\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[textwidth=165mm,top=24mm,bottom=25mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{newtxtext,newtxmath,microtype}
\usepackage{booktabs,enumitem,needspace,adjustbox,array,tabularx,graphicx}
\usepackage{tikz}
\usepackage{capt-of}
\usepackage[hidelinks,
 pdfauthor={Julius A. Zeiss},
 pdftitle={No Particle Left Behind: A Quantum de Finetti Theorem Without a Partial Trace},
 pdfsubject={Bose symmetry, positive partial transpose and finite quantum de Finetti estimates}]{hyperref}
\usepackage[capitalise,noabbrev,nameinlink]{cleveref}
\setlist{leftmargin=1.6em,topsep=4pt,itemsep=2pt}
\setlist[enumerate]{align=left,leftmargin=1.8em,labelwidth=1.45em,labelsep=.35em}

\newtheoremstyle{result}{8pt}{6pt}{\itshape}{}{\bfseries}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}

\newcommand{\B}{\mathcal B}
\newcommand{\U}{\mathcal U}
\newcommand{\kk}{\mathbf k}
\newcommand{\nn}{\mathbf n}
\newcommand{\dd}{\mathbf d}
\newcommand{\dif}{\mathrm d}
\newcommand{\id}{\mathrm{id}}
\newcommand{\one}{\mathbf 1}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\Ad}{\operatorname{Ad}}

\newcommand{\diag}{\operatorname{diag}}

\newcommand{\PPT}{\mathrm{PPT}}
\newcommand{\SEP}{\mathrm{SEP}}
\newcommand{\LOCC}{\mathrm{LOCC}}
\newcommand{\la}{\lesssim}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\bra}[1]{\langle #1|}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\norm}[1]{\left\|#1\right\|}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\cL}{\mathcal L}

\newcommand{\cA}{\mathcal A}

\newcommand{\ad}{\operatorname{ad}}
\newcommand{\V}{\mathcal V}

\newcommand{\panel}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}

\theoremstyle{result}
\newtheorem{conjecture}{Conjecture}

\newcommand{\mainbox}[1]{\displaystyle #1}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}

\begin{document}
\setlength{\abovedisplayskip}{5pt plus 2pt minus 1pt}
\setlength{\belowdisplayskip}{5pt plus 2pt minus 1pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{4pt}
\begin{center}
  {\LARGE\bfseries No Particle Left Behind\par}
  \vspace{4pt}
  {\Large\bfseries A Quantum de Finetti Theorem Without a Partial Trace\par}
  \vspace{15pt}
  {\large Julius A. Zeiss\par}
  \vspace{4pt}
  {\small\itshape Institute for Quantum Information, RWTH Aachen University, Aachen, Germany\par}
  {\small\href{mailto:jzeiss@physik.rwth-aachen.de}{\texttt{jzeiss@physik.rwth-aachen.de}}\par}
  \vspace{7pt}
  20 December 2026
\end{center}

\begin{abstract}
\noindent We prove a quantum de Finetti theorem without a partial trace. This constitutes a substantial departure from the standard finite quantum de Finetti setting, where, under Bose symmetry alone, vanishing worst-case trace-norm error requires discarding almost all particles, even at fixed local dimension $d\ge2$. For Bose-symmetric states, we show that positivity under partial transpose across a single balanced cut allows the entire $n$-particle state to be approximated by a mixture of pure tensor powers with trace-norm error $O(n^{-2})$ at fixed dimension. For sufficiently large $d$, the optimal worst-case error has order
\[
             \min\left\{1,\frac{d^{3/2}}n,\frac{d^{5/2}}{n^{3/2}},\frac{d^4}{n^2}\right\}.
\]
It vanishes precisely when $d=o(n^{2/3})$ and tends to the maximal trace-norm distance two when $d/n^{2/3}\to\infty$. For sufficiently large $d\le n$, we determine the optimal order at every prescribed sample size $2\le k\le n$. Requiring a single mixing distribution for all sizes costs a factor of $\Theta(\sqrt d/\log(2d))$ in the worst case over lengths $n\ge d$. In each case, the mixture can reproduce the one-particle state exactly. These results extend to two gases of equal length. We also establish multipartite bounds at fixed dimensions, prove sharpness under local measurements in a range of dimensions, and determine the cost of preserving both one-particle states at unequal lengths in sufficiently large fixed dimensions. We expect this theorem to have broad applications in quantum information theory and mathematical physics, particularly in settings where tracing out even a single particle can erase the correlations of interest.
\end{abstract}

\section{Introduction}\label{sec:intro}

Choose a coin at random and toss that same coin repeatedly. Conditional on its probability $p$ of heads, the tosses are independent. Yet the first toss can tell us the outcome of every toss to come. This happens, for instance, if we choose with equal probability between a two-headed coin and a two-tailed coin.

Write $X_i=1$ for heads and $X_i=0$ for tails. Whatever the distribution of $p$, the sequence is \emph{exchangeable}, meaning that its law is unchanged by any finite permutation. The classical de Finetti theorem gives the converse \cite[pp.~35--36]{deFinetti}. Every infinite exchangeable sequence of bits can be generated this way. For any string $x$ of length $k$ with $s$ ones,
\[
   \Pr\bigl((X_1,\ldots,X_k)=x\bigr)=\int_0^1 p^s(1-p)^{k-s}\,\dif\nu(p).
\]
The same probability measure $\nu$ works for every $k$. All dependence comes from drawing the bias once for the entire sequence.

The quantum de Finetti theorem replaces the random bias by a random one-particle state \cite{Stormer,HM,CFS}. Consider permutation-invariant states $\rho_k$ on $(\C^d)^{\otimes k}$ for every $k\ge1$, consistent in the sense that tracing out one particle of $\rho_{k+1}$ gives $\rho_k$. There is a probability measure $\mu$ on density matrices such that
\[
                        \rho_k=\int \sigma^{\otimes k}\,\dif\mu(\sigma)
                        \qquad(k\ge1).
\]
For a Bose gas we assume in addition that each $\rho_k$ is supported on the symmetric subspace $\Sym^k\C^d$. Then $\sigma$ can be taken pure~\cite{LNR}. Draw a unit vector $u\in\C^d$, called an orbital, and put every particle in that orbital. This single distribution predicts the statistics of every joint measurement, at every size.

\clearpage
\panel{What changes for a finite system}
Shuffle a string of $n/2$ zeros and $n/2$ ones uniformly, with $n$ even. The bits are exchangeable, yet their sum is fixed. A small sample looks much like independent fair coin tosses. Counting all the ones reveals the constraint. More generally, given the total number of ones in an exchangeable string, the first $k$ bits are a sample without replacement. Sampling with replacement gives a de Finetti approximation in which the random bias is the fraction of ones in the full string \cite{DF}.

For a finite Bose gas we are given a single state $\rho$ on $\Sym^n\C^d$, with no guarantee of an infinite extension. The usual finite quantum de Finetti theorem approximates the marginal $\rho_k$ obtained by tracing out $n-k$ particles \cite{CKMR,Chiribella,LNR}. One construction uses a collective measurement on the gas to estimate an orbital $u$. Preparing $k$ copies of the estimate and averaging over outcomes gives the approximating mixture \cite{Chiribella,LNR}. Write $P_u=\ket{u}\bra{u}$. For the best choice of distribution, Jeronimo, Wu and Xu \cite[Theorem~1.3]{JWXarg} give the dimension-dependent bound
\[
    \inf_\mu\left\|\rho_k-\int P_u^{\otimes k}\,\dif\mu(u)\right\|_1
             \le C\min\left\{1,\frac{k\sqrt d}{n}\right\}\qquad(2\le k\le n).
\]
At fixed $d\ge2$ the worst-case trace-norm error vanishes precisely when $k=o(n)$ \cite{CKMR}. Thus a uniform guarantee of vanishing error requires discarding almost all particles.

\par\smallskip\noindent\textbf{What can the last particle reveal?}\enspace
Return to the two coins. The corresponding mixture of powers puts all $n$ particles in mode $0$ or all in mode $1$, with equal probabilities. Compare this mixture with the coherent Greenberger--Horne--Zeilinger (GHZ) superposition
\[
           \ket{\mathrm{GHZ}_n}=\frac{\ket0^{\otimes n}+\ket1^{\otimes n}}{\sqrt2}.
\]
Every proper marginal of this state agrees exactly with the corresponding marginal of the mixture. A joint measurement on all $n$ particles distinguishes the two preparations with success probability $3/4$ under equal priors. Even an exact de Finetti representation on $n-1$ particles can miss this coherence.

\panel{A quantum de Finetti theorem without a partial trace}
When can we approximate $\rho$ itself? We impose positivity under partial transpose (PPT) across a single balanced cut. Transposing $\lfloor n/2\rfloor$ particles in a product basis must leave a positive operator. This excludes the GHZ state while allowing entanglement \cite{Peres,HHH,TG,Tura}. Bose support is essential too. The shuffled string encoded in a computational basis is permutation invariant and PPT across every cut, yet its trace-norm distance from mixtures of tensor powers tends to two (Appendix~\ref{app:examples}).

Earlier work on PPT symmetric extensions controls small marginals \cite{DPS,NOP,ZB}. We show that under Bose symmetry and balanced PPT one can keep \emph{every particle}. There is a distribution $\mu$ on orbitals such that
\[
      \left\|\rho-\int P_u^{\otimes n}\,\dif\mu(u)\right\|_1\le \frac{C_d}{n^2},
      \qquad \int P_u\,\dif\mu(u)=\rho_1 .
\]
The mixture approximates the statistics of every joint measurement on the gas and reproduces the one-particle state exactly. The key is to read the matrix entries of $\rho$ as candidate moments of a random orbital. Balanced PPT makes the resulting functional positive on a class of polynomial squares. It also controls how much small collective rotations can change the entire state. Together these properties allow us to construct a genuine probability distribution with the required accuracy.

\panel{The number of modes and the choice of a single law}
How large can $d$ be? The worst-case error on the full state vanishes precisely when $d=o(n^{2/3})$ and tends to two when $d/n^{2/3}\to\infty$.

The classical theorem suggests a further question. Taking marginals of the approximating mixture gives one law for every size, with the same error bound. A small sample, however, may admit a much more accurate approximation. Can one law attain the best order at \emph{each} size? For sufficiently large $d\le n$ we determine the optimal order for every $2\le k\le n$. Requiring one law to serve all these sizes costs a factor of order $\sqrt d/\log(2d)$ in the worst case over lengths $n\ge d$.

Section~\ref{sec:results} gives the results for one and two gases, followed by the multipartite bounds and applications. Section~\ref{sec:sketch} sketches the main ideas. Section~\ref{sec:discussion} discusses the boundary regimes and open problems. All proofs are in the appendices.
\clearpage

\clearpage
\section{Results}\label{sec:results}
\subsection{A quantum de Finetti theorem without a partial trace}\label{sec:full}

Consider two gases with $n$ particles each. In a de Finetti approximation we draw the orbitals \emph{jointly}. Putting each gas in its own orbital then preserves the possibility of correlations between the gases. Taking $d_B=1$ gives the theorem for a single gas.

Write $P_u=\ket{u}\bra{u}$ for the projector onto an orbital and $X_{k,\ell}$ for the marginal on $k$ particles of gas $A$ and $\ell$ of gas $B$. A zero index or tensor exponent omits that gas. We use the full trace norm $\|Z\|_1=\Tr\sqrt{Z^\dagger Z}$, so the distance between states is at most two.

\begin{theorem}[Quantum de Finetti without a partial trace]\label{main:full}
Let $n\ge2$ and let $X$ be a density operator supported on
$\Sym^n\C^{d_A}\otimes\Sym^n\C^{d_B}$. Suppose $X^\Gamma\ge0$, where $\Gamma$ jointly transposes $\lfloor n/2\rfloor$ particles of each gas in fixed local bases. Then there exists a probability measure $\mu$ on pairs of unit vectors $u\in\C^{d_A}$ and $v\in\C^{d_B}$ such that
\begin{equation}\label{eq:fulld}
 \left\|X-\int P_u^{\otimes n}\otimes P_v^{\otimes n}\,\dif\mu(u,v)\right\|_1
 \le C\min\left\{1,\frac{d^{3/2}}n,\frac{d^{5/2}}{n^{3/2}},\frac{d^4}{n^2}\right\},
\end{equation}
where $d=\max(d_A,d_B)$ and $C$ is an absolute constant. Moreover, $\mu$ can be chosen to reproduce both one-particle states exactly,
\[
 \int P_u\,\dif\mu(u,v)=X_{1,0},\qquad
 \int P_v\,\dif\mu(u,v)=X_{0,1}.
\]

For all sufficiently large $d$ and every $n\ge2$, there exists such a state $X$ for which every probability measure $\mu$ incurs an error of at least $c$ times the minimum in \eqref{eq:fulld}, with $c>0$ absolute.

As $n\to\infty$, the worst-case error tends to zero if and only if $d=o(n^{2/3})$. It tends to two if $d/n^{2/3}\to\infty$. These conclusions hold with or without the one-particle constraints. All lower bounds hold even for states that are PPT across every particle cut.
\end{theorem}

\panel{What the representation predicts}
Given $X$, draw $(u,v)$ from $\mu$ and prepare $n$ copies of each orbital. The law is fixed before the measurement is chosen. If the trace-norm error is $\varepsilon$, every event probability changes by at most $\varepsilon/2$. Even a joint measurement on all particles distinguishes the two preparations with success probability at most $1/2+\varepsilon/4$ under equal priors. Learning $\mu$ from independent preparations is a separate problem.

For one gas of fixed dimension $d\ge3$, the worst-case order $n^{-2}$ can already be detected by local measurements (\cref{th:lower}). A single two-mode gas admits a faster rate without the exact one-particle constraint (Section~\ref{sec:two-modes}).

\panel{Calibration and error}
Let $\mathcal B$ denote the states in \cref{main:full}. We call the condition $X^\Gamma\ge0$ \emph{balanced PPT}. A law matching both one-particle states is \emph{calibrated}. The joint pair $X_{1,1}$ may still have error. Write
\[
 Y_{k,\ell}(\mu)=\int P_u^{\otimes k}\otimes P_v^{\otimes\ell}\,\dif\mu(u,v),\qquad
 e_k(X,\mu)=\norm{X_{k,k}-Y_{k,k}(\mu)}_1 .
\]
The worst-case errors at size $k$ are
\begin{equation}\label{eq:error}
 \Delta_k=\sup_{X\in\mathcal B}\inf_\mu e_k(X,\mu),\qquad
 \Delta_k^{\rm cal}=\sup_{X\in\mathcal B}\inf_{\mu\ {\rm calibrated}}e_k(X,\mu).
\end{equation}
We display the parameters as $\Delta_k(n;d_A,d_B)$ when needed. In the growing-dimension results $a\asymp b$ means comparison in both directions up to absolute positive constants. In particular, the best fixed-dimensional prefactor $K(d_A,d_B)=\sup_{n\ge2}n^2\Delta_n$ grows as $d^4$. This order is already attained at $n=d^3$ (Appendix~\ref{app:assembly}).

\clearpage
\subsection{A prescribed retained size}\label{sec:retained}

Suppose the observer announces the number $k$ of particles to be retained per gas. The best approximation can now be much more accurate. The relevant scale is the square of the collective displacement $\sqrt k\,d/n$ of an orbital in the proof. In the examples giving the lower bound for $d\le n$, it also describes the expected number of sampled particles outside a distinguished mode, up to constants. Put
\begin{equation}\label{eq:profile}
 y=\frac{kd^2}{n^2},\qquad R_d(y)=\min\left\{1,\frac y{\sqrt d},\frac{y^{3/2}}{\sqrt d},y^2\right\}.
\end{equation}

\begin{theorem}[Sharp retained-size profile]\label{main:retained}
For all sufficiently large $d\le n$ and all $2\le k\le n$,
\begin{equation}\label{eq:prescribed}
              \mainbox{\Delta_k\asymp\Delta_k^{\rm cal}\asymp R_d(kd^2/n^2).}
\end{equation}
One real parent state for each choice of dimensions and length, invariant under every particle partial transpose, attains the lower bound simultaneously for all these sizes. The separating measurement can depend on $k$.

Along any sequence with $n\to\infty$, $d=O(n)$ and $2\le k\le n$, the error tends to zero precisely when $kd^{3/2}/n^2\to0$, and tends to two if $kd^{3/2}/n^2\to\infty$. Both statements hold with or without calibration.
\end{theorem}

\par\smallskip\noindent\begin{minipage}{\linewidth}
\centering\small
\captionof{table}{Optimal error orders for large $d$. Setting $k=n$ gives $y=d^2/n$.}\label{tab:orders}
\vspace{4pt}
\renewcommand{\arraystretch}{1.28}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
\multicolumn{2}{l}{\textbf{Prescribed size} ($d\le n$)}&
\multicolumn{2}{l}{\textbf{Entire state} ($k=n$)}\\
\cmidrule(r){1-2}\cmidrule(l){3-4}
Scale & Error order & Length & Error order\\
\midrule
$y\ge\sqrt d$&$1$&$n\le d^{3/2}$&$1$\\
$1\le y\le\sqrt d$&$y/\sqrt d$&$d^{3/2}\le n\le d^2$&$d^{3/2}/n$\\
$1/d\le y\le1$&$y^{3/2}/\sqrt d$&$d^2\le n\le d^3$&$d^{5/2}/n^{3/2}$\\
$y\le1/d$&$y^2$&$n\ge d^3$&$d^4/n^2$\\
\bottomrule
\end{tabular*}
\end{minipage}

\medskip
The parent in \cref{main:retained} is PPT across every cut. For one gas the linear term $y/\sqrt d$ is $d/n$ times the scale $k\sqrt d/n$ in Section~\ref{sec:intro}. For $d\asymp n$ one can still keep $k=o(\sqrt n)$ particles per gas with vanishing error. A single particle of one gas always has an exact representation. One particle from \emph{each} gas is a different problem, treated in Section~\ref{sec:discussion}.

\par\medskip
\noindent\begin{minipage}{\linewidth}
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round]
  \begin{scope}[x=9.5mm,y=10.6mm]
    \fill[black!4] (0,0) -- (6,0) -- (6,2) -- cycle;
    \fill[black!10] (0,0) -- (6,2) -- (6,3) -- cycle;
    \fill[black!17] (0,0) -- (6,3) -- (6,4) -- cycle;
    \fill[black!26] (0,0) -- (6,4) -- (6,5) -- (0,5) -- cycle;
    \draw[thin] (6,0) -- (6,5) -- (0,5);
    \draw (0,0) -- (6,2) node[right] {$d=n^{1/3}$};
    \draw (0,0) -- (6,3) node[right] {$d=n^{1/2}$};
    \draw[very thick] (0,0) -- (6,4) node[right] {$d=n^{2/3}$};
    \draw[->] (0,0) -- (6.28,0);
    \draw[->] (0,0) -- (0,5.25);
    \node[anchor=west] at (.09,5.28) {$\log d$};
    \node[below] at (5.45,0) {$\log n$};
    \node at (4.15,.66) {$d^4/n^2$};
    \node[rotate=25] at (4.15,1.71) {$d^{5/2}/n^{3/2}$};
    \node[rotate=33] at (4.15,2.41) {$d^{3/2}/n$};
    \node at (2.43,3.54) {Order $1$};
    \node at (3.68,-.95) {\textbf{(a)}\quad Full state};
  \end{scope}
  \begin{scope}[shift={(133mm,53mm)},x=24mm,y=16.78mm]
    \draw[black!55,densely dotted] (-1.5,-2) -- (-1,-2) -- (-1,-3.16)
        (-1.5,-.5) -- (0,-.5) -- (0,-3.16) (.5,0) -- (.5,-3.16);
    \draw[black!55,thin] (-1.5,0) -- (1,0) -- (1,-3.16);
    \draw[->] (-1.5,-3.16) -- (1.12,-3.16);
    \draw[->] (-1.5,-3.16) -- (-1.5,.28);
    \node[anchor=west] at (-1.48,.21) {$\log_d R_d(y)$};
    \node[anchor=east] at (1.1,-3.65) {$\log_d y$};
    \foreach \x/\lab in {-1/-1,0/0,.5/{1/2},1/1}
        \draw (\x,-3.16) -- ++(0,-.06) node[below] {$\lab$};
    \foreach \y/\lab in {-2/-2,-.5/{-1/2},0/0}
        \draw (-1.5,\y) -- ++(-.04,0) node[left] {$\lab$};
    \draw[very thick] (-1.5,-3) -- (-1,-2) -- (0,-.5) -- (.5,0) -- (1,0);
    \foreach \x/\y in {-1/-2,0/-.5,.5/0} \fill (\x,\y) circle[radius=1.6pt];
    \node at (-1.09,-2.62) {$2$};
    \node at (-.32,-1.47) {$3/2$};
    \node at (.33,-.53) {$1$};
    \node at (.75,-.26) {$0$};
    \node at (-.25,-3.76) {\textbf{(b)}\quad Prescribed size};
  \end{scope}
\end{tikzpicture}
\par\small
\captionof{figure}{Optimal error orders for large $d$, up to absolute constants. In (a) the heavy line marks the threshold for retaining the entire state. In (b) the numbers give the slopes of $\log_d R_d(y)$ as a function of $\log_d y$, with breakpoints at $y=1/d,1,\sqrt d$ in \eqref{eq:profile}.}\label{fig:profile}
\end{minipage}

\clearpage
\subsection{The cost of using one law at every size}\label{sec:all-sizes}

In \cref{main:retained} the observer specifies $k$ and then we choose the distribution. Reverse this order. We know the parent state $X$ and must commit to a distribution $\mu$. Only then does the observer choose how many particles to measure. Can the same $\mu$ attain the orders in Table~\ref{tab:orders} at every size?

\panel{A conflict between two sizes}
Consider a single gas of length $n=(d-1)^2$. When the distribution may depend on the sample size, the two ends of the range satisfy
\[
        \Delta_2\asymp d^{-4},\qquad \Delta_n\asymp d^{-1/2}.
\]
Both errors vanish. Yet there is a sequence of real states $X$ at these lengths, invariant under every particle partial transpose, for which any sequence of distributions $\mu$ satisfies
\[
       e_2(X,\mu)=O(d^{-4})\quad\Longrightarrow\quad
                    \liminf_{d\to\infty} e_n(X,\mu)>0 .
\]
Insisting on the optimal order for two particles can prevent convergence on the entire gas. What goes wrong? Matching both the populations and a coherence on two particles to this accuracy forces large \emph{relative} fluctuations in the occupation probability outside a distinguished mode. A measurement on all particles detects those fluctuations. Section~\ref{sec:compromise} describes the two experiments and Appendix~\ref{app:common} gives the construction.

\panel{The optimal compromise}
Measure the loss at each size by dividing the actual error by the optimal worst-case order for that size. The observer maximizes this ratio over $k$. We minimize it over the distributions available for the given state. The outer suprema below ask for a guarantee uniform in the state and the length.

\begin{theorem}[One law for all sizes]\label{main:common}
Fix $d_A,d_B$ with $d=\max(d_A,d_B)$ sufficiently large. Then
\begin{equation}\label{eq:sim}
 \mainbox{\sup_{n\ge d}\ \sup_{X\in\mathcal B}\ \inf_{\mu}\ \max_{2\le k\le n}
              \frac{e_k(X,\mu)}{R_d(kd^2/n^2)}
             \asymp\frac{\sqrt d}{\log(2d)} .}
\end{equation}
The upper bound holds with calibration. The lower bound allows arbitrary laws and already holds at $n=(d-1)^2$ for a state invariant under every particle transpose.
\end{theorem}

The factor in \eqref{eq:sim} measures the largest relative loss across sizes. It need not occur at every length or at every size. In fact, a single calibrated distribution suffices up to an absolute constant throughout each of the following ranges, with a possibly different distribution for each range.
\[
\begin{array}{lcl}
   \text{Range}&\text{Error order}&\text{Uniform guarantee}\\[2pt]\hline\\[-6pt]
   y\le 1/d &\quad y^2 &\quad\text{\cref{prop:quartic}}\\[3pt]
   1/d\le y\le 1 &\quad y^{3/2}/\sqrt d &\quad\text{\cref{prop:middle}}\\[3pt]
   y\ge 1 &\quad \min\{1,y/\sqrt d\} &\quad\text{\cref{prop:linear}}
\end{array}
\]
The difficulty is to cover different ranges with the same distribution. The proof of the sharp factor uses a sequence of intermediate sample sizes to quantify the conflict seen at the two endpoints.

\panel{What changes at fixed dimension}
If the dimensions are fixed, the loss can be absorbed into the constant. We can then ask for more flexibility in the sample. In particular, we may wish to retain different fractions of two gases or to study correlations among several species.

\clearpage
\subsection{Unequal blocks and local measurements}\label{sec:setup}

We now fix the dimensions and allow each species to have its own number of particles. A \emph{block} consists of the particles of one species. One law will serve all retained sizes in all blocks.

Fix $m\ge1$ species, $H_i=\C^{d_i}$ with $d_i\ge2$, and write
\[
 \mathcal H_{\nn}=\bigotimes_{i=1}^m\Sym^{n_i} H_i,\qquad
 \Pi_{\kk}(u)=\bigotimes_{i=1}^m P_{u_i}^{\otimes k_i}.
\]
Unless indicated otherwise, $1\le k_i\le n_i$ on every block. The balanced partial transpose acts on $\lfloor n_i/2\rfloor$ sites in each block, jointly. A state on $\mathcal H_{\nn}$ is identified with its extension by zero to the full tensor product. Write $X_{\kk}$ for its marginal and let $\dd=(d_1,\ldots,d_m)$. In the fixed-dimension bounds all implicit constants may depend on $\dd$, including the number of blocks, and are independent of $\nn,\kk,X$. Define
\begin{equation}\label{eq:rate}
 b_i=\frac{k_i}{n_i^2},\qquad
 R(\nn,\kk)=\sum_{i=1}^m\frac{k_i(k_i-1)}{n_i^4}
              +\sum_{1\le i<j\le m} b_i b_j .
\end{equation}
Unlike $R_d$ in \eqref{eq:profile}, $R$ records which blocks supply a pair of sites. The first sum counts ordered pairs within a block and the second counts pairs from different blocks, each weighted by the lengths. A block represented by a single site contributes only through its correlations with other blocks.

\begin{theorem}[Uniform multipartite upper bound]\label{th:main}
For every state $X$ on $\mathcal H_{\nn}$ with positive partial transpose across the balanced cut there is one finitely supported probability measure $\mu$ on tuples of unit vectors such that
\begin{equation}\label{eq:main}
 \|X_{\kk}-Y_{\kk}\|_1\le C_{\dd}R(\nn,\kk),
 \qquad Y_{\kk}=\int\Pi_{\kk}(u)\,\dif\mu(u)
\end{equation}
for every vector of positive retained sizes. The one-particle matrix of any one chosen shortest block can be preserved exactly.
\end{theorem}

For one gas the bound is $C_d k(k-1)/n^4$, including zero error at $k=1$. For two gases of equal length the simultaneous error is at most $C_{d_A,d_B}(k+\ell)^2/n^4$. Both one-particle matrices can then be preserved exactly (\cref{main:means}).

\panel{Local detection}\label{sec:sharp-intro}
The approximating mixture is fully separable. The larger class $\mathsf{FS}_{\kk}$ of all fully separable states on the retained particles allows different preparations within the same gas. How well can a local experiment distinguish a PPT state even from this larger class?

Treat each particle as a party. For Hermitian $Z$ define \cite{MWW}
\[
  \|Z\|_{\mathrm{LO}}=\sup_{\{M_x\}}\sum_x|\Tr(M_x Z)|,\qquad
  \|\cdot\|_{\mathrm{LO}}\le\|\cdot\|_{\LOCC}\le\|\cdot\|_{\SEP}
      \le\|\cdot\|_{\PPT}\le\|\cdot\|_1 .
\]
The supremum is over products of single-particle positive operator-valued measures (POVMs). Write $\operatorname{dist}_{\mathrm{LO}}$ for the induced distance to a set. LOCC allows local operations and classical communication. SEP and PPT require measurement effects to be fully separable or positive under all partial transposes, respectively. These restrictions on measurements are independent of the PPT hypothesis on $X$.

\begin{theorem}[Sharpness, including qubits]\label{th:sharp}
For each $d_A,d_B\ge2$ there is a constant $c=c(d_A,d_B)>0$ such that for every $n\ge2$ there is a separately Bose-symmetric state $X$, PPT across every bipartition, such that
\begin{equation}\label{eq:loc}
 \operatorname{dist}_{\mathrm{LO}}(X_{t,t},\mathsf{FS}_{t,t})
 \ge c\,t^2/n^4\qquad (2\le t\le n).
\end{equation}
One state works for every $2\le t\le n$. If the local dimensions admit PPT entanglement, one state works for the entire range $1\le t\le n$.
\end{theorem}

For two qubit gases of equal length $n\ge2$, a single pair is always separable under balanced PPT \cite{HHH}. Retaining just two particles per gas already gives the order in \eqref{eq:loc}.

\clearpage
\panel{From individual pairs to arbitrary sizes}
For blocks of dimension at least three, the separate local tests in \cref{th:lower} detect the contributions to \eqref{eq:rate} from within a block and across blocks. Together with \cref{th:main} they yield the following comparison for unequal lengths.

\begin{corollary}[Unequal blocks]\label{cor:unequal}
If every $d_i\ge3$, the worst-case error for each vector of positive retained sizes is comparable to $R(\nn,\kk)$, uniformly in the lengths and the sizes. This holds for every measurement norm between the local and trace norms, for either the fully separable target or the convex hull of $\Pi_{\kk}(u)$, and under either the balanced or the all-cuts PPT hypothesis.
\end{corollary}

The extremizing state in \cref{cor:unequal} may depend on the tuple. Appendix~\ref{sec:scores} gives simultaneous bounds for the individual terms of $R$.

\subsection{The cost of preserving both one-particle states}\label{sec:calibration}

Return to two gases. In this subsection $m$ denotes the shorter length, so $n_A=m\le n=n_B$. Retain $k$ particles from $A$ and $\ell$ from $B$. In this notation the benchmark of \cref{cor:unequal} is
\[
  R=R((m,n),(k,\ell))=
    \frac{k(k-1)}{m^4}+\frac{k\ell}{m^2 n^2}+\frac{\ell(\ell-1)}{n^4}.
\]
\Cref{th:main} allows the one-particle state of $A$ to be matched exactly. Suppose both one-particle states are known and we insist that our distribution reproduce them. How much freedom does this leave to fit the correlations?

\begin{theorem}[The price of preserving both means]\label{main:means}
For fixed dimensions $d_A,d_B\ge2$ and a separately Bose-supported state PPT on the joint balanced cut there exists one finite calibrated law such that, simultaneously for $1\le k\le m,\ 1\le\ell\le n$,
\begin{equation}\label{eq:means}
 \mainbox{\norm{X_{k,\ell}-Y_{k,\ell}(\mu)}_1\le
 C_{d_A,d_B}\left(R+\frac{\sqrt\ell}{m^3n}\right).}
\end{equation}
For $d_A\ge5$ and $d_B\ge14$ the order on the right is optimal in the worst case at each $(k,\ell)$. The lower bound holds for all-cuts PPT inputs, under local measurements, even against fully separable competitors required to reproduce only the average of the longer block's one-site marginals.
\end{theorem}

\panel{One particle from each gas}
In the dimensions of the matching lower bound, requiring both means changes the optimal worst-case order from $1/(m^2n^2)$ to $1/(m^3n)$. The ratio is of order $n/m$. For instance, if $n=m^2$, the two orders are $m^{-6}$ and $m^{-5}$. Even a measurement on a single pair can reveal the cost of the second constraint.

\panel{Every particle}
For $d_A\ge5$ and $d_B\ge14$, the cost at full retention depends on whether the shorter block contains a pair. For $m\ge2$ the error remains of order $1/m^2$ with both means fixed. For $m=1$ the first term of $R$ disappears and the optimal order changes from $1/n$ to $1/\sqrt n$. For intermediate samples the new term can dominate only when $k=1$ and $\ell<(n/m)^2$. In that range its dependence on the longer sample is through $\sqrt\ell$.

\panel{Where the dimensions enter}
The lower bound in Appendix~\ref{app:means} uses the Choi--Lam quartic \cite{CL} in four real directions transverse to one orbital of $A$. Thirteen quadratic coordinates are paired with thirteen transverse directions at an orbital of $B$. This gives the sufficient dimensions $5$ and $14$. Whether smaller dimensions suffice is open.

\clearpage
\subsection{Applications}\label{sec:uses}

\panel{Broadcast channels}
A channel $\Phi$ distributes a $D$-dimensional input to $n$ receivers, each of dimension $d$. Assume its output is supported on $\Sym^n\C^d$ and write $\Phi_k$ for its marginal on $k$ outputs. How closely can one simulate the channel by measuring the input once and sending the same pure state to every receiver?

Without a transpose assumption, Chiribella \cite[Theorem~4]{Chiribella} gives a single such simulation with diamond-norm error at most $2dk/n$ for every $k$. We impose balanced PPT on the normalized Choi state, leaving the input reference untransposed. We use the full diamond norm, allowing an observer to keep a quantum reference.

\begin{theorem}[Uniform approximation of broadcast channels]\label{th:channel}
Let $\Phi$ have output supported on $\Sym^n\C^d$. Suppose its Choi state remains positive after transposing $\lfloor n/2\rfloor$ outputs. There is a finite POVM $(M_j)_j$ on the input and unit vectors $v_j\in\C^d$ such that
\begin{equation}\label{eq:diamond}
 \Psi_k(\rho)=\sum_j\Tr(M_j\rho)P_{v_j}^{\otimes k},\qquad
 \|\Phi_k-\Psi_k\|_\diamond\le C_d\,k/n^2\qquad(1\le k\le n).
\end{equation}
The constant is independent of $D$. If $\C^D\otimes\C^d$ admits PPT entanglement, for each $n$ there is one such $\Phi$ whose Choi state is PPT across every cut and for which
\[
  \inf_{\Lambda\ {\rm entanglement\ breaking}}
           \|\Phi_k-\Lambda\|_\diamond\ge c_{D,d}\,k/n^2
                  \qquad(1\le k\le n).
\]
Here the infimum allows arbitrary preparations on the $k$ outputs.
\end{theorem}

At fixed output dimension this gives error $O_d(n^{-1})$ even if all receivers pool their outputs. The same measurement of the input works for every group of receivers.

\panel{Optimization and sums of squares}
Consider an observable $H_t$ on $t$ particles in each of two equal-length blocks. Its minimum over orbital powers exceeds the minimum over marginals of balanced PPT states by at most $C_{d_A,d_B}\|H_t\|_\infty t^2/n^4$. At $t=n$ this gives $O(1/n)$ error in the total energy for $\|H_n\|_\infty=O(n)$ at fixed dimensions. The comparison concerns the minimum over powers, which may exceed the unrestricted ground energy.

One common distribution also controls sums of observables acting on different numbers of particles. In the following certificate $\kk$ runs over $1\le k_i\le n_i$ in each block. The dual relaxation allows a Hermitian, trace-one operator $X$ on $\mathcal H_{\nn}$ subject to $X^\Gamma\ge0$ alone, even if $X$ itself has a negative eigenvalue.

\begin{corollary}[A common balanced bidegree]\label{cor:sos}
Let $W_{\kk}$ be Hermitian operators on $\mathcal H_{\kk}$, possibly zero. On the product of unit spheres define
\[
 p(u)=\sum_{\kk}\Tr(W_{\kk}\Pi_{\kk}(u)),\qquad p_{\min}=\min_u p(u).
\]
Then on these spheres there is an identity
\begin{equation}\label{eq:sos}
 p(u)-p_{\min}+C_{\dd}\sum_{\kk}R(\nn,\kk)\|W_{\kk}\|_\infty
               =\sum_a |f_a(u,\bar u)|^2 ,
\end{equation}
where every $f_a$ is homogeneous of bidegree $(\lceil n_i/2\rceil,\lfloor n_i/2\rfloor)$ in $(u_i,\bar u_i)$ for each $i$. If $p\ge0$, the same conclusion holds with $p_{\min}$ replaced by zero. For two equal blocks and a single nonzero contraction $W_{t,t}$, the worst-case required shift is of order $t^2/n^4$ for $2\le t\le n$, already for qubits.
\end{corollary}

\panel{Relative entropy of entanglement}
Under the assumptions of \cref{main:full} at fixed dimensions, a single mixture also yields relative entropy $O_{d_A,d_B}(t^2\log(1+t)/n^4)$ from $X_{t,t}$ to its approximation for every $1\le t\le n$. In particular the relative entropy of entanglement of the entire state is $O_{d_A,d_B}(\log n/n^2)$. See Appendix~\ref{app:applications} for all three applications.

\clearpage
\section{Proof sketches}\label{sec:sketch}

\subsection{How a balanced transpose gives access to all particles}

Consider one gas and a measurement on $k$ of its $n$ particles. A rotation through an angle of order $1/n$ barely moves a single orbital. Yet its generator on the full gas can have norm $n$, so averaging over such rotations could change a global measurement by order one. Two uses of the same PPT hypothesis let us localize the orbital and still recover these measurements.

\panel{The state as a table of moments}
For a mixture of powers, each matrix entry of $X_k$ is the expectation of a monomial in $u$ and $\bar u$. For a general Bose state read the entries in the same way, as values of a linear functional $L$ on polynomials. Bose support makes the order of the indices immaterial. Taking a partial trace corresponds to inserting $\|u\|^2=1$. After averaging over the phase of $u$, balanced PPT gives
\[
 L(P_u^{\otimes k})=X_k,\qquad
 L(|f|^2)\ge0\quad
 \bigl(\deg_u f\le\lceil n/2\rceil,\ 
       \deg_{\bar u} f\le\lfloor n/2\rfloor\bigr).
\]
The two degrees count ordinary and transposed sites. Positivity on these squares need not give a probability law for the full table.

We choose a random rotation $U$ such that the density $K(u,x)$ of $x=Uu$ is an average of squares of low-degree polynomials in $u$. Then $L(K(\cdot,x))$ gives a genuine probability density for the center $x$. Weighting by $K$ leaves enough degrees available to ask for local moments of the displacement $u-x$. At a center of positive density the analogue of a conditional expectation is
\[
 L(f\mid x)=\frac{L(K(\cdot,x)f)}{L(K(\cdot,x))}.
\]
At $k=n$, however, the matrix polynomial $P_u^{\otimes n}$ already uses the entire degree available. We cannot simply insert it into this formula. We need to reconstruct its expectation from much lower degrees.

\panel{Why the rotation is gentle}
Let $G=\sum_{a=1}^k H_a$ for a one-particle Hermitian contraction $H$. Retain a balanced cut on the $k$ sites, with transposed set $F$. The rotation acts on density matrices by commutators, and transposition reverses the order on the sites in $F$. Thus
\[
 [G,X_k]^\Gamma=[T,X_k^\Gamma],\qquad
 T=\sum_{a\notin F} H_a-\sum_{a\in F} H_a^{\mathsf T}.
\]
Measuring the indicated one-site observables in the positive state $X_k^\Gamma$ gives exchangeable outcomes before the minus signs are applied. Pair sites of opposite signs and randomly swap the outcomes within each pair. The signed sum has standard deviation $O(\sqrt k)$, even when the particles are strongly correlated.

A bound on the transposed error alone would be insufficient, since partial transpose can change trace norms dramatically. To return to the original trace norm we use Bose support again. For $W$ supported on $\Sym^k\C^d$, \cref{lem:inverse} gives $\|W\|_1\le4^{d-1}\|W^\Gamma\|_1$, independently of $k$.

\panel{Recovering the state}
At fixed $d$ we correct the rotated power on up to three sites at a time. A change of one projector has both linear and quadratic terms in the displacement. Thus three changed sites can involve degrees up to six. We match through degree three with a genuine distribution \cite{ZG} and estimate the higher degrees separately. The reconstruction uses signed terms, while the orbital law has positive weights. With an angle of scale $\theta\asymp 1/n$, the fourth-order error has scale
\[
 (\sqrt k\,\theta)^4\asymp \frac{k^2}{n^4},
 \qquad \frac{k^2}{n^4}\bigg|_{k=n}=\frac1{n^2}.
\]

Weighting by the squared length of a sampled vector before normalization preserves the one-site state exactly. For several gases we do this on a shortest block. The fourth-order estimate then counts distinct sites within a block and pairs across blocks, giving \eqref{eq:rate}. Appendices~\ref{sec:localize} and~\ref{sec:match} give the details.

\clearpage
\subsection{Three ways to approximate a localized state}

When $d$ grows, both the width of the localization and the cost of reconstructing the state matter. The factor $4^{d-1}$ above is too large to pay in a fourth-order estimate. We now reconstruct through order proportional to $d$, so that an exponentially small remainder can absorb the cost of undoing the transpose.

\panel{The displacement scale}
For $n$ sufficiently large compared with $d$, the rotation kernel concentrates each eigenangle $t$ using a factor $|1+e^{\mathrm i t}+\cdots+e^{\mathrm i s t}|^{2p}$. We take $p$ of order $d$ to counter the repulsion between eigenangles under Haar measure. Keeping $ps$ within the available degree allows $s$ of order $n/d$, giving angular width $d/n$. In a $k$-particle power the amplitude for one orthogonal excitation carries a factor $\sqrt k$. The resulting expansion parameter and the corresponding scale for the excitation count are
\[
 \sqrt k\,\frac d n=\sqrt y,\qquad
 k\left(\frac d n\right)^2=y .
\]
The three estimates below use different laws. Above the last range the trace norm diameter suffices.

\begin{center}
\renewcommand{\arraystretch}{1.18}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Range & Treatment of the local moments & Error scale\\
\midrule
$y\le 1/d$ & Match through degree three & $y^2$\\
$1/d\le y\le1$ & Match two moments and compare the rest & $y^{3/2}/\sqrt d$\\
$1\le y\le\sqrt d$ & Encode and decode the occupation sectors & $y/\sqrt d$\\
\bottomrule
\end{tabular*}
\end{center}

\panel{Matching three moments}
Even when a law reproduces every cubic moment, its fourth moment can be costly in many coordinates. A radial weight $R^{2s}$, with $R$ the radius in real coordinates and $s\asymp d$, lets us control the cubic data by averaging over directions \cite{BSS,Lean}. We obtain a sample whose fourth moment, in units of the displacement scale, is bounded by an absolute constant. The first possible discrepancy then costs $(\sqrt y)^4=y^2$, the quartic estimate of \cref{prop:quartic}.

\panel{Comparing with a Gaussian}
In the middle range we can afford a cubic error if its coefficient is small. Imagine observing the rescaled displacements in Gaussian noise. This is the viewpoint of stochastic localization \cite{Eldan,EM}. A finite table of moments cannot in general determine a Gaussian likelihood average. Instead we condition using polynomial squares, building on the idea of polynomial reweighting \cite{BKS}. Averaging these conditional tables recovers the original moments up to a reduced degree. For the rescaled variables on a real sphere, the conditional covariance $S$ satisfies
\[
 \E\|S\|_{\rm F}^2\le C/d .
\]

At each observation we take a Gaussian of the same conditional mean and covariance. Two integrations by parts give a factor $1/\sqrt d$ in the comparison of higher moments after averaging over observations. The Gaussian estimate grows with the degree. Since the first two moments already agree, the error starts at $(\sqrt y)^3/\sqrt d$. Replacing Gaussian coordinates by signs in the covariance eigenbasis keeps the first two moments and limits this growth to an exponential in the degree. Coupling the signs across gases compensates for normalization. A final adjustment of the ensemble removes the exponentially small errors in both one-site states (Appendix~\ref{up:middle}).

\panel{Decoding many excitations}
For $1\le y\le\sqrt d$ and sufficiently long parents we encode the local data in auxiliary Bose states of length $D=d_A+d_B$. A product-vector maximization adapted from \cite{JWXarg} gives one law with error $O(T/\sqrt D)$ on $T$ auxiliary sites per gas. The decoder shrinks amplitudes orthogonal to the center by a factor of order $D/n$ and produces $k$ physical sites. It starts at $T$ of order $1+y$, enough to supply the typical number of excitations, and then doubles the size in successive steps. Successive decoders agree between low occupation sectors. Tail estimates control the changes, including coherences with high sectors. The total cost stays of order $y/\sqrt d$. For $n=O(d)$ we apply the maximization argument directly to the parent. See Appendix~\ref{up:outer}.

\clearpage
\subsection{How to detect the error}

A measurement can exploit coherences between different occupations, or it can simply count particles in a fixed basis. The first approach gives the sharp powers throughout the profile. The second explains the threshold for almost perfect discrimination. Both constructions need just one gas. The other can be in a fixed pure power.

\panel{One parent for all retained sizes}
Let $m=d-1$, with $d$ large and $n\ge d$. The starting point is a table of moments of sign vectors $v\in\{\pm1/\sqrt m\}^m$. It is nonnegative on $|f|^2$ for all polynomials $f$ of degree up to a constant times $m$. Yet it assigns a cubic $T(v,v,v)$ a value at least two, even though the trilinear form $T$ has norm at most one on real unit vectors. We embed this discrepancy near a distinguished mode $e_0$, using orbitals
\[
 u_v=\frac{e_0+t v}{\sqrt{1+t^2}},\qquad
 t=\frac{\beta m}{n},\qquad
 p=\frac{t^2}{1+t^2},
\]
where $\beta$ is a small positive constant. The table initially gives a signed mixture of real powers. The challenge is positivity on all $n$ particles, even for $n$ much larger than $m$. The small amplitude $t$ suppresses high degrees enough that an exponentially small admixture of a positive state suffices. Every particle transpose fixes the resulting state.

\panel{Reading the cubic}
Call an occupation outside $e_0$ an excitation. In $u_v^{\otimes k}$ the component with $j$ excitations points along $v^{\otimes j}$. Its squared norm is the probability of $j$ successes in $k$ Bernoulli trials of parameter $p$. The coherence between one and two excitations therefore carries the cubic. Set $a=\sqrt k\,t$, so $kp\asymp a^2\asymp y$. For small counts the witness combines this coherence with penalties on the two populations. These penalties make its score nonpositive on every complex power. The signal is at least of order $a^4$ and the operator norm costs at most order $1+a\sqrt d$. The resulting scale is
\[
 \frac{a^4}{1+a\sqrt d}\asymp
 \min\left\{y^2,\frac{y^{3/2}}{\sqrt d}\right\}.
\]
As the mean grows, the weight moves to higher occupations. We test transitions from $j$ to $j+1$ around the mean, capping their singular values to keep the sum bounded. Together they give order $y/\sqrt d$ up to saturation. Beyond this range one can test fewer sites. Only the measurement changes with $k$ (Appendix~\ref{low:rates}).

\panel{Why the distance can tend to two}
A different family uses local assignments to parity equations, an idea also used in separability bounds by Harrow, Natarajan and Wu \cite{HNW}. Here $M$ equations have consistent solutions on small sets, yet every global assignment satisfies at most $9M/10$. A label specifies an equation and an assignment to its three variables.

A group passes if every excitation carries such a label, each assignment satisfies its equation, the indices are distinct and the assignments agree on overlaps. For the constructed state, groups of order $\sqrt M$ excitations fail only through a repeated index among uniform draws from the $M$ equations, up to negligible errors. For a fixed power, conditional on which sites are excited, their labels are independent and identically distributed. Any collection passing the test extends to a single assignment and so contains at most $9M/10$ distinct equations. A weighted clique bound shows that the success probability is at most that of avoiding repeats among $9M/10$ uniform choices.

For $d\le n$ we have $M\asymp d$ and excitation probability $p\asymp(d/n)^2$. The expected number of active sites is of order $y$. The birthday problem gives the collision scale
\[
 \frac{(kp)^2}{M}\asymp\frac{y^2}{d}
 =\left(\frac{k d^{3/2}}{n^2}\right)^2,
 \qquad \frac{y^2}{d}\bigg|_{k=n}=\frac{d^3}{n^2}.
\]
At $d\asymp n^{2/3}$ the full sample thus sees a constant gap. When $kd^{3/2}/n^2\to\infty$ with $d\le n$, disjoint groups of order $\sqrt M$ excitations amplify the gap until the trace norm error approaches two. For $d>n$ we can use just $n$ modes at full retention (Appendix~\ref{low:threshold}).

\clearpage
\subsection{Why choosing the law first costs more}\label{sec:compromise}

Consider the cubic construction at $n=(d-1)^2$. There the excitation probability is $p\asymp 1/n$. An orbital drawn from a proposed common law has its own excitation probability $Q$. Write $V=Q/p$. The two-particle experiment sees both the populations and the coherence. If $e_2=O(d^{-4})$, these require
\[
 \E V=1+o(1),\qquad \E V^2=O(1),\qquad \E V^{3/2}\ge 2-o(1).
\]
In particular the law must allow substantial fluctuations in $V$. At full retention a much simpler test sees those fluctuations. The probability of no excitation for a given orbital is $(1-pV)^n$. The curvature near $V=1$ makes this probability sensitive to fluctuations. With the first two moments constrained as above, this test detects the spread required by the excess of $\E V^{3/2}$.

\panel{Where the logarithm enters}
Let $H$ be the largest ratio of the error to the prescribed-size benchmark for this law. To detect values $V\ge u$, use $k=\lfloor n/u\rfloor$ particles. The vacuum probability is sensitive at this size because $kp u$ is of constant order. Comparing it with its tangent at one yields
\[
 \Pr(V\ge u)\le \frac{C(1+H)}{\sqrt d\,u^{3/2}}
 \qquad (2\le u\le d-1).
\]
The exponent is exactly the one required by the coherence. Each interval $[u,2u)$ can supply at most order $(1+H)/\sqrt d$ to the excess moment. There are order $\log d$ such intervals on a geometric progression, and the two-site population test controls the far tail. This accounts for the loss $\sqrt d/\log(2d)$ in \cref{main:common}.

\panel{Spreading the correction over scales}
The upper construction exploits the same freedom. At a conditional mean in the Gaussian comparison, symmetric signs reproduce the covariance but have zero centered third moment. We choose a scale $\lambda$ uniformly from a geometric progression of powers of two. With probability $\lambda^{-3}$, we substitute a centered displacement with the required third moment, amplified by $\lambda$. Its cubic contribution is then independent of the scale. On the other branch we rescale the signs to restore the covariance. We average over scales, reweight and make the same final adjustment to match both one-particle matrices (Appendix~\ref{app:common}).

\subsection{Unequal lengths and operational consequences}

\panel{The price of two exact means}
Take lengths $m\le n$ and retain $k,\ell$ particles, respectively. The two squared lengths used for normalization usually differ. For large $m$, at each center we couple the two weighted laws by keeping their common mass together. Averaged over centers, the unmatched mass changes the correlations at cost $O(\sqrt{k\ell}/(m^3n))$. For $k\ge2$ this fits inside $R$. For $k=1$ it gives the extra term in \cref{main:means}.

For $d_A\ge5$, $d_B\ge14$, $k=1$ and $\ell\le(n/m)^2$, a witness at scale $L\asymp n/m$ uses a large population term to stay nonnegative on products. That term cancels when the longer mean is prescribed. A signal of order $m^{-4}$ remains, with measurement cost of order $L/\sqrt\ell$ from the coherence between zero and one excitation. The resulting scale in Appendix~\ref{app:means} is
\[
 \frac{m^{-4}}{L/\sqrt\ell}\asymp\frac{\sqrt\ell}{m^3n}.
\]

\panel{Local measurements and channels}
The fixed-mode witnesses exploit a related gain. Grouping $s$ sites lets one collect a single excitation in any of $s$ positions, gaining a factor $\sqrt s$ in amplitude with a bounded local score (Appendix~\ref{sec:scores}). For channels we leave the input reference untouched. The positive weights of the localized Choi state specify the sender's measurement. Estimating the error directly on each joint input gives a diamond norm bound independent of the input dimension. In the optimization applications, trace norm control bounds the error in each observable, and duality turns the estimate into a polynomial certificate on the product of spheres (Appendix~\ref{app:applications}).

\clearpage
\section{Discussion, boundary regimes and open problems}\label{sec:discussion}

A law on orbitals can describe measurements on every particle and still allow strong correlations within a gas or between gases. Whether such a description becomes accurate depends on the number of modes. The sharp orders in Section~\ref{sec:results} leave open the actual error at the threshold, the decay rate for a single two-mode gas and the extent to which a small sample can reveal a failure of the approximation when $d$ is much larger than $n$. We collect partial results on these questions here. Both conjectures concern distributions without calibration.

\subsection{The critical profile}

At $d\asymp n^{2/3}$ the worst-case error stays bounded away from zero. Does it approach a definite value? The count experiment of Appendix~\ref{low:critical} gives a lower bound as a function of the two dimension ratios. Write $\operatorname{TV}$ for half the $\ell^1$ distance between probability laws.

\begin{proposition}[Poisson lower bound at the threshold]\label{prop:poisson}
There is an absolute $a>0$ such that if $d_i/n^{2/3}\to c_i\in[0,\infty)$ for $i=A,B$, then, with $\Lambda=a(c_A^3+c_B^3)$,
\[
 \liminf_{n\to\infty}\Delta_n
 \ge 2\,\operatorname{TV}\big(\operatorname{Pois}(\Lambda),\operatorname{Pois}(10\Lambda/9)\big).
\]
\end{proposition}

Two features of the count experiment explain the parameters. In a gas with $d$ modes, the expected number of repeated equation indices has scale
\[
                 \frac{(d^2/n)^2}{d}=\frac{d^3}{n^2}.
\]
The two gases contribute independently in this construction. For each tested gas the state samples labels from a system of $10m$ parity equations on $m$ variables, whereas a globally consistent assignment satisfies at most $9m$. The smaller set in the comparison increases the collision mean by a factor $10/9$.

This lower bound comes from one family of states and one type of measurement. Neither is known to be optimal. Even the existence of a limit for a single gas is open.

\begin{conjecture}[Critical profile for a single gas]\label{conj:profile}
There is a function $F:(0,\infty)\to(0,2]$ such that for every sequence with $d_n/n^{2/3}\to c\in(0,\infty)$,
\[
                     \Delta_n(n;d_n,1)\longrightarrow F(c).
\]
\end{conjecture}

Any such profile must satisfy $F(0+)=0$ and $F(\infty)=2$ by \cref{main:full}. For two gases, does the limiting error depend only on $c_A^3+c_B^3$ as in the count experiment, or do the two ratios enter separately?

\subsection{Why two modes are special}\label{sec:two-modes}

At fixed dimensions the difference between one gas and two is particularly striking for qubits. For a single gas of dimension $d\ge3$ the worst full-state error has order $n^{-2}$. The same order holds for two gases of qubits by \cref{th:sharp}. A single gas of qubits admits a strictly better upper bound if the law can depend on the retained size and calibration is dropped.

For one two-mode gas, balanced PPT gives an exact representation on up to three particles. The first possible error arises at four particles \cite{TG,Tura,Aug,TuraDS}. Louvet et al.\ constructed entangled symmetric five-qubit states that remain PPT under every symmetry-preserving unitary \cite{Louvet}. Bound entanglement also occurs in symmetric random induced states \cite{LouvetRandom}. These finite examples leave open how quickly the maximal error decays when the parent gas grows.

\clearpage
\panel{Bounds for one gas}
The two estimates below differ in their quantifiers. One state witnesses all the lower bounds. The upper bound allows a different distribution at each size.

\begin{proposition}[Two-mode lower bound]\label{prop:twolower}
There is an absolute $c>0$ such that for every $n\ge4$ there is a state $X$ on $\Sym^n\C^2$, PPT across every particle cut, satisfying
\[
 \inf_\mu\left\|X_k-\int P_u^{\otimes k}\,\dif\mu(u)\right\|_1
 \ge c\left(\frac{\sqrt k}n\right)^6
 \qquad(4\le k\le n).
\]
The same state works for every $k$, even when the measure on complex unit vectors depends on $k$.
\end{proposition}

\begin{proposition}[Two-mode upper bound]\label{prop:twoupper}
There are absolute constants $C,\varepsilon>0$ such that for every state $X$ on $\Sym^n\C^2$ with balanced PPT and every $1\le k\le n$ there exists a probability measure $\mu_k$ on complex unit vectors satisfying
\[
 \left\|X_k-\int P_u^{\otimes k}\,\dif\mu_k(u)\right\|_1
 \le C\left(\frac{\sqrt k}n\right)^{5+\varepsilon}.
\]
\end{proposition}

The gap is visible for a fixed sample and for the entire gas. The entries below give the current lower and upper orders up to constants, which may depend on $k$ in the first row.
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular*}{.85\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
One two-mode gas & Lower bound & Upper bound\\
\midrule
Fixed $k\ge4$ & $n^{-6}$ & $n^{-5-\varepsilon}$\\
Full state, $k=n$ & $n^{-3}$ & $n^{-5/2-\varepsilon/2}$\\
\bottomrule
\end{tabular*}
\end{center}

A qubit orbital has two real transverse directions after removing the overall phase. Hilbert's theorem on ternary quartics implies that every nonnegative polynomial of degree at most four in these two variables is a sum of squares \cite{HilbertQuartic}. A sextic already supplies a separating test (Appendix~\ref{app:qubits}).

For the upper bound one must also control a perturbation of degree five. In Appendix~\ref{app:twoupper} a compactness argument gives a vanishing relative error. Semialgebraicity, via the Tarski--Seidenberg theorem \cite{TarskiSeidenberg}, turns that improvement into a positive power. The argument gives no explicit value of $\varepsilon$.

\begin{conjecture}[A single two-mode gas]\label{conj:two}
The optimal full-state rate at balanced PPT satisfies $\Delta_n(n;2,1)\asymp n^{-3}$.
\end{conjecture}

\panel{Two gases with different sample sizes}
For two qubit gases of equal length the order is $t^2/n^4$ when both retained sizes equal $t\ge2$. For positive $k,\ell$ with $k+\ell\ge3$, the known lower and upper bounds are
\[
                c\,\frac{k\ell}{n^4}
              \quad\text{and}\quad
                C\,\frac{(k+\ell)^2}{n^4}.
\]
They agree up to constants for comparable sizes. What happens when $k/\ell\to\infty$?

\clearpage
\subsection{How far can retention be pushed?}

When $d/n\to\infty$, how small a sample can have worst-case error tending to two?

\begin{proposition}[More modes than particles]\label{prop:grouped}
There are absolute constants $C_0>1$ and $c,C>0$ such that for all sufficiently large $n$, $d\ge C_0n$ and $2\le k\le n$,
\[
 c\min\left\{1,\frac{k^2S}{n}\right\}\le\Delta_k\le\Delta_k^{\rm cal}
 \le C\min\left\{1,\frac{k\sqrt d}{n}\right\},
 \qquad S=\left\lfloor\frac{\log d}{\log(C_0n)}\right\rfloor .
\]
One state invariant under every particle partial transpose gives the lower bound for all $k$. Both errors tend to two if $k^2S/n\to\infty$.
\end{proposition}

For $d/n\to\infty$ and $2\le k\le n$, these bounds leave a gap between sufficiency and necessity.
\[
 \frac{k\sqrt d}{n}\to0
 \quad\Longrightarrow\quad
 \Delta_k\to0
 \quad\Longrightarrow\quad
 \frac{k^2\log d}{n\log n}\to0 .
\]
Both implications hold with calibration (Appendices~\ref{up:linear} and~\ref{low:grouped}). If $\log d/(n\log n)\to\infty$, even $k=2$ gives worst-case error tending to two. For a single gas this is the smallest sample that can show any discrepancy.

\panel{One particle from each gas}
How does the smaller dimension enter? Recall $R_d$ from \eqref{eq:profile}.

\begin{proposition}[One particle from each gas]\label{prop:pair}
For all dimensions, $\Delta_1\le\sqrt{\min(d_A,d_B)-1}/n$ even without PPT \cite[Theorem~1.4]{JWXarg}. Under balanced PPT, let $r=\min(d_A-1,d_B-1,n)$ be sufficiently large. Then $\Delta_1\ge c R_r(r^2/n^2)$. If also $d\le n$, we have
\[
 c R_r(r^2/n^2)\ \le\ \Delta_1\ \le\ \Delta_1^{\rm cal}\ \le\ C R_d(d^2/n^2).
\]
The constants are absolute.
\end{proposition}

The first bound concerns unrestricted laws. For comparable large dimensions with $d\le n$, the PPT bounds agree in order (Appendix~\ref{low:pair}). Under balanced PPT with $n\ge2$, a pair is exact if one gas has a single mode or the pair fits in $2\times3$ up to exchange \cite{HHH}. The general unequal-dimension case remains open.

\panel{Different sizes, different laws}
What does one law cost at fixed $n$ or for a list of sizes? How does calibration depend on the number of species? What are the least dimensions for the lower bound in \cref{main:means}?

\subsection{Which measurements and which resources?}

Local tests attain the lower bounds in Theorems~\ref{th:sharp} and~\ref{main:means} under their respective hypotheses. As $d$ grows, occupation counts detect the threshold. The sharper finite-size tests use coherences. Can local measurements attain the whole profile against fully separable states?

The affine construction in Appendix~\ref{sec:short} gives a slower rate uniform in the dimension of a quantum reference. How does the optimal error depend on this dimension, the mode count and the particle number?

For an unknown gas, how many independent preparations suffice to learn a law with the stated accuracy?

\par\medskip
\begingroup\small
\panel{Acknowledgments}
The author thanks Mario Berta for discussions on the optimal dependence on the local dimension in the quantum de Finetti theorem without a partial trace. The author acknowledges support from the European Research Council (ERC) under Grant Agreement No.~948139 and from the Deutsche Forschungsgemeinschaft (DFG, German Research Foundation) under Germany's Excellence Strategy -- EXC~2004/2 -- 390534769 (ML4Q-2).

\panel{Author contributions and use of AI}
The author conceived this project after establishing, with Mario Berta, the results of \href{https://arxiv.org/abs/2612.25029}{\emph{The Power of PPT in Quantum de Finetti Theorems}}~\cite{ZB}. The author directed the research and contributed initial proof ideas for several of the results. ChatGPT Astra~6.3 assisted throughout all stages of the research and the preparation of the manuscript. Codex and Claude also assisted with mathematical exploration, literature searches, proof development, manuscript preparation and verification. Gemini provided suggestions on exposition. The existing \href{https://github.com/JuliusAZeiss/no-particle-left-behind-lean}{Lean~4 project} covers the first version~\cite{VOne}.

The author has reviewed all proofs and understands their main arguments at a conceptual level. A more detailed examination of the proofs and formal verification in Lean are currently underway.\par
\endgroup

\clearpage
\appendix

\pdfbookmark[1]{Guide to the proofs}{proofguide}
\section*{Guide to the proofs}

The appendices are organized by the questions in Section~\ref{sec:results}. For the global theorem with growing mode number, read E and F for the approximating ensembles, G for the matching finite-size examples and H for the threshold, the diameter and the assembly of the estimates. For the fixed-dimensional result one can read B--D independently.

\medskip
\newcommand{\proofrow}[3]{\textbf{\ref{#1}}&\textbf{#2}\enspace #3&\pageref{#1}\\[6pt]}
\noindent\begin{tabularx}{\linewidth}{@{}lXr@{}}
\toprule
&\textbf{Appendix}&\textbf{Page}\\
\midrule
\proofrow{app:examples}{Conventions, comparisons and examples.}{Measurement errors, assumptions, comparisons and the two-block Dicke example.}
\proofrow{sec:localize}{Positive localization by small rotations.}{The balanced functional, rotations, partial transpose, occupation coherence and collective fluctuations.}
\proofrow{sec:match}{One law for fixed dimensions and unequal blocks.}{Moment matching, reconstruction, bounded block lengths and an untouched reference.}
\proofrow{sec:scores}{Bounded scores for local measurements.}{Polynomial separation, simultaneous lower bounds and the two-mode sextic example.}
\proofrow{up:outer}{Uniform reconstruction and the two outer bounds.}{Uniform kernels, signed reconstruction and the quartic and linear upper estimates.}
\proofrow{up:middle}{Gaussian comparison and calibrated transfer.}{Bounded replacement, coupling, calibrated transfer and a two-mode refinement.}
\proofrow{low:rates}{A single lower-bound state for all retained sizes.}{A cubic on signs, positivity, physical realization and tests between occupation sectors.}
\proofrow{low:threshold}{Counting obstructions and the dimension threshold.}{Diameter, critical lower envelope, grouping, pair endpoints and the proof of Theorems~\ref{main:full} and~\ref{main:retained}.}
\proofrow{app:common}{The cost of one law.}{Competing scales and the proof of Theorem~\ref{main:common}.}
\proofrow{app:means}{Preserving both one-particle states.}{Two exact means, the extra term in \eqref{eq:means} and its local detection.}
\proofrow{app:applications}{Channels, optimization and relative entropy.}{Broadcast channels, energy bounds, balanced certificates and relative entropy.}
\bottomrule
\end{tabularx}

\subsection*{Where to find the bounds in the discussion}
The count experiment in Appendix~\ref{low:critical} gives \cref{prop:poisson}. For the two-mode estimates, see Appendix~\ref{app:qubits} for \cref{prop:twolower} and Appendix~\ref{app:twoupper} for \cref{prop:twoupper}. The proof of \cref{prop:grouped} in Appendix~\ref{low:grouped} uses the linear estimate in \cref{prop:linear}. Appendix~\ref{low:pair} treats the one-pair case of \cref{prop:pair}.

\subsection*{Correspondence with the first version}
Theorem~1 of \cite{VOne} is stated in its original form in \cref{th:global}. Its upper bound is part of \cref{th:main} and the growing-dimension refinement is \cref{main:full}. Theorems~2--4 of \cite{VOne} correspond to \cref{th:sharp,th:main,th:lower}. Lemmas~5--13 are in B and C, and Lemmas~14--18 in D. The channel theorem and the two corollaries at the end of the first version correspond to \cref{th:channel,cor:sos,cor:unequal}. The notation for auxiliary dimensions and local variables is introduced separately within each proof. The full trace norm is used throughout.

\clearpage
\section{Conventions, comparisons and examples}\label{app:examples}

\panel{Conventions}
Write $Z^\Gamma$ for a partial transpose in a fixed product basis, $\|Z\|_\infty$ for operator norm, and $P_z=zz^\dagger$ also for unnormalized $z$. Inner products are conjugate linear in the first entry. All spaces of polynomials in complex vectors use their real and imaginary coordinates, equivalently the vectors and their complex conjugates. All Haar measures are normalized. In Appendices B--D and K the symbol $a\la b$ means $a\le C_{\dd}b$.

\subsection{Finite symmetry and the cost of discarding a particle}

Now suppose we are given a single $n$-particle state $\rho$ without any assumption of extendibility. We assume \emph{Bose symmetry}, meaning that $\rho$ is supported on $\Sym^n(\C^d)$. For the marginal $\rho_k$ on $k$ particles, the finite quantum de Finetti theorem gives a probability measure on unit vectors satisfying \cite{CKMR,Chiribella,LNR}
\[
            \left\|\rho_k-\int P_u^{\otimes k}\,\dif\mu(u)\right\|_1
                        \le C_d\,\frac{k}{n}.
\]
Here $\|\cdot\|_1$ is the trace norm. At fixed $d\ge2$ the worst-case error vanishes as $n\to\infty$ precisely when $k=o(n)$. The qubit lower bound for each limiting fraction in $(0,1/2)$ \cite[Theorem II.10]{CKMR} extends to larger fractions by contractivity under partial trace. It also applies for $d>2$. A trace-preserving channel fixing the qubit subspace and sending its orthogonal complement to a fixed qubit state takes any competing power to a power of a possibly mixed qubit state, as allowed in that bound.

To see what can be lost when we discard even one particle, compare two preparations of $n\ge2$ qubits. The first uses a fair coin. On heads, prepare every qubit in $\ket0$. On tails, prepare every qubit in $\ket1$. The second prepares the Greenberger--Horne--Zeilinger (GHZ) state
\[
  \ket{\mathrm{GHZ}_n}=\frac{\ket0^{\otimes n}+\ket1^{\otimes n}}{\sqrt2}.
\]
Tracing out a single qubit removes the coherence between the two strings. The preparations then agree exactly. With all qubits in hand, the projector onto $\ket{\mathrm{GHZ}_n}$ has expectation one in the GHZ state and $1/2$ in the coin mixture. The two Schmidt coefficients of $\ket{\mathrm{GHZ}_n}$ across the first qubit and the rest are both $1/\sqrt2$. Thus the expectation of this projector is at most $1/2$ in every fully separable state.

\panel{Why both assumptions matter}
Bose symmetry permits the GHZ state. PPT alone permits states far from separability \cite{BS}. Even imposing permutation invariance and PPT across every cut leaves a classical obstruction \cite{DF,CKMR}. For even $n$, shuffle $n/2$ zeros and $n/2$ ones uniformly and prepare the resulting computational basis string. This state is fully separable. Counting ones gives $n/2$ with certainty, whereas any mixture of tensor powers gives this count with probability at most $2^{-n}\binom{n}{n/2}$. The shuffled state's trace-norm distance from mixtures of tensor powers therefore tends to two. More generally, at fixed dimension $d\ge2$ the worst-case error on $2\le t\le n$ particles in this permutation-invariant PPT setting is $\Theta(t/n)$, even allowing tensor powers of mixed states \cite[overview, Proposition~3]{ZB}.

For qubits, the Dicke state $\ket{D_j}$ is the normalized symmetric superposition of bit strings with $j$ ones. Yu \cite[Theorem~2]{Yu} and Quesada, Rana and Sanpera \cite[Theorem~3]{QRS} proved that for states diagonal in this basis, PPT on $\lfloor n/2\rfloor$ qubits implies an \emph{exact} mixture of pure tensor powers.

Coherences change the picture. T\'oth and G\"uhne \cite{TG} gave an entangled state of four symmetric qubits that is PPT across the balanced cut. Tura et al.\ \cite{Tura} gave four-qubit examples that are PPT across every cut. For every $d\ge3$ and $n\ge3$, even Dicke-diagonal states can be entangled and PPT across every cut \cite[Theorem~4.29]{GNP}.

How far from full separability can such states be? The single-block case of \cref{th:main} gives a bound on the entire state. If $\rho$ is supported on $\Sym^n(\C^d)$ and is PPT across the balanced cut, there is a probability measure $\mu$ on unit vectors such that
\begin{equation}\label{eq:oneblock}
     \left\|\rho-\int P_u^{\otimes n}\,\dif\mu(u)\right\|_1\le \frac{C_d}{n^2}.
\end{equation}
For $d\ge3$ the order $n^{-2}$ is optimal, even under local measurements and with PPT imposed across every cut (\cref{th:lower}, part~\ref{it:single}).

Let $\omega_n$ denote the fully separable mixture in this integral. An observer receives one copy of either $\rho$ or $\omega_n$ with equal prior probabilities and may measure all $n$ particles jointly. If the effect $0\le M\le I$ corresponds to guessing $\rho$, the success probability satisfies
\[
 p_{\rm guess}(M)=\tfrac12+\tfrac12\Tr[M(\rho-\omega_n)]
 \le\tfrac12+\tfrac14\|\rho-\omega_n\|_1
 \le\tfrac12+\frac{C_d}{4n^2}.
\]

The first inequality follows by taking the positive part of the traceless difference. For the GHZ state and the coin mixture, the projection above gives success probability $3/4$ at every $n$. For a Bose-symmetric state with balanced PPT, even the best global measurement has vanishing advantage in distinguishing $\rho$ from $\omega_n$.

There is also an exact statement at every finite $n$. For a single Bose-symmetric block with balanced PPT in any local dimension, a pure tensor power can reproduce any one occupation-basis matrix element exactly (\cref{lem:tail}). The tensor power can depend on the entry. For qubits, coherences between Dicke states $q$ excitations apart are at most $e^{-q^2/(2n)}$. The exact maximum between $\ket0^{\otimes n}$ and $\ket1^{\otimes n}$ is $2^{-n}$, compared with $1/2$ in the GHZ state.

Perfect classical correlations can survive. The coin mixture is PPT across every cut and already has de Finetti form. Measuring a single qubit in the computational basis predicts every other outcome in that basis with certainty.

\panel{Why dephasing does not suffice}
Consider a Bose-symmetric block of qubits that is PPT on half its sites. Fix any one-qubit basis. Averaging over collective phase shifts $\ket{1}\mapsto e^{i\theta}\ket{1}$ removes the Dicke coherences in that basis and preserves both PPT and the excitation counts. By Yu's theorem, the counts in \emph{each} basis follow an exact mixture of binomial laws. The mixing distribution can depend on the basis. We need one ensemble that approximates \emph{all} measurement statistics simultaneously.

Dephasing can change the state almost maximally. Consider $\ket{+}^{\otimes n}$ with $\ket{+}=(\ket0+\ket1)/\sqrt2$. Projecting onto the original state succeeds with certainty before dephasing. Afterwards its success probability is
\[
 \sum_{j=0}^n\left(2^{-n}\binom nj\right)^2=4^{-n}\binom{2n}{n}\longrightarrow0.
\]
Both states are fully separable, yet their trace-norm distance tends to two.

\panel{Small rotations and phases}
Let $u(\theta)=\cos\theta\,e_0+\sin\theta\,e_1$ with $0\le\theta\le\pi/2$. Computing the two eigenvalues on the span of the two powers gives
\[
  \|P_{u(\theta)}^{\otimes t}-P_{e_0}^{\otimes t}\|_1
  =2\sqrt{1-\cos^{2t}\theta}\le2\sqrt t\,\sin\theta .
\]
The fourth derivative in trace norm is $O(t^2)$ by \cref{lem:signed}, since differentiating this orbit four times gives the fourth collective commutator and all the powers satisfy balanced PPT. In contrast a phase $\pi/t$ on each $\ket1$ changes the sign of the second summand of $\mathrm{GHZ}_t$, making the two vectors orthogonal. For the fair coin and even $t$, assigning $+1$ to zero and $-1$ to one gives total $\pm t$, while the two half sums always agree.

\panel{Detecting one alternative}
In $s$ independent trials the event of one specified alternative of probability $p$ and $s-1$ copies of the usual outcome of probability $q$ has probability $spq^{s-1}$, by summing over the exceptional slot. At $p=1/s$ and $q=1-p$ it tends to $1/e$. This is the scale used by the local tests of Appendix~\ref{sec:scores}.

\subsection{Earlier finite estimates}

\panel{Finite de Finetti theorems}
Christandl, K\"onig, Mitchison and Renner \cite{CKMR} obtained trace-norm bounds linear in the fraction retained. Chiribella \cite{Chiribella} and Lewin, Nam and Rougerie \cite{LNR} give explicit common measures. Jeronimo, Wu and Xu \cite[Theorem~1.3]{JWXarg} improved the bosonic bound to $O(t\sqrt d/n)$. Following work on local and one-way measurements \cite{BH,LS}, their two-sided theorem \cite[Theorem~A.1]{JWX} treats separately permutation-invariant states. It allows mixed single-particle preparations, matches both one-site marginals exactly and gives simultaneous estimates in LOCC, SEP and PPT norms with logarithmic dimension dependence. In that result PPT restricts the measurements. Here we impose PPT on the state, assume Bose support and obtain trace-norm estimates for mixtures of pure preparations also when the dimensions grow.

\panel{Extensions and constraints}
Doherty, Parrilo and Spedalieri \cite{DPS,DPSm} use PPT symmetric extensions to test separability. Navascu\'es, Owari and Plenio \cite{NOP} obtained a quadratic improvement for one copy of a one-sided extension. Brand\~ao and Christandl \cite[Corollary~2]{BC} treated one copy per party. Berta et al.\ \cite[Theorem~2.3]{BBFS} impose linear constraints on the product factors. Ko\ss mann and Zeiss study fixed points of quantum channels, including two-sided extensions and a Bose-symmetric setting \cite[Theorems~5.1 and~5.6]{KZ}.

\panel{Growing marginals}
Earlier work \cite{ZB} gives a sharp rate $1/(a^2b^2)$ for one pair from blocks of lengths $a,b$ in dimensions admitting PPT entanglement. A single balanced cut already suffices for the earlier upper bounds \cite[overview, Corollary~1 and Proposition~4]{ZB}. For equal lengths the fixed-size bound is $O_{k,\ell}(n^{-4})$. Its implicit constant depends on the retained sizes, so this estimate alone gives no control over the full state. Equation~\eqref{eq:growing} makes the dependence on $k,\ell$ explicit, with one measure up to $k=\ell=n$. Together with \cref{th:sharp}, this settles the growing-marginal question in \cite[full manuscript, \S11]{ZB} for equal block lengths and equal retained sizes.

\subsection{Equal lengths and local tests}
For clarity we record together the two-block consequences of \cref{th:main} used in the applications.

\begin{corollary}[Global approximation]\label{th:global}
If the separately Bose-symmetric state $X$ is PPT across the balanced cut, there is a probability measure $\mu$ on pairs of unit vectors such that
\begin{equation}\label{eq:global}
 \left\|X-\int P_u^{\otimes n}\otimes P_v^{\otimes n}\,\dif\mu(u,v)\right\|_1
 \le \frac{C_{d_A,d_B}}{n^2}.
\end{equation}
The same measure can be chosen to satisfy, simultaneously for $1\le k,\ell\le n$,
\begin{equation}\label{eq:growing}
 \left\|X_{k,\ell}-\int P_u^{\otimes k}\otimes P_v^{\otimes\ell}\,\dif\mu(u,v)\right\|_1
 \le C_{d_A,d_B}\frac{(k+\ell)^2}{n^4}.
\end{equation}
\end{corollary}

\begin{proof}For two equal lengths the expression in \eqref{eq:rate} is bounded by $(k+\ell)^2/n^4$. At $k=\ell=n$ absorb the factor four into the constant. The exact-mean refinement follows separately from \cref{main:means} or the bound in \cref{up:quartic}.\end{proof}

Each of two qubit blocks can have an exact de Finetti representation while their joint state is PPT across every cut and fails full separability (\cref{app:dicke}). Equation~\eqref{eq:global} controls even joint measurements. Replacing $X$ by the mixture changes the probability of any event on all $2n$ particles by at most $C_{d_A,d_B}/(2n^2)$.

\subsection{One ensemble for all subsystem sizes}\label{sec:impact}
The measure $\mu$ may depend on $X$ and $n$, but it works for every pair of retained sizes and every measurement. A single draw $(u,v)$ specifies all copies in both blocks. By \emph{global classicality} we mean approximation of the full state in trace norm by such a mixture. The shared draw can still correlate the blocks.

\panel{Keeping fewer particles}
For $t=o(n)$ particles per block, \eqref{eq:growing} improves on the $O(n^{-2})$ bound from tracing out particles in \eqref{eq:global}. It gives $O(n^{-3})$ for $t=\lfloor\sqrt n\rfloor$ and $O(n^{-4})$ for $t=1$.

\panel{Preparing more particles}
The same rule prepares arbitrarily many particles. Its marginals are consistent, so $X$ is within $O(n^{-2})$ in trace norm of an infinitely extendible state.

For the state in \cref{th:sharp} and each $2\le t\le n$, a single randomized local experiment separates $X_{t,t}$ from \emph{every} fully separable state. If the two local dimensions admit PPT entanglement, the corresponding construction also covers $t=1$. The experiment may depend on $t$. The parties use shared randomness to choose local bases and compute a score in $[-1,1]$. Its expectation is nonnegative on fully separable states and at most $-c\,t^2/n^4$ on $X_{t,t}$ (\cref{sec:lower}). A single fixed product basis could never do this. Dephasing in that basis produces a fully separable state with identical outcome probabilities.

By \eqref{eq:growing} and \eqref{eq:loc}, the worst-case error for $2\le t\le n$ is $\Theta(t^2/n^4)$ both for mixtures of pure tensor powers and for arbitrary fully separable approximants. This holds in every norm in the chain
\[
 \|\cdot\|_{\mathrm{LO}}\le \|\cdot\|_{\LOCC}\le\|\cdot\|_{\SEP}
 \le\|\cdot\|_{\PPT}\le\|\cdot\|_1 .
\]
Here each particle is one party. LOCC denotes local operations and classical communication. SEP and PPT refer to POVMs with fully separable effects and effects positive under all partial transposes, respectively. Restricting to local measurements leaves the worst-case rate unchanged, although the norms can differ on individual states.

Table~\ref{tab:rates} compares the two regimes. At a fixed positive retained fraction, the error changes from order one to order $n^{-2}$.
\begin{table}[htbp]
\caption{\label{tab:rates}Worst-case trace-norm error for approximating two Bose-symmetric blocks of $n$ particles each by mixtures of pure tensor powers at fixed local dimensions. The middle column uses the Bose-symmetric case of Proposition~3 in the overview and Lemma~10.2 in the full manuscript of \cite{ZB}. In the last column a single balanced PPT constraint suffices for the upper bounds, and the lower bounds obey every PPT constraint.}
\centering
\renewcommand{\arraystretch}{1.18}
\begin{tabular*}{.95\linewidth}{@{\extracolsep{\fill}}lcc@{}}
\toprule
Particles retained per block & Bose symmetry & Bose symmetry and PPT\\
\midrule
Fixed $t\ge2$ & $\Theta(n^{-1})$ & $\Theta(n^{-4})$\\
$t=\lfloor\sqrt n\rfloor$ & $\Theta(n^{-1/2})$ & $\Theta(n^{-3})$\\
$t=\lfloor n/2\rfloor$ & $\Theta(1)$ & $\Theta(n^{-2})$\\
$t=n$ & $\Theta(1)$ & $\Theta(n^{-2})$\\
\bottomrule
\end{tabular*}
\end{table}

For $n\ge2$, retaining one transposed $A$ and one untransposed $B$ makes $X_{1,1}$ PPT and hence separable in $2\times2$ and $2\times3$ \cite{HHH}. \emph{For qubits, one extra particle suffices.} Some states that are PPT across every cut have separable pairs, yet $X_{2,1}$ has local distance $\Theta(n^{-4})$ from full separability (\cref{th:main,th:lower}). In these examples $X_{2,1}$ is separable across $A_1A_2:B_1$ by the $3\times2$ criterion on $\Sym^2(\C^2)\otimes\C^2$.

For a single Bose-symmetric block of qubits with balanced PPT, the marginals on up to three particles are already mixtures of pure tensor powers. For three particles retain one transposed and two untransposed qubits. The state is PPT on $\C^2\otimes\Sym^2(\C^2)$, a $2\times3$ system. It is separable across this cut \cite{HHH,ESBL}. Every pure product vector in the decomposition belongs to the symmetric subspace. Its first one-site marginal is pure, so symmetry forces all three marginal states to be that same pure state. This proves the assertion. The two-particle case uses the $2\times2$ criterion in the same way.

\subsection{Why two Dicke-diagonal blocks are different}\label{app:dicke}
Each two-qubit block in this example has an exact de Finetti representation \cite{Yu,QRS}. The state is separable across the split between the blocks, yet no joint de Finetti representation exists.

Let $Q_0,Q_1,Q_2$ project onto $\ket{00}$, $(\ket{01}+\ket{10})/\sqrt2$, $\ket{11}$, respectively. Consider
\[
 X=\sum_{i,j=0}^2 p_{ij}\,Q_i\otimes Q_j,\qquad
 p=\frac1{49}\begin{pmatrix}1&4&8\\4&8&4\\8&4&8\end{pmatrix}.
\]
Each term is a product across the two blocks.

\panel{An exact representation of each marginal}
The row and column sums of $p$ are both $(13,16,20)/49$. To reproduce these probabilities, set $\omega=e^{2\pi\mathrm i/3}$ and $u_\ell=(\ket0+\omega^\ell\ket1)/\sqrt2$ for $\ell=0,1,2$. Averaging over the three phases cancels all off-diagonal entries in the Dicke basis, giving
\[
 \tau=\frac13\sum_{\ell=0}^2 P_{u_\ell}^{\otimes2}
      =\frac{Q_0+2Q_1+Q_2}{4}.
\]
Thus tracing out either block gives the same mixture of pure tensor powers,
\[
 \frac{13Q_0+16Q_1+20Q_2}{49}
 =\frac5{49}Q_0+\frac{32}{49}\tau+\frac{12}{49}Q_2.
\]

\panel{Positivity under partial transpose}
Write $c_i=\binom{2}{i}$, $R_i=c_i Q_i$ and $m_{ij}=49p_{ij}/(c_i c_j)$, so $49X=\sum_{i,j}m_{ij}R_i\otimes R_j$. Transposing a whole block fixes each $R_i$. After transposing one qubit, $R_0,R_1,R_2$ act on the span of $\ket{00},\ket{11}$ as the first coordinate projector, the coordinate swap and the second coordinate projector, respectively. On its orthogonal complement they act as $0,I_2,0$.

For a transpose on one qubit in the first block it therefore suffices to check $\left(\begin{smallmatrix}m_{0j}&m_{1j}\\m_{1j}&m_{2j}\end{smallmatrix}\right)$ for each $j$. Their diagonals are positive and their determinants are $4,0,60$. The blocks are interchangeable. Transposing one qubit in each block gives the direct sum
\[
 \begin{pmatrix}1&2&2&2\\2&8&2&2\\2&2&8&2\\2&2&2&8\end{pmatrix}
 \ \oplus\ \bigoplus_{r=1}^{4}\begin{pmatrix}2&2\\2&2\end{pmatrix}
 \ \oplus\ 2I_4
\]
for the partial transpose of $49X$. In the first matrix the Schur complement of the top left entry is $6I_3-2\,\one\one^{\mathsf T}\ge0$, with $\one=(1,1,1)^{\mathsf T}$.

\panel{Obstruction to full separability}
A pure product vector in a fully separable decomposition must belong to the support of $X$. Symmetry within each pair forces it to be $u^{\otimes2}\otimes v^{\otimes2}$. Its Dicke probabilities $q_{ij}$ follow two independent binomial laws with parameters $|u_1|^2,|v_1|^2$. The arithmetic--geometric mean inequality gives
\[
 q_{00}+\frac{q_{21}}2+\frac{q_{12}}2
 \ \ge\ 3\left(q_{00}\,\frac{q_{21}}2\,\frac{q_{12}}2\right)^{1/3}
 \ =\ \frac{3q_{11}}4 .
\]
The inequality is linear, so it holds for mixtures. Here $5/49<6/49$, ruling out full separability.

\Needspace{.33\textheight}
\section{Positive localization by small rotations}\label{sec:localize}
We begin with all lengths above a sufficiently large threshold depending only on $\dd$. The proof will treat bounded block sizes separately. Relabel the blocks so that $n_1=\min_i n_i$.

\subsection{Moments on unit spheres}
For an even number of symmetric qubits, Bohnet-Waldraff, Braun and Giraud related balanced PPT to the positivity of a moment matrix in Bloch coordinates \cite[Sec.~IV.C]{BBG}. We work with complex amplitudes for several blocks. The arguments in this appendix require only a Hermitian $X$ of trace one on the indicated Bose subspaces with $X^\Gamma\ge0$. This distinction is useful for the duality argument in \cref{sec:sos}.
A mixture of pure tensor powers defines a moment functional by integration. We reverse this construction. The matrix entries of a Bose-symmetric state define a linear functional $L$ even when no representing probability measure exists. On phase-invariant polynomials of bidegree at most $(n_i,n_i)$ in each block, set
\begin{equation}\label{eq:functional}
 L\big(\Pi_{\kk}(u)\big)=X_{\kk},\qquad 0\le k_i\le n_i .
\end{equation}
In each block $i$, multiply each monomial by the power of $\|u_i\|^2$ needed to reach bidegree $(n_i,n_i)$. This leaves its value on the sphere unchanged and corresponds to taking partial traces in \eqref{eq:functional}. The resulting polynomial is homogeneous separately in each block. If it vanishes on the product of unit spheres, independent scaling of the blocks shows that it vanishes everywhere. Its coefficients in the occupation bases are therefore zero. This proves consistency. Extend $L$ to the same degree bounds without phase invariance by first averaging the independent phases of all $u_i$.

\begin{lemma}[Positivity at a balanced cut]\label{lem:positive}
Put $p_i=\lceil n_i/2\rceil$ and $q_i=\lfloor n_i/2\rfloor$. For a polynomial $f$ of degrees at most $p_i$ in $u_i$ and $q_i$ in $\bar u_i$ in each block, $L(|f|^2)\ge0$. Here and below a square is evaluated after averaging the independent phases.
\end{lemma}
\begin{proof}
Write $f=\sum_\lambda f_\lambda$, where $\lambda_i$ is the difference of the two degrees in block $i$. Averaging over phases removes all cross terms between distinct $\lambda$. Within one component, the degrees in a block are ordered coordinatewise. We may therefore make all its monomials homogeneous of the largest bidegree $(a_i,b_i)$ in that block by inserting powers of $\|u_i\|^2=1$. The identity
\[
 1=\sum_{\substack{|\alpha|=p_i-a_i\\|\beta|=q_i-b_i}}
 \binom{p_i-a_i}{\alpha}\binom{q_i-b_i}{\beta}
 \big|u_i^\alpha\bar u_i^\beta\big|^2
\]
on the sphere raises the bidegree of each square factor to $(p_i,q_i)$. A resulting factor is a linear form in $\bigotimes_i(u_i^{\otimes p_i}\otimes\bar u_i^{\otimes q_i})$. Thus its squared modulus evaluates under $L$ to a quadratic form of $X^\Gamma$, where $\Gamma$ transposes the last $q_i$ sites in each block. This proves positivity, even when $n_i=1$.
\end{proof}

\subsection{A kernel with a rotation representation}
For one block write $d=d_i\ge2$, $n=n_i$, and let $U$ be a random unitary on $\C^d$. We require two properties of its law. It should concentrate on rotations of size $1/n$, and the density of $Uu$ at a fixed center $x$ should be a sum of squares of low degree as a function of $u$.

\begin{lemma}\label{lem:kernel}
There is a conjugation- and inversion-invariant probability law on $\mathrm U(d)$ with
\begin{equation}\label{eq:rotmom}
 \E\|U-I\|_\infty^j\le C_d n^{-j}\qquad (1\le j\le12).
\end{equation}
For $u$ of unit norm, the law of $Uu$ has a density $K_n(u,x)$ against uniform sphere measure. In $u$, this density is a sum or an integral of squared moduli of polynomials of total degree at most $\lfloor n/16\rfloor$. It is polynomial in the center coordinates as well.
\end{lemma}
\begin{proof}
Fix an integer $p>d^2+10$, take $n\ge32p$, put $s=\lfloor n/(16p)\rfloor$ and let $\cos\varphi=\Re\Tr U/d$ with $0\le\varphi\le\pi$. Use the Haar density proportional to
\[
  \left(1+2\sum_{j=1}^s\cos(j\varphi)\right)^{2p}.
\]
It is the square of a real polynomial of degree at most $ps$ in the real and imaginary parts of the matrix entries. For the Hilbert--Schmidt norm,
$\|U-I\|_2^2=2d(1-\cos\varphi)$. Haar measure of a small ball of radius $t$ is comparable to $t^{d^2}$ in exponential coordinates. The Dirichlet kernel in parentheses is bounded by $C\min(s,1/\varphi)$ and is at least $cs$ on $[0,c/s]$ for a sufficiently small $c$. The normalizing integral is at least $c_d s^{2p-d^2}$. The shell with $\varphi$ between $2^h/s$ and $2^{h+1}/s$ contributes at most $C_d s^{-j}2^{h(d^2+j-2p)}$ to the normalized $j$th moment. This proves \eqref{eq:rotmom}.

The density at $x$ is the average over the coset of unitaries taking $u$ to $x$. By conjugation invariance, in suitable coordinates $u=e_1$ and $x=a e_1+b e_2$, with $a=\ip{u}{x}$ and $b^2=1-|a|^2$. Represent the coset by the plane unitary
\[
 \begin{pmatrix}a&-b\\ b&\bar a\end{pmatrix}\oplus I_{d-2}
\]
times $1\oplus S$ on the right, where $S$ is Haar distributed on $\mathrm U(d-1)$ and its rows and columns are indexed by $2,\ldots,d$. The trace of the product is
\[
             a+\bar a S_{22}+\sum_{j=3}^d S_{jj}.
\]
It is independent of $b$. For each $S$ the square factor in the density is therefore a polynomial in $a,\bar a$ of degree at most $ps$. Since $a=\ip{u}{x}$, averaging over $S$ gives the required integral of squares in $u$ and polynomial dependence on $x$. For $n<32p$ take Haar measure and enlarge $C_d$.
\end{proof}

Use independent rotations $U_i$ with these laws. Write $\dif x$ for product uniform sphere measure, $K(u,x)=\prod_i K_{n_i}(u_i,x_i)$ and
\[
 L_x(f)=L(K(u,x)f(u)),\qquad w(x)=L_x(1),\qquad
 T_x(u)=\sum_i n_i^2\|u_i-x_i\|^2.
\]
Choose the lower threshold so that $\lfloor n_i/16\rfloor+12\le\lfloor n_i/2\rfloor$. By \cref{lem:positive,lem:kernel}, $L_x$ is nonnegative on squares of polynomials of degree at most twelve per block. Indeed each square factor is multiplied by a kernel factor of degree at most $\lfloor n_i/16\rfloor$. In particular $w\ge0$ and $\int w\,\dif x=1$. Moreover,
\begin{equation}\label{eq:weighted}
 \int L_x(T_x^j)\,\dif x\le C_{\dd},\qquad 0\le j\le6.
\end{equation}
Before applying $L$, the integral on the left with $K$ in place of $L_x$ is independent of the unit vectors $u_i$ by conjugation invariance. Its value is bounded by \eqref{eq:rotmom}, since $x_i=U_i u_i$ in that integral. Now use $L(1)=1$.

For fixed lengths, take all the following polynomial identities together, for every retained tuple. Include the normalization of $K$, the moments in \eqref{eq:weighted}, the reconstruction identities of \cref{sec:reconstruct} and the full-size identity of \cref{sec:short}. The real and imaginary coefficient functions of $x$ span a finite-dimensional real vector space. Carath\'eodory's theorem applied to their joint evaluation vector gives one finite positive quadrature exact on that space and on constants. From now on, center integrals in the ensemble construction denote this weighted sum. We choose local measures independently at its nodes. No quadrature exactness is required for functions of the samples.

\subsection{Collective rotations and the full state}\label{sec:tails}

For each marginal $X_{\kk}$, retain $\lfloor k_i/2\rfloor$ transposed and $\lceil k_i/2\rceil$ untransposed sites of each block. This is possible for all parities. The marginal has positive balanced partial transpose, by tracing out the excess sites and using Bose symmetry. We will apply the same estimates to Hermitian inputs whose partial transpose is positive, as needed in \cref{sec:sos}.

\subsection{Returning from the partially transposed operator}
Partial transpose simplifies the generator of a collective rotation, but it can change the trace norm. The next lemma controls the cost of returning to the original operator. On Bose support this cost is bounded independently of the block lengths and of any reference dimension.
Write $D_{d,s}=\binom{s+d-1}{s}$ and $\Pi_{\mathrm{sym},s}$ for the projector onto the corresponding symmetric subspace. Let $\Gamma$ denote the balanced partial transpose on any collection of blocks of lengths $r_i$.

\begin{lemma}[Compression after a partial transpose]\label{lem:inverse}
Let $W$ act on the product of these symmetric subspaces and an arbitrary reference system $R_0$. Extend $W$ by zero and leave $R_0$ untransposed. For $p_i=\lceil r_i/2\rceil$ and $q_i=\lfloor r_i/2\rfloor$,
\begin{equation}\label{eq:inverse}
 \|W\|_1\le
 \prod_i\frac{D_{d_i,r_i}^2}{D_{d_i,p_i}D_{d_i,q_i}}\ \|W^\Gamma\|_1
 \le \prod_i 4^{d_i-1}\,\|W^\Gamma\|_1 .
\end{equation}
\end{lemma}
\begin{proof}
For one block omit $d$ from the notation and put $V_\xi=\ket{\xi}\otimes I_{R_0}$. Twice insert the identity
$D_r\int P_u^{\otimes r}\,\dif u=\Pi_{\mathrm{sym},r}$,
which follows from unitary invariance and irreducibility. The triangle inequality and the identity for matrix elements of a partial transpose give
\begin{align*}
 \|W\|_1 &\le D_r^2\iint
 \|V_{u^{\otimes r}}^\dagger W V_{v^{\otimes r}}\|_1\,\dif u\,\dif v\\
 &=D_r^2\iint\|V_{u^{\otimes p}\otimes\bar v^{\otimes q}}^\dagger
 W^\Gamma V_{v^{\otimes p}\otimes\bar u^{\otimes q}}\|_1\,\dif u\,\dif v .
\end{align*}
In the first line the outer isometries preserve the trace norm. For a term $\ket{a}\bra{b}$ in a singular value decomposition of $W^\Gamma$ the last integrand is the product of the Euclidean norms of two vectors in $R_0$. The mean square of the first factor is
\[
 \frac{\bra a(\Pi_{\mathrm{sym},p}\otimes\Pi_{\mathrm{sym},q}\otimes I_{R_0})\ket a}{D_pD_q}
 \le \frac{1}{D_pD_q}
\]
for a unit vector $a$, by the same identity and invariance under complex conjugation. The same holds for $b$. Apply Cauchy--Schwarz and sum with the singular values. For several blocks use independent pairs of vectors in each block and tensor the resolutions of the identity. Finally $D_r/D_q=\prod_{j=1}^{d-1}(r+j)/(q+j)\le2^{d-1}$ since $r\le2q+1$, and $D_p\ge D_q$. No constant depends on the reference dimension.
\end{proof}

\Needspace{10\baselineskip}
\subsection{How much coherence can survive?}\label{sec:occupation}
We pause to give a consequence of \cref{lem:inverse} that is independent of the approximation theorem. For one block, we can determine the largest possible magnitude of each matrix element exactly.

\begin{lemma}[Sharp bound for a single occupation coherence]\label{lem:tail}
Let $Z$ be Hermitian of trace one on $\mathcal H_{\kk}$, possibly tensored with a reference, with $Z^\Gamma\ge0$ for the balanced partial transpose acting trivially on the reference. Fix a block $i$ of length $r=k_i$. In the normalized occupation basis associated with any orthonormal basis of $H_i$, write $Z_{\alpha\beta}=\bra{\alpha}Z\ket{\beta}$ for the operator on the remaining systems. Put
\[
 m_\alpha=\frac{r!}{\prod_h\alpha_h!},\qquad
 p=\frac{\alpha+\beta}{2r},\qquad C_{-i}=\prod_{j\ne i}4^{d_j-1}.
\]
Then, with the vector $\ell^1$ norm in the exponent,
\begin{equation}\label{eq:tail}
 \|Z_{\alpha\beta}\|_1
 \le C_{-i}\sqrt{m_\alpha m_\beta}\prod_{h:p_h>0}p_h^{r p_h}
 \le C_{-i}\exp\!\left(-\frac{\|\alpha-\beta\|_1^2}{8r}\right).
\end{equation}
For a single block $C_{-i}=1$ and the first inequality is attained by $P_u^{\otimes r}$ with $|u_h|^2=p_h$, tensored with any reference state.
\end{lemma}

\panel{Physical interpretation}
For $r$ qubits, let $\ket{D_j}$ be the Dicke state with $j$ excitations. A collective phase shift $\ket1\mapsto e^{\mathrm i\theta}\ket1$ multiplies $\bra{D_{j+q}}Z\ket{D_j}$ by $e^{\mathrm iq\theta}$. For $0\le j\le j+q\le r$, put $a=(j+q/2)/r$. The maximum over Bose-symmetric states with balanced PPT is
\[
 \max_Z\big|\bra{D_{j+q}}Z\ket{D_j}\big|
 =\sqrt{\binom rj\binom r{j+q}}\,a^{ra}(1-a)^{r(1-a)}
 \le e^{-q^2/(2r)},
\]
where $0^0=1$. Thus balanced PPT suppresses coherences with $q\gg\sqrt r$ in every one-qubit basis. The extreme strings may each have probability $1/2$, as in the coin mixture, but their coherence is at most $2^{-r}$. The state $\ket{+}^{\otimes r}$ attains this value.

\panel{What one entry can reveal}
For a single block without a reference, \emph{every individual occupation-basis entry of a Bose-symmetric state with balanced PPT can be reproduced exactly by a pure tensor power}. Indeed the magnitude varies continuously from zero to the maximum in \eqref{eq:tail} as the populations vary. To get zero, set one population with $\alpha_h+\beta_h>0$ to zero. For $\alpha\ne\beta$, varying the phase of a coordinate with $\alpha_h\ne\beta_h$ gives any desired phase. Thus no one entry can certify entanglement in this class. The tensor power can depend on the entry, whereas \cref{th:main} requires one ensemble for the entire state.

We prove \cref{lem:tail} in \cref{app:coherence}. The proof of \cref{lem:signed} uses only \cref{lem:inverse}.

\subsection{The difference between the two halves}\label{sec:gen}
In this subsection and in \cref{sec:fourth}, let $Z$ be Hermitian of trace one on $\mathcal H_{\kk}$ with an optional untransposed reference, and suppose $Q=Z^\Gamma\ge0$. Let $A_i,B_i$ be the untransposed and transposed sites of block $i$. For a Hermitian contraction $H^{(i)}$ on $H_i$, write $H_a$ for its copy on site $a$ of that block. Define
\[
 G_i=\sum_{a\in A_i\cup B_i} H_a,\qquad
 T_i=\sum_{a\in A_i}H_a-\sum_{a\in B_i}H_a^{\mathsf T},\qquad
 \ad_G(W)=[G,W].
\]
Transposition reverses the order of multiplication on each transposed site. Thus for every $W$,
$(\ad_{G_i}W)^\Gamma=\ad_{T_i}(W^\Gamma)$.

\begin{lemma}[Collective commutators]\label{lem:signed}
For every multi-index $\alpha$ with $|\alpha|\le4$,
\begin{equation}\label{eq:signed}
 \left\|\left(\prod_i\ad_{G_i}^{\alpha_i}\right)Z\right\|_1
 \la\prod_i k_i^{\alpha_i/2}.
\end{equation}
The constant is independent of the reference dimension.
\end{lemma}
\begin{proof}
Measure $H_a$ on the untransposed sites of $Q$ and $H_a^{\mathsf T}$ on the transposed sites. Their joint outcome law is invariant under permutations within each block. Indeed transposing the product of the spectral projections back gives the same one-site measurement on every site of $Z$ within each block. Bose symmetry gives the invariance, and $Q\ge0$ makes this a probability law even when $Z$ is indefinite.

Pair each site in $B_i$ with one in $A_i$ and independently swap the two outcomes in each pair with probability $1/2$. The joint law is unchanged. Conditional on the original outcomes, the value of $T_i$ after the swaps is
\[
  c_i+\sum_{j=1}^{\lfloor k_i/2\rfloor}\varepsilon_{ij}d_{ij},
  \qquad |c_i|\le1,\quad |d_{ij}|\le2,
\]
where $c_i$ is the unpaired outcome, or zero, and the $\varepsilon_{ij}$ are independent fair signs. In the $2r$-th moment each surviving term uses every sign an even number of times, hence at most $r$ distinct pairs. This bounds the moment by $C_r k_i^r$. Conditional independence of the swaps across blocks gives, with $T^\beta=\prod_i T_i^{\beta_i}$,
\[
                 \Tr(QT^{2\beta})\le C_{|\beta|}\prod_i k_i^{\beta_i}
                 \qquad (|\beta|\le4).
\]
Expand the iterated commutators on $Q$. For $\beta+\gamma=\alpha$, factor through $Q^{1/2}$ and apply Schatten Cauchy--Schwarz,
\[
  \|T^\beta Q T^\gamma\|_1
  \le \sqrt{\Tr(QT^{2\beta})\Tr(QT^{2\gamma})}
  \le C_{|\alpha|}\prod_i k_i^{\alpha_i/2}.
\]
Each $G_i$ preserves the symmetric support, so \cref{lem:inverse} applies to the iterated commutator on $Z$. Its partial transpose is the commutator just estimated. This proves \eqref{eq:signed}.
\end{proof}

The random swaps use only permutation invariance. Bose support is crucial for the last step of the proof and for the moment representation in \cref{sec:localize}. The shuffled strings in Appendix~\ref{app:examples} illustrate why the distinction matters.

\subsection{The largest possible occupation coherence}\label{app:coherence}

\begin{proof}[Proof of \cref{lem:tail}]
We first reduce the problem to diagonal entries. The diagonal entries define a symmetric multilinear form. Positivity after partial transpose ensures that replacing two nonnegative arguments by their average never decreases its value.

\panel{Probabilities of individual strings}
Work in the chosen basis, which is allowed by basis independence of PPT. Let $\Gamma'$ act on the other blocks and put $Q=Z^\Gamma$. For a string of type $\eta$ on the selected block, the corresponding diagonal block of $Q$ is $Z_{\eta\eta}^{\Gamma'}/m_\eta$. Its trace
\[
             b_\eta=\Tr Z_{\eta\eta}/m_\eta
\]
is the probability of that particular string in $Q$. Define the symmetric $r$-linear form $T$ on $\R^{d_i}$ by $T(e_{j_1},\ldots,e_{j_r})=b_\eta$ when the string $(j_1,\ldots,j_r)$ has type $\eta$. All coefficients are nonnegative and $T(\mathbf 1,\ldots,\mathbf 1)=1$.

For $r\ge2$ fix a string of type $\nu$ on all but two sites of this block, leaving one transposed and one untransposed site free. Trace out all other blocks and the reference from $Q$. Compress the resulting positive operator to the strings with the fixed entries and the same label $h$ on both free sites. The matrix of this compression is
\[
                 \big[b_{\nu+e_h+e_\ell}\big]_{h,\ell}\succeq0 .
\]
Indeed, undoing the transpose gives two strings of the same type $\nu+e_h+e_\ell$, and Bose support makes their matrix element equal to the corresponding diagonal entry. By multilinearity, $T(\cdot,\cdot,z_3,\ldots,z_r)$ is positive semidefinite whenever the remaining arguments are coordinatewise nonnegative.

For qubits, write $w_j=b_{(r-j,j)}$ for the probability of one specified string with $j$ ones. If the fixed string has $j-1$ ones, the compression above gives
\[
 \begin{pmatrix}w_{j-1}&w_j\\ w_j&w_{j+1}\end{pmatrix}\succeq0
 \quad\Longrightarrow\quad
 2w_j\le w_{j-1}+w_{j+1}\qquad(1\le j<r)
\]
by testing on $(1,-1)^{\mathsf T}$. The following averaging argument extends this convexity observation to arbitrary local dimension.

\panel{Averaging a list}
For a list $A$ of $r$ nonnegative vectors with mean $x$, let $A_{[s]}$ denote $s$ entries sampled uniformly without replacement. With all other arguments fixed and nonnegative,
\[
       \E T(A_{[s]},\ldots)\le T(x^{[s]},\ldots),
\]
where $x^{[s]}$ denotes $s$ copies of $x$. To see this, replace two list entries $v,w$ by $(v+w)/2$. Terms selecting neither are unchanged. Those selecting exactly one are unchanged in expectation. When both are selected the gain is $T(v-w,v-w,\ldots)/4\ge0$. Among lists with the given mean maximizing the expectation, choose one minimizing the sum of squared Euclidean norms. Such a list exists by compactness, and averaging any unequal pair would contradict minimality. Thus all entries equal $x$.

\panel{Crossing the two strings}
Write $a=\lceil r/2\rceil$ and $b=\lfloor r/2\rfloor$. Write two strings of types $\alpha,\beta$ as $uv$ and $u^\prime v^\prime$, with the last $b$ sites transposed. Exchanging the transposed parts gives $uv^\prime$ and $u^\prime v$, of types $\gamma,\delta$. The corresponding off-diagonal block of $Q$ is $Z_{\alpha\beta}^{\Gamma'}/\sqrt{m_\alpha m_\beta}$ up to adjoint. The trace norm of an off-diagonal block of a positive matrix is bounded by the geometric mean of the traces of its two diagonal blocks, by Gram factorization and Schatten Cauchy--Schwarz. This also holds for coincident strings. By \cref{lem:inverse} on the other blocks,
\[
 \frac{\|Z_{\alpha\beta}\|_1}{C_{-i}\sqrt{m_\alpha m_\beta}}
 \le\sqrt{b_\gamma b_\delta}.
\]
To compare with the candidate product state, replace every letter $h$ in either original string by $e_h/p_h$. Only letters with $p_h>0$ occur. Denote the two lists by $A,B$ and their means by $x,y$. The corresponding values of $T$ on the two crossed lists are $b_\gamma/\prod_h p_h^{\gamma_h}$ and $b_\delta/\prod_h p_h^{\delta_h}$, with zero exponents omitted. Since $\gamma+\delta=2rp$, their geometric mean is $\sqrt{b_\gamma b_\delta}/\prod_{h:p_h>0}p_h^{rp_h}$.

Bound this geometric mean by the arithmetic mean and average over independent uniform permutations of the two original strings. The left side below is unchanged. The first crossed list now consists of independent samples of sizes $a$ from $A$ and $b$ from $B$. The second has the sizes interchanged. Applying the list inequality to each sample gives
\[
 \frac{\|Z_{\alpha\beta}\|_1}
 {C_{-i}\sqrt{m_\alpha m_\beta}\prod_{h:p_h>0}p_h^{rp_h}}
 \le \frac{T(x^{[a]},y^{[b]})+T(y^{[a]},x^{[b]})}{2}.
\]
Put $z=(x+y)/2$. The cut is balanced, so $a-b$ is zero or one. By symmetry and linearity, the right side equals $T(x^{[b]},y^{[b]},z^{[a-b]})$. Averaging each of the $b$ pairs $x,y$ bounds this by $T(z^{[r]})$. Now $z_h=1$ on the support of $p$ and zero elsewhere, so $T(z^{[r]})\le1$. This proves the first inequality. For one block, the occupation amplitudes of $u^{\otimes r}$ have moduli $\sqrt{m_\alpha}\prod_h |u_h|^{\alpha_h}$. Choosing $|u_h|^2=p_h$ gives equality in the first bound of \eqref{eq:tail}.

\panel{Gaussian decay}
Let $s=\alpha/r$, $t=\beta/r$ and use natural logarithms. Since the multinomial probability $m_\alpha\prod_h s_h^{\alpha_h}$ is at most one, $m_\alpha\prod_h p_h^{\alpha_h}\le e^{-rD(s\|p)}$, where $D$ is classical relative entropy. The same holds for $\beta$. Pinsker's inequality and $p=(s+t)/2$ give
\[
 \frac{D(s\|p)+D(t\|p)}2\ge\frac{\|s-t\|_1^2}{8}.
\]
Taking the geometric mean proves the second inequality in \eqref{eq:tail}.

Even for qubits the Gaussian coefficient is optimal. Let $r=m^4$, $q=m^3$ and $j=(r-q)/2$ for integers $m\ge2$. The maximizing state $\ket{+}^{\otimes r}$ has coherence $2^{-r}\binom rj$. By Stirling's formula its logarithm is $-m^2/2+O(\log m)$. Since $q^2/r=m^2$, no bound $C e^{-c q^2/r}$ with fixed $C$ and $c>1/2$ can hold uniformly.
\end{proof}

\Needspace{.33\textheight}
\section{One law for fixed dimensions and unequal blocks}\label{sec:match}
We use the following moment completion theorem of Zhao and Gan. The input specifies a positive quadratic form on polynomials of degree at most two. We need a probability measure that reproduces every moment through degree three and controls the fourth moment of the displacement.

\begin{lemma}[Zhao and Gan {\cite[Lemma~10.5]{ZG}}]\label{lem:moment}
Let $\Lambda$ be a real linear functional on polynomials of degree at most four in $D$ real variables $v$, with $\Lambda(1)=1$ and $\Lambda(q^2)\ge0$ for every polynomial $q$ of degree at most two. There is a finitely supported random vector $V$ matching $\Lambda$ through degree three such that
\[
 \E\|V\|^4\le C_D\Lambda(\|v\|^4).
\]
\end{lemma}
Zhao and Gan give $C_D\le 6000D^6$ in \cite[Eq.~(10.17)]{ZG}. Their subsequent Lemma~10.6 uses this moment bound by duality to turn a cubic $p(v)\ge-M\|v\|^4$ into a sum of squares by adding $6000D^6M\|v\|^4$ for $M\ge0$. Here we use the probability measure itself. We give a variant of their construction with four sign choices per ordered triple. For an estimate linear in $D$, see Zeiss and Berta \cite[Supplement, Secs.~S4.1--S4.2]{ZB}.
\begin{proof}
Put $\mu=\Lambda(v)$ and rotate $y=v-\mu$ so that $\Lambda(yy^{\mathsf T})=A=\diag(\lambda_1,\ldots,\lambda_D)$. Let $M=\Lambda(\|y\|^4)$ and $T_{ijk}=\Lambda(y_i y_j y_k)$. Cauchy--Schwarz on the polynomials of degree at most two gives
\[
  (\Tr A)^2\le M,\qquad T_{ijk}^2\le m_{ijk}M,\qquad
  m_{ijk}=\min(\lambda_i,\lambda_j,\lambda_k).
\]
Indeed pair the coordinate of smallest variance with the product of the other two. Thus triples with $m_{ijk}=0$ may be omitted.

For each remaining ordered triple and each $\epsilon,\delta\in\{-1,1\}$ put
\[
  a=e_i+\epsilon e_j+\delta e_k,\qquad
  s=\frac{m_{ijk}}{36D^3},\qquad t=\frac{\epsilon\delta}{24}T_{ijk}.
\]
Take independent centered variables $Y$ supported on the two roots of $z^2-(t/s)z-s=0$, one variable per choice. The roots have opposite signs, so the centered distribution exists. The equation gives second, third and fourth moments $s,t,s^2+t^2/s$. Summing $Ya$ matches the required third moments, since
\[
 \sum_{\epsilon,\delta=\pm1}\epsilon\delta
   (x_i+\epsilon x_j+\delta x_k)^3=24x_ix_jx_k .
\]
Each summand uses covariance $saa^{\mathsf T}\preceq A/(4D^3)$ because $\|a\|\le3$ and $A$ dominates $m_{ijk}I$ on the selected coordinates. There are at most $4D^3$ summands. Supply the residual covariance by adding independent signs along its eigenvectors scaled by the square roots of its eigenvalues. The resulting finite random vector $Y_*$ has mean zero, covariance $A$ and third tensor $T$.

Expanding the fourth moment of a sum of independent centered vectors, each distinct pair contributes at most six times the product of their second moments. The individual fourth moments here are the squared second moments plus $\|a\|^4 t^2/s$ for the two-point corrections. Thus
\[
 \E\|Y_*\|^4\le 3(\Tr A)^2+\sum\|a\|^4 t^2/s
 \le (3+81D^6/4)M .
\]
Finally $\|\mu\|^4\le\Lambda(\|v\|^4)$ by Cauchy--Schwarz and $M\le16\Lambda(\|v\|^4)$. Indeed for $a=\|v\|^2$, $b=\|\mu\|^2$ and $c=\|v-\mu\|^2$,
\[
 8(a^2+b^2)-c^2=4(a-b)^2+\|v+\mu\|^2\big(2(a+b)+c\big).
\]
The right side is a sum of squares of quadratics. Undo the rotation and add $\mu$. Using $\|x+y\|^4\le8(\|x\|^4+\|y\|^4)$ gives the admissible constant $8[1+16(3+81D^6/4)]\le6000D^6$.
\end{proof}

\subsection{Construction of the common ensemble}\label{sec:ensemble}
Write $h_i=u_i-x_i$. At each center of positive weight apply \cref{lem:moment} to the real and imaginary coordinates of $(n_i h_i)_i$ under $L_x/w(x)$. Divide the sampled coordinates by their respective $n_i$ and denote the resulting displacements by $z_i$. Thus for every polynomial $q$ of total degree at most three,
\begin{equation}\label{eq:matching}
 w(x)\E_x q(z)=L_x(q(h)),\qquad
 \int w(x)\E_x\left(\sum_i n_i^2\|z_i\|^2\right)^2\,\dif x\le C_{\dd}.
\end{equation}
The inequality uses \eqref{eq:weighted}. At a center of zero weight, $|L_x(f)|^2\le w(x)L_x(|f|^2)=0$ for every $f$ of degree at most twelve per block. Thus even the moments in \eqref{eq:weighted} vanish at such centers. Set $z=0$ there.

For $s_i=\|x_i+z_i\|^2$ let $\pi_i(z_i)=P_{x_i+z_i}/s_i$ when $s_i>0$, with $\pi_i(z_i)=P_{x_i}$ otherwise. The sampled tuple of projectors receives the additional weight $s_1$ on the shortest block. The mass is exactly one, since \eqref{eq:matching} gives $w(x)\E_x s_1=L_x(\|u_1\|^2)=w(x)$. Define
\begin{equation}\label{eq:G}
 G_{\kk,x}(z)=s_1\bigotimes_i\pi_i(z_i)^{\otimes k_i},\qquad
 Y_{\kk}=\int w(x)\E_x G_{\kk,x}(z)\,\dif x.
\end{equation}
Neither the samples nor the weights depend on $\kk$. When $k_1=1$ the first weighted factor is exactly $P_{x_1+z_1}$, a quadratic polynomial. This is the reason for the extra weight. It removes an error of order $n_1^{-4}$ that would be too large when the shortest block is retained only once and all other blocks are much longer.

\subsection{Reconstruction in trace norm}\label{sec:reconstruct}

There are two ways to truncate the expansion at third order. The samples match terms of degree at most three in the displacement. A linear map on the original marginal is obtained by keeping terms that change at most three sites. A changed projector has a linear and a quadratic term, so counting sites also retains some terms of degrees four through six. We estimate the two errors separately.

Let $J_x$ be the Taylor polynomial through total degree three of $G_{\kk,x}$ at $z=0$, in real coordinates.

\subsection{Taylor bounds for actual samples}
Write $A_i=\sqrt{k_i}\|z_i\|$, $A=\sum_i A_i$ and $A'=\sum_{i>1} A_i$.

\begin{lemma}\label{lem:taylor}
Uniformly over the centers and displacements,
\[
 \|G_{\kk,x}(z)-J_x(z)\|_1
 \le C_{\dd}
 \begin{cases}
  A^4,&k_1\ge2,\\
  (A')^4+\|z_1\|(A')^3+\|z_1\|^2(A')^2,&k_1=1.
 \end{cases}
\]
Consequently $\|Y_{\kk}-\int L_x(J_x(h))\,\dif x\|_1\la R(\nn,\kk)$.
\end{lemma}
\begin{proof}
Suppose $\|z_i\|\le1/2$. For the curve $P(t)=\pi_i(tz_i)$ on $0\le t\le1$ the $j$th derivative is $O_j(\|z_i\|^j)$ in trace norm for $j\le 8$, by differentiating the quotient. For $k=k_i$,
\[
 \left\|\frac{\dif^j}{\dif t^j}P(t)^{\otimes k}\right\|_2^2
 =\left.\partial_s^j\partial_t^j
       \big(\Tr P(s)P(t)\big)^k\right|_{s=t}.
\]
A factor hit by just one derivative vanishes on the diagonal, because $\Tr(P'P)=0$. Hence at most $j$ factors are differentiated in each surviving term. The expression is $O_j(k^j\|z_i\|^{2j})$. The derivative of a rank-one projector curve has rank at most $j+1$ at order $j$, by differentiating its vector outer product. This yields a trace-norm bound $C_j A_i^j$ for $j\le4$.

Apply the product rule along $tz$ and Taylor's formula with integral remainder. Multiplication by $s_1$ costs at most a constant at order zero and $O(\|z_1\|^j)$ at the nonzero derivative orders $j=1,2$. When any displacement is large, $A\ge1/2$, the polynomial is bounded by $C(1+A^3)$ and the weighted product by $(1+A)^2$. This gives the first line. The same argument for the unweighted product on blocks $i>1$ bounds its Taylor remainder through degree $j-1$ by $C(A')^j$ for $1\le j\le4$. When $k_1=1$, multiply those remainders for $j=4,3,2$ by the degree $0,1,2$ parts of $P_{x_1+z_1}$, respectively. This proves the second line, including for large displacements.

Put $B'=\sum_{i>1} b_i$. By Cauchy--Schwarz $A^2\le(\sum_i b_i)\sum_i n_i^2\|z_i\|^2$, and the analogous estimate holds for $A'$. If $k_1\ge2$, $(\sum_i b_i)^2\la R$ because $b_i\le b_1$ for every singleton block. If $k_1=1$, $(B')^2+b_1B'\la R$ because $b_i^2\le b_1 b_i$ for singletons $i>1$ and $b_i^2\le 2k_i(k_i-1)/n_i^4$ when $k_i\ge2$. Also $\|z_1\|(A')^3\le((A')^4+\|z_1\|^2(A')^2)/2$. Integrate and use \eqref{eq:matching}. The cubic terms have the prescribed moments, proving the last assertion.
\end{proof}

\subsection{Comparing the two cubic expansions}
Put $C_i=P_{x_i}$. Write $B_x(P)$ for the sum of terms in the expansion of $\Pi_{\kk}(u)$ around $\Pi_{\kk}(x)$ with at most three sites replaced by $P_{u_i}-C_i$, where $P=(P_{u_i})_i$. The next lemma compares this expansion with $J_x$ by introducing one scalar parameter.

\Needspace{6\baselineskip}
\begin{lemma}\label{lem:compare}
For every retained tuple,
\begin{equation}\label{eq:compare}
 \left\|\int L_x\big(B_x(P)-J_x(h)\big)\,\dif x\right\|_1\la R(\nn,\kk).
\end{equation}
\end{lemma}
\begin{proof}
Set $\delta_i=s_i-1$ and $E_i=P_{x_i+z_i}-s_i C_i$, with $s_i=\|x_i+z_i\|^2$. Define
\[
 A(\tau,z)=(1+\tau\delta_1)
 \bigotimes_i\left(C_i+\frac{\tau E_i}{1+\tau\delta_i}\right)^{\otimes k_i},
 \qquad F(z)=\sum_{j=0}^3[\tau^j]A(\tau,z),
\]
where $[\tau^j]$ extracts the coefficient at zero. On the spheres $z=h$, all $\delta_i$ vanish, so $\tau$ counts replaced sites and $F(h)=B_x(P)$. Near $z=0$, $A(1,z)=G_{\kk,x}(z)$. Expanding the denominators at zero gives exactly $j$ factors of $\delta_i$ or $E_i$ in each term of $[\tau^j]A$. These factors have no constant term and degree at most two in the real coordinates of $z$, so the coefficient has degrees between $j$ and $2j$. Consequently the cubic Taylor polynomial of $F$ is $J_x$, and $F-J_x$ has only degrees four through six. If $k_1=1$, the prefactor cancels the first denominator, leaving degree at most two in $z_1$.

We bound $F$ on the product of balls $\|z_i\|\le1/(4\sqrt{k_i})$. There $|\delta_i|\le9/16$, so $A$ is analytic for $|\tau|\le1$ and $\lambda_i=\tau/(1+\tau\delta_i)$ satisfies $|\lambda_i|\le16/7$. Fix a block and omit its index. With $v=(I-C)z$ we have
\[
 C+\lambda E=(x+\lambda v)(x^\dagger+\lambda v^\dagger)
            -\lambda^2vv^\dagger+\lambda(P_z-\|z\|^2C).
\]
Since $v\perp x$, the rank-one term has trace norm $1+|\lambda|^2\|v\|^2$. Thus $\|C+\lambda E\|_1\le 1+2(|\lambda|^2+|\lambda|)\|z\|^2$. Taking the tensor powers costs at most $\prod_i(1+c/k_i)^{k_i}\le e^{cm}$ for an absolute $c$. Cauchy's coefficient formula now gives $\|F(z)\|_1\la1$ on these balls. In the rescaled coordinates $\sqrt{k_i}z_i$, each coefficient is a fixed linear combination of values on a degree-six interpolation grid inside the fixed balls of radius $1/4$. Rescaling back, each coefficient of multidegree $(q_i)_i$ in $F-J_x$ has trace norm at most $C_{\dd}\prod_i k_i^{q_i/2}$.

For the corresponding real monomial $M(h)$ of total degree $q=\sum_i q_i$, Cauchy--Schwarz and $\int w(x)\,\dif x=1$ give
\[
 \int |L_x(M(h))|\,\dif x
 \le\left(\int L_x(M(h)^2)\,\dif x\right)^{1/2}
 \la\prod_i n_i^{-q_i}.
\]
Indeed $T_x^q$ contains $(\prod_i n_i^{q_i}M(h))^2$ with coefficient at least one and all remaining terms are squares, so \eqref{eq:weighted} applies. Each term therefore costs at most $C_{\dd}\prod_i b_i^{q_i/2}$. Since $b_i\le1$ and $q\ge4$, this product is bounded by $(\sum_i b_i)^2$. If $k_1=1$, at least two factors $\sqrt{b_i}$ come from $i>1$, giving the bound $(\sum_{i>1} b_i)(\sum_i b_i)$ instead. The respective bounds are $O_{\dd}(R)$ by the last paragraph of the proof of \cref{lem:taylor}. The number of monomials depends only on $\dd$, which proves \eqref{eq:compare}.
\end{proof}

\subsection{The linear reconstruction operator}
Index the retained sites by $a$ and let $i(a)$ denote the block containing site $a$. Let $\U_a=\Ad_{U_{i(a)}}$ act on that site, where $\Ad_U(Z)=UZU^\dagger$, with the same unitary repeated within a block. All site maps below are extended by identities to the remaining sites. In this appendix $\B$ denotes the reconstruction map
\begin{equation}\label{eq:reconstruct}
 \B=\E\sum_{|S|\le3}
 \prod_{a\in S}(\id-\U_a)\prod_{a\notin S}\U_a.
\end{equation}
For each tuple $u$ set $x_i=U_i u_i$. Then $C_i=\Ad_{U_i}(P_{u_i})$ and $P_{u_i}-C_i=(\id-\Ad_{U_i})(P_{u_i})$. Using the same rotation on every site of a given block and the pushforward law from \cref{lem:kernel}, we obtain
\[
                    \int K(u,x)B_x(P)\,\dif x=\B\Pi_{\kk}(u).
\] This is a polynomial identity on the spheres. The integrand on the left has input degree at most $2\lfloor n_i/16\rfloor+6$ per block. The identity therefore lies within the domain of $L$, including at $k_i=n_i$. Applying $L$ after integration, then using \cref{lem:taylor,lem:compare}, gives
\begin{equation}\label{eq:first}
 \|Y_{\kk}-\B X_{\kk}\|_1\la R(\nn,\kk).
\end{equation}
It remains to bound $\|X_{\kk}-\B X_{\kk}\|_1$ directly. The correction terms in \eqref{eq:reconstruct} will be the first three orders of a Taylor expansion.

\subsection{A fourth-order estimate for the reconstruction}\label{sec:fourth}
For the rotations in \cref{lem:kernel}, choose eigenangles in $(-\pi,\pi]$ and let $\theta_i$ be their largest absolute value in block $i$. Write $U_i=\exp(\mathrm i \theta_i H^{(i)})$ with $H^{(i)}$ a Hermitian contraction, taken zero when $\theta_i=0$. Since $\theta_i\le(\pi/2)\|U_i-I\|_\infty$, \eqref{eq:rotmom} gives $\E \theta_i^j\la n_i^{-j}$ for $1\le j\le 12$.

\begin{lemma}[Reconstruction error]\label{lem:direct}
With $\B$ as in \eqref{eq:reconstruct}, acting trivially on the reference,
\begin{equation}\label{eq:direct}
                    \|Z-\B Z\|_1\la R(\nn,\kk).
\end{equation}
\end{lemma}
\begin{proof}
For fixed rotations consider the polynomial in $s$
\[
            F(s)=\prod_a\big((1-s)\U_a+s\id\big),\qquad 0\le s\le1 .
\]
Then $F(1)=\id$ and $\B=\E\sum_{j=0}^3 F^{(j)}(0)/j!$. By Taylor's formula it suffices to bound $\E\|F^{(4)}(s)Z\|_1$ uniformly in $s$. If fewer than four sites are retained this derivative vanishes.

\panel{Four distinct sites}
Conditional on the rotations choose $\V_a=\id$ with probability $s$ and $\V_a=\U_a$ otherwise, independently across sites. Set $D_a=\V_a^{-1}(\id-\U_a)$. Let $e_r$ be the elementary symmetric polynomial of degree $r$ in commuting maps. The product rule gives
\[
 \frac{F^{(4)}(s)}{4!}
   =\E_{\V}\!\left[\left(\prod_a\V_a\right)e_4((D_a)_a)\right].
\]
Indeed $\V_a D_a=\id-\U_a$ on the four selected sites, and the other factors average to the corresponding factors of $F(s)$. The composition $\prod_a\V_a$ preserves trace norm.

\panel{Extracting the collective rotations}
Estimating each four-site term separately would cost order $k^4\theta^4$ in a single block of size $k$ at angle $\theta$. We first sum the linear terms to expose a collective commutator. For higher powers, the elementary norm bound already suffices.

In block $i$ put $\eta_i=\sqrt{k_i}\theta_i$, $p_{ij}=\sum_{a\in A_i\cup B_i}D_a^j$ and let $e_{r,i}$ denote the corresponding block polynomial. For either choice of $\V_a$, the first-order term of $D_a$ is $-\mathrm i \theta_i\ad_{H_a}$. In fact $D_a$ is either $\id-\exp(\mathrm i \theta_i\ad_{H_a})$ or $\exp(-\mathrm i \theta_i\ad_{H_a})-\id$. Since $\|\ad_{H_a}\|_{1\to1}\le2$ and real-time conjugations are isometries, the integral Taylor remainder gives
\[
 p_{i1}=-\mathrm i \theta_i\ad_{G_i}+E_i,\qquad
 \|E_i\|_{1\to1}\le2\eta_i^2,\qquad
 \|p_{ij}\|_{1\to1}\le k_i(2\theta_i)^j\le 2^j \eta_i^j\quad(j\ge2).
\]
All these maps commute. Newton's identity
$r e_{r,i}=\sum_{j=1}^r(-1)^{j-1}e_{r-j,i}p_{ij}$, $e_{0,i}=\id$, expresses $e_{r,i}$ in power sums of total weight $r$. Expand each $p_{i1}$ and move every collective commutator next to $Z$. Apply \cref{lem:signed} to their product, including $\alpha=0$ if none occur. Use induced norms for the remaining maps, which need not preserve symmetric support. In this way each first power sum costs at most order $\eta_i+\eta_i^2$. Thus for $\sum_i r_i=4$,
\[
 \left\|\left(\prod_i e_{r_i,i}\right)Z\right\|_1
       \la \prod_i \eta_i^{r_i}(1+\eta_i)^{r_i}.
\]

\panel{Recovering the pair weights}
In $e_4=\sum_{\sum_i r_i=4}\prod_i e_{r_i,i}$ only $r_i\le k_i$ occur. Recall that $b_i=k_i/n_i^2\le1$. Since $2r_i\le8$, the rotation moment bounds in \eqref{eq:rotmom} give
\[
 \E\big[\eta_i^{r_i}(1+\eta_i)^{r_i}\big]
 =\sum_{j=0}^{r_i}\binom{r_i}{j} k_i^{(r_i+j)/2}\,\E\theta_i^{r_i+j}
 \la \sum_{j=0}^{r_i}\binom{r_i}{j} b_i^{(r_i+j)/2}
 \la b_i^{r_i/2}.
\]
Independence across blocks therefore bounds the expected trace norm by a constant times $\prod_i b_i^{r_i/2}$. To relate this product to \eqref{eq:rate}, pair the four distinct sites arbitrarily. If their two pair weights are $u=b_i b_j$ and $v=b_\ell b_h$, the product is $\sqrt{uv}\le(u+v)/2$. For a pair in a single block we have $k_i\ge2$, hence $b_i^2\le2k_i(k_i-1)/n_i^4$. Thus every term is $O_{\dd}(R)$ by \eqref{eq:rate}. Summing over the bounded number of tuples and integrating the Taylor remainder proves \eqref{eq:direct}.
\end{proof}

\begin{proof}[Proof of \cref{th:main} for large lengths]
Apply \eqref{eq:direct} to $Z=X_{\kk}$ and combine it with \eqref{eq:first} by the triangle inequality. For the chosen shortest block, \eqref{eq:matching} gives
\[
 \int w(x)\E_x[s_1\pi_1(z_1)]\,\dif x
 =\int L_x(P_{u_1})\,\dif x=L(P_{u_1})=X_{(1,0,\ldots,0)} .
\]
This uses $s_1\pi_1(z_1)=P_{x_1+z_1}$ even at $s_1=0$. Thus \eqref{eq:main} and this exact marginal hold for the same finite ensemble \eqref{eq:G}. In a tie, any designated shortest block may be labeled first.
\end{proof}

\subsection{Bounded block sizes and a reference system}\label{sec:short}
We first give a second-order estimate that preserves an arbitrary reference system. We will use the same estimate for broadcast channels in \cref{sec:channel}. Let $Z$ be Hermitian of trace one on $R_0\otimes\mathcal H_{\nn}$ with $Z^\Gamma\ge0$, leaving the reference $R_0$ untouched. Let $\mathcal S_{\kk}$ average conjugation on the retained blocks by $\bigotimes_i U_i^{\otimes k_i}$, with the independent laws of \cref{lem:kernel} at lengths $n_i$. Write $Z_{\kk}$ for the marginal including $R_0$. Simultaneously for all $\kk$,
\begin{align*}
 Y_{\kk}=(\id_{R_0}\otimes\mathcal S_{\kk})Z_{\kk}
       &=\sum_j W_j\otimes\Pi_{\kk}(x_j),\qquad W_j\ge0,\quad\sum_j W_j=Z_{R_0},\\
 \|Z_{\kk}-Y_{\kk}\|_1&\la\sum_i k_i/n_i^2 .
\end{align*}
Both the rotation laws and the bound are independent of the reference dimension.

\panel{Positive matrix weights}
Define the operator-valued functional $L$ by $L(\Pi_{\kk}(u))=Z_{\kk}$ as in \eqref{eq:functional}. Put $W(x)=L(K(u,x))$. For each vector $v$ on the reference, $\bra vW(x)\ket v\ge0$ by \cref{lem:positive} applied to the compression $\bra vZ\ket v$, whose balanced partial transpose is positive. Normalization is unnecessary for that lemma. The kernel factors fit the degree bounds for all lengths, including the Haar case. Integrating gives $Z_{R_0}$. Since $\int K(u,x)\Pi_{\nn}(x)\,\dif x=\mathcal S_{\nn}\Pi_{\nn}(u)$, application of $L$ and finite positive quadrature give the claimed representation at full size. Taking marginals gives it for every $\kk$ with the same weights.

\panel{Error under averaging}
Write $G=\sum_i \theta_i G_i$ for the generator on the retained sites. Inversion invariance lets us average conjugations by $\exp(\mathrm iG)$ and $\exp(-\mathrm iG)$. The linear terms cancel. Along either path the second derivative is a unitary conjugate of $-[G,[G,Z_{\kk}]]$. By \cref{lem:signed} and \eqref{eq:rotmom},
\[
 \|Z_{\kk}-Y_{\kk}\|_1
 \le\tfrac12\,\E\|[G,[G,Z_{\kk}]]\|_1
 \la\E\left(\sum_i\sqrt{k_i}\theta_i\right)^2
 \la\sum_i k_i/n_i^2 .
\]

\begin{proof}[Completion of the proof of \cref{th:main}]
Let $N$ be the length threshold of \cref{sec:localize}. If two lengths are below $N$, a cross term in $R$ is at least $N^{-4}$, so a product of spectral ensembles for the one-site states suffices. If only $n_1<N$, tuples with $k_1\ge2$ likewise have $R\ge2N^{-4}$. It remains to construct one ensemble for $k_1=1$.

Keep one untransposed site of block 1 as the reference and trace out the rest of that block. The retained operator has positive balanced partial transpose on the other blocks. Apply the preceding construction and spectrally decompose each $W_j$ into weighted pure states. This gives one ensemble, using these pure states for block 1 and the corresponding centers for the others. Since $b_1=1/n_1^2\ge N^{-2}$, the error is $O_{\dd}(\sum_{i>1}b_i)=O_{\dd}(R)$. If block 1 is the only block, decompose its one-site marginal directly. This proves \cref{th:main}. The case of one block yields the single-gas bound in Section~\ref{sec:setup}, and two blocks of equal length give \cref{th:global}.
\end{proof}

\Needspace{.33\textheight}
\section{Bounded scores for local measurements}\label{sec:scores}
\begin{theorem}[Lower bounds by local measurements]\label{th:lower}
Consider separately Bose-symmetric states that are PPT across every bipartition. The following lower bounds on $\operatorname{dist}_{\mathrm{LO}}(X_{\kk},\mathsf{FS}_{\kk})$ hold in the worst case, up to a positive dimension-dependent constant.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item\label{it:single} For $d_i\ge3$ and $k_i\ge2$ the error is bounded below by a constant times $b_i^2$.
 \item\label{it:pair} For $i\ne j$ it is at least of order $b_i b_j$ if $H_i\otimes H_j$ admits a PPT entangled state. This holds even for distance of the two retained blocks to states separable across the split between those blocks.
 \item\label{it:two} For all $d_i,d_j\ge2$, $i\ne j$ and $k_i\ge2$, the error is bounded below by a constant times $\min\{b_i^2,b_i b_j\}$.
\end{enumerate}
In each part, for fixed indices and extension lengths, a single state satisfies the lower bound for all admissible marginal sizes.
\end{theorem}

How can a local measurement detect correlations as small as $t^2/n^4$? We start with an observable on a few sites and amplify its sensitivity to small changes in the single-particle state. Applying a large filter directly would also enlarge the range of the score. Measuring a group of $s$ sites lets us gain a factor of $\sqrt{s}$ in amplitude while keeping the score bounded. We express the expectation by a completely positive map. The experiment itself uses only local projective measurements, shared randomness and classical postprocessing.

Fix a pole $e\in\C^d$ of unit norm, put $Q=I-P_e$, and define $D_L=P_e+LQ$. Choose a smooth nonnegative density $\phi$ on $e^\perp$ of integral one supported in the unit ball, using real Lebesgue measure. For a group of $s\ge1$ sites set
\begin{equation}\label{eq:score}
 \begin{split}
 w_z&=e+z/\sqrt{s},\qquad g_z(a)=w_z^\dagger a w_z,\qquad
 F_s(a)=\int\phi(z)g_z(a)^{s-1}\,\dif z,\\
 S_s(a)&=F_s(a)\,D_{\sqrt s}aD_{\sqrt s}.
 \end{split}
\end{equation}
The zeroth power in this formula is one. On states, $0\le F_s\le\exp(1)$ and $F_s(P_e)=1$.

\begin{lemma}[Local estimation]\label{lem:local}
There is a completely positive map $\cA_s$ from operators on $s$ sites to operators on one site such that $\cA_s(a^{\otimes s})=S_s(a)$. For each unit vector $v$, the functional $v^\dagger\cA_s(\cdot)v$ can be measured by a real score of absolute value at most $C_d$, uniformly in $s$, using only local projective measurements, shared randomness and postprocessing.
\end{lemma}
\begin{proof}
Define the linear map on product inputs by the symmetric multilinear expression
\begin{equation}\label{eq:polar}
 \cA_s(a_1\otimes\cdots\otimes a_s)
 =\int \frac{\phi(z)}{s}\sum_{j=1}^s
     D_{\sqrt s}a_jD_{\sqrt s}\prod_{i\ne j}g_z(a_i)\,\dif z .
\end{equation}
The diagonal formula follows immediately. For fixed $j,z$, contract all sites except $j$ against $\bra{w_z}$ and apply $D_{\sqrt s}$ to the remaining site. Conjugation by this rectangular operator gives the corresponding summand, proving complete positivity.

To estimate the expectation of $\cA_s^*(P_v)$, write $w=w_z$, $G(z)=P_w^{\otimes s}$ and let $E_z(M)$ be the average over the $s$ positions of replacing one $P_w$ in $G(z)$ by $M$. By \eqref{eq:polar},
\[
 \cA_s^*(P_v)=\int\phi(z) E_z(P_h)\,\dif z,\qquad h=D_{\sqrt s}v.
\]
Write $v=v_0e+v'$ with $v'\perp e$ and put
\[
 \alpha=\frac{w^\dagger h}{\|w\|^2}=\frac{v_0+z^\dagger v'}{1+\|z\|^2/s},
 \qquad h_\perp=h-\alpha w,\qquad \beta=v'-v_0 z/s .
\]
Then $h=v_0w+\sqrt s\,\beta$ and $w^\dagger h_\perp=0$. Regard $V(z)=\bar\alpha\beta$ as a real vector field on $e^\perp$. With $a(z)=2\Re(\bar\alpha v_0)-|\alpha|^2$, expansion gives
\[
 P_h=P_{h_\perp}+a(z)P_w+\sqrt s\,(Vw^\dagger+wV^\dagger).
\]
The last term equals $s D_V P_w$, where $D_V$ is the directional derivative in real coordinates. By the product rule $s E_z(D_V P_w)=D_V G$. Integrating by parts entrywise and using compact support yields
\begin{equation}\label{eq:ibp}
 \cA_s^*(P_v)=\int\big[\phi(z) E_z(P_{h_\perp})+c(z)G(z)\big]\,\dif z,
 \qquad c=\phi a-\operatorname{div}(\phi V).
\end{equation}
Fixing $\phi$ for each dimension, $c$ is real and uniformly bounded because $\alpha,\beta$ and their first derivatives are uniformly bounded on the unit ball.

Sample $z$ uniformly from that ball of volume $\omega$. Measure every site in an orthonormal basis containing $w/\|w\|$ and, if $h_\perp\ne0$, $h_\perp/\|h_\perp\|$. If all outcomes are $w$, return $\omega c(z)\|w\|^{2s}$. If exactly one is $h_\perp$ and all others are $w$, return $\omega\phi(z)\|w\|^{2(s-1)}\|h_\perp\|^2/s$. Otherwise return zero. The factor $1/s$ averages over the possible positions of the exceptional outcome, so \eqref{eq:ibp} gives the required expectation on every input. Both scores are uniformly bounded since $\|w\|^{2s}\le\exp(1)$ and $\|h_\perp\|^2\le\|h\|^2\le s$. Continuous shared randomness can be replaced by a finite convex combination, by compactness of the set of bounded scores in local bases and Carath\'eodory's theorem.
\end{proof}

\subsection{Filtered tests on several groups}
Partition selected sites into a bounded number of disjoint groups. For a group of size $s$ in block $i$, use the completely positive map $Z\mapsto D_{L_i/\sqrt s}\cA_s(Z)D_{L_i/\sqrt s}$, where $L_i=B n_i$ and $B\ge1$ is a fixed scalar. Its value on $P_{u_i}^{\otimes s}$ is $F_s(P_{u_i})P_{D_{L_i}u_i}$. It maps every product of positive operators to a positive matrix.

Contract the tensor product of the group outputs with a fixed Hermitian operator $W$ on the output systems, one for each group. If $W$ is \emph{block positive}, meaning it has nonnegative expectation on every product vector of these systems, the resulting score has nonnegative expectation on every fully separable input. To describe the experiment, absorb the diagonal filters into $W$ and expand the resulting Hermitian operator as $\sum_r c_r\bigotimes_G P_{v_{r,G}}$ in a tensor product basis of one-site rank-one projectors. Write $C=\sum_r|c_r|$. If $C=0$ take the zero score. Otherwise select $r$ with probability $|c_r|/C$ and return
\[
                 C\,\operatorname{sgn}(c_r)\prod_G S_{r,G},
\]
where $S_{r,G}$ is the scalar score of \cref{lem:local} for $v_{r,G}$, using independent randomness on distinct groups $G$ conditional on $r$. Averaging over $r$ restores every coefficient $c_r$. The absolute score is bounded by $C$ times a dimension-dependent constant. The identity of the associated Hermitian operators follows by linearity from product inputs, so it holds on entangled inputs as well.

For cost estimates we can equivalently bound the sum of the absolute matrix entries of the conjugated $W$ in pole-adapted orthonormal bases. For example, take the projectors onto the basis vectors and onto $(e_a+e_b)/\sqrt2$ and $(e_a+\mathrm i e_b)/\sqrt2$ for $a<b$. Subtracting the diagonal parts recovers both Hermitian off-diagonal directions. The change of basis thus costs a constant for a bounded number of groups of fixed dimensions. Each transverse row or column index in a group contributes one factor $L_i/\sqrt s$, whereas the pole contributes one.

\subsection{Three polynomial obstructions}\label{sec:witness}

For the lower bound we need a polynomial that is nonnegative on product inputs but cannot be written as a sum of squares on a specified affine chart. Here a sum of squares means a sum of squares of real polynomials in the real and imaginary coordinates. We use three witnesses. The first acts on two sites of one block. The second acts on two sites of one block and one of another, and gives the sharp two-block result for qubits. The third acts on one site of each block when the two local dimensions admit PPT entanglement.

\subsection{A common real restriction}
Consider the homogeneous quartic
\begin{equation}\label{eq:quartic}
 H(t,x,w,y)=(w^2+x^2/4)^2+x^2y^2+t^2y^2+t^2x^2-4wxyt .
\end{equation}
This is the Choi--Lam quartic \cite{CL} with $x^2w^2/2+x^4/16$ added. It arises by restricting the qutrit example in \cite[full manuscript, Proposition~10.4, Eq.~(10.5)]{ZB} to real parameters and rescaling one coordinate. We verify directly that the additional terms preserve the obstruction.

\Needspace{4\baselineskip}
\begin{lemma}\label{lem:nosos}
$H(1,x,w,y)$ is not a sum of squares of real polynomials.
\end{lemma}
\begin{proof}
Such a representation would use polynomials of degree at most two, by the leading homogeneous terms. Homogenizing would give $H$ as the squared norm of a vector of quadratic forms. Let $a_{ij}$ be its coefficient vector for the monomial $ij$, each unordered monomial counted once. The $t^4,y^4$ coefficients give $a_{tt}=a_{yy}=0$, and $w^2t^2,w^2y^2$ then give $a_{wt}=a_{wy}=0$. We have $\|a_{ww}\|=1$, $\|a_{xx}\|=1/4$, $\|a_{yt}\|=1$, and
\[
 \|a_{wx}\|^2=\tfrac12-2\ip{a_{ww}}{a_{xx}}\le1 .
\]
The coefficient of $wxyt$ must consequently have absolute value $2|\ip{a_{wx}}{a_{yt}}|\le2$, contrary to \eqref{eq:quartic}.
\end{proof}

\subsection{One block of dimension at least three}
Use the following polynomial of bidegree $(2,2)$ on $\C^3$ from \cite[full manuscript, \S10.3]{ZB}. Set
\[
 A+iA'=z_1\bar z_0,\quad C+iC'=z_1\bar z_2,\quad
 R=|z_1|^2,\quad S=|z_0z_2|,\quad J=\Im(z_2\bar z_0),
 \quad U=\Im(z_1^2\bar z_2\bar z_0).
\]
With $D^2=S^2+4J^2$ and $D\ge0$, put
\[
 p_3(z)=R^2+D^2+4(A^2+C^2)-4U .
\]
To see nonnegativity, note that $U=A'C+AC'$ and $RJ=A'C-AC'$. Thus $U^2=R^2J^2+4ACA'C'\le R^2J^2+4RS|AC|$, so
\[
 (RD+4|AC|)^2-4U^2\ge(RS-4|AC|)^2.
\]
The arithmetic-geometric mean inequality now gives $p_3\ge 2(RD+4|AC|)-4|U|\ge0$. On $z=(t,x/2+iw,y)$ with real parameters, $p_3(z)=H(t,x,w,y)$. Thus its restriction to the chart about the first basis vector is not a sum of squares.

\subsection{Two qubit blocks}
For $a=s+iw$ and $b=y+iz$ define
\[
 f(a,b)=|a|^4+4s^2+(1+4s^2)|b|^2-8sw\,\Re b.
\]
In fact $f(a,b)=p_3(1,a,y)+(1+4s^2)z^2$. It is therefore nonnegative. Setting $s=x/2$ and $z=0$ gives precisely \eqref{eq:quartic} at $t=1$. The polynomial
\begin{equation}\label{eq:qubit}
 p_{21}(u,v)=|u_0|^4 |v_0|^2 f(u_1/u_0,v_1/v_0)
\end{equation}
extends across zero denominators by clearing them. It has bidegrees $(2,2)$ on the first block and $(1,1)$ on the second. Its nonnegativity follows by continuity. In each monomial there are at most four transverse coordinates in total, counting conjugates, and at most two in the second block.

\subsection{From diagonal positivity to separate product inputs}
A nonnegative polynomial such as $p_3$ or $p_{21}$ defines a Hermitian operator $V$ supported on the symmetric subspace of the first two labels, with a possible third label. This follows by expanding the polynomial in the normalized monomial basis. Extend $V$ by zero on the antisymmetric subspace. Its diagonal symbol is nonnegative on $x\otimes x$ or $x\otimes x\otimes z$. We need positivity also when the first two factors differ.

\begin{lemma}[Badzi\k{a}g et al.\ {\cite[Lemma~3(i)]{BHHA}}]\label{lem:penalty}
With $P_-$ the projector onto the antisymmetric subspace of the first two labels, the operator
\[
 W=V+\|V\|_\infty P_-\otimes I
\]
is block positive, with the same diagonal symbol. The identity factor is omitted when there is no third label.
\end{lemma}
\begin{proof}
If present, compress the third label against a unit vector. This preserves diagonal positivity and cannot increase the operator norm. For unit $x,y$ align the phases so that $c=x^\dagger y\in[0,1]$. The projection of $x\otimes y$ onto the symmetric subspace is $\alpha e\otimes e-\beta f\otimes f$, where $\alpha=(1+c)/2$, $\beta=(1-c)/2$, and $e,f$ are the normalized sum and difference whenever defined. The diagonal terms are nonnegative, and the cross term costs at most $2\alpha\beta\|V\|_\infty$. The squared norm of the antisymmetric projection is $2\alpha\beta$, which proves the assertion. The equal-vector case follows directly.
\end{proof}

For \eqref{eq:qubit} use this construction within the two chosen qubit subspaces, then extend the whole witness by zero if a dimension is larger. Each nonzero entry of $P_-$ on a qubit pair has exactly two transverse indices across its row and column. The penalty therefore preserves the total transverse count of at most four, even including the last label. For $p_3$ work in the first three dimensions and extend by zero in the same manner.

\subsection{One site from each of two blocks}
We also use the following established input from Fawzi \cite[\S5 and Appendix A, Proposition 3]{Fawzi}, in the form used in \cite[overview, \S4.1]{ZB}. Whenever the dimensions admit PPT entanglement there are a block-positive operator $W$ and poles $e,f$ such that
\[
 p_{11}(u,v)=\bra{u\otimes v}W\ket{u\otimes v},
 \qquad (x,y)\longmapsto p_{11}(e+x,f+y)
\]
is not a sum of squares in the real coordinates of $x\perp e$, $y\perp f$. In $3\times3$ use the witness whose real restriction is Choi's biquadratic form \cite{Choi,Fawzi}. On the affine chart every factor in a putative real sum of squares would have degree at most one separately in each vector, by comparing the highest degrees. Rehomogenizing would express Choi's form as a sum of squares of bilinear forms. In $4\times2$ use the Ha--Kye witness \cite{HK} with both first coordinates fixed to one, the particular chart treated in \cite[Proposition 3]{Fawzi}. By the PPT criterion in $2\times2$ and $2\times3$ \cite{HHH}, every applicable pair contains one of these subspaces, possibly after exchanging the two systems. Choose the poles inside the subspaces and extend the operator by zero. Restriction back to the original subspaces preserves the obstruction. This input is needed for part \ref{it:pair} of \cref{th:lower}. The bound for $2\le t\le n$ in \cref{th:sharp} uses only \eqref{eq:qubit}.

\subsection{Simultaneous lower bounds for all marginal sizes}\label{sec:lower}

Fix one of the three witnesses in \cref{sec:witness}, with its indicated block or pair of blocks. For now omit all other blocks. Use two groups of size $\lfloor k_i/2\rfloor$ in a block that occurs twice in the witness, ignoring a possible leftover site. Use one group of size $k_j$ in each block occurring once. Denote the collection of groups by $\mathcal G$, the block of a group $G$ by $i(G)$, and its size by $s_G$. Let $\mathcal I$ be the finite set of allowed retained sizes for these blocks. We assume it is nonempty. The diagonal rescaling goes back to Reznick \cite[Theorem~1]{Reznick} and its use for entanglement witnesses by Doherty, Parrilo and Spedalieri \cite[\S VIII.A]{DPS}. We adapt the quantitative arguments of \cite[Theorem~10.10]{ZG} and \cite[full manuscript, \S\S4.1 and 10.3]{ZB} to obtain a common separation margin for all convex combinations of the tests.

Use the local scores of \cref{sec:scores} with $L_i=B n_i$ and the block-positive operator corresponding to $p\in\{p_3,p_{11},p_{21}\}$. Write $T_{\kk}$ for the Hermitian operator representing the score on the retained sites, tensored with identities up to the full lengths. Its expectation on a product of powers of unit vectors is
\begin{equation}\label{eq:symbol}
 q_{\kk}(u)=\Tr(T_{\kk}\Pi_{\nn}(u))
   =p\big((D_{L_i}u_i)_i\big)\prod_{G\in\mathcal G} F_{s_G}(P_{u_{i(G)}}).
\end{equation}
The functions $q_{\kk}$ are nonnegative on the product of unit spheres. We need a single state on which \emph{all} their expectations are negative. Separating each test individually could produce a different state for each size. Instead, we show that a common rescaling gives the same limiting polynomial for every convex combination of the tests. This allows us to separate their convex hull in one step.

\subsection{A uniform obstruction on the product of spheres}
Let $\Sigma_{\nn}$ be the cone of sums of squares on the product of unit spheres, with each real square factor the restriction of a polynomial of degree at most $n_i$ in the real coordinates of the $i$th vector, separately for every $i$. Equalities here are equalities of functions on the spheres.

\Needspace{6\baselineskip}
\begin{lemma}[Uniform separation]\label{lem:uniform}
For each of the three choices of $p$ there exist $B\ge1$ and $\delta>0$, independent of the lengths, such that for every probability vector $\pi$ on $\mathcal I$,
\begin{equation}\label{eq:nosos}
           \delta+\sum_{\kk\in\mathcal I}\pi_{\kk}q_{\kk}
                 \notin\Sigma_{\nn}.
\end{equation}
\end{lemma}
\begin{proof}
Suppose this fails. Along a sequence $B\to\infty$, set $\delta=B^{-1}$ and choose lengths, weights and a vector $\mathbf f$ of real square factors such that $\|\mathbf f(u)\|^2=\delta+\sum_{\kk}\pi_{\kk}q_{\kk}(u)$. The number of factors may vary. We rescale all blocks along a single path so that the frequencies along it stay bounded as the lengths grow.

Fix $A>0$ and $x_i\perp e_i$ with $\|x_i\|\le A$, where $e_i$ are the poles of the filters. Set
\[
 u_i(r)=e_i\cos(r\|x_i\|/n_i)+\frac{x_i}{\|x_i\|}\sin(r\|x_i\|/n_i),
 \qquad G_x(r)=\mathbf f\big((u_i(r))_i\big),
\]
using the constant path $u_i(r)=e_i$ when $x_i=0$. Each component of $G_x$ is a finite sum of exponentials $e^{i\omega r}$ with $|\omega|\le\sum_i\|x_i\|\le mA$, by the separate degree bounds. Each transverse coordinate of $D_{L_i}u_i(r)$ is bounded by $Bn_i|\sin(r\|x_i\|/n_i)|\le BA|r|$. At most four such coordinates occur in each monomial of $p$. Hence \eqref{eq:symbol} and $F_s\le\exp(1)$ give
\begin{equation}\label{eq:growth}
 \|G_x(r)\|\le C_A(1+B|r|)^2\qquad (r\in\R).
\end{equation}

Choose a Schwartz function $\kappa$ whose Fourier transform equals one on $[-mA,mA]$. Convolution reproduces every exponential above, so $G_x=\kappa*G_x$. Differentiating the kernel and using \eqref{eq:growth} gives
\begin{equation}\label{eq:localder}
 \sup_{|r|\le1}\|G_x'''(r)\|\le C_A B^2
       \int_{\R}(1+|y|)^2|\kappa'''(y)|\,\dif y .
\end{equation}
This bound is independent of the number of square factors. Taylor's formula and \eqref{eq:localder} yield
\[
 G_x(1/B)=J_B(x)+O_A(B^{-1}),\qquad
 J_B(x)=G_x(0)+B^{-1}G_x'(0)+(2B^2)^{-1}G_x''(0).
\]
Since $u_i'(0)=x_i/n_i$ and $u_i''(0)=-\|x_i\|^2 e_i/n_i^2$, the chain rule shows that $J_B$ is a vector of real polynomials of total degree at most two in $x$.

At $r=1/B$ we have $D_{L_i}u_i(r)\to e_i+x_i$ uniformly. Write $t_i=\|x_i\|/(Bn_i)$. For $1\le s\le n_i$ and $\|z\|\le1$,
\[
 g_z(P_{u_i(1/B)})=1+O(t_i^2+t_i/\sqrt s),
 \qquad s t_i^2+\sqrt s\,t_i=O_A(B^{-1}).
\]
Indeed $s|g_z-1|=O_A(B^{-1})$, so $|g_z^{s-1}-1|\le \exp(s|g_z-1|)-1=O_A(B^{-1})$. Thus $F_s(P_{u_i(1/B)})\to1$ uniformly over all permitted group sizes. By \eqref{eq:symbol} every $q_{\kk}$ along this rescaling has the same limit, uniformly in $\kk$. The limit persists under arbitrary probability weights. Since \eqref{eq:growth} bounds $\|G_x(1/B)\|$ independently of $B$, the square identity and the Taylor bound give
\[
                    \|J_B(x)\|^2\ \longrightarrow\
                   p\big((e_i+x_i)_i\big)
\]
locally uniformly. Interpolation at a fixed set of points determining all quadratics bounds the norms of the coefficient vectors of $J_B$. Their Gram matrices have fixed size and admit a subsequence converging to a positive semidefinite matrix. This represents the limiting chart polynomial as a sum of squares, contradicting \cref{sec:witness}.
\end{proof}

\subsection{One state for all retained sizes}
\begin{lemma}\label{lem:minimax}
With the choices in \cref{lem:uniform} there is one state $X$ on $\mathcal H_{\nn}$, PPT across every cut, with $\Tr(T_{\kk}X)\le-\delta$ for every $\kk\in\mathcal I$.
\end{lemma}
\begin{proof}
Work in the real space of restrictions of polynomials of degrees at most $2n_i$ in their respective variables. The cone $\Sigma_{\nn}$ is closed in this finite-dimensional space. In an orthonormal basis for the square factors with respect to product Haar measure, the integral of a represented function is the trace of its positive semidefinite Gram matrix. A converging sequence of represented functions therefore has a bounded sequence of such matrices, and a subsequential limit represents its limit.

By \cref{lem:uniform} the compact convex set
\[
 K=\conv\{\delta+q_{\kk}:\kk\in\mathcal I\}
\]
is disjoint from $\Sigma_{\nn}$. Strict separation gives a real linear functional $\cL$ nonnegative on the cone and strictly negative on $K$. Extend it complex linearly and set $Y=\cL(\Pi_{\nn}(u))$ entrywise. Then $Y$ is supported on $\mathcal H_{\nn}$. For any cut, including the empty cut, the partially transposed projector is the outer product of a tensor of vectors $u_i$ and their complex conjugates. Its quadratic form at any fixed vector is the squared modulus of a polynomial of separate degrees at most $n_i$. The real and imaginary parts are admissible square factors. Thus $Y\ge0$ and $Y^\Gamma\ge0$ for every cut. For every $\kk\in\mathcal I$, \eqref{eq:symbol} gives
\[
 0>\cL(\delta+q_{\kk})=\delta\Tr Y+\Tr(T_{\kk}Y).
\]
In particular $Y\ne0$, so $\Tr Y>0$. The state $X=Y/\Tr Y$ satisfies all the required inequalities simultaneously.
\end{proof}

\subsection{Converting the scores to distances}
\begin{proof}[Proof of \cref{th:lower,th:sharp}]
For the fixed indices take the state from \cref{lem:minimax} and tensor with pure powers on all unused blocks. Each score is nonnegative in expectation on fully separable states by \cref{lem:local,lem:penalty} and block positivity. For $p_{11}$ the block positivity is the input from \cite{Fawzi}. Write $\widehat T_{\kk}$ for the score operator on the retained sites, so $T_{\kk}$ is its extension by the identity. If the score lies in $[-M_{\kk},M_{\kk}]$, then for every fully separable $\sigma$,
\[
   \frac{\delta}{M_{\kk}}
   \le \frac{\Tr[\widehat T_{\kk}(\sigma-X_{\kk})]}{M_{\kk}}
   \le \|\sigma-X_{\kk}\|_{\mathrm{LO}} .
\]
The last inequality holds for each choice of local bases with scores in $[-1,1]$ and hence also after averaging over shared randomness. The cost bounds from \cref{sec:scores} now yield all three assertions. Indeed each transverse index in block $i$ costs at most $C B/\sqrt{b_i}$ since $\lfloor k_i/2\rfloor\ge k_i/3$ for $k_i\ge2$.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item For $p_3$ there are at most four transverse indices, all in block $i$. Thus $M_{\kk}\la b_i^{-2}$.
 \item For $p_{11}$ there are at most two in each block. Thus $M_{\kk}\la(b_i b_j)^{-1}$. Here there is just one group per block. Since the group maps are completely positive, the score is nonnegative even on any product of two positive matrices on the respective groups, allowing arbitrary entanglement within each group. This proves the stronger assertion about the bipartite split.
 \item For $p_{21}$ there are at most four in total and at most two in the second block. Since $b_i,b_j\le1$,
 \[
  M_{\kk}\la b_i^{-2}+b_i^{-3/2}b_j^{-1/2}+(b_i b_j)^{-1}
            \la b_i^{-2}+(b_i b_j)^{-1}.
 \]
\end{enumerate}
Here $B$ has been fixed once for the witness. At each retained size the same randomized score separates the chosen state from all competitors. The score may depend on the size. The reciprocal cost bounds prove \cref{th:lower}. For $k_i=k_j=t$ and equal lengths, the third bound gives \eqref{eq:loc}. In dimensions admitting PPT entanglement the second bound holds for every $1\le t\le n$ with one state. This proves \cref{th:sharp}.
\end{proof}

\panel{Unequal block lengths}
The upper bound uses one ensemble for all retained sizes. For each part of \cref{th:lower} and each fixed choice of indices, one state witnesses the corresponding lower bound simultaneously for every admissible size. In \cref{cor:unequal} we choose the largest term of $R$ for each $\kk$, so the extremizing state may depend on $\kk$.

\begin{proof}[Proof of \cref{cor:unequal}]
The upper bound follows from \cref{th:main}. If $R>0$, its largest summand is at least $R/(m+\binom{m}{2})$. A positive within-block term requires $k_i\ge2$ and is bounded by $b_i^2$. For a cross term the two local spaces contain a $3\times3$ pair. Thus part \ref{it:single} or \ref{it:pair} of \cref{th:lower} supplies the converse. Indeed the all-cuts inputs are among the balanced PPT inputs, the pure-power hull is contained in the fully separable set and the local norm is the smallest norm under consideration. If $R=0$, the upper bound is exact.
\end{proof}

If all $d_i\ge3$, the maximum of the first two lower bounds is comparable to \eqref{eq:rate}, for arbitrary ratios of block sizes. For two blocks of length $n$, part \ref{it:two} yields \cref{th:sharp} by taking $k_i=k_j=t$. It also gives a lower bound of order $k\ell/n^4$ for any $1\le k,\ell\le n$ with $k+\ell\ge3$ by using the larger retained count as $k_i$. For qubits, a gap remains when one retained size is much larger than the other (\cref{sec:discussion}).

If some $k_i$ vanish, the same ensemble still applies. Take $k'_i=\max\{1,k_i\}$ and trace out the extra sites in \eqref{eq:main} to obtain the bound $C_{\dd}R(\nn,\kk')$. For a fixed subset of blocks one can instead apply \cref{th:main} directly to their reduced state. The rate then involves only those blocks, but the ensemble may depend on the subset.

For two blocks with fixed $k,\ell$, the three terms of \eqref{eq:rate} recover the dependence on the two lengths in \cite[full manuscript, Proposition~10.3 and Corollary~10.5]{ZB}. Here the constant is uniform in $k,\ell$. For $m\ge2$ and one site per block, $R$ is comparable to the product of the inverse squares of the two shortest lengths \cite[overview, Proposition~5]{ZB}. Keeping all blocks gives $O_{\dd}((\sum_i1/n_i)^2)$.

\subsection{A lower bound for one two-mode gas}\label{app:qubits}

For each $n\ge4$ there is a state $X$ on $\Sym^n\C^2$, PPT across every particle cut, whose $k$-particle marginals satisfy
\begin{equation}\label{eq:qubitsextic}
 \inf_\mu\left\|X_k-\int P_u^{\otimes k}\,\dif\mu(u)\right\|_1
 \ \ge\ c\,\frac{k^3}{n^6}\qquad(4\le k\le n).
\end{equation}
The law may use arbitrary complex unit orbitals and may be chosen anew for each $k$. The test depends on $n$ and $k$. This gives order at least $n^{-3}$ at full size and $n^{-6}$ at each fixed $k\ge4$.

\begin{proof}[Proof of \cref{prop:twolower}]
For $z=x+\mathrm i y$ use the sextic
\[
 f(z)=x^2(x^2+y^2)^2+16y^4+4y^2-12x^2y^2 .
\]
It is nonnegative since $x^6+16y^4+4y^2\ge12x^2y^2$ by the arithmetic--geometric mean inequality, and the remaining terms are $2x^4y^2+x^2y^4$. If it were a sum of squares, comparison of leading terms would bound the degrees of the roots by three. Homogenizing with $t$ would represent
\[
 x^2(x^2+y^2)^2+16y^4t^2+4y^2t^4-12x^2y^2t^2
\]
as the squared norm of a vector of real cubics. Write $a_M$ for the coefficient vector of the monomial $M$. Setting $y=0$ forces $a_{x^2t}=a_{xt^2}=a_{t^3}=0$ and $\|a_{x^3}\|=1$, since at $x=1$ the squared norm is constant in $t$. Also $a_{y^3}=0$. The $x^2y^4$ and $y^2t^4$ terms give $\|a_{xy^2}\|=1$ and $\|a_{yt^2}\|=2$. The $x^4y^2$ term then gives $\|a_{x^2y}\|^2=2-2\langle a_{x^3},a_{xy^2}\rangle\le4$. Hence the coefficient of $x^2y^2t^2$ is
$\|a_{xyt}\|^2+2\langle a_{x^2y},a_{yt^2}\rangle\ge-8$, a contradiction.

\panel{Tests on four or more particles}
Write $f(z)=\sum_{j,h}f_{jh}z^j\bar z^h$. Since the leading term is $x^2|z|^4$, we have $j,h\le4$ and $j+h\le6$. For $B\ge1$ put
\[
 q_{n,k}(u)=|u_0|^{2k} f(Bn\,u_1/u_0),\qquad u=(u_0,u_1)\in\C^2,\quad \|u\|=1 .
\]
The contribution of $(j,h)$ is
\[
 f_{jh}(Bn)^{j+h}u_1^j\bar u_1^h u_0^{k-j}\bar u_0^{k-h}.
\]
All exponents are nonnegative even for $k=4$. Thus $q_{n,k}$ extends to a polynomial of bidegree $(k,k)$ and stays nonnegative at $u_0=0$ by continuity. Its Hermitian representative $W_{n,k}$, with $\Tr(W_{n,k}P_u^{\otimes k})=q_{n,k}(u)$, has entries in the normalized Dicke basis indexed by the number of particles in mode one
\[
 (W_{n,k})_{h j}=\frac{f_{jh}(Bn)^{j+h}}{\sqrt{\binom{k}{j}\binom{k}{h}}}.
\]
It vanishes off the symmetric subspace. The fixed number of entries and $\binom{k}{j}\ge c_0 k^j$ for $0\le j\le4\le k$ give $\|W_{n,k}\|_\infty\le C_B n^6/k^3$.

\panel{A uniform margin}
Let $\Sigma_n$ consist of sums of squares on the complex unit sphere with real polynomial roots of degree at most $n$ in the real coordinates. For some fixed $B\ge1$ and $\eta>0$ we claim
\[
 \eta+\sum_{k=4}^n\theta_k q_{n,k}\ \notin\ \Sigma_n
\]
for all $n\ge4$ and probability weights $\theta_k$. Otherwise take $B\to\infty$, $\eta=1/B$, and offending lengths and weights for which the displayed function equals $\|g\|^2$ for a vector $g$ of roots. For $|z|\le1$ and real $s$ put
\[
 u_z(s)=\left(\cos(s|z|/n),\ \frac{z}{|z|}\sin(s|z|/n)\right),\qquad G_z(s)=g(u_z(s)),
\]
using the constant path at zero direction. In the cleared polynomial each monomial contains at most six factors of $Bn\,u_1$ or its conjugate, of modulus at most $B|s|$. Thus $\|G_z(s)\|\le C(1+B|s|)^3$ on the real axis. Each component is a sum of exponentials $\exp(\mathrm i\omega s)$ with $|\omega|\le1$ by the degree bound.

Continue these exponentials to complex $s$. In the upper half-plane the function
$e^{\mathrm i s}G_z(s)/(1-\mathrm i s)^3$
has boundary norm at most $CB^3$ and tends to zero on expanding semicircles for each fixed polynomial, since the shifted frequencies are nonnegative. The maximum principle applied to scalar projections and reflection give $\sup_{|s|\le1}\|G_z(s)\|\le C'B^3$. Each Taylor coefficient has norm at most $C'B^3$ by Cauchy's formula on the unit circle. For $B\ge2$ the error of the cubic Taylor polynomial at $1/B$ is therefore at most $C'B^3\sum_{j\ge4} B^{-j}\le 2C'/B$, independently of the number of roots, $k$ and $n$. This Taylor vector is a polynomial of degree at most three in $x,y$, since each derivative of the path at zero is homogeneous of its order in those coordinates.

Uniformly in $|z|\le1$ and $4\le k\le n$, at $s=1/B$ we have $|u_0|^{2k}=1+O(B^{-2})$ and $Bn\,u_1/u_0=z+O(B^{-2})$. Consequently the squared norms of the Taylor vectors converge uniformly to $f$ on the disk. Interpolation at fixed points determining all cubics bounds their coefficient vectors in norm. The Gram matrices of those vectors have fixed size and a convergent subsequence. Its positive semidefinite limit would represent $f$ as a sum of squares on the disk, hence identically. This proves the claim.

Finally separate the compact convex hull of $\eta+q_{n,k}$ from the closed cone $\Sigma_n$ as in the proof of \cref{lem:minimax}. Here the cone is taken in the space of restricted real polynomials of degree at most $2n$. In an orthonormal basis of the restricted root space the integral of a represented polynomial is the trace of its positive Gram matrix, which gives closedness. Let $\Lambda$ be nonnegative on the cone and strictly negative on the hull, and apply it entrywise to $P_u^{\otimes n}$. The resulting matrix is positive under every partial transpose, including the empty one, since testing any such transpose gives a squared modulus of a polynomial of real degree $n$. Its trace $\Lambda(1)$ is positive, as trace zero would force the matrix to vanish and thus annihilate all $q_{n,k}$ by taking marginals. Normalize to obtain $X$. Then $\Tr(W_{n,k}X_k)<-\eta$ for all $k$, whereas every power mixture has nonnegative expectation. The operator norm bound proves \eqref{eq:qubitsextic}.
\end{proof}

\Needspace{.33\textheight}
\section{Uniform reconstruction and the two outer bounds}\label{up:outer}
We prove the dimension-dependent upper bounds for Theorems~\ref{main:full} and~\ref{main:retained}. The first two constructions give separate calibrated laws. We give their precise simultaneous estimates here because the proof of Theorem~\ref{main:common} will also use them. The third construction, in Appendix~\ref{up:middle}, gives the intermediate rate.

\subsection{Localization and signed reconstruction}\label{up:reconstruction}

The following notation is local to this appendix. Let \(X\) be a density operator supported on the two symmetric spaces of length \(n\), positive under the joint balanced transpose, with \(d_B=1\) allowed. Constants \(c,C>0\) are absolute and may change between occurrences. All errors are in full trace norm.

\subsubsection{Positivity on squares}\label{up:res1}

Let \(q=\lfloor n/2\rfloor\), \(D=d_A+d_B\), \(r=10D\), \(p=1000D\), \(s=\lfloor n/(16p)\rfloor\), \(\delta=D/n\). Take \(n\ge C_1D\) with \(C_1\) sufficiently large when invoking localization. We first take \(k\) sites per species. For a balanced transpose on the output retain \(\lfloor k/2\rfloor\) flipped and \(\lceil k/2\rceil\) ordinary particles from each block. This is feasible, and tracing a transposed discarded particle just traces it. Bose support identifies all such marginals. The argument also applies to different retained lengths in the two blocks. We call the degree bound before squaring the root degree.

On the unit spheres average over the two independent phases. For surviving monomials fill each block to bidegree \((n,n)\) with powers of its squared norm. A homogeneous zero on the two spheres scales to zero everywhere. The change between real coordinates and complex coordinates with their conjugates is invertible over \(\mathbb C\), so the coefficient array on symmetric indices is unique. Contract it with \(X\) using \(L(u_I\bar u_J)=X_{IJ}\) on ordered indices, suppressing the second block. Bose support ensures agreement for all permutations on either side separately. Norm padding is precisely partial trace. This gives a well-defined functional on the required polynomials, with \(L(1)=1\).

For a square, different phase charges decouple. In each remaining root, the two exponents in a block differ by a fixed integer, so pad each term to the two maxima in that block. Maxima across blocks need not occur on the same monomial. If the root initially has real degree at most \(q\) per block, each maximum is at most \(q\). Its square is a quadratic form in a marginal of \(X^\Gamma\), retaining the holomorphic count on ordinary sites and the antiholomorphic count on flipped sites. This proves positivity including complex coefficients. Separate positivity of two transposes is unnecessary. Permutation invariance alone would leave the coefficient assignment unjustified.

\subsubsection{A rotation kernel with high moments}\label{up:res2}

In a block of dimension \(b\le D\), draw \(U\) from Haar probability on the unitary group tilted by \(|\det\sum_{j=0}^s U^j|^{2p}\), with its positive finite normalizer. By the Weyl integration formula \cite[Theorem~3.1]{Meckes}, the labelled eigenangle density before tilting is proportional to the squared modulus of the Vandermonde determinant. Indeed at distinct eigenvalues, variations of the eigenbasis modulo the diagonal torus give entries \((e^{it_j}-e^{it_i})A_{ij}\) for an anti-Hermitian tangent \(A\). Each pair has two real coordinates, orthogonal to the angle directions in Hilbert--Schmidt metric. Multiplying the area factors gives the density. Repeated eigenvalues are a Haar-null discriminant set, and random labelling absorbs the finite permutation factor.

The eigenangles are in \([-\pi,\pi]\). Given the others \(t_j\), one angle \(t\) has density proportional to
\[
 \left|\sum_{h=0}^s e^{iht}\right|^{2p}
 \prod_{j=1}^{b-1}|e^{it}-e^{it_j}|^2 .
\]
Put \(a=1/(s+1)\le1/2\). Given all but one angle, put \(d_j=|1-e^{it_j}|\). On \([-a,a]\) the Dirichlet modulus is at least \(2/(\pi a)\). For \(d_j\ge2a\) each chord is at least \(d_j/2\). Otherwise \(|t_j|\le\pi a\), the difference has size at most \((1+\pi)a<\pi\), and the average log chord is at least \(\log(2a/\pi)-1\) by integrating \(\log |t-t_j|\), minimized at zero shift. Jensen on the log of the product bounds the normalizer from below by
\[
 2a(2/(\pi a))^{2p}\prod_j c^2(a+d_j)^2 .
\]
Above \(z=|t|/a\ge1\) use \(\pi/(az)\) and \(z(a+d_j)\) as the corresponding upper bounds. The conditional tail moment of order \(j\le50r\) above a fixed \(R\) is at most
\(C^{p+b} R^{j+2b-1-2p}/(2p-j-2b+1)\).
Here \(2p-j-2b+1\ge1498D\), so one absolute \(R\) makes it at most \(1/b\). For the maximum, sum just these tails and add \(R^j\) once. This avoids any dimension loss even at \(j=1\). Since \(a\le16p/n\), the maximum absolute angle \(\theta\) has \(L^j\) norm \(O(\delta)\).

For fixed \(u,x\) disintegrate over the stabilizer of \(u\). Centrality permits the simultaneous coordinate choice \(u=e_1,\ x=(u^*x,\sqrt{1-|u^*x|^2},0,\ldots)\). For \(b\ge2\) and \(\alpha=u^*x\), the coset carrying \(u\) to \(x\) has Haar parametrization
\[
 \left(\begin{pmatrix}\alpha&-\sqrt{1-|\alpha|^2}\\
 \sqrt{1-|\alpha|^2}&\bar\alpha\end{pmatrix}\oplus I_{b-2}\right)
 (1\oplus U'),\qquad U'\in U(b-1).
\]
Each principal minor is affine in \(u^*x,x^*u\). In Cauchy--Binet the factor fixing \(e_1\) forces equal index-1 membership on both sets, while off-plane indices must coincide for the plane rotation minor to survive. Its possible nonzero values are \(1,u^*x,x^*u\). The formula also works at collinearity by continuity, and \(b=1\) follows directly. Each characteristic determinant inherits this affine dependence. Factoring the geometric sum into \(s\) linear factors makes the pushforward density an average of squared moduli of polynomials of degree at most \(ps\). Denote these densities on the unit spheres by \(K_i(u_i,x_i)\), with uniform probability as reference. Use independent rotations in the two species. Thus the product kernel \(K=\prod_i K_i\) gives \(L_x(f)=L(Kf)\) positive on squares through root degree \(50r\) per block since \(ps+50r\le q\).

Factor the block Gram matrix of vector roots \(f,g\) and use the Hilbert--Schmidt product bound, then ordinary Cauchy--Schwarz in \(x\). This gives
\begin{equation}\label{up:re-G}
 \int\|L_x(fg^*)\|_1\,dx\le
 \left(\int L_x\|f\|^2\,dx\ \int L_x\|g\|^2\,dx\right)^{1/2}.
\end{equation}
Partial trace contracts even a rectangular cross term between like ambient domains by duality with tensoring the identity. For invariant scalar polynomials within budget, integrate \(Kf\) in \(x\) first. The result is constant in \(u\) by simultaneous rotations. Thus the integrated value is an ordinary expectation at any fixed \(u,\ x_i=U_i u_i\). In particular \(\int L_x(1)=1\), and for \(a_i=x_i^*u_i,\ v_i=(I-P_{x_i})u_i,\ t_i=\|v_i\|^2,\ b_i=\bar a_i v_i,\ S=t_A+t_B\) one has \(\|S\|_{L^j}\le C\delta^2\) through \(20r\), using \(t_i\le\|U_i-I\|^2\). This rule is applied only to integrated scalars.

\subsubsection{Signed reconstruction on the retained slots}\label{up:res3}

For \(X_{k,k}\), use the single Taylor cutoff through order \(r\) in \(w\) on the product of \(C_i+w(P_{u_i}-C_i)\) over the retained sites, \(C_i=P_{x_i}\). Denote its sum at 1 by \(B^{[r]}\). Each coefficient before weighting has real degree at most \(2r\). On products of powers, writing \(x_i=U_i u_i\), the integrated answer equals the corresponding Taylor sum of
\[
 F(w)=\bigotimes_{\rm sites} ((1-w)\operatorname{Ad}_{U_i}+wI)
\]
applied to the powers, averaged over rotations. Here each factor acts on its own matrix slot and \(\operatorname{Ad}_U(W)=UWU^*\). The right side as an input polynomial has bidegrees \((k,k)\). Apply \(L\) to this identity after integration, then compress on both sides by the retained Bose projection \(\Pi\). Applying \(L_x\) to the entire series before the cutoff would lack the required degree budget.

For an arbitrary \(W\), insert the coherent resolution on each side of the compression. In one block put \(D_j=\binom{j+b-1}{b-1}\), \(h=\lfloor k/2\rfloor\). The resolution \(\Pi_k=D_k\int P_u^{\otimes k}\,du\) follows by unitary invariance on the irreducible symmetric subspace and trace. Moving the transpose on the coherent matrix element produces the two test vectors \(\bar v^{\otimes h}\otimes u^{\otimes(k-h)}\) and \(\bar u^{\otimes h}\otimes v^{\otimes(k-h)}\). Against any unit singular vector the integrated squared overlap is at most \(1/(D_hD_{k-h})\). For two blocks the bound multiplies even on entangled singular vectors, because the integrated projectors form a tensor product. Cauchy--Schwarz and summation over the singular values give \(\|\Pi W\Pi\|_1\le4^D\|W^{\Gamma_k}\|_1\), since the cost is at most
\[
 \prod_i \frac{D_{k,i}^2}{D_{h,i}D_{k-h,i}}\le4^D,
\]
since \((k+j)^2\le4(h+j)(k-h+j)\) for \(j\ge1\). This proves the compression bound without support restrictions on \(W\).

Let \(Q=X_{k,k}^{\Gamma_k}\), \(\xi^2=k\sum_i\theta_i^2\), \(\lambda=k\delta^2\). On moving through the transpose, \(J=i[H,\cdot]\) becomes \(-i[H^{\mathsf T},\cdot]\) on flipped sites. Write \(U=e^{iH}\), \(\|H\|=\theta_i\). Factor each map as
\[
 e^{(1-w)J}\, e^{wJ}\big(I+w(e^{-J}-I)\big).
\]
These commute. In the last two factors the first-order terms cancel. With \(\|J\|_{1\to1}\le2\theta_i\) including spectators, the exponential remainder bounds the product by \(1+C(|w|+|w|^2)\theta_i^2\) for \(|w|\theta_i\le1\). Outside use \(e^{2|w|\theta_i}(1+2|w|\theta_i)\), from \(\|e^{-J}-I\|\le2\theta_i\).

The factors \(e^{(1-w)J}\) together act as \(Q\mapsto e^{i(1-w)G}Qe^{-i(1-w)G}\). The signed sum \(G\) of site Hamiltonians has exponential moments under \(Q\) bounded by
\[
 \operatorname{Tr}Q e^{yG}\le
 \exp\big(|y|\sum_i\theta_i+C y^2\xi^2\big).
\]
Indeed unsigned measurements on \(Q\) transpose back to identical measurements on \(X_{k,k}\). Exchangeability permits independently swapping the outcomes inside every opposite-sign pair. The resulting signed differences have magnitude at most \(2\theta_i\) and conditional moment generating function bounded using \(\cosh z\le e^{z^2/2}\). At most one site per block is unpaired. Positivity allows the Hilbert--Schmidt factorization through \(Q^{1/2}\) with moments at \(y=\pm2\operatorname{Im}w\). Absorb the unpaired terms by \(C+C|w|^2\xi^2\). Together these estimates bound \(\|\Pi F(w)(X_{k,k})\Pi\|_1\) by \(4^D\exp(C+C(|w|+|w|^2)\xi^2)\).

If \(\xi=0\) the error is zero. On the radius \(\rho=\min(\sqrt r/\xi,r/\xi^2)\) the bound is \(C^r\). For \(\rho\ge2\) sum the geometric tail. For \(\rho<2\) use the endpoint norm 1 and sum the first \(r+1\) coefficient bounds, absorbing \(2^{r+1}(r+1)\) into an exponential constant. Averaging needs only moments through \(2r+2\) and gives
\begin{equation}\label{up:re-R}
 \left\|X_{k,k}-\int\Pi L_x(B^{[r]})\Pi\,dx\right\|_1\le
 (C\sqrt{\lambda/r})^{r+1}+(C\lambda/r)^{r+1}.
\end{equation}
This is exponentially small for \(\lambda/r\) sufficiently small. For \(X_{k,\ell}\), use \(k_A=k,\ k_B=\ell\), \(\xi^2=\sum_i k_i\theta_i^2\) and \(\lambda=(k+\ell)\delta^2\) in the same argument.

\subsubsection{From the signed sum to two local vectors}\label{up:res4}

For the linear bound we need a positive local matrix. In a physical block, omitting the species index, define
\[
 V_k=\mathcal T\left(\sqrt{1-tz^2}\,x+\frac{z b}{\sqrt{1-tz^2}}\right)^{\otimes k},
 \qquad \psi_k=V_k^{(A)}\otimes V_k^{(B)}.
\]
Here \(a=x^*u,\ v=(I-P_x)u,\ t=\|v\|^2,\ b=\bar a v\). The operation \(\mathcal T\) keeps the terms through order \(r\) in \(z\) at zero, with the branch of the square root equal to one there, then sets \(z=1\). We claim
\begin{equation}\label{up:re-V}
 \int\|L_x(\Pi B^{[r]}\Pi-\psi_k\psi_k^*)\|_1\,dx\le Ce^{-cD}
 \quad\text{if }(k+r)\delta^2/r\text{ is sufficiently small}.
\end{equation}
To see this, identify the sector of \(j\) excitations with \(\operatorname{Sym}^j(x^\perp)\) using the isometry obtained by summing insertions on \(j\)-subsets and dividing by \(\sqrt{\binom kj}\). The ranges before summing are orthogonal. In this basis the physical polynomial vector in sector \(j\) is
\[
 b^{\otimes j}\sqrt{\binom kj}\ \mathcal T\!\left[z^j(1-tz^2)^{k/2-j}\right].
\]
This follows by expanding the power in the formula for \(V_k\).

For \(j\ge l\) factor out \(\sqrt{\binom kj\binom kl}\bar a^{j-l}v^{\otimes j}(v^{\otimes l})^*\) algebraically, with no division by a possibly zero number. Reverse and adjoint for \(l>j\). For \(\psi_k\psi_k^*\) and \(B^{[r]}\), respectively, the two scalar multipliers for a block are

\begin{itemize}
\item the product of the two truncated binomial series after removing \(z^j,z^l\) with the corresponding reduced cutoffs, times \((1-t)^{\min(j,l)}\),
\item the hypergeometric average of \((1-t)^{\min(j,l)-c}w^{j+l-c}(1-wt)^{k-j-l+c}\), with \(c\) the intersection of independent uniform subsets of sizes \(j,l\).
\end{itemize}
Indeed the common, singly occupied and empty slots contribute \(wvv^*\), the two off-diagonal entries and \(1-wt\), respectively. Multiply across blocks \textbf{before} the \(w\) cutoff. The intersection ensures \(k-j-l+c\ge0\). Only indices at most \(\min(k,r)\) occur.

Let \(J=\sum(j_i+l_i), H=\sum h_i\), with radial monomial \(\prod t_i^{h_i}\). For \(J,H\le r/4\) the powers \(J+H\) and each \(j_i+2H,l_i+2H\) are within budget. Both expressions give the coefficient in \(\prod(1-t_i)^{k-\max(j_i,l_i)}\) by the formal binomial identity. Every mismatch has \(m=H+J/2\ge r/8\). The vector product has \(H\le2r\) since the factor \((1-t_i)^{\min(j_i,l_i)}\) uses at most the radial degree saved by the two sector indices. The other expression has \(H\le r\). Absolute coefficients of their difference are bounded by \(2(C(k+r))^H/\prod h_i!\), by convolution and the falling-product estimate even for negative or half-integer exponents.

In \eqref{up:re-G} put the radial monomial on the ket and retain the extra factors \(a_i,\bar a_i\). The squared norms have radial degrees at most \(2H+\sum_i\max(j_i,l_i)\le6r\) by assigning the unmatched powers to the side with fewer excitations. For instance, for \(j\ge l\), put \(v^{\otimes j}\) on the ket and \(a^{j-l}v^{\otimes l}\) on the bra, before inserting the radial monomial. Each squared norm then has radial degree at most \(j\). Only after integration drop the factors with \(|a_i|\le1\). This gives \((C\delta)^{2m}\) before restoring the binomial factors. Now
\[
 \prod_i h_i!\sqrt{j_i!\,l_i!}\ \ge\sqrt{(2m)!/8^{2m}},
 \qquad
 \text{cost per tuple}\le 2(C(k+r)\delta^2/m)^m .
\]
The factorial inequality counts each \(h_i\) twice. Indeed the eight multiplicities \(h_i,h_i,j_i,l_i\) for \(i=A,B\) sum to \(2m\), so the corresponding multinomial coefficient is at most \(8^{2m}\). The site factors cost at most \(k^{J/2}/\sqrt{\prod_i j_i!\,l_i!}\). Combining these bounds with \((2m)!\ge(2m/e)^{2m}\) gives the displayed cost. A polynomial number of tuples is absorbed by shrinking the small absolute bound on \((k+r)\delta^2/r\). This proves the claimed integrated norm comparison to \(L_x(\psi_k\psi_k^*)\). The proof works also for \(k<r\) because the kernel degree is set at length \(n\).

\subsection{The quartic bound}\label{up:quartic}

\begin{proposition}[Calibrated quartic bound]\label{prop:quartic}
Let \(X\) be a state on \(\Sym^n\C^{d_A}\otimes\Sym^n\C^{d_B}\) with joint balanced PPT. Set \(D=d_A+d_B\) and \(\delta=D/n\). There is one probability measure on pairs of unit vectors whose power moments \(Y_{k,\ell}\) satisfy, with an absolute constant \(C\),
\begin{equation}\label{up:quartic-law}
 Y_{1,0}=X_{1,0},\qquad Y_{0,1}=X_{0,1},\qquad
 \|X_{k,\ell}-Y_{k,\ell}\|_1
 \le C\min\{1,(k+\ell)^2\delta^4\}
 \quad(1\le k,\ell\le n).
\end{equation}
\end{proposition}

For the proof of \cref{prop:quartic} put \(d=\max(d_A,d_B)\) and \(r=10D\). We first give the moment estimate used in the construction.

\subsubsection{A weighted moment inequality without a dimension loss}\label{up:qs2}
The radial weighting below draws on the work of Taveira Blomenhofer et al.~\cite{BSS} and the supplementary homogeneous sphere certificates in \cite[Sec.~11]{Lean}. The repository's proof guide credits the latter arguments to \href{https://github.com/Lucas-Slot/OptimalConvergenceRates/pull/4}{contribution~4 by \texttt{a44l}}. We give the dimension-uniform moment argument here.

Take an integer \(s\ge N\), a real functional \(\Psi\) positive on squares through \textbf{root degree} \(s+4\), \(t\in\mathbb R^N\), \(R^2=t\cdot t\), and \(\Lambda f=\Psi(R^{2s}f)/\Psi(R^{2s})\) with positive denominator. Writing \(R^{2s}=\|t^{\otimes s}\|^2\) gives square positivity through root degree four for \(\Lambda\). Set \(m=\Lambda t,\ z=t-m,\ \sigma^2=\Lambda R^2,\ \mu_6=\Lambda R^6\). Cauchy--Schwarz gives
\[
 \|m\|^2\le\sigma^2,\qquad
 \sigma^4\le\Lambda R^4\le(\sigma^2\mu_6)^{1/2},
 \qquad \sigma^6\le\mu_6 .
\]
The middle upper bound uses \(t\) and \(R^2t\).

\textbf{Quadratic form with a linear parameter.} Suppose \(q\) is quadratic homogeneous in \(z\), linear in \(y\), with \(|q(z,y)|\le L_*\|Bz\|\|C_1z\|\|y\|\) pointwise. For fixed real unit \(y\), set \(g=t\cdot y\). The Gram blocks of \(g^sz,g^{s+1}z\) under \(\Psi\) have form \(\left(\begin{smallmatrix}U&V\\V&W\end{smallmatrix}\right)\) with symmetric \(V\). Add \(\varepsilon I\) to \(U\), then apply the same whitening congruence to each block. Now \(U'=I,\ W'\succeq(V')^2\). Each unit eigenvector \(v\) of \(V'\) with eigenvalue \(b\) contributes the rank-one block vector \((v,bv)\). Positive remainder vectors have form \((0,v')\). Undo the congruence. Applying the pointwise inequality to each common direction, then ordinary Cauchy--Schwarz and \(\varepsilon\downarrow0\), gives
\[
 |\Psi(g^{2s+1}q(z,y))|
 \le L_*\sqrt{\Psi(g^{2s}\|Bz\|^2)\Psi(g^{2s+2}\|C_1z\|^2)} .
\]
Integrate over the real unit sphere. With \(c_j=\mathbb E y_1^{2j}\), rotation invariance gives \(\mathbb E g^{2s+1}y=c_{s+1}R^{2s}t\). The beta integral gives \(c_s/c_{s+1}=(N+2s)/(2s+1)\le3/2\), with ratio one when \(N=1\). After scalar Cauchy--Schwarz divide by \(c_{s+1}\Psi(R^{2s})\). For the term \(q(z,m)\), diagonalize \(\Lambda zz^\top\succeq0\) and bound each spectral term. Subtracting gives
\begin{equation}\label{up:q-Q}
 |\Lambda q(z,z)|\le C L_*\sqrt{\Lambda\|Bz\|^2}
 \left(\sqrt{\Lambda(R^2\|C_1 z\|^2)}
             +\sigma\sqrt{\Lambda\|C_1 z\|^2}\right).
\end{equation}
This step explains why a pointwise inequality can be used despite the absence of a joint representing measure.

\textbf{Global cubic lower bound.} Write \(J(z)=a+\ell(z)+H(z)+B_3(z)\) in homogeneous parts and suppose \(J(z)\ge -M\|z\|^4\) for every \(z\), \(M\ge0\). Then \(a\ge0\). Along each line the nonnegative polynomial \(J(t'z)+M(t')^4\|z\|^4\) factors as \(\|a_0+t'a_1+(t')^2a_2\|^2\) by pairing conjugate roots and halving the multiplicities of real roots. Lower degrees and the zero polynomial are allowed. Comparing orders two and three gives
\[
 \|Az\|^2=H(z)+2\sqrt{aM}\|z\|^2\ge0,\qquad
 |B_3(z)|\le2\sqrt M\|Az\|\|z\|^2
\]
for the positive square root \(A\) of the shifted quadratic form. In particular \(M=0\) forces \(B_3=0\).

Put \(E=\Lambda\|Az\|^2\). If \(\sigma=0\), pairing a linear coordinate with a quadratic kills every centered cubic. If \(E=0\), the component in the positive eigenspaces of \(A\) has zero second moment and kills every monomial involving it by the same pairing. On the nullspace \(B_3=0\). Otherwise put \(\tau=\sqrt E/\sigma\). Split the spectrum into \([0,\tau)\) and \([2^j\tau,2^{j+1}\tau)\) for \(j\ge0\). For each band with upper endpoint \(b\), use \(u=Pz\) in the band, \(h=Qz\) above it. For the symmetric trilinear form \(T\) of \(B_3\), telescope \(B_3(h+u)-B_3(h)\).

The three quadratic forms with final entry \(Py\) have the following choices of maps in \eqref{up:q-Q}, with \(L_*\le C\sqrt M\).

\[
\begin{array}{ccc}
\text{First two entries of }T & B & C_1\\
\hline
u,u & bP & P\\
h,u & AQ & P\\
h,h & AQ & Q
\end{array}
\]
These choices apply to \(q(z,y)=T(u,u,Py),T(h,u,Py),T(h,h,Py)\), respectively. For the first line use polarization on the band. For unit high and band vectors, \(\|Au\|\le b\le\|Ah\|\). The sum and difference \(B_3(h+u)\pm B_3(h-u)\) minus \(2B_3(h)\) or \(2B_3(u)\) give \(6T(h,u,u)\) or \(6T(h,h,u)\). Their norms are \(O(\sqrt M\|Ah\|)\). Polarizing the two band slots and rescaling gives the other two lines.

The first square root of \eqref{up:q-Q} is bounded by \(2\sqrt E\), including the low band where \(\tau\sigma=\sqrt E\). For either second projection \(P'\), put \(V=\Lambda\|P'z\|^2\). Then
\[
 \Lambda(R^2\|P'z\|^2)\le\sqrt{V\Lambda(R^4\|P'z\|^2)}
 \le2\sqrt{V\mu_6}.
\]
Indeed the projection difference is a sum of squares and \(2(R^2+\|m\|^2)-\|z\|^2=\|t+m\|^2\). Multiply by \(R^4\) and use \(\sigma^2\Lambda R^4\le\mu_6\). On band \(j\) or above it \(V\le4^{-j}\sigma^2\), by spectral comparison with \(E\). Thus the parenthesis of \eqref{up:q-Q} is at most \(C2^{-j/2}(\sigma^2\mu_6)^{1/4}\), with decay omitted on the low band. Summing and using \(\Lambda\ell(z)=0\) gives
\[
 \Lambda J\ge a+E-2\sqrt{aM}\sigma^2-C\sqrt{ME}(\sigma^2\mu_6)^{1/4}
 \ge -CM\mu_6^{2/3}.
\]
The last step completes squares against \(a,E\). No count of spectral bands enters the constant.

\subsubsection{Comparing the physical marginal with a cubic}\label{up:qs3}

Take \(n\ge C_1D\), \(C_1\ge16000\) sufficiently large, and \(p=k+\ell,\ \beta=\sqrt p\,\delta\le c_0\) sufficiently small. In each block retain \(\lfloor k_i/2\rfloor\) transposed and \(\lceil k_i/2\rceil\) other sites, \(k_A=k,\ k_B=\ell\). These counts fit for odd \(n\) and for \(k_i=1\). Partial trace commutes with the surviving transpose and kills the discarded transposes. Bose support identifies the resulting marginal. The signed reconstruction \eqref{up:re-R} now uses \(\xi^2=\sum_i k_i\theta_i^2\) and the original kernel and \(n\)-site functional \(L\). The averaged tail is bounded by
\[
 (C\beta/\sqrt r)^{r+1}+(C\beta^2/r)^{r+1}\le C'\beta^4.
\]
This power of \(\beta\) matters for arbitrarily large \(n\) at fixed \(D\). An additive \(e^{-cr}\) would be insufficient.

For each center pair \(x\), let \(G(h)\) be the product of normalized projector powers in \(x_i+h_i\), taking the corresponding center at a zero denominator. Write \(J_{k,\ell,x}\) for its real Taylor polynomial through degree three at zero. Along the line \(x_i+t'h_i\), for \(\|h\|\le1/2\) and \(0\le t'\le1\), the one-site projector derivatives of order \(j\le8\) cost \(C_j\|h_i\|^j\) in Hilbert--Schmidt norm. For its \(k_i\)-fold power the squared norm of the order-\(j\) derivative is the mixed derivative of order \((j,j)\) of the \(k_i\)-th power of the one-site overlap, evaluated on the diagonal. Every hit factor requires at least two derivatives as \(\mathrm{Tr}(P'P)=0\). At most \(j\) factors are hit, giving \(C_j k_i^j\|h_i\|^{2j}\). The derivative has rank at most \(j+1\) by the outer product rule. Multiplying the two blocks and integrating the Taylor remainder gives
\[
 \|G-J_{k,\ell,x}\|_1\le Cp^2\|h\|^4,\qquad
 \|G-G(0)-DG(0)h\|_1\le Cp\|h\|^2.
\]
These bounds and the analogous zeroth-order remainder \(C\sqrt p\|h\|\) are global by bounding the output and each Taylor coefficient separately outside the ball.

The pointwise Taylor bound alone cannot be applied under \(L_x\). Write \(C_i=P_{x_i}\), \(\eta_i=\|x_i+h_i\|^2-1\), \(v_i=(I-C_i)h_i\), \(E_i=v_ix_i^*+x_iv_i^*+h_ih_i^*-\|h_i\|^2 C_i\). Expand the symmetrically compressed product of powers of \(C_i+wE_i/(1+w\eta_i)\) through order \(r\) in \(w\) and set \(w=1\). On the spheres this is exactly the signed reconstruction. The order-\(j\) coefficient has real degrees \(j,\ldots,2j\) in \(h\). Its sum through orders \(0,\ldots,r\) therefore reproduces the cubic Taylor coefficients of the full product at \(w=1\).

For one block choose \(a\) ket-linear, \(b\) bra-linear and \(c\) quadratic sites. First symmetrize the \(m'=k_i-c\) nonquadratic sites. On the ket this is the isometric embedding of the \(a\)-excitation sector multiplied by \(\binom{m'}a^{-1/2}\), since distinct placements of transverse vectors are orthogonal. The bra has its own factor. These are separate compressions absorbed by the final projection. Including all placements gives at most
\[
 \frac{\binom{k_i}c\binom{m'}a\binom{m'-a}b}
 {\sqrt{\binom{m'}a\binom{m'}b}}
 \le k_i^{c+(a+b)/2}.
\]
Represent scalar quadratic factors by auxiliary partial traces of \(h_i h_i^*\) and scalar linear factors by contractions with \(x_i\). Delay these contractions until after applying the integrated Gram inequality \eqref{up:re-G}. All are trace-norm contractions, also on non-Hermitian matrices by operator-norm duality. The uncontracted norm squares are products of powers of \(\|h_i\|^2,\|v_i\|^2\). Integrated against \(K(u,x)\) they are invariant on the spheres and therefore evaluated at genuine rotations before bounding by angle moments. This includes the phase-sensitive \(h_i=u_i-x_i\). At total real degree \(q\) the resulting cost is \((C\delta)^q\) before site counts, with roots of degree at most \(2r\) and angle moments through \(4r\). The count factor is at most \(p^{q/2}\).

For \(j>0\) active sites the denominator contributes \(\binom{j+t'-1}{t'}\) at extra order \(t'\). Empty blocks contribute just the constant. Expanding \(\eta_i\) and \(E_i\), and summing the possible counts and degree splits for two blocks, costs at most \(C^q\). Summing \((C\beta)^q\) from \(4\) to \(2r\) and adding the signed tail proves
\begin{equation}\label{up:q-P}
 \left\|X_{k,\ell}-\int L_x(J_{k,\ell,x}(u-x))\,dx\right\|_1\le C\beta^4.
\end{equation}

\subsubsection{A second center and an exact cubic moment match}\label{up:qs4}

Use \(K_x=K(u,x), K_y=K(u,y)\), \(t=(u-y,\delta)\) in real coordinates, \(N=2D+1\), \(s=N\). At fixed \(x,y\) take \(\Psi f=L(K_x K_y f(t))\), \(w=\Psi R^{2s}\). Each kernel is an average of squares of root degree at most \(\lfloor n/16\rfloor\) per block. The joint budget
\[
 2\lfloor n/16\rfloor+s+6\le\lfloor n/2\rfloor
\]
gives \(w\ge0\), the needed Gram inequalities, and zero weighted moments through degree six at \(w=0\) by pairing \(t^{\otimes s}\) with that tensor times the monomial. Use \(\Lambda=\Psi(R^{2s}\,\cdot)/w\) only where \(w>0\).

The \(y\)-integral of \(K_yR^{2s}\) alone is constant in \(u\) by simultaneous unitary invariance. Its value \(Z\) equals \(\int w\,dx\,dy\) by normalization of \(K_x\) and \(L(1)=1\). Thus averaging \(\Lambda f(u,x)\) under \(w/Z\) recovers \(\int L_x f\,dx\) for the required polynomials. To bound errors, integrate the invariant polynomials first and evaluate the resulting constants with genuine independent rotations of fixed \(u\). In this last expectation \(Z=\mathbb E R^{2s}\ge\delta^{2s}\) and \(\|R\|_{4s}\le C\delta\). For \(j=4,6\), since \(2s\ge j\), interpolation gives
\[
 \frac{\mathbb E R^{2s+j}}{Z}\le
 \left(\frac{\mathbb E R^{4s}}{Z}\right)^{j/(2s)}
 \le C^{2j}\delta^j .
\]
It follows that the \(w/Z\)-averages of \(\Lambda R^6\), \((\Lambda R^6)^{2/3}\) and \(\|x-y\|^4\) are respectively \(O(\delta^6),O(\delta^4),O(\delta^4)\). The second uses concavity. The third uses the triangle inequality under the genuine rotations with only \(y\) tilted.

\paragraph{Moment separation.} Under the weighted hypotheses of the \hyperref[up:qs2]{weighted moment inequality} let \(M_3(z)\) list all nonconstant monomials through degree three. The epigraph of feasible pairs \((\mathbb E M_3(Z'),c)\) with \(\mathbb E\|Z'\|^4\le c\) for actual probability laws is convex and closed. Bounded costs imply tightness, and tails of degree at most three outside radius \(R_0\ge1\) are bounded by \(c/R_0\). The fourth moment is lower semicontinuous under weak convergence. A strict separator at \((\Lambda M_3,C\mu_6^{2/3})\) has nonnegative last coefficient \(M\) by the upward ray, choosing the sign so the epigraph lies on the nonnegative side. Evaluating at point masses gives \(J(z)\ge-M\|z\|^4\) and strict negativity at the proposed tuple gives \(\Lambda J<-CM\mu_6^{2/3}\), contrary to the preceding weighted cubic bound. We have proved the following fact, also used later for the common-law estimate. Under the hypotheses of the \hyperref[up:qs2]{weighted moment inequality}, there is a genuine random vector \(Z'\) with
\begin{equation}\label{up:q-match}
 \mathbb E[(Z')^{\otimes j}]=\Lambda(z^{\otimes j})\quad(1\le j\le3),
 \qquad \mathbb E\|Z'\|^4\le C(\Lambda R^6)^{2/3}.
\end{equation} Write primes for the first \(2D\) coordinates and \(e=m'+y-x\). Translating the first \(2D\) coordinates by \(e\) produces an actual displacement \(h\) with conditional moments agreeing through degree three with \(u-x\) and conditional fourth moment bounded by \(C(\mu_6^{2/3}+\|x-y\|^4)\).

One can avoid measurable selection entirely. Before choosing local laws, apply positive finite quadrature to the compact center space with uniform measure. Preserve \(w,\ w\|x-y\|^4,\ \Psi R^{2s+6}\) and the weighted numerators of every Taylor matrix, both unnormalized one-site projectors and the squares of the two linear forms \(2\Re(x_i^*(u_i-x_i))\). These are continuous polynomial data, so compact convex hull and Carathéodory suffice. Drop zero weights, multiply the quadrature coefficients by \(w/Z\), then apply concavity as above. The resulting finite centers and genuine displacements satisfy \(\mathbb E\|h\|^4\le C\delta^4\).

\subsubsection{Calibrating both individual one-site states}\label{up:qs5}

Let \(s_A,s_B\) be the actual squared lengths of \(x_i+h_i\) and \(A,B\) the normalized powers, using the center when the numerator vector vanishes. Given the centers, \(\mathbb E_c[(s_i-1)f]=0\) for every affine \(f\) by cubic matching and the formal sphere equations. Both weights thus have conditional mass one. After averaging, \(\mathbb E s_A A_1=X_{1,0}\) and \(\mathbb E s_B B_1=X_{0,1}\) by quadratic matching. Further,
\[
 \mathbb E (s_i-1)^2\le
 2\mathbb E [(2\Re(x_i^*h_i))^2]+2\mathbb E\|h_i\|^4\le C\delta^4 .
\]
The first expectation matches the formal square, which equals \(\|u_i-x_i\|^4\) on the spheres and integrates by the kernel angle bound. The second uses the actual moment cost. No fourth-order matching was assumed.

The unweighted output \(\mathbb E A\otimes B\) costs \(Cp^2\delta^4\) by the Taylor remainder bound and \eqref{up:q-P} and cubic matching. Weighting by \(s_A\) changes this by at most \(Cp\delta^4\) since the constant and linear terms vanish against \(s_A-1\), leaving the second-order remainder and Cauchy--Schwarz. Now conditionally couple two draws \(i,j\) of displacement pairs with densities \(s_A,s_B\) relative to the original law. Use the common density \(\min(s_A,s_B)\) on equal draws. On the remainder use the product of the residual measures divided by their common mass if positive. Output the first orbital of draw \(i\) and second of draw \(j\). This has both required marginals.

In the change \(\mathbb E A_i\otimes(B_j-B_i)\), the center part \(A_0=P_{x_A}^{\otimes k}\) costs \(C\ell\delta^4\) by applying affine cancellation to \(\mathbb E_c[(s_B-s_A)B]\). The remaining product vanishes on matched draws. On unmatched draws its two squared factors integrate to at most
\[
 Ck\mathbb E|s_A-s_B|\|h_A\|^2\le Ck\delta^4,\qquad
 C\ell\mathbb E|s_A-s_B|\|h_B\|^2\le C\ell\delta^4 .
\]
Use \(B_0\) between \(B_i,B_j\) and the two residual marginal densities. Cauchy--Schwarz gives \(C\sqrt{k\ell}\delta^4\). Neither weights nor coupling depend on \(k,\ell\). Bad pairs with \(\beta>c_0\) are covered by the diameter two. For \(n<C_1D\) or no good pair take independent spectral decompositions of the two one-site states and enlarge the absolute constant. This proves the simultaneous quartic bound.

\subsection{The linear bound}\label{up:linear}

\begin{proposition}[Calibrated linear bound]\label{prop:linear}
Let \(X\) be a density operator supported on \(\Sym^n H_A\otimes\Sym^n H_B\), with \(D=\dim H_A+\dim H_B\). Assume \(X^\Gamma\ge0\) for the joint transpose of \(\lfloor n/2\rfloor\) slots of each species. There is a probability law \(\mu_X\) on pairs of unit vectors satisfying
\[
 \int P_u\,d\mu_X=X_{1,0},\qquad \int P_v\,d\mu_X=X_{0,1},
\]
such that, with an absolute constant \(C\), for every \(1\le k\le n\),
\begin{equation}\label{up:lin-L}
 \left\|X_{k,k}-\int P_u^{\otimes k}\otimes P_v^{\otimes k}\,d\mu_X\right\|_1
 \le C\min\left(1,\frac{k\sqrt D}{n},\frac{kD^{3/2}}{n^2}\right).
\end{equation}
\end{proposition}

Tracing down from the larger retained size gives the corresponding unequal-size bound. A trivial second gas gives one species. The joint one-pair state can have error. To prove \cref{prop:linear} we first round two auxiliary symmetric blocks without any transpose assumption. We will apply the rounding to auxiliary states of length \(D\) built from the localized polynomial vectors. A family of channels then recovers the retained marginals. The channels may depend on \(k\) but their output on each relevant power is close to a product of powers of the same two orbitals for every \(k\).

\subsubsection{A simultaneous auxiliary bound without transposition}\label{up:lins1}

Take two Bose blocks of length \(N\), dimensions at most \(b\), and any state \(S\) on their symmetric supports. No transpose assumption is needed. For \(N\ge2\), fix one Hermitian contraction \(A_i\) per species and write \(v_i=\operatorname{Tr}(S_{2,i}A_i^{\otimes2})\), where \(S_{2,i}\) retains just two of species \(i\). We prove that a \textbf{single} finite joint power law \(\nu\), with \(N\)-site power mixture \(\tau\), satisfies
\begin{equation}\label{up:lin-A}
 \tau_{1,i}=S_{1,i},\qquad
 \|(\tau-S)_{j,j}\|_1\le Cj\sqrt b/N,\qquad
 \mathbb E_\nu\langle x_i,A_i x_i\rangle^2
 \le v_i+C(1/N+b/N^2).
\end{equation}
For \(N=1\) omit \(v_i\) and the last constraint. The first two apply at every length and all \(1\le j\le N\). We prove the assertion by testing the joint vector of these marginal matrices and scalar moments with arbitrary linear functionals. We first record a bound for one summand of such a test.

We adapt the rectangular maximization and symmetry test of Jeronimo, Wu and Xu~\cite[Proposition~3.10 and Lemma~4.4]{JWXarg}. Their related sphere argument maximizes a polynomial of high moments~\cite[Sec.~1.1]{JWXsphere}. Here we use one maximizing product vector for all the blocks, retained sizes and calibration tests together.
On a product of symmetric spaces of lengths \(n_a\), compress a sum of Hermitian terms using one slot in each of one or two distinct blocks. Fix a unit top eigenvector \(\Psi\) of this \textbf{whole} sum. Maximize its absolute overlap with \(U=\bigotimes_a u_a^{\otimes n_a}\) and fix the phase to give \(c=\langle\Psi,U\rangle>0\). Spanning and compactness justify the choice. Perturbing one factor by \(t e^{i\alpha}w_a\), \(w_a\perp u_a\) unit, gives zero first variation for every phase, so the one-substitution overlaps vanish.

For two blocks vary both vectors by \(t e^{i\alpha}w_a/\sqrt{n_a}\) and \(t e^{i\beta}w_b/\sqrt{n_b}\). The norm of the resulting unnormalized product is \(1+t^2+O(t^4)\). Its overlap has real part at most \(c\) times this norm. Fix \(\alpha+\beta\) to align the mixed coefficient, then average \(\alpha\) over the circle. The two pure second derivatives disappear. Since there are \(n_an_b\) choices of the slots, the coefficient inequality is
\[
 \sqrt{n_an_b}\,|\langle\Psi,U[w_a,w_b]\rangle|\le c,
\]
where \(U[w_a,w_b]\) has one specified substitution per block. Pairing the eigenvalue equation with \(U\) and dividing by \(c\), single terms now give their product expectations exactly. A two-block term \(M\) differs from its product expectation by at most
\begin{equation}\label{up:lin-B}
 \frac{\|(P_{u_a}^\perp\otimes P_{u_b}^\perp)M(u_a\otimes u_b)\|_\pi}
 {\sqrt{n_an_b}}.
\end{equation}
Here the numerator is the sum of Schmidt coefficients, by expanding the doubly transverse vector in Schmidt pairs. Projecting the original slot operator onto the block symmetric supports does not change the pairing. In particular a pair involving a singleton space of dimension \(b\) costs at most \(\sqrt b\) times the Euclidean numerator divided by the displayed denominator.

\subsubsection{Grouping particles into bundles and counting spectator excitations}\label{up:lins2}

Assume \(N\ge16\) and \(K=\lfloor N/(8\sqrt b)\rfloor\ge4\). For each species take two groups of \(a=\lfloor N/4\rfloor\) individual particles, called singleton blocks, and use a fifth block of \(m=\lfloor N/(2K)\rfloor\) bundles. Each bundle contains \(K\) of each species. This uses at most \(N\) slots of each. Separate Bose support implies Bose support on the four singleton blocks and under simultaneous permutations of the bundles. Write \(x_i,x_i'\) for the two singleton maximizers of species \(i\), \(y\) for the unit bundle maximizer. For the next estimates fix one choice from each pair and call it \(x_i\). Within each bundle we work on \(\operatorname{Sym}^K H_A\otimes\operatorname{Sym}^K H_B\), with \(H_i\) here the corresponding auxiliary one-particle space. Let \(H\) be the expectation in \(y\) of the total transverse count about these \(x_i\).

Split \(J\le j\le K/2\) slots from one species and count \(r\) retained and \(h\) spectator excitations. In the sector with \(l\) total excitations, the count effect compressed to symmetric support is a scalar with probability
\(\binom Jr\binom{K-J}h/\binom Kl\) for \(r+h=l\). Indeed the normalized sector embedding has orthogonal placements with equal norms for every transverse vector. The count effects commute with both total counts. Given the two totals the laws multiply, even in the presence of entanglement or an extra singleton. For \(a'=1,2\), using falling factorials,
\[
 \mathbb E\frac{(r)_{a'}}{1+h}
 \le\frac{(J)_{a'}}{K-J+1}
 \frac{\binom{K-a'+1}{l-a'+1}}{\binom Kl}.
\]
Shift \(r\) to \(r-a'\), \(h\) to \(h+1\), and include the missing nonnegative boundary term in Vandermonde's sum. The binomial ratio is one for \(a'=1\), \(l/K\) for \(a'=2\), using zero outside the binomial range. For \textbf{total} retained and spectator counts across both species, now denoted \(r,h\), this gives
\begin{equation}\label{up:lin-C}
 \mathbb E r\le(j/K)H,\quad
 \mathbb E\frac r{1+h}\le Cj/K,\quad
 \mathbb E\frac{r(r-1)}{1+h}\le C(j/K)^2 H.
\end{equation}
For the mixed term, bound the denominator below by \(1+h_A\), then use the conditional mean \(J_B l_B/K\) for \(r_B\). The middle bound is independent of \(H\), a fact needed on a different test vector.

\subsubsection{Replacing a bundle by powers}\label{up:lins3}

For each \(j\le K/2\) use an arbitrary Hermitian \(M_j\) on \(j\) slots per species, extended by zero off the two symmetric spaces. Write \(w_j=\|M_j\|_\infty\), \(\rho\) for this marginal of \(y\), \(N_i\) for its retained transverse count of species \(i\), \(R=N_A+N_B\), \(P_0\) for its vacuum. The term \(T_i\) uses the distinguished singleton of species \(i\) in place of one of those \(j\) slots, compressed back to the bundle space. Test the combination
\[
 R_j=j\sum_i\langle x_i\otimes y,T_i(x_i\otimes y)\rangle
       -(2j-1)\operatorname{Tr}(M_j\rho).
\]
Here \(R_j\) is the value at the maximizing tuple of the lifted test \(j\sum_i T_i-(2j-1)M_j\), where \(M_j\) on the right acts on the bundle alone. On \(S\) each slot selection has the same marginal, so the lifted test preserves the target expectation.

\textbf{Ordinary expectation.} Tracing one slot against the center then reinserting the center and projecting contributes \(I-N_i/j\) on the ket and on the bra. Each of the two operations contributes \(\sqrt{1-r_i/j}\) on sector \(r_i\). All transverse trace outcomes leave a positive remainder of trace at most \(\operatorname{Tr}(N_i\rho)/j\). Consequently the signed matrix paired with \(M_j\) is
\[
 U_j=\rho-R\rho-\rho R+\sum_i N_i\rho N_i/j+Q,\qquad
 Q\ge0,\quad\operatorname{Tr}Q\le\operatorname{Tr}(R\rho).
\]
The last two terms cost at most \(2\operatorname{Tr}(R\rho)\) together. In the first three terms the vacuum-to-one block vanishes exactly. Replacing \(R\) there by its projection onto count one costs at most \(2\|R\mathbf{1}_{R\ge2}\rho\|_1\). Relative to \(P_0\), the vacuum mass defect and the compression outside the vacuum then cost at most \(4\operatorname{Tr}(R\rho)\), by positivity of \(\rho\). The remaining vacuum-to-higher entries and adjoints cost at most \(2\|R\mathbf{1}_{R\ge2}\rho\|_1\). Insert inverse square root and square root of one plus the spectator count on opposite sides under the partial trace of \(yy^*\). Trace-norm Cauchy--Schwarz and \eqref{up:lin-C} give
\[
 \|R\mathbf{1}_{R\ge2}\rho\|_1^2
 \le \mathbb E\frac{r^2\mathbf{1}_{r\ge2}}{1+h}\ \mathbb E(1+h)
 \le C(j/K)^2 H(1+H).
\]
This proves \(|R_j-\operatorname{Tr}(M_jP_0)|\le Cw_j(j/K)(\sqrt H+H)\) without a second moment of the full count.

The cancellation above concerns the first three terms of \(U_j\). The positive remainder \(Q\) can have nonzero vacuum-to-one entries and is paid for by its trace.

\textbf{Doubly transverse vector.} Let \(V\) split the bundle into the acted \((j-1,j)\) slots for \(i=A\) and spectators, with reversed sizes for \(i=B\). Denote the acted vacuum by \(P\), write \(\widetilde y=Vy\), and pair
\[
 U=(P_{x_i}^\perp\otimes I)M_j(x_i\otimes I)
\]
on the acted slots against \(\widetilde\xi=(I\otimes V)\xi\), where \(\xi\) is any unit vector in \(x_i^\perp\otimes y^\perp\). This pairing implements recompression. With a transverse singleton and \(r_i\) further excitations in its species, projection onto the symmetric \(j\)-slot space has norm at most \(\sqrt{(r_i+1)/j}\), by the adjoint split of the sector with \(r_i+1\) excitations. Distinct acted count pairs remain orthogonal under this projection.

On acted \textbf{nonvacuum output}, insert the spectator weights as before, commuting them through \(M_j\). The pairing is bounded by
\[
 w_j\left(\mathbb E_{\widetilde\xi}
 \frac{(r_i+1)\mathbf{1}_{r\ge1}}{j(1+h)}\right)^{1/2}
 \left(\mathbb E_{\widetilde y}(1+h)\right)^{1/2}
 \le C w_j\sqrt{(1+H)/K},
\]
since \((r_i+1)\mathbf{1}_{r\ge1}\le2r\) and \eqref{up:lin-C} applies to \(\widetilde\xi\) independently of its excitation expectation. On vacuum output the symmetric projection costs \(1/\sqrt j\). Nonvacuum input therefore costs at most \(w_j\sqrt{jH/K}/\sqrt j\). The remaining vacuum-to-vacuum map is \(z\otimes P\) for a vector of norm at most \(w_j/\sqrt j\). Subtract \(z\otimes I\), which pairs to zero because \(\xi\perp H_i\otimes y\). Its difference has the same nonvacuum input bound. This gives the Euclidean numerator bound \(Cw_j\sqrt{(1+H)/K}\) in \eqref{up:lin-B}, including \(j=1\) when one acted set is empty.

\subsubsection{Penalties and simultaneous separation}\label{up:lins4}

Set \(e=\sqrt{b/(am)}\asymp\sqrt{Kb}/N\), so \(e\sqrt K\le C\). Write \(W=\sum j w_j\), \(z=\sqrt{H/K}\). By \eqref{up:lin-B}, the sum of errors for both singleton terms over all sizes is at most \(CW e\sqrt{(1+H)/K}\). Penalize failure of full symmetry of each singleton with the whole bundle of its species by \(-L(I-\Pi_i)\). Here \(\Pi_i\) symmetrizes \(K+1\) particles of species \(i\). On a bundle sector with \(l\) transverse slots of this species, the squared norm after this projection is \((K+1-l)/(K+1)\), by averaging the position of the added central particle. Thus the defect \(\delta_i\) is the corresponding expected excitation count divided by \(K+1\). Hence \(\sum\delta_i=H/(K+1)\), and \eqref{up:lin-B} costs at most \(L e\sqrt{\delta_i}\) per penalty. Together with the replacement estimate, the total error after penalties is bounded by
\[
 CW[(1/\sqrt K+e)z+z^2+e/\sqrt K]+CLez-Lz^2/2.
\]
For \(W>0\) take \(L=C_0W/(e\sqrt K)\) with \(C_0\) large. The quadratic coefficient is at most \(-L/4\) and the linear coefficient at most \(C_{C_0}W/\sqrt K\). Completing the square leaves \(O(We/\sqrt K)=O(W\sqrt b/N)\). Omit these penalties if \(W=0\).

Average the lifts and penalties over the four equally weighted choices of one singleton per species. Include arbitrary one-site Hermitian tests, halved on each singleton block. For each species add the term
\(-\ell_i[A_i\otimes A_i+4(I-\operatorname{SWAP})]\)
between its singleton blocks, \(\ell_i\ge0\). For \(s=1-|\langle x_i,x'_i\rangle|^2\), the two expectations \(u,u'\) of \(A_i\) differ by at most \(2\sqrt s\). Hence \(uu'+4s\ge(u^2+u'^2)/2+2s\). In \eqref{up:lin-B} the doubly transverse projective norm is at most \(1+4\sqrt{2bs}\) before the factor \(\ell_i\). The first term has Schmidt rank at most one, and \((I-\operatorname{SWAP})(x_i\otimes x_i')\) has norm \(\sqrt{2s}\) and Schmidt rank at most \(b\). Absorbing the square-root term into \(2s\) leaves error \(C\ell_i(1/a+b/a^2)\). On the original input all symmetry penalties vanish and this last test contributes \(-\ell_i v_i\).

Choose the maximizing tuple \textbf{once}, after building the whole averaged operator. The averaged product expectations are bounded by the supremum of the combined objective on a pair of unit vectors. Separate the input tuple from the compact convex hull of power tuples plus the allowed closed errors. These errors are zero at each first site, trace balls of radius \(Cj\sqrt b/N\) on the joint matrices and rays \([-C(1/N+b/N^2),\infty)\) on the scalar coordinates. Indeed a scalar test needs nonpositive coefficient \(-\ell_i\) for the supremum along such a ray to be finite. The upper bound just proved precludes separation, giving \eqref{up:lin-A} simultaneously. For \(j>K/2\) the matrix estimate follows from the diameter. When \(K<4\) all matrix estimates follow this way. For \(N\ge16\) use the singleton and scalar tests alone on the four singleton blocks. For \(N<16\) the product of the two spectral laws suffices after increasing the constants.

\subsubsection{Length regimes and decoder}\label{up:lins5}

When \(n<C_1D\), apply \eqref{up:lin-A} directly. The ratio of the two nonconstant terms of \eqref{up:lin-L} is \(n/D<C_1\). For \(n>D^{5/2}\) the calibrated quartic estimate \eqref{up:quartic-law} suffices because \(kD^{5/2}/n^2\le1\). Bounded \(D\) in the remaining interval means bounded \(n\), handled by the diameter with exact spectral laws.

Work henceforth with \(D\) large, \(C_1D\le n\le D^{5/2}\). Put \(\delta=D/n\), \(r=10D\), \(\gamma=C_2\delta^2\le1/16\), \(\rho=k\gamma\). The target is \(C\rho/\sqrt D\), and \(\rho\ge C_2 D^{-3}\). Treat \(\rho>\sqrt D\) by the diameter. For other sizes take \(T_0=\lceil C_3(1+\rho)\rceil\), \(C_3\ge16\), and double it up to the largest such \(T_*\) with \(8T_*\le D\). For large \(D\) these sizes exist and \(8T_*>D/2\).

At center \(x\) on \(T\) physical input slots the decoder uses the coefficients
\[
 B_T(v)=(1+v)^T(1+\gamma v)^{-k}=\sum b_jv^j,\qquad J=\lfloor T/10\rfloor.
\]
Differentiation gives \(b_0=1,\ b_1=T-k\gamma\) and
\[
 (j+1)b_{j+1}=[T-k\gamma-(1+\gamma)j]b_j-\gamma(k-T+j-1)b_{j-1}.
\]
For \(1\le j<J\) the bracket exceeds \(0.83T\) and the positive part of the subtracted coefficient is at most \(T/16\), including \(T>k\). Hence \(b_j\) is positive and nondecreasing through \(J\). Convolution gives \(b_j\le\binom Tj\) there. Use the natural isometric inclusion \(\operatorname{Sym}^j(x^\perp)\to\operatorname{Sym}^\ell(x^\perp)\otimes\operatorname{Sym}^{j-\ell}(x^\perp)\), obtained by grouping slots. Split each transverse sector \(j\le J\) isometrically into output count \(\ell\) and environment count \(j-\ell\), with amplitude squared
\[
 \binom k\ell\gamma^\ell b_{j-\ell}/\binom Tj,\qquad 0\le\ell\le\min(k,j).
\]
Take positive square roots for the amplitudes. Convolution gives unit sum and distinct sector pairs are orthogonal. Send higher inputs to the center power with a separate isometric environment. For \(a(z)=(x+z)/\sqrt{1+\|z\|^2}\) with \(z\perp x\), the successful output vector for \(a(z)^{\otimes T}\) is the projection onto total count \(\le J\) of
\[
 (1+t)^{-T/2}(x+\sqrt\gamma z)^{\otimes k}
 \otimes\bigoplus_{s\le J}\sqrt{b_s}\,z^{\otimes s},\qquad t=\|z\|^2 .
\]
Weight counts by \(2^{\ell+s}\). Both the discarded squared norm and the input upper tail are bounded by \(2^{-J}\exp[2(T+k\gamma)t]\), exponentially small in \(T\) on a sufficiently small fixed chart. Normalization and tracing thus approximate the power of \(a(\sqrt\gamma z)\) within \(Ce^{-cT}\). No sign assumption on the omitted coefficients is needed.

\subsubsection{Localization and the two local comparisons}\label{up:lins6}

Use the original \(n\)-site kernels on the two species. Section~\ref{up:reconstruction} gives square positivity of \(L_x\) through root degree \(50r\) per species, Gram Cauchy--Schwarz in integrated trace norm, and reconstruction of \(X_{k,k}\) within \(Ce^{-cD}\) by \(\int L_x(\psi_k\psi_k^*)\,dx\). Here \(\psi_k\) is the product of the two physical vectors truncated separately through order \(r\) as in the sector formula \eqref{up:re-V}. This use requires \((k+r)\delta^2/r\) small, true since \(k\le n\) and \(C_1\) is large. It uses balanced survivor cuts, including odd \(n\), and the \(k+r\) binomial estimate when \(k<r\).

Adjoin a dummy mode \(e_0\) per species. Suppress species indices and put \(t=1-|x^*u|^2,\ b_0=\overline{x^*u}(I-P_x)u\). The filter \(B\) acts by \(1,\sqrt\gamma,0\) on center, transverse and dummy. Use the power series at zero of
\[
 w(y)=\sqrt p\left(\sqrt{1-ty^2}\,x+\frac{y b_0}{\sqrt\gamma\sqrt{1-ty^2}}\right)
        +\sqrt{1-p[1+(\gamma^{-1}-1)ty^2]}\,e_0 .
\]
Take \(\eta>0\) small enough for the decoder estimate whenever the squared transverse amplitude is at most \(2\eta\), with \(16\eta<1/10\). Here and below reset \(p=1-\varepsilon\) with \(\varepsilon<\eta/1000\). For genuine orbitals with \(t\) sufficiently small relative to \(\gamma\varepsilon\), at \(y=1\) this is a unit vector, \(Bw(1)\) equals \(\sqrt p\,u\) up to phase and the noncentral probability including the dummy is \(\varepsilon+pt\). Conditional on no dummy the physical vector is \(a(b_0/[\sqrt\gamma(1-t)])\). The vector needs to have unit norm only at 1. Indeed the squared norm minus one for real \(y\) is \(pt^2y^2(y^2-1)/[\gamma(1-ty^2)]\), so we do not impose a polynomial sphere identity along this path.

Truncate \(w(y)^{\otimes D}\) through \(r\) separately in the two species and evaluate at 1. Call the product \(W_x\), and put \(Z_x=L_x(W_xW_x^*)\), \(m_x=\operatorname{Tr}Z_x\). Each coefficient of order \(j\) has real degree at most \(2j\) per species. Thus \(Z_x\ge0\) and is independent of \(k\). Only after forming this full vector take auxiliary marginals. On \(8T\) sites per species the channel \(\mathcal D_T\) reads dummy flags, selects the first \(T\) physical sites and applies the \hyperref[up:lins5]{sector decoder}, using center powers on shortage. On good product inputs the physical probability is at least \(p\). The shortage probability is exponentially small in \(T\).

Here are the tail and polynomial details. For \(S=t_A+t_B\) set \(h=(1+\gamma^{-1}+k/r)S\). A scalar polynomial invariant under simultaneous rotations of \(u_i,x_i\) has integrated \(L_x\) value equal to its ordinary rotation expectation, since integration against the kernels gives a constant on the input spheres. Under that law \(\|h\|_{10r}\le C(\delta^2+C_2^{-1}+k\delta^2/r)\). Choose \(h_0\ll\varepsilon\) and then \(C_2,C_1\) sufficiently large in that order. On \(|y|^2=h_0/h\) both radicands differ from their constant terms by \(O(h_0)\), and orthogonality bounds each auxiliary site squared norm by \(1+Ch_0\). The physical site squared norm is at most \(1+C|y|^2S\). At \(h=0\) the vectors are constant. Cauchy's estimate bounds each truncated power by
\[
 B_*=(r+1)e^{Ch_0r}\max(1,(h/h_0)^{r/2}).
\]
For \(h\le h_0/4\), the contour radius is at least two, so truncation costs \(Ce^{-cD}\). Each physical vector after removing the dummy component lies in the required neighborhood of its center, and \(\varepsilon+pt\le\eta/100\). On the complement the ordinary expectation of \(B_*^{20}\) is exponentially small by
\[
 (r+1)^{20}e^{20Ch_0r}
 \left[(4\|h\|_{10r}/h_0)^{10r}+(\|h\|_{10r}/h_0)^{10r}\right].
\]
We use these two ranges of \(h\) only in ordinary rotation averages obtained after integrating invariant scalar polynomials. We never restrict \(L_x\) by an indicator.

For the terminal decoded state take \(F\) to be the dilation of \(\mathcal D_{T_*}\) on \(W_x\), including all unused sites. Write \(e=(\psi^*\otimes I)F\), \(G=\psi\otimes e\), first using \(\psi=\psi_k\). The scalar squared norms of \(F,G,\psi,F-G,(\|e\|^2-1)\psi\) are invariant. Indeed \(\|e\|^2\) is the physical test \(\psi\psi^*\) on the channel output and \(\|F-G\|^2=\|F\|^2+(\|\psi\|^2-2)\|e\|^2\). Covariance follows from the sector splits, flags and center insertions. Root degrees are at most \(10r\) per species and all squared norms are bounded by \(CB_*^{20}\). The last two squared norms have exponentially small integrals by the decoder estimate and the tail bound. To see the smallness of both terms pointwise on \(h\le h_0/4\), before truncation the vector \(\psi_k\) is a unit vector of orbitals equal up to phase to the target \(u_i\). The decoder output on the exact \(w(1)\) powers is within \(Ce^{-cD}\) of its projector. Hence the expectation of the complementary projector is at most \(Ce^{-cD}\), and \(\|e\|^2\) differs from one by at most \(Ce^{-cD}\). Truncation changes these polynomial expressions by \(Ce^{-c'D}\) because the untruncated vectors at 1 are unit vectors and the individual norm errors are exponentially small. Apply Gram to \((F-G)F^*+G(F-G)^*\) and then to \(((\|e\|^2-1)\psi)\psi^*\) after tracing the environment. Indeed the first two outer products sum to \(FF^*-GG^*\), and tracing the environment in \(GG^*\) gives \(\|e\|^2\psi\psi^*\). This controls the integral of the trace norm even when a truncated \(\psi\) has norm different from one.

Write \(\xi_{x,k}\) for the normalized terminal decoded state and \(Y_{x,i}=L_x(P_{u_i})\). Repeat the argument on one output slot with \(\psi=u_i\), and again with \(F\) obtained by applying \(B_i/\sqrt p\) to one auxiliary slot of \(W_x\). The latter ideal vector is unit and passes the projector exactly. Thus
\begin{equation}\label{up:lin-D}
 \begin{aligned}
 \left\|\int m_x\xi_{x,k}\,dx-X_{k,k}\right\|_1 &\le Ce^{-cD},\\
 \int\left(\|B_iZ_{x,1,i}B_i^*-pY_{x,i}\|_1+
 \|m_x(\xi_{x,k})_{1,i}-Y_{x,i}\|_1+|m_x-L_x(1)|\right)dx
 &\le Ce^{-cD}.
 \end{aligned}
\end{equation}
The mass estimate follows by trace, with all mass-weighted outputs taken as zero at zero mass. A norm only after the second integral would be insufficient.

\subsubsection{One-sided estimates on the decoder differences}\label{up:lins7}

Put \(P_{s,b}\) for the projection onto total noncentral count at most \(bs\) in \(s\) slots of each species. The integrated high-count probability of \(I-P_{s,\eta/2}\) in \(Z_x\) is \(O(e^{-cD})\) for \(D/2<s\le D\). On good true inputs this is a binomial tail, and the compressed count effect is invariant so the same tail estimate applies. Likewise for \(A_i=B_i^*B_i-pI\), \(\int\operatorname{Tr}(Z_{x,2,i}A_i^{\otimes2})dx=O(e^{-cD})\) since the ideal single-site expectation is zero.

Preserve these integrals and \eqref{up:lin-D}, including each norm and the matrix targets, by one finite positive quadrature before normalization. Include \(m_x,L_x(1),Y_{x,A},Y_{x,B}\) in the quadrature. There are finitely many \(k,s\) and continuous unnormalized functions in fixed ambient spaces (use local orthonormal frames for \(x_i^\perp\), since the sector maps are independent of the frame), so the integral lies in the compact convex hull. Normalize the \(m_x\) weights by their total \(1+O(e^{-cD})\) and write \(\mathbb E_x\) for this average. Apply \eqref{up:lin-A} to each \(\sigma_x=Z_x/m_x\) at positive mass with \(N=D\), \(b\le D+1\), obtaining a joint law \(\nu_x\) and mixture \(\tau_x\). For auxiliary labels \((\phi_A,\phi_B)\) and \(q_i=\|B_i\phi_i\|^2\) it gives
\begin{equation}\label{up:lin-E}
 \|(\sigma_x-\tau_x)_{s,s}\|_1\le Cs/\sqrt D,\quad
 (\tau_x)_{1,i}=(\sigma_x)_{1,i},\quad
 \mathbb E_x\mathbb E_{\nu_x}(q_i-p)^2\le C/D.
\end{equation}
For the last estimate, apply the scalar bound of \eqref{up:lin-A} to the contraction \(A_i=B_i^*B_i-pI\), then average the two-site term before using its exponential bound. Since \(p>1-\eta/1000\), the combined mass of pairs with either \(q_i<1-\eta/200\) is \(O(1/D)\). All other pairs have noncentral probabilities \(\le(1-q_i)/(1-\gamma)\le\eta/100\) and exponentially small high-count projections at \(s>D/2\).

\textbf{Exact low-sector relation.} On \(2T\) physical slots use the dyad of unnormalized powers of \(x+z,x+z'\). Up to ket and bra orders \(J=\lfloor T/10\rfloor\) separately, the decoder produces the dyad of powers of \(x+\sqrt\gamma z,x+\sqrt\gamma z'\) of length \(k\), times \(B_{2T}(\langle z',z\rangle)\). Decoding after tracing \(T\) slots gives the identical series since \((1+v)^T B_T(v)=B_{2T}(v)\). Extracting the independent ket and bra coefficients spans every low-sector matrix unit. With flags, first read all \(16T\) flags in each species, forgetting unused outcomes. This preserves the smaller protocol since those sites are traced out. On \(P_{16T,\eta}\) the total noncentral count is \(\le J\). On each flag pattern both selections succeed and the first \(T\) physical sites are a subset of the first \(2T\). The remaining physical sites are symmetric and still have at most \(J\) excitations. Hence, after lifting the smaller channel by ignoring extra sites,
\begin{equation}\label{up:lin-F}
 P_{16T,\eta}(\mathcal D_{2T}^*A-\mathcal D_T^*A)P_{16T,\eta}=0.
\end{equation}
This says nothing about either off-diagonal corner of the difference.

\textbf{Lifting one high side.} For a contraction \(V_s=(I-P_{s,\eta})V_s\), lift it by the symmetric split \(J_s\) to \(J_s^*(V_s\otimes I)J_s\) at twice the size. Iterate at \(s_l=2^ls\), thresholds \(b_l=\eta(1+2^{-l/4})/2\). At each step split off the low output side at \(b_{l+1}\). Its operator norm is at most
\[
 \|( (I-P_{s_l,b_l})\otimes I)J_{s_l}P_{2s_l,b_{l+1}}\|
 \le C\exp(-c s\,2^{l/2}).
\]
Its square is bounded by the maximum conditional probability of an excess \(s_l(b_l-b_{l+1})\) above the mean of the sum of two hypergeometric counts. This follows by the \hyperref[up:lins2]{spectator count calculation}. For the tail, the sample exponential moment is at most the corresponding binomial one by pairwise averaging the nonnegative weights in the elementary symmetric mean. For binary mean \(p'\) the centered binomial log moment is at most \(s_l t^2/8\) since its second derivative is at most \(s_l/4\). Exponential Markov and a union bound give the stated exponent after taking the square root.

Charge each low part to \eqref{up:lin-E} at \(2s_l\). More precisely, write \(W=J_{s_l}^*(V_{s_l}\otimes I)J_{s_l}\) and \(P=P_{2s_l,b_{l+1}}\). The part \(PW\) has norm bounded by the preceding estimate since \(V_{s_l}\) has high output. Its pairing with the difference of the two marginals costs at most \(C(2s_l)e^{-cs2^{l/2}}/\sqrt D\). Use \(V_{2s_l}=(I-P)W\) for the next step. This is still contractive. The sum costs \(Cse^{-c's}/\sqrt D\). At the final size in \((D/2,D]\) use Cauchy--Schwarz against the actual high tail, and against each good rounded power. Charge the exceptional powers by their convex mass \(O(1/D)\). The same proof applies to an input-high test by adjoint. Every contraction with zero low-low block is a sum of two such contractions. If all adjoint tests \(\mathcal D_T^*A\) have norm at most \(L\), telescope from \(T_0\) using \eqref{up:lin-E} first, then \eqref{up:lin-F} with this one-sided bound. Uniformly for center-dependent tests,
\begin{equation}\label{up:lin-G}
 \mathbb E_x\left|\operatorname{Tr}A\,\mathcal D_{T_*}
 ((\sigma_x-\tau_x)_{8T_*,8T_*})\right|
 \le C L\left(\frac{1+\rho}{\sqrt D}+\frac{\log(2D)}{D}\right).
\end{equation}

\subsubsection{Small amplitudes and restoration of the linear terms}\label{up:lins8}

Take any Hermitian contraction \(H\) on the two symmetric output spaces. The decoded states and the power mixtures are supported there, so compressing the test to these spaces incurs no loss. For \(\rho\ge1\) take \(A=H\), \(L=1\). For \(\rho<1\) let \(\Omega\) be the joint center power and \(g_i\) the normalized-sector coordinates of the species \(i\) single-excitation part of \(H\Omega\). Set
\[
 A=H-\langle\Omega,H\Omega\rangle I
 -\sum_i k^{-1/2}\sum_{a=1}^k
   (|g_i\rangle\langle x_i|+|x_i\rangle\langle g_i|)_a .
\]
This time the whole observable has zero vacuum-to-one and vacuum-to-vacuum blocks. The raising part has norm at most \(\sqrt{(j+1)(k-j)/k}\) on the species sector \(j\). On the nonvacuum subspace Cauchy--Schwarz on adjacent sectors therefore bounds the absolute quadratic form by \(CN\), with \(N\) now the total output transverse count. The remaining cross term uses only \(H\) connecting vacuum to count at least two. For every state \(\xi\),
\begin{equation}\label{up:lin-H}
 |\operatorname{Tr}A\xi|\le C\operatorname{Tr}(N\xi)
       +C\sqrt{\operatorname{Tr}(N(N-1)\xi)}.
\end{equation}
The full norm is at most \(C(1+\sqrt k)\).

For successful sector \(j\le T/10\) the decoder output distribution is bounded termwise by \((\rho/9)^\ell/\ell!\), using \(b_{j-\ell}\le\binom T{j-\ell}\) and \(\binom T{j-\ell}/\binom Tj\le9^{-\ell}\). Thus the first two factorial moments are \(O(\rho)\), \(O(\rho^2)\). These are operator bounds since total count is conserved within each successful split and the failure environment is orthogonal with zero moments. Dummy flags preserve these bounds. The cross moment of species counts is bounded by the product of the two adjoint norms, even on entangled inputs. By \eqref{up:lin-H} we can take \(L=C\rho\) in \eqref{up:lin-G}, giving \(C\rho/\sqrt D\) in both regimes.

Write \(\bar q_i=\mathbb E_{\nu_x}q_i\). From \eqref{up:lin-D} and the one-site equalities in \eqref{up:lin-E}, \(\mathbb E_x|\bar q_i-p|\le Ce^{-cD}\). Use center powers if either \(\bar q_i<p/2\), of exponentially small mass. At every other center tilt the pair label distribution separately by \(q_i/\bar q_i\) for each species. Couple each tilted draw maximally to the same original draw, independently conditional on that draw, and use the physical orbital \(B_i\phi_i/\sqrt{q_i}\) from draw \(i\). Zero \(q_i\) carries no tilted mass. The resulting single-site matrix is \(B_i(\sigma_x)_{1,i}B_i^*/\bar q_i\). By inserting \(pY_{x,i}\) in \eqref{up:lin-D} and bounding \(1/\bar q_i\le2/p\), its integrated norm difference from \((\xi_{x,k})_{1,i}\) is exponentially small. This restores the center-dependent subtractions for \(H\) at cost \(O(\sqrt k e^{-cD})\).

The chance of either label changing is \(O(D^{-1/2})\) by \eqref{up:lin-E}. For unchanged good pairs, the decoder estimate applies after dummy removal since the noncentral probability is at most \(\eta/100\). The terminal discrepancy is exponentially small even multiplied by the full norm of \(A\). On changed or originally bad pairs the old decoder test costs at most \(L\) per pair. For the new powers and \(\rho<1\), the factorial second moment is at most the squared mean. Their cost in \eqref{up:lin-H} is at most \(C\rho(1/q_A+1/q_B)\) since each transverse probability is at most \(\gamma/q_i\). The good denominators cost a constant times the event probability. For a bad new denominator, integrating \(1/q_i\) against the tilted law costs at most \(2/p\) times the original bad probability, hence \(O(1/D)\) after averaging. For \(\rho\ge1\) use \(\|H\|_\infty\le1\) directly. These contributions fit \(C\rho/\sqrt D\).

Finally an individual approximate barycenter \(\sigma\) at trace error \(\epsilon\) from \(\omega\) can be corrected exactly. Pad the ensemble column matrix with zero columns and write it as \(\sqrt\sigma U\) with \(UU^*=I\). Take \(\sqrt\omega U\) as the new columns. Their total squared displacement is at most \(\epsilon\). Indeed for \(A_0=\sqrt\sigma,B_0=\sqrt\omega,F=A_0-B_0\),
\[
 \|\sigma-\omega\|_1\ge\operatorname{Tr}[(\operatorname{sgn} F)(\sigma-\omega)]
 =\operatorname{Tr}|F|(A_0+B_0)\ge\operatorname{Tr}F^2
\]
by evaluating in the eigenbasis of \(F\). The weights differ in total variation by at most \(\sqrt\epsilon\) by Cauchy--Schwarz. On common label masses the mean squared orbital displacement is at most \(\epsilon\) by expansion of the column differences. Power projectors differ by at most \(2\sqrt k\) times orbital displacement. Coupling unmatched mass arbitrarily therefore costs \(O(\sqrt{k\epsilon})\). Apply the two couplings successively conditional on the corresponding species alone. This preserves the other marginal. The kernel identity gives \(\int Y_{x,A}\,dx=X_{1,0}\) and \(\int Y_{x,B}\,dx=X_{0,1}\). Hence \eqref{up:lin-D} and the preceding comparison of the tilted means give \(\epsilon\le Ce^{-cD}\). All corrections are negligible since \(n\le D^{5/2}\) and \(\rho/\sqrt D\ge C_2 D^{-7/2}\).

The quadrature and the laws on its centers were chosen simultaneously over all eligible \(k\). The auxiliary samples and the changes of label are independent of \(k\), as are the final changes of the one-site means. For the remaining \(k\), the bound follows from the trace diameter. This proves \eqref{up:lin-L}.

\Needspace{.62\textheight}
\section{Gaussian comparison and calibrated transfer}\label{up:middle}
We prove the remaining upper bound of Theorems~\ref{main:full} and~\ref{main:retained}. First we compare real moment tensors with those of a bounded law. Then we give a conditional coupling that preserves the individual one-particle matrices at the required accuracy. We finish by applying these statements to a localized displacement and removing the remaining calibration error exactly.

\subsection{Gaussian interpolation for sphere moments}\label{up:interpolation}
Here \(D\) denotes a polynomial degree. We revert to the physical notation in Section~\ref{up:calibrated}. For a tensor \(A\), choose any subset of its slots as row indices and put the rest on the column side. We call this choice a \emph{shape} and write \(\|A\|_1\) for the trace norm of the resulting matrix. If one side is empty this is the Euclidean norm. The Frobenius norm \(\|A\|_{\rm F}\) is independent of the shape. At order four we will need both \(ij\mid k\ell\) and \(i\mid jk\ell\).

\begin{theorem}[Gaussian comparison for sphere moments]\label{th:gaussian}
Fix \(\delta>0\) and positive integers \(m,D\) with \(D\ge\max(2,\delta m)\). Let \(L\) be a real linear functional on polynomials of degree at most \(2D\) in \(x\in\mathbb R^m\) satisfying
\[
 L1=1,\qquad L[p^2]\ge0\quad(\deg p\le D),\qquad
 L[(\|x\|^2-1)q]=0\quad(\deg q\le 2D-2).
\]
Put \(X_j=L[x^{\otimes j}]\). There is a single random vector \(Z\in\mathbb R^m\) such that, in every shape,
\begin{equation}\label{up:interp-1}
 \begin{aligned}
 \|Z\|&\le\sqrt2,\qquad \mathbb E Z^{\otimes j}=X_j &&(0\le j\le2),\\
 \|\mathbb E Z^{\otimes j}-X_j\|_1&\le C_\delta^j/\sqrt m
                  &&(3\le j\le2D).
 \end{aligned}
\end{equation}
More precisely, set \(r=\lfloor m\min(\delta,1)/8\rfloor\). One can draw a random functional \(L_\omega\) on polynomials through degree \(2(D-r)\), satisfying the displayed normalization, square positivity and sphere relation with \(D-r\) in place of \(D\), such that
\[
 \mathbb E_\omega L_\omega(p)=L(p)\qquad(\deg p\le2(D-r)).
\]
Write
\[
 \mu=L_\omega[x],\qquad S=L_\omega[xx^\top]-\mu\mu^\top .
\]
Then \(S\succeq0\), \(\operatorname{tr} S=1-\|\mu\|^2\) and \(\mathbb E_\omega\|S\|_{\rm F}^2\le C_\delta/m\). Conditional on \(\omega\), take
\[
 Z=\mu+\sum_i\sqrt{\lambda_i}\,\varepsilon_i e_i,
 \qquad Y=\mu+S^{1/2}g,
\]
where \(S e_i=\lambda_i e_i\) in an orthonormal eigenbasis, the \(\varepsilon_i\) are independent uniform signs and \(g\) is a standard Gaussian vector. The Gaussian mixture \(Y\) also matches \(X_1,X_2\) exactly. For sufficiently large \(m\) depending only on \(\delta\), in every shape,
\[
 \|\mathbb E Y^{\otimes j}-X_j\|_1\le (C_\delta\sqrt j)^j/\sqrt m
 \qquad(3\le j\le r/2).
\]
The constants depend only on \(\delta\).
\end{theorem}

\paragraph{Proof of \cref{th:gaussian}.}

Doherty and Wehner~\cite[Theorem~6.4]{DW} study approximation in trace norm for real maximally symmetric moment matrices. For sphere pseudo-distributions, Barak, Kothari and Steurer~\cite[Theorem~5.1]{BKS} find a polynomial reweighting with small covariance in Frobenius norm relative to the squared mean length. Here we need a distribution of reweightings that recovers all the indicated moments on average. We construct it using a polynomial observation \(b\). The crucial estimate for its posterior covariance is \(E\|S\|_{\rm F}^2\le C/m\).

A Gaussian with mean \(\mu\) and covariance \(S\) has the right first two moments. We compare its higher moments with \(X_j\) along a path of generating functions. The first integration by parts leaves a third centered moment. The second puts a covariance on one side of the matrix, where its cost is \(\|S\|_{\rm F}\). This is the source of the gain \(1/\sqrt m\). Finally we replace the Gaussian coordinates by signs to obtain the exponential constant in \eqref{up:interp-1}.

\paragraph{Two norm facts.}

If \(U,V\) are polynomial vectors of degree at most \(D\), their entries have a joint positive Gram matrix under \(L\). Factor its cross block as \(L[UV^\top]=AB^\top\). The Hilbert--Schmidt inequality gives
\[
 \|L[UV^\top]\|_1\le\|A\|_{\rm F}\|B\|_{\rm F}
      =\sqrt{L\|U\|^2\,L\|V\|^2}.
\]
Thus \(\|X_j\|_1\le1\) whenever each side fits degree \(D\). Also, for tensors on disjoint slots, row and column permutations turn their product into a Kronecker product. Its singular values are pairwise products, so the trace norms multiply. This applies pointwise even to functions of the same observation.

\subsubsection{A positive polynomial observation}\label{up:interps2}

For motivation, if \(x\) were a random unit vector and \(b=tx+\sqrt t\,g\) with independent standard Gaussian noise \(g\), then the density of \(b\) given \(x\), relative to \(G_t=N(0,tI_m)\), would be \(\exp(b\cdot x-t/2)\). The exponential in \(x\) lies outside the domain of \(L\). We replace it by a polynomial whose positivity follows from our assumptions.

Assume \(m\) sufficiently large depending on \(\delta\). Letters \(c,C\) denote positive constants depending only on \(\delta\), possibly different at each occurrence.
Set
\[
 \rho=\min(\delta/8,1/8),\quad r=\lfloor\rho m\rfloor,\quad
 t\in[\gamma m,2\gamma m],\quad v=1/t,\quad b\in\mathbb R^m,\quad y=b/t .
\]
Here \(\gamma>0\) is sufficiently small depending on \(\rho\). Write \(G_t\) for the centered Gaussian measure of covariance \(tI\) in the \(b\) variable. Define
\[
 K(u)=1+\left(\sum_{q=0}^r\frac{(u/2)^q}{q!}\right)^2
      =\sum_{q=0}^{2r} c_q u^q,\quad
 f_j(b)=L[x^{\otimes j}K(b\cdot x)],\quad f=f_0,\quad
 A(t)=\int f\,dG_t .
\]
We use \(f_j\) only for \(j\le2(D-r)\). Since \(K\) is one plus a square, \(f\ge1\). Multiplying \(p^2\) by \(K\) gives a sum of squares with root degrees at most \(\deg p+r\). Consequently
\[
 L_b(p)=\frac{L[p(x)K(b\cdot x)]}{f(b)}
\]
is normalized, satisfies the sphere relation and is positive on squares through root degree \(D-r\). We call \(L_b\) the posterior functional. More generally, if \(L(aq)=0\) whenever \(\deg q\le 2D-\deg a\), then \(L_b(aq)=0\) whenever \(\deg q\le2(D-r)-\deg a\), since multiplication by \(K\) adds at most \(2r\) degrees.

\paragraph{A genuine probability on the observation space.}

Let \(E_t\) denote integration against the density \(p_t\) defined by
\[
 p_t(b)\,db=\frac{f(b)}{A(t)}\,dG_t(b).
\]
To see why this works, integrate the kernel at a fixed formal \(x\). Odd powers vanish. The even Gaussian moments give
\[
 \int K(b\cdot x)\,dG_t(b)
 =\sum_{h=0}^r(2h)!\,c_{2h}\frac{(t/2)^h}{h!}\|x\|^{2h}.
\]
On the unit sphere this equals \(A(t)\). Since the sum is finite, integration commutes with \(L\). The factor \(f\) cancels the posterior denominator, giving exactly
\[
 E_t L_b(p)=A(t)^{-1} L\!\left[p\int K(b\cdot x)\,dG_t(b)\right]=L(p)
                  \qquad(\deg p\le2(D-r)).
\]
Write \(M_j=f_j/f\), \(\mu=M_1\), \(S=M_2-\mu\mu^\top\), and \(T=L_b[(x-\mu)^{\otimes3}]\). These objects depend on \(b\). We have \(S\succeq0\) by testing a centered linear square and \(\mathrm{tr}S=1-\|\mu\|^2\). The Gram bound above gives \(\|M_j\|_1\le1\) for \(j\le D-r\), hence \(\|T\|_1\le8\) in every shape by expanding the translation.

The order of these operations matters. Positivity is a pointwise fact about \(L_b\), proved before integrating. The identity \(E_t L_b=L\) is a statement about averages. In particular the averaged covariance satisfies \(E_t S=X_2-E_t[\mu\mu^\top]\), which need not equal \(X_2-X_1X_1^\top\).

\paragraph{Differentiation of the kernel.}

Multiplying the two finite sums gives \(c_0=2\) and
\[
 q!c_q=2^{-q}\!\!\sum_{\substack{0\le i\le r\\0\le q-i\le r}}\binom qi
      \quad(q\ge1).
\]
Thus \(q!c_q=1\) for \(1\le q\le r\), and \(0\le q!c_q\le1\) thereafter, setting missing coefficients to zero. This single estimate controls the normalization, the derivatives and the initial endpoint of our interpolation.

In the next two displays all derivatives are in \(b\), with the differentiation index as a new tensor slot. For \(j=0,1,2\),
\begin{equation}\label{up:interp-2}
 \|\nabla f_j-f_{j+1}\|_1+\|\Delta f_j-f_j\|_1
 \le H(b),\qquad H(b)=C(1+2^{-r}e^{2\|b\|}) .
\end{equation}
In fact these errors involve \(K'-K\) and \(K''-K\), using \(\|x\|^2=1\) in the Laplacian. Discrepancies in positive degrees start at \(r-1\), with coefficients bounded by \(2/q!\). For any used shape,
\(\|L[x^{\otimes h}(b\cdot x)^q]\|_1\le\|b\|^q\).
To see this, split the \(q\) factors as evenly as possible across the Gram pairing. Multiplication by \(b\cdot x\) costs at most \(\|b\|\) in Gram norm because \(\|b\|^2\|x\|^2-(b\cdot x)^2\) is a sum of squares. Each root has degree at most \(r+3\). Summing the tail proves \eqref{up:interp-2}.
Here the tail is bounded using \(\sum_{q\ge r-1}u^q/q!\le 2^{1-r}e^{2u}\) for \(u\ge0\). The root budget holds since \(r+3\le D\).

Differentiating \(\log p_t\), \(f_1/f\) and \(f_2/f-\mu\mu^\top\) gives
\begin{equation}\label{up:interp-3}
 \nabla\log p_t=\mu-y+E_0,\qquad
 \nabla\mu=S+E_1,\qquad \nabla S=T+E_2,\qquad
 \|E_i\|_1\le C H(b)/f(b).
\end{equation}
Our convention is \((\nabla S)_{i\ell k}=\partial S_{i\ell}/\partial b_k\). For the last identity, differentiate \(M_2-\mu\mu^\top\). The leading terms are \(M_3\) minus the three placements of \(M_2\otimes\mu\) plus \(2\mu^{\otimes3}\). All remaining terms contain just one error from \eqref{up:interp-2} divided by \(f\), multiplied by bounded moments. Products on disjoint slots multiply the trace norms in the respective induced shapes.

\paragraph{The errors after averaging.}

For \(R=1+\|y\|\) we use
\begin{equation}\label{up:interp-4}
 A=e^{t/2}(1+O(e^{-cm})),\qquad
 E_t R^q\le C^q,\qquad
 E_t[R^q H/f]\le C^{q+1}e^{-cm}\qquad(0\le q\le 2m).
\end{equation}
The scalar normalizer is \(\sum_{h\ge0}(2h)!c_{2h}(t/2)^h/h!\). Compared to \(e^{t/2}\), the relative difference is bounded by \(e^{-t/2}\) plus the upper tail above \(r/2\) of a Poisson variable of mean \(t/2\). For instance \(\Pr(N>r/4)\le 2^{-r/4} e^{t/2}\), exponentially small for our choice of \(\gamma\).

For the second bound, radial integration makes \(\int R^q K(b\cdot x)dG_t\) a polynomial in \(\|x\|^2\), so use \(x=e_1\). Odd powers integrate to zero, and the even terms are bounded in integral by replacing \(K\) with \(1+\exp(b_1)\). Completing the square shifts \(b\) by \(te_1\). For a standard Gaussian \(g\) in \(m\) coordinates, \(\mathbb E\|g\|^{2h}=\prod_{a=0}^{h-1}(m+2a)\). Thus \(1+\|g\|/\sqrt t\) has \(L^q\) norm bounded by a constant for \(1\le q\le4m\), which suffices for the stated integer moments.

For the last bound in \eqref{up:interp-4}, \(f\) cancels. Apply Cauchy--Schwarz under \(G_t\). For any sufficiently small fixed \(\eta>0\),
\[
 \int e^{4\|b\|}dG_t\le e^{4t/\eta}(1-2\eta)^{-m/2}
\]
by \(4\sqrt t\|g\|\le 4t/\eta+\eta\|g\|^2\). Choose \(\eta\) first so that \(-\log(1-2\eta)/4<\rho\log(2)/4\), then \(\gamma\) so small that \(4\gamma/\eta<\rho\log(2)/4\), also ensuring the Poisson estimate. This proves \eqref{up:interp-4}, including the constant term of \(H\) since \(A\) grows exponentially.

\paragraph{The initial endpoint.}

We first recover \(X_j\) up to an exponentially small error from the observed \(y=b/t\). The formal factor \(\exp(-v z\cdot z/2)\) removes the Gaussian noise in its generating function. For a real vector \(z\), completing the square gives
\[
 e^{z\cdot b/t-\|z\|^2/(2t)}\,dG_t(b)=dG_t(b-z).
\]
Consequently \(E_t\exp(z\cdot y-v z\cdot z/2)\) equals
\(A^{-1} L[\int K((b+z)\cdot x)\,dG_t(b)]\).
Take the raw order \(j\) derivative at zero, with no division by \(j!\). The \(j\) factors of \(x\) come from the shift and the remaining \(2h\) factors pair under \(G_t\). For \(0\le j\le r/2\) the result is
\begin{equation}\label{up:interp-5}
 X_j\,A^{-1}\sum_{h\ge0}(j+2h)!\,c_{j+2h}\frac{(t/2)^h}{h!} .
\end{equation}
The scalar multiplier is \(1+O(e^{-cm})\). Indeed, with \(N\) Poisson of mean \(t/2\), the numerator sum divided by \(e^{t/2}\) equals \(\mathbb E[(j+2N)!\,c_{j+2N}]\). On \(N\le r/4\) this coefficient is one except at \(j=N=0\). The total error is bounded by \(\Pr(N>r/4)+e^{-t/2}\), exactly as for \(A\). All calculations inside \(L\) involved only the polynomial kernel.

\subsubsection{Averaged covariance}\label{up:interps3}

For genuine probability laws the relevant precedent is Eldan's stochastic localization~\cite{Eldan}. In the Gaussian channel formulation of El Alaoui and Montanari~\cite[Theorem~1, Eq.~(1.6) and Sec.~2.3]{EM}, take the noise covariance \(Q=(\gamma m)^{-1}I\) and take traces. For a law on the sphere the resulting mean squared Frobenius norm of the posterior covariance is at most \(1/(\gamma m)\). Indeed their uniform parameter \(\tau\in[1,2]\) corresponds, after rescaling the observation, to \(t=\gamma m\tau\). We prove the analogue for our polynomial kernel, tracking its differentiation errors.

Let \(g=f_1,\ B(t)=\int\|g\|^2/f\,dG_t\), so \(B/A=E_t\|\mu\|^2\in[0,1]\). The functions \(f,g,\mu\) depend on \(b\) alone. The Gaussian density obeys \(\partial_t G_t=\Delta_b G_t/2\), as one sees by differentiating its explicit formula. Twice integrating by parts in \(b\) gives
\[
 A'=\tfrac12\int \Delta f\,dG_t,\qquad
 B'=\tfrac12\int [2\mu\cdot\Delta f_1-\|\mu\|^2\Delta f+
                             2 f\|\nabla\mu\|_{\rm F}^2]dG_t.
\]
For the second identity, use \(g=f\mu\) and expand
\[
 2\mu\cdot\Delta g
 =2\|\mu\|^2\Delta f+
   4\sum_i(\partial_i f)\,\mu\cdot\partial_i\mu+2f\mu\cdot\Delta\mu .
\]
Subtract \(\|\mu\|^2\Delta f\) and add \(2f\|\nabla\mu\|_{\rm F}^2\) to obtain \(\Delta(f\|\mu\|^2)\). The derivatives have polynomial growth for fixed \(m\), since \(f\ge1\). Equations \eqref{up:interp-2} and \eqref{up:interp-4} allow us to replace \(\Delta f,\Delta g\) by \(f,g\) with integrated error \(O(Ae^{-cm})\). Hence \(2A'=A+O(Ae^{-cm})\) and the first two terms of \(2B'\) sum to \(B+O(Ae^{-cm})\). By the quotient rule,
\[
 (B/A)'=E_t\|\nabla\mu\|_{\rm F}^2+O(e^{-cm})
       \ \ge\ E_t\operatorname{tr}S^2-O(e^{-cm}).
\]
The inequality uses \(\|S\|_{\rm F}\le1\) and \(\|S+E_1\|_{\rm F}^2\ge\|S\|_{\rm F}^2-2\|E_1\|_{\rm F}\). It only needs a first absolute moment of the derivative error. In the rest of the proof \(E\) averages \(E_t\) over \(t\) uniform on \([\gamma m,2\gamma m]\). Since \(0\le B/A\le1\),
\begin{equation}\label{up:interp-6}
 E\|S\|_{\rm F}^2\le C/m .
\end{equation}
This estimate averages over the pair \((t,b)\), which we call a node. We choose \(t\) first, then \(b\) according to \(p_t\). All subsequent comparisons use this same probability law.

\subsubsection{Two integrations by parts}\label{up:interps4}

At a node, we want to replace the generating function from \eqref{up:interp-5} by that of a Gaussian with mean \(\mu\) and covariance \(S\). Interpolate for \(0\le s\le1\) by setting
\[
 a_s=(1-s)y+s\mu,\qquad Q_s=s^2S-(1-s)^2vI,\qquad
 F_s(z)=\exp(z\cdot a_s+z^\top Q_s z/2).
\]
The endpoint \(s=0\) is the function in \eqref{up:interp-5}. At \(s=1\) we have the conditional Gaussian. Intermediate \(Q_s\) may have negative eigenvalues. We use only the formal coefficients
\(P_h=\nabla_z^h F_s(0)\). For example \(P_0=1,\ P_1=a_s,\ P_2=a_s a_s^\top+Q_s\). In general, expand the exponential and partition the \(h\) slots into singletons carrying \(a_s\) and pairs carrying \(Q_s\).

\paragraph{Cancellation of the quadratic terms.}

Take a smooth weight \(0\le w(b)\le1\) with polynomially bounded derivative. We first use \(w=1\). Write \(D_z=z\cdot\nabla_b\) and \(A_s(z)=sS[z,z]+(1-s)v\|z\|^2\), where brackets mean contraction in the displayed slots. Direct differentiation and \eqref{up:interp-3} give
\[
 \begin{aligned}
 \partial_s F_s&=F_s\{(\mu-y)\cdot z+A_s(z)\},\\
 D_z F_s&=F_s\{A_s(z)+sE_1[z,z]+\tfrac{s^2}{2}(T+E_2)[z,z,z]\}.
 \end{aligned}
\]
At fixed \(t\), substitute \(\mu-y=\nabla_b\log p_t-E_0\). Integration by parts gives
\(E_t[wF_s D_z\log p_t]=-E_t[F_sD_z w+wD_z F_s]\).
The term \(+wF_s A_s\) in the \(s\)-derivative cancels \(-wF_s A_s\) from this integration. This explains the two squares in \(Q_s\). Indeed \(\tfrac12\partial_s Q_s=sS+(1-s)vI\), the leading part of \(\nabla_b a_s\). Averaging over \(t\) yields
\begin{equation}\label{up:interp-7}
 \frac{d}{ds}E[w F_s(z)]
 =-E\left[F_s(z)\left(
 z\cdot\nabla_b w+
 w\left[E_0\cdot z+sE_1[z,z]+\tfrac{s^2}{2}(T+E_2)[z,z,z]\right]
 \right)\right].
\end{equation}
We integrate coefficient by coefficient. Each coefficient and its first derivatives grow at most polynomially in \(b\). The Gaussian factor in \(p_t\) makes the boundary terms vanish. No positivity is needed along the interpolating path.

\paragraph{Moving a derivative onto the other factors.}

Fix \(j\ge3\), a matrix shape and one placement of the three slots of \(T\) in the order \(j\) derivative of \eqref{up:interp-7}. Two slots must be on the same side of the matrix. Call them \(i,\ell\), and denote the remaining one by \(k\). The other slots carry \(P=P_{j-3}\). These indices are free, with no summation.

To see the placements, label the \(j\) derivatives by \(1,\ldots,j\). In the derivative at zero of \(F_s(z)T[z,z,z]\), choose one ordered triple of distinct labels for the three linear factors in the contraction. Every other derivative acts on \(F_s\). This yields \(j(j-1)(j-2)\) terms. The same rule applies to \(E_2[z,z,z]\), with the third label specifying the derivative slot of \(E_2\).

The centered moment \(T\) is symmetric. Keep the error from \eqref{up:interp-7} in its original order, and rewrite the reordered \(T_{i\ell k}\) as \(\partial_k S_{i\ell}-(E_2)_{i\ell k}\), with \(\partial_k=\partial/\partial b_k\). Integrate by parts once more, now differentiating \(wP p_t\). This gives
\begin{equation}\label{up:interp-8}
 \begin{aligned}
 E[w T_{i\ell k}P]={}&-E[w (E_2)_{i\ell k}P]\\
 &-E\left[S_{i\ell}\left\{
    (\partial_k w)P+w\partial_k P+
    w(\mu-y+E_0)_k P\right\}\right].                              
 \end{aligned}
\end{equation}
Bound the two occurrences of \(E_2\) separately by \eqref{up:interp-3}. Their derivative slots may differ.

\paragraph{Why the choice of derivative slot matters.}

\textbf{A two-coordinate example.} Consider equal point masses at \(e_1,e_2\) and take \(r=1,\ b=(0,2)\) to test the identity at finite degree. The kernel values are 2 and 5, with derivatives 1 and 2. Thus \(p=K(b_1)/(K(b_1)+K(b_2))=2/7\) and \(S_{11}=-S_{12}=p(1-p)\). Differentiating gives
\[
 \partial_2 S_{11}=-12/343,\qquad \partial_1 S_{12}=-15/343 .
\]
Therefore \(E_2\) need not be symmetric in its derivative slot, even though \(T\) is symmetric. This is why \eqref{up:interp-8} uses the error in the chosen order.

\textbf{The balanced fourth moment.} Consider the shape \(i\ell\mid kq\) and a term \(T_{i\ell k}(a_s)_q\). Here \(P=a_s\), so the term in \eqref{up:interp-8} differentiating \(P\) gives
\[
 -E\!\left[w S_{i\ell}
    \left((1-s)v\,\delta_{qk}+sS_{qk}+s(E_1)_{qk}\right)\right].
\]
In each term the factor \(S_{i\ell}\) now occupies two row slots. For any remaining tensor \(B_{kq}\) the resulting matrix has rank at most one, so
\[
 \left\|\big(S_{i\ell}B_{kq}\big)_{i\ell\mid kq}\right\|_1
      =\|S\|_{\rm F}\|B\|_{\rm F}.
\]
Putting one index of \(S\) on each side could instead cost \(\|S\|_1=\mathrm{tr}S\). For general orders the same argument uses the norm multiplication rule. It applies before averaging over the shared node.

\paragraph{Differentiating the remaining slots.}

In the partition formula for \(P_h\), mark the singleton or pair on which \(\partial_k\) acts. The sum over all remaining partitions is the lower tensor on the complementary slots. Hence
\begin{equation}\label{up:interp-9}
 \partial_k P_h=
 \sum_{\text{one slot }i}(\partial_k a_s)_i\,P_{h-1}
 +\sum_{\text{unordered pairs }i,l}(\partial_k Q_s)_{il}\,P_{h-2}.
\end{equation}
Terms that have too few slots are absent. Here \(\nabla_b a_s=(1-s)vI+s(S+E_1)\) and \(\nabla_b Q_s=s^2(T+E_2)\). The tensors \(S,T,vI\) cost at most \(1,8,mv\) in every shape and \(mv\le1/\gamma\). The new \(T\) already comes with the small factor \(\|S\|_{\rm F}\) from \eqref{up:interp-8}. No further integration by parts is required.

\subsubsection{The Gaussian law}\label{up:interps5}

Set \(w=1\). There are at most \(2^h h^{h/2}\) partitions into singletons and pairs for \(h\ge1\). Choose the paired positions, then choose successive partners. Thus \(\|P_h\|_1\le(C\sqrt j)^h R^h\) for \(h\le j\), with \(R=1+\|y\|\). There are at most \(Cj^3\) placements in \eqref{up:interp-7} and \(Cj^2\) terms in \eqref{up:interp-9}. Each term is bounded using a factor \(\|S\|_{\rm F}\) or one derivative error. In the latter case use \(\|S\|_{\rm F}\le1\). The trace norm of the differentiated expectation is at most
\begin{equation}\label{up:interp-10}
 C j^5 (C\sqrt j)^j
 \left(E[\|S\|_{\rm F}R^j]+E[R^j H/f]\right)
 \le (C'\sqrt j)^j/\sqrt m
 \quad(3\le j\le r/2).
\end{equation}
Use Cauchy--Schwarz with \eqref{up:interp-4} and \eqref{up:interp-6} on the first expectation and \eqref{up:interp-4} directly on the second. Integrating from \(s=0\) to \(1\) and using \eqref{up:interp-5} gives the bound in \eqref{up:interp-10} for the Gaussian moment discrepancy. Explicitly, draw the node and an independent \(g\sim N(0,I_m)\). Then
\[
 Y=\mu+S^{1/2}g,\qquad
 \|\mathbb E Y^{\otimes j}-X_j\|_1\le (C_\delta\sqrt j)^j/\sqrt m
 \qquad(3\le j\le r/2).
\]
Its first two moments are exact by the posterior averaging identity.

\subsubsection{A bounded law and exponential constants}\label{up:interps6}

The factor \(j^{j/2}\) in \eqref{up:interp-10} would be too costly in a general power series. We remove it by comparing the Gaussian coordinates to independent signs. This also bounds the length of every sample.

At each node take an orthonormal eigenbasis \(e_i\) for \(S\), with eigenvalues \(\lambda_i\). Use any measurable choice, for instance ordered Gram--Schmidt on the projections of the coordinate axes within each eigenspace. Define
\[
 Z=\mu+\sum_i \sqrt{\lambda_i}\,\varepsilon_i e_i
\]
for independent uniform signs. Its conditional mean and covariance are exactly \(\mu,S\). The squared norm of the fluctuation is \(\operatorname{tr}S=1-\|\mu\|^2\), proving \(\|Z\|\le\sqrt2\). This also constructs the bounded law at small \(m\) by using the initial mean and covariance without any observations.

\paragraph{An order-dependent cutoff for the comparison.}

Fix \(3\le j\le r/2\) and put \(\sigma=\|S\|_{\rm F}\). Choose a smooth \(0\le\chi\le1\) equal to one on \([0,1]\) and zero on \([4,\infty)\). In \eqref{up:interp-7} and \eqref{up:interp-8} use
\begin{equation}\label{up:interp-11}
 w_j=\chi(j^2\sigma^2),\qquad 1-w_j\le j\sigma,\qquad
 \|\nabla_b w_j\|\le Cj^2(\sigma+H/f).
\end{equation}
Indeed \(1-w_j\) vanishes for \(j\sigma\le1\). Differentiating \(\mathrm{tr}S^2\) contracts \(2S\) against \(\nabla_b S\). Use \eqref{up:interp-3}, \(\|T\|_{\rm F}\le8\) and \(\sigma\le1\). This avoids differentiating a norm at zero. From \eqref{up:interp-4}, \eqref{up:interp-6} and Cauchy--Schwarz,
\begin{equation}\label{up:interp-12}
 E[R^j(1-w_j+\|\nabla_b w_j\|)]
 \le Cj^2 E[R^j(\sigma+H/f)]\le C^j/\sqrt m .
\end{equation}
Only the estimate uses \(w_j\). The law of \(Z\) includes every node with the same probability for every order and shape.

\paragraph{Bounding the interpolating coefficients on the support of the cutoff.}

Where \(w_j\) or its derivative is nonzero, \(\lambda_{\max}(S)\le\sigma\le2/j\). For independent standard Gaussian vectors \(g,g'\) we have
\begin{equation}\label{up:interp-13}
 P_h=\mathbb E_{g,g'}\left(
 a_s+s S^{1/2}g+\mathrm i(1-s)\sqrt v\,g'
 \right)^{\otimes h}.
\end{equation}
This follows by the exponential generating function, with bilinear pairing in the formal exponent. The imaginary Gaussian accounts for the negative term of \(Q_s\). In every matrix shape the norm of the complex tensor inside the expectation is the \(h\)th power of the ordinary complex Euclidean norm of its vector.

For \(1\le h\le j\) the \(L^h\) norm of \(\|S^{1/2}g\|\) is bounded by an absolute constant there. Indeed set \(u=h/16\). Then \(2u\lambda_{\max}\le1/4\), so
\[
 \mathbb E\exp(u\|S^{1/2}g\|^2)
 =\prod_i(1-2u\lambda_i)^{-1/2}\le\exp(2u\operatorname{tr}S)\le e^{2u}.
\]
Now \(x^{h/2}\le(h/(2eu))^{h/2}e^{ux}\) for \(x\ge0\). The other Gaussian in \eqref{up:interp-13} has bounded norm in \(L^h\) by the radial moment calculation in \eqref{up:interp-4}. Consequently every shape satisfies
\begin{equation}\label{up:interp-14}
 \|P_h\|_1\le C^h R^h\qquad (0\le h\le j) .
\end{equation}
At \(s=0\) the same estimate holds on \textbf{all} nodes since the first Gaussian vanishes.

\paragraph{The product rule with the cutoff.}

Write \(P_h(s)\) for the conditional coefficient and \(\mathcal P_h\) for its largest trace norm over shapes at this node. Set \(\mathcal P_0=1\) and \(\mathcal P_h=0\) for \(h<0\). Put \(w=w_j\), \(g_w=\|\nabla_b w\|\) and \(\epsilon_b=H(b)/f(b)\). Fix a shape for \(P_j\). Differentiate by \eqref{up:interp-7}--\eqref{up:interp-9} first, then take trace norms. This gives
\[
 \begin{aligned}
 \|\partial_s E[wP_j(s)]\|_1\le C E\big[&
 j(g_w+w\epsilon_b)\mathcal P_{j-1}+j^2w\epsilon_b\mathcal P_{j-2}\\
 &+j^3\{w\epsilon_b+\sigma g_w+w\sigma(R+\epsilon_b)\}\mathcal P_{j-3}\\
 &+w\sigma(1+\epsilon_b)\{j^4\mathcal P_{j-4}+j^5\mathcal P_{j-5}\}\big].
 \end{aligned}
\]
The first line counts the linear and quadratic terms of \eqref{up:interp-7}. For each ordered triple, the second line bounds both placements of \(E_2\) and the derivatives of \(w\) and \(p_t\) in \eqref{up:interp-8}. The last line comes from applying \eqref{up:interp-9} to \(P_{j-3}\). Marking a singleton or a pair adds at most \(j\) or \(j^2\) choices. The derivative in \eqref{up:interp-8} acts on just one factor at a time, so no term contains \(g_w\epsilon_b\).

Every term contains \(w\) or \(g_w\), so \eqref{up:interp-14} applies. Using \(\sigma\le1\), \(R\ge1\) and then \eqref{up:interp-11} gives
\[
 \begin{aligned}
 \|\partial_s E[wP_j(s)]\|_1
 &\le C^j j^5 E[R^j(\sigma+\epsilon_b+g_w)]\\
 &\le (C')^j j^7 E[R^j(\sigma+\epsilon_b)]\le (C'')^j/\sqrt m .
 \end{aligned}
\]
Indeed \(E[R^j\sigma]\le(E R^{2j})^{1/2}(E\sigma^2)^{1/2}\) by Cauchy--Schwarz. Use \eqref{up:interp-4} and \eqref{up:interp-6} here and \eqref{up:interp-4} alone for \(E[R^j\epsilon_b]\). The required orders satisfy \(2j\le r\). Enlarging the constant absorbs \(j^7\), uniformly in \(s\) and the shape.

\paragraph{Integrating from the initial endpoint.}

At \(s=0\), \eqref{up:interp-14} holds everywhere. Thus \(\|E[(1-w)P_j(0)]\|_1\le C^j E[(1-w)R^j]\), controlled by \eqref{up:interp-12}. By \eqref{up:interp-5}, \(E P_j(0)=X_j+\mathcal E_j\), where \(\|\mathcal E_j\|_1\le Ce^{-cm}\) in every shape since \(j\le r/2\le D\). Hence
\[
 E[wP_j(1)]-X_j=\int_0^1\partial_s E[wP_j(s)]\,ds-E[(1-w)P_j(0)]+\mathcal E_j.
\]
Combining the bounds gives
\begin{equation}\label{up:interp-15}
 \|E[w_j P_j(1)]-X_j\|_1\le C^j/\sqrt m\qquad(3\le j\le r/2).
\end{equation}

\paragraph{Replacing the Gaussian coordinates.}

At \(s=1\), where \(w_j>0\), replace the Gaussian coordinates by signs one at a time. Write the vector as \(V+\sqrt{\lambda_i}\xi e_i\), with \(V\) independent of the coordinate \(\xi\) being replaced. For \(h\le j\), \(\mathbb E\|V\|^h\le C^h\). The mean and sign part each have norm at most one. The Gaussian part obeys the preceding moment estimate on a subset of the eigenvalues.

Terms with fewer than four copies of \(\xi\) cancel by moment matching. For \(4\le q\le j\), \(q\lambda_i\le2\), so
\[
 \lambda_i^{q/2}(\mathbb E|g_i|^q+1)
   \le C^q \lambda_i^2 q^2(q\lambda_i)^{(q-4)/2}
   \le (C')^q\lambda_i^2 .
\]
At \(\lambda_i=0\) the replacement costs zero. For each of the \(\binom jq\) placements, the other slots contribute at most \(\mathbb E\|V\|^{j-q}\le C^{j-q}\) in any shape, by independence and the rank-one norm formula. Summing over placements, \(q\) and \(i\) costs at most \(C^j\sum_i\lambda_i^2=C^j\sigma^2\) per node. The weighted average is \(O(C^j/m)\) by \eqref{up:interp-6}.

At the final endpoint, let \(Z_j=\mathbb E_\varepsilon Z^{\otimes j}\) at the node. We have
\[
 E Z_j-X_j
   =\big(E[w_jP_j(1)]-X_j\big)
    +E[w_j(Z_j-P_j(1))]+E[(1-w_j)Z_j].
\]
The last term costs at most \(2^{j/2}jE\sigma\) by \eqref{up:interp-11}, so \eqref{up:interp-1} follows through \(\lfloor r/2\rfloor\). The discarded Gaussian moment at \(s=1\) need never be estimated.

\paragraph{Higher orders.}

If \(r/2<j\le D\), use \(\|X_j\|_1\le1\). If \(D<j\le2D\), first flatten as evenly as possible. Both sides then fit the root degree, so the trace norm in that shape is at most one by Gram. The Frobenius norm is therefore at most one in every shape. In a shape with \(a\) row slots the image lies in \(\operatorname{Sym}^a\mathbb R^m\) by symmetry. Its rank is therefore at most \(\binom{m+a-1}{a}\le\binom{m+j}{j}\), including the scalar side at \(a=0\). By Cauchy--Schwarz on the singular values and \(j>D\ge\delta m\), its trace norm is bounded by
\[
 \binom{m+j}{j}^{1/2}\le[e(1+1/\delta)]^{j/2}.
\]
Add the bound \(2^{j/2}\) for the sign law. For large \(m\) we have \(r/2>\log m\). Thus \(j>r/2\) gives \(\sqrt m<e^{j/2}\). An enlarged exponential constant proves \eqref{up:interp-1} throughout.

For \(m\) below the fixed threshold \(m_0(\delta)\), allow \(D\) to be arbitrarily large. Take a single node with \(L_\omega\) the restriction of \(L\) to degrees through \(2(D-r)\). Since \(r\le D/8\) and \(D\ge2\), the remaining root degree is at least two, including when \(r=0\). Averaging is exact on this domain. Take \(\mu=X_1\) and \(S=X_2-\mu\mu^\top\). The same signs have the required first two moments, norm at most \(\sqrt2\) and zero centered third moment. Here \(\|S\|_{\rm F}^2\le1\le m_0(\delta)/m\). For the original \(X_j\), use the Gram bound through degree \(D\) and the rank bound above for \(D<j\le 2D\). The cost of the missing factor \(1/\sqrt m\) is at most \(\sqrt{m_0(\delta)}\), absorbed by one increase of \(C_\delta\) uniform in \(D\).

\subsection{Conditional calibration of the two orbitals}\label{up:coupling}
Tilting the conditional sign law will correct for the normalization of each orbital. We couple the linear part of each change of density first. Estimating the entire tilt by total variation would lose a power of the dimension.

\begin{lemma}[Conditional coupling of the two orbitals]\label{lem:coupling}
Fix \(C_0\ge1\). There exist \(h_0,C>0\) depending only on \(C_0\) with the following property. Take \(\mu\in\mathbb R^m\) and \(S\succeq0\) real symmetric with \(\|\mu\|+\operatorname{tr} S\le C_0\). In an orthonormal eigenbasis write \(S e_j=\lambda_j e_j\). With independent uniform signs \(G_j\), set
\[
 Y(g)=\mu+\sum_j \sqrt{\lambda_j}\,e_j g_j,\qquad P=\operatorname{law}(G).
\]
For \(i=A,B\) take a unit vector \(x_i\) in a complex Hilbert space, real linear functionals \(r_i,q_i\) on \(\mathbb R^m\) and a real linear map \(z_i\) from \(\mathbb R^m\) into \(x_i^\perp\). All map norms are at most \(C_0\). For \(0<h\le h_0\) put
\[
 \begin{gathered}
 w_i(g)=\big(1+h^2 r_i(Y(g))+\mathrm i h q_i(Y(g))\big)x_i+h z_i(Y(g)),\\
 s_i(g)=\|w_i(g)\|^2,\quad \bar s_i=\mathbb E_P s_i,\quad
 u_i(g)=w_i(g)/\|w_i(g)\|.
 \end{gathered}
\]
There is a coupling of \(G,G_A,G_B\) with \(G\sim P\) and \(G_i\sim(s_i/\bar s_i)P\) such that, for \(i=A,B\),
\begin{equation}\label{up:couple-1}
 \mathbb E P_{u_i(G_i)}=\mathbb E_P[w_i w_i^*]/\bar s_i .
\end{equation}
The same coupling satisfies, simultaneously for every \(k\ge1\),
\begin{equation}\label{up:couple-2}
 \mathbb E\left\|\bigotimes_i P_{u_i(G_i)}^{\otimes k}
                   -\bigotimes_i P_{u_i(G)}^{\otimes k}\right\|_1
 \le C\sqrt{k}\,h^3\|S\|_{\rm F}.
\end{equation}
\end{lemma}

Here \(Y(G)\) denotes the sign sample called \(Z\) in \cref{th:gaussian}. Both species start with the same \(G\). Since \(\|Y(g)\|\le\|\mu\|+\sqrt{\operatorname{tr} S}\), choosing \(h_0\) small gives \(\|w_i(g)\|\ge1/2\) everywhere and \(1/2\le\bar s_i\le2\). For the first assertion of \cref{lem:coupling}, \eqref{up:couple-1} follows by cancellation of \(s_i\). Its numerator and denominator depend only on the first two moments of the real input. The application uses the coordinates \((r_i,q_i,z_i)_{i=A,B}\), with complex entries represented by their real and imaginary parts, and an unused slack coordinate in \(m=2(d_A+d_B)+1\).

Under the averaged bound \(\mathbb E_{\rm nodes}\|S\|_{\rm F}^2\le C/m\) from \eqref{up:interp-6}, the cost is at most \(C\sqrt{k}\,h^3/\sqrt m\), in particular at most \(C(h\sqrt{k})^3/\sqrt m\). The estimate does not need a separate variance bound on \(r_i\). Equation \eqref{up:couple-1} is conditional at each node. Matching its average to a prescribed physical state still requires identifying the numerator and accounting for \(\bar s_i\).

\subsubsection{First change of density}\label{up:couples2}

Suppress the species index. Use real Euclidean adjoints for maps of the real variables, also for the transverse map into the complex space with its real scalar product. In the eigenbasis of \(S\) put \(L=S^{1/2}\) and
\[
 B=z^*z+q^*q+h^2r^*r,\qquad v=r^*(1)+B\mu,\qquad
 \ell=2h^2 Lv/\bar s,\qquad Q=h^2 LBL/\bar s .
\]
Here \(r^*(1)\) is the vector representing \(r\). Orthogonality to the center and the imaginary coefficient of \(q\) give the density expansion
\[
 f(g)=s(g)/\bar s
 =1+\ell^\top g+g^\top Qg-\operatorname{tr}Q.
\]
We have \(\|v\|+\|B\|_{\rm op}\le C\) and
\begin{equation}\label{up:couple-3}
 \|\ell\|^2+\|Q\|_{\rm F}\le Ch^2\|S\|_{\rm F}.
\end{equation}
Indeed \(\|Lv\|^2\le\|S\|_{\rm op}\|v\|^2\) and
\(\sum_{ij}\lambda_i\lambda_j B_{ij}^2\le\|B\|_{\rm op}^2\sum_i\lambda_i^2\) by averaging the two squares of the eigenvalues. The centered quadratic has \(L^2(P)\) norm at most \(\sqrt2\|Q\|_{\rm F}\) by independence and the fourth moments.

Take \(p(g)=\prod_j(1+\ell_j g_j)\). Reduce \(h_0\) so \(\|\ell\|\le1/2\). Independently in each coordinate couple the original sign to a sign of mean \(\ell_j\) by changing a sign opposite to \(\ell_j\) with conditional probability \(|\ell_j|\). The resulting \(G'\) has density \(p\). Orthogonality of sign monomials gives
\[
 \|p-1-\ell^\top g\|_{L^2(P)}^2
 =\prod_j(1+\ell_j^2)-1-\|\ell\|^2
 \le e^{\|\ell\|^2}-1-\|\ell\|^2\le C\|\ell\|^4 .
\]
Moreover
\[
 \mathbb E\|Y(G')-Y(G)\|
 \le\sum_j\sqrt{\lambda_j}|\ell_j|
 \le Ch^2\sum_j\lambda_j |v_j|
 \le Ch^2\|S\|_{\rm F}.
\]
Consequently
\begin{equation}\label{up:couple-4}
 \|p-f\|_{L^2(P)}\le Ch^2\|S\|_{\rm F},\qquad
 \mathbb E\|w(G')-w(G)\|\le Ch^3\|S\|_{\rm F}.
\end{equation}

\subsubsection{Normalization and the remaining change}\label{up:couples3}

Write \(U_k(g)=P_{u(g)}^{\otimes k}\). For two nonzero vectors \(a,b\), the full trace norm of the difference between the projectors onto the powers of their directions equals \(2\sqrt{1-|\langle a/\|a\|,b/\|b\|\rangle|^{2k}}\). This is at most \(2\sqrt{k}\|a-b\|/\|a\|\), by projecting \(a\) orthogonally to \(b\). Apply this estimate with \(a=w(G)\), \(b=w(G')\), and use \eqref{up:couple-4} and \(\|w(G)\|\ge1/2\). Thus
\[
 \mathbb E\|U_k(G')-U_k(G)\|_1\le C\sqrt{k}\,h^3\|S\|_{\rm F}.
\]

Couple \(G'\) to \(G_i\) by retaining their common density \(\min(p,f)\) and drawing the remaining label from the positive part of \(f-p\), normalized when this has positive mass. On the changed labels compare both projectors to the center power. The expected cost is at most
\[
 \int |p-f|\,\|U_k(g)-P_x^{\otimes k}\|_1\,dP(g)
 \le 2\sqrt{k}\,\|p-f\|_{L^2(P)}
                  \big(\mathbb E_P\|w-x\|^2\big)^{1/2}
 \le C\sqrt{k}\,h^3\|S\|_{\rm F}.
\]
Here the denominator in the direction estimate is one by starting from \(a=x\).

Run both species' couplings independently conditional on \(G\), keeping the common starting draw. Telescoping the tensor product costs the sum of the two bounds since all other factors have trace norm one. The coupling requires no choice of \(k\). This proves \eqref{up:couple-2}. For random nodes all constructions can be made measurable, for instance by sorting the eigenvalues and applying Gram--Schmidt to the projected standard basis in each eigenspace.

\Needspace{13\baselineskip}
\subsection{The intermediate rate with exact one-particle matrices}\label{up:calibrated}

\begin{proposition}[Calibrated intermediate bound]\label{prop:middle}
Let \(X\) be a state on \(\Sym^n\C^{d_A}\otimes\Sym^n\C^{d_B}\) with joint balanced PPT. Write \(D=d_A+d_B\) and \(\lambda_k=kD^2/n^2\). There is one probability law on pairs of unit vectors whose power moments satisfy, with an absolute constant \(C\),
\begin{equation}\label{up:cal-1}
 \begin{aligned}
 Y_{1,0}&=X_{1,0},\qquad Y_{0,1}=X_{0,1},\\
 \|X_{k,k}-Y_{k,k}\|_1&\le C\,\lambda_k^{3/2}/\sqrt D
 \quad (1\le k\le n,\ \lambda_k\le 4).
 \end{aligned}
\end{equation}
\end{proposition}

Set \(d=\max(d_A,d_B)\), \(\delta=D/n\) and \(Y_{a,b}=\mathbb E[P_{u_A}^{\otimes a}\otimes P_{u_B}^{\otimes b}]\). The case \(d_B=1\) covers one gas. The two individual one-particle states are exact. The joint pair may have error. Partial trace gives the same estimate at unequal sizes with \(k\) their maximum.

The cutoff 4 covers the entire middle interval. Indeed \(1/d\le y=kd^2/n^2\le1\) implies \(y\le\lambda_k\le4y\), and \(\lambda_k^{3/2}/\sqrt D=(D/d)^{5/2}y^{3/2}/\sqrt d\). At \(k=n\) this gives \(C d^{5/2}/n^{3/2}\) throughout \(d^2\le n\le d^3\).

\textbf{Proof of \cref{prop:middle}.} For \(C_1D\le n\le D^3\), we localize the state, reconstruct the physical matrices and adjust the individual means. Retaining factorials in the reconstruction covers both endpoints. We handle \(n<C_1D\) directly on the original orbitals, since the eligible \(k\) are then bounded. Here \(C_1\) is a sufficiently large absolute constant.

For \(n>D^3\), the calibrated quartic estimate \eqref{up:quartic-law} gives one law with both equalities and error \(O(\lambda_k^2)\). This implies \eqref{up:cal-1} since \(\lambda_k\le D^2/n<1/D\). This separate input is needed here only beyond the middle interval, where an additive exponential in \(D\) could exceed the target. For bounded \(D\) and \(n\le D^3\), independent spectral decompositions of the two one-particle states suffice by increasing \(C\). They also suffice whenever the interval is empty.

\subsubsection{A local polynomial functional with one slack coordinate}\label{up:cals2}

\paragraph{Moments and localization.}

Use the functional \(L\) of Section~\ref{up:reconstruction} on the formal orbitals \(u=(u_A,u_B)\). Recall that \(L\) represents the entries of all \(X_{a,b}\), with \(\|u_i\|^2=1\), and is positive on squares through root degree \(q=\lfloor n/2\rfloor\) in each block. Now suppose \(C_1D\le n\le D^3\) and \(D\) sufficiently large.

Take \(R=10D\), \(K\) a large fixed constant, \(h=K\delta\), and \(b=\sqrt k\,h=K\sqrt{\lambda_k}\). We use the rotation kernel of Section~\ref{up:reconstruction} at length \(n\). Its precise inputs are as follows. In each species draw a rotation \(U_i\) independently with Haar density proportional to
\[
 \left|\det\left(\sum_{j=0}^{s}U_i^j\right)\right|^{2p},
 \qquad p=1000D,\qquad s=\lfloor n/(16p)\rfloor .
\]
The largest absolute eigenangle \(\theta_i\) satisfies \(\|\theta_i\|_{L^j}\le C\delta\) through \(j=50R\). The density \(\mathcal K(u,x)\) of the centers \(x_i=U_i u_i\) relative to product uniform measure \(dx\) is an average of squared polynomials of root degree at most \(ps\) in each \(u_i\).

Set \(L_x(f)=L(\mathcal K(u,x)f)\). Since \(ps+50R\le q\) for \(C_1\) large, \(L_x\) is positive on squares through root degree \(50R\) per species. Integrating \(L_x\) recovers \(L\) within this budget. For any scalar polynomial invariant under simultaneous rotations of \(u_i,x_i\) in each species, the inner integral against the kernel is constant in \(u\). Thus the integrated value equals the ordinary rotation average at any fixed unit pair \(u\). We use this rule only after integration over the centers.

\paragraph{Displacement coordinates.}

Choose real coordinates in the two complex transverse spaces. At a fixed center put
\[
 r_i=\frac{\operatorname{Re}(x_i^*u_i)-1}{h^2},\qquad
 q_i=\frac{\operatorname{Im}(x_i^*u_i)}h,\qquad
 z_i=\frac{(I-P_{x_i})u_i}{h},\qquad
 V=(r_i,q_i,z_i)_{i=A,B}\in\mathbb R^{2D}.
\]
Define \(w_i(v)=(1+h^2 r_i+\mathrm i hq_i)x_i+h z_i\) on arbitrary coordinates \(v\), and \(s_i(v)=\|w_i(v)\|^2\). Then \(w_i(V)=u_i\) and \(s_i(V)=1\) exactly. Retaining the phase coordinate \(q_i\) ensures these identities at each center.

Put \(U=\|V\|^2\). Under genuine rotations, \(1-\operatorname{Re}(x_i^*u_i)=\|u_i-x_i\|^2/2\) and \(\|u_i-x_i\|\le\theta_i\). Hence \(U\le\sum_i[(\theta_i/h)^2+(\theta_i/h)^4/4]\). Apply the invariant integration rule to \(U^j\) and then the angle bounds through \(4j\le24R\). This gives
\begin{equation}\label{up:cal-2}
 0\le \int L_x U^j\,dx\le(C/K)^{2j}\qquad(1\le j\le6R).
\end{equation}

\paragraph{Enforcing the sphere relation and positivity.}

Set \(m=2D+1\), \(M=4R\), and add one coordinate \(a\). On the unit sphere in \((v,a)\), reduce each polynomial to \(P(v)+aQ(v)\) by replacing \(a^2\) by \(1-\|v\|^2\). Evaluating both signs above the open ball proves uniqueness. Define \(F_x^0(P+aQ)=L_x P(V)\) through degree \(2M\). This gives the sphere relation and all the original local moments in \(v\). The multiplier \(1-U\) in squares can spoil positivity. We repair it as follows.

Let \(\phi=P+aQ\) be the column of an orthonormal basis of real polynomial restrictions through degree \(M\) for uniform sphere probability \(\omega\). Its squared norm is the constant dimension \(N\le e^{CD}\), by rotation invariance and monomial counting. Rotating \(v\) transforms \(Q\) by an orthogonal matrix. Thus \(\|Q(v)\|^2=H(\|v\|^2)\) for a polynomial \(H\) of degree at most \(M-1\), by restricting to the first axis and using evenness. Taking the difference of the two signs gives \(0\le H(t)\le 2N\) on \([0,1/2]\). Its absolute coefficient sum is at most \(e^{CD}\). Indeed, interpolate at \(j/(2p')\) for \(0\le j\le p'=M-1\). Each Lagrange numerator has absolute coefficient sum at most \((3/2)^{p'}\), and the absolute denominator is \(j!(p'-j)!/(2p')^{p'}\). Summing costs at most \(2N(6p')^{p'}/p'!\).

Put \(\alpha_x=L_x[U^R\|Q(V)\|^2]\ge0\). As \(U=\|V\|^2\), the identity
\[
 1-U+U^R=(1-U)^2\sum_{j=0}^{R-2}U^j+U^{R-1}
\]
is a sum of squares. For any unit coefficient vector \(c\), it follows that
\[
 F_x^0[(c^\top\phi)^2]
 = L_x[(c^\top P(V))^2+(1-U)(c^\top Q(V))^2]
 \ge -L_x[U^R(c^\top Q(V))^2]\ge-\alpha_x .
\]
All roots have degree at most \(R+M\). The last inequality uses the positive Gram matrix of \(V^{\otimes R}\) times the components of \(Q(V)\). The Gram matrix under \(\omega\) is the identity. Consequently
\begin{equation}\label{up:cal-3}
 F_x=F_x^0+\alpha_x\omega,\quad p_x=F_x1,\qquad
 A=\int\alpha_x\,dx\le e^{CD}(C/K)^{2R}\le e^{-cD}
\end{equation}
gives positivity through root degree \(M\). The mass bound follows from \eqref{up:cal-2} at \(R\le j\le R+M\) and the coefficient bound on \(H\). Fix \(K\) sufficiently large here. Since \(M\ge m\), use \cref{th:gaussian} with degree parameter \(M\) and ratio parameter \(1\), independently of the physical \(\delta=D/n\). Each posterior retains root degree \(M-\lfloor m/8\rfloor\ge m+4\). Its averaging identity covers degree \(6R\) since \(2(M-\lfloor m/8\rfloor)\ge6R\).

\subsubsection{Reconstruction by a polynomial with controlled matrix coefficients}\label{up:cals3}

Suppress the center index and put \(C_i=P_{x_i},\ \sigma_i=s_i-1,\ B_i=w_iw_i^*-s_i C_i\). For fixed \(k\) let \(T_{l_A,l_B}(v)\) be the coefficient of \(\tau_A^{l_A}\tau_B^{l_B}\) in
\[
 \Pi\bigotimes_i(C_i+\tau_i B_i)^{\otimes k}\Pi ,
\]
where \(\Pi\) projects onto the two symmetric spaces. At \(\tau_i=1/s_i\) this product gives the desired normalized powers whenever \(s_i>0\). To work within the polynomial degree budget, let \(D_l(t)=\sum_{j=0}^{R}(-1)^j\binom{l+j-1}j t^j\) for \(l\ge1\) and \(D_0=1\). Use
\begin{equation}\label{up:cal-4}
 J_k(v)=\sum_{l_A+l_B\le R} T_{l_A,l_B}(v) D_{l_A}(\sigma_A)D_{l_B}(\sigma_B).
\end{equation}
The insertion count is combined across species. The two reciprocal series are truncated separately. Thus \(J_k\) has degree at most \(2R+2R+2R=6R\le2M\).

On the original spheres \(\sigma_i(V)=0\), so \(J_k(V)\) is precisely the compressed Taylor sum through order \(R\) of the product of \(C_i+\tau(P_{u_i}-C_i)\) over the retained slots, evaluated at \(\tau=1\). The signed reconstruction estimate \eqref{up:re-R} therefore gives
\begin{equation}\label{up:cal-5}
 \left\|X_{k,k}-\int F_x^0 J_k\,dx\right\|_1
 \le (C\sqrt{\lambda_k/R})^{R+1}+(C\lambda_k/R)^{R+1}\le e^{-cD}.
\end{equation}
Here the kernel keeps its original length \(n\), even for \(k<R\). Retaining \(\lfloor k/2\rfloor\) transposed and \(\lceil k/2\rceil\) ordinary particles per species gives the required positive retained transpose. The final estimate uses \(\lambda_k\le4\).

\paragraph{How the tensor slots are used.}

A degree-\(j\) term acts linearly on a real moment tensor. Bound its output in trace norm by the largest nuclear norm over all placements of the tensor slots into rows and columns, times the cost of the term. Row and column maps multiply this cost by their operator norms. A real scalar linear factor contracts a single slot. For a real quadratic such as \(\|z_i\|^2\), place one slot on each side and contract by a partial trace after orthogonal projection. The dual operation tensors the test with a contraction, so the cost is one even for rectangular matrices. The real-to-complex maps for an unpaired \(z_i\) or its conjugate have complexified operator norm at most \(\sqrt2\). These operations involve disjoint slots, so a single placement realizes all of them. This is why the interpolation estimate covers every shape. Evaluation at an ordinary vector of norm \(L\) costs at most the same coefficient bound times \(L^j\).

\paragraph{The factorials in the placement count.}

In one block put \(a=1+h^2r+\mathrm i hq\). The four terms of \(B\) are
\[
 h\bar a\, z x^*,\qquad h a\,x z^*,\qquad h^2zz^*,\qquad -h^2\|z\|^2 C .
\]
Let their multiplicities be \(u,v',c,d'\), summing to \(l\). There are \(p_1=u+c\) transverse slots on the ket and \(p_2=v'+c\) on the bra. In a sector of \(p_i\) transverse slots, insertion followed by projection gives the normalized symmetric insertion times \(1/\sqrt{\binom{k}{p_i}}\), since the distinct slot subsets are orthogonal. Hence the multiplier from summing all placements is bounded by
\begin{equation}\label{up:cal-6}
 \frac{\binom{k}{u,v',c,d',k-l}}
 {\sqrt{\binom{k}{p_1}\binom{k}{p_2}}}
 \le \sqrt{\binom{k}{p_1}\binom{k}{p_2}}\binom{k}{d'}
 \le\frac{k^{(p_1+p_2)/2+d'}}{\sqrt{u!\,v'!}\ c!\,d'!}.
\end{equation}
For the first inequality count the two subsets with intersection \(c\), followed by \(d'\) further slots, dropping the intersection and exclusion restrictions. For the second use \((u+c)!\ge u!c!\) and likewise for \(v'\).

\paragraph{One estimate for both small and bounded amplitudes.}

Let \(a_j\) be the sum of costs at degree \(j\) for the complete expansion of \eqref{up:cal-4} without either cutoff. A fixed degree has only finitely many terms. For any weight \(L>0\) with \(h\le1\) and \(hL\le\eta\) for a sufficiently small absolute \(\eta\), we claim
\[
 \sum_{j\ge0}a_j L^j\le C\exp(C b^2 L^2).
\]
Indeed the weighted cost of \(a\) or \(\bar a\) is at most two, and
\[
 \sigma=2h^2r+h^4r^2+h^2q^2+h^2\|z\|^2
\]
has weighted cost at most \(C(h^2L+h^2L^2)\le1/2\). Thus the reciprocal series for \(l\) insertions costs at most \(2^l\) by the binomial identity. With \(b=\sqrt k\,h\), the four multiplicities in \eqref{up:cal-6} contribute at most
\[
 \frac{(CbL)^{u+v'}(Cb^2L^2)^{c+d'}}{\sqrt{u!\,v'!}\ c!\,d'!}.
\]
Sum using \(\sum_{j\ge0}t^j/\sqrt{j!}\le\sqrt2\,e^{t^2}\) for \(t\ge0\), by Cauchy--Schwarz with weights \(2^{-j}\). Multiplication of the two species' bounds proves the claim. In particular \(L=\eta/b\) is admissible since \(h\le b\). It gives the geometric bound \(a_j\le(Cb)^j\) for \(j\ge1\).

Write \(C_{\rm I}\) for the exponential constant in \eqref{up:interp-1}. Fix \(L_0>2\max(C_{\rm I},\sqrt2,1)\). Choose \(C_1\) after \(K,L_0\) so \(hL_0\le\eta\) and \(h\) meets the smallness condition of Section~\ref{up:coupling}. Since \(b\le2K\), the sum at \(L_0\) is bounded by an absolute constant, even at the largest amplitude.

On \(\|v\|\le\sqrt2\), the series sums at \(\tau_i=1/s_i\), since \(|\sigma_i|<1\). The resulting powers already have symmetric support. Each omitted term has either \(l_A+l_B>R\) insertions in total or reciprocal order above \(R\) in at least one species. Each insertion and each factor of \(\sigma_i\) has positive degree. Thus
\begin{equation}\label{up:cal-7}
 \left\|J_k(v)-\bigotimes_i(w_iw_i^*/s_i)^{\otimes k}\right\|_1
 \le\sum_{j>R}a_j(\sqrt2)^j\le C\,2^{-R}.
\end{equation}
In particular \(\|J_k(v)\|_1\le2\) for large \(D\). Only genuine bounded labels require the infinite series. The formal functional in \eqref{up:cal-5} uses the finite polynomial.

\subsubsection{Comparing the physical matrices}\label{up:cals4}

Draw a center with density \(p_x/(1+A)\). Apply the bounded sign construction of \cref{th:gaussian} to \(F_x/p_x\) at each positive-mass center. At zero mass, the nonnegative Gram diagonal on each tensor level sums to zero by the sphere relation. Every available moment splits into two such levels and vanishes by Cauchy--Schwarz. Thus omitting these centers loses nothing.

Discard the slack coordinate in the genuine sign sample \(Z\), retaining \(v\). Projection preserves the comparison in every shape and \(\|v\|\le\sqrt2\). Initially use both orbitals \(w_i(v)/\sqrt{s_i(v)}\) from this one sample. Center bases and eigenspaces can be selected measurably by Gram--Schmidt on the projected coordinate axes.

The repair adds \(\int\alpha_x\omega[J_k]\,dx\) of norm at most \(2A\) by \eqref{up:cal-7}. The integrated matrix in \eqref{up:cal-5} has bounded norm, so normalization by \(1+A\) costs \(O(A)\) as well. At each center comparing \(J_k\) under \(F_x/p_x\) and the sign law gives zero discrepancy through degree two. For the remaining terms choose \(L=\max(L_0,\eta/b)\). This weight still obeys \(hL\le\eta\), and \(bL\le\max(2KL_0,\eta)\). Consequently the comparison costs at most
\begin{equation}\label{up:cal-8}
 \frac1{\sqrt m}\sum_{j=3}^{6R}a_j C_{\rm I}^j
 \le \frac{(C_{\rm I}/L)^3}{\sqrt m}\sum_{j\ge0}a_jL^j
 \le C b^3/\sqrt m .
\end{equation}
Here \(1/L\le b/\eta\) gives the third power. For \(b\le b_0\) with \(b_0<1\) sufficiently small this also follows from the geometric bound for the coefficients. By \eqref{up:cal-7} the resulting power mixture has error at most \(C b^3/\sqrt m+Ce^{-cD}\), before calibration. The choice of \(L\) affects only the estimate. The distribution is independent of \(k\).

\subsubsection{Exact calibration}\label{up:cals5}

\paragraph{Correcting each species at a posterior node.}

At a given center and observation node let \(S\) be the posterior covariance of Section~\ref{up:interpolation}. Use the two tilted labels of \cref{lem:coupling} conditional on the original common sign draw. This changes the powers in mean trace norm by at most \(C\sqrt k\,h^3/\sqrt m\le C b^3/\sqrt m\), since the node average of \(\operatorname{tr}S^2\) is at most \(C/m\).

Write \(N_i\) for the posterior moment of \(w_iw_i^*\) and \(\bar s_i=\operatorname{tr}N_i\). Matching the conditional moments through degree two gives \(\bar s_i=\mathbb E_g s_i\) under the uniform signs \(g\). The tilt by \(s_i/\bar s_i\) gives the individual state \(N_i/\bar s_i\), with \(\bar s_i>0\). Its trace-norm difference from \(N_i\) is \(|1-\bar s_i|\).

For node averages at fixed \(x\), posterior positivity and the exact moment identity through degree four give
\[
 \mathbb E_{\rm node}|1-\bar s_i|^2
 \le (F_x/p_x)[(s_i-1)^2]
 =(\alpha_x/p_x)\,\omega[(s_i-1)^2].
\]
The right side is the expectation of the square. The uncorrected moment vanishes because \(s_i(V)=1\) on the original spheres. The degree-four identity here is for the formal posterior. The signs need match only the first two moments. The integrand under \(\omega\) is bounded by an absolute constant, so \eqref{up:cal-3} and Cauchy--Schwarz bound the total denominator cost by \(C\sqrt A\).

Integrating \(p_x\mathbb E_{\rm node}N_i\) gives the true one-particle matrix plus \(\int\alpha_x\omega[w_iw_i^*]\,dx\) by the kernel integral. After center normalization each individual mean differs from its target by at most \(C\sqrt A\).

\paragraph{Restoring both means.}

Take a finite convex representation preserving all the resulting power matrices at once, possible by compactness of the pair of orbital spheres. For one species let \(\sigma\) be the current one-particle mean and \(\tau\) its target, with \(\epsilon=\|\sigma-\tau\|_1\). The matrix of ensemble columns \(\sqrt{p_j}u_j\) factors as \(\sqrt\sigma U\) with \(UU^*=I\), by polar decomposition and padding by zero columns to extend the partial isometry. Replace it by \(\sqrt\tau U\), with columns \(\sqrt{q_j}v_j\). Their total squared displacement is at most \(\epsilon\), since for \(F=\sqrt\sigma-\sqrt\tau\),
\[
 \|\sigma-\tau\|_1\ge\operatorname{tr}[(\operatorname{sgn} F)(\sigma-\tau)]
 =\operatorname{tr}|F|(\sqrt\sigma+\sqrt\tau)\ge\operatorname{tr}F^2 .
\]
The last step uses the diagonal in an eigenbasis of \(F\). Expanding the column differences gives
\[
 \sum_j\big((\sqrt{p_j}-\sqrt{q_j})^2+\sqrt{p_j q_j}\,\|u_j-v_j\|^2\big)
 \le\epsilon .
\]
Couple weight \(\min(p_j,q_j)\) at each index, assigning any unit direction at a zero column. The sum of the squared orbital displacements weighted by these matched masses is at most \(\epsilon\). The unmatched probability is at most \(\sqrt\epsilon\) by Cauchy--Schwarz on the differences of weights. Powers at matched indices cost at most \(2\sqrt k\,\|u_j-v_j\|\). Use the diameter two on the rest. The total cost is \(O(\sqrt{k\epsilon})\).

Make the two changes independently conditional on the original label, so both new one-particle states are exact. These couplings work at all sizes. The last cost is \(O(\sqrt k A^{1/4})\), exponentially small since \(k\le n\le D^3\). All exponential losses fit \eqref{up:cal-1} because \(\lambda_k^{3/2}/\sqrt D\ge D^{-13/2}\). Finally \(b^3/\sqrt m=K^3\lambda_k^{3/2}/\sqrt{2D+1}\). This proves \eqref{up:cal-1} for \(C_1D\le n\le D^3\).

\subsubsection{Direct comparison for short parent lengths}\label{up:cals6}

Suppose now that \(n<C_1D\) with \(D\) sufficiently large depending on \(C_1\). If any size is eligible, then \(n\ge D/2\) and
\[
 1\le k\le4C_1^2,\qquad \lambda_k\ge C_1^{-2}.
\]
It suffices to obtain error \(O_{C_1}(1/\sqrt D)\) simultaneously at these bounded sizes. We can apply the interpolation directly, without localizing the orbitals.

\paragraph{Normalizing the sign outputs.}

Restrict the original functional \(L\) to real coordinates \(x=(u_A,u_B)/\sqrt2\) on the unit sphere in \(\mathbb R^{2D}\), identifying complex entries with their real and imaginary parts. Its root degree \(\lfloor n/2\rfloor\) is at least \(2D/10\) for large \(D\), so \cref{th:gaussian} applies with ratio parameter \(1/10\). In particular \(4k+2\le 2\lfloor n/2\rfloor\) throughout the bounded range of eligible sizes after enlarging the threshold on \(D\). In this section define
\[
 w_i(x)=\sqrt2 x_i,\quad s_i(x)=\|w_i(x)\|^2,\qquad
 F_k(x)=\bigotimes_i(w_i(x)w_i(x)^*)^{\otimes k}.
\]
The relations \(s_i=1\) hold on the original labels and in every posterior functional within its degree budget, because observation only multiplies the input by a polynomial before normalization.

Now evaluate these polynomials at the bounded sign sample \(Z\) of Section~\ref{up:interpolation}. With \(E\) averaging nodes and signs, the comparison through degree \(4k+2\) gives
\[
 \|E F_k-X_{k,k}\|_1+
 \sum_i\big(\|E[(s_i-1)F_k]\|_1+E[(s_i-1)^2]\big)
 \le C_{C_1}/\sqrt D .
\]
The last two terms vanish under the original functional. As in the coefficient estimate above, each extra squared norm uses a row and a column slot. The map norms and \(4k+2\) are bounded independently of \(D\).

On \(|s_i-1|\le1/2\) for both species, normalization multiplies \(F_k\) by
\[
 (s_As_B)^{-k}=1-k\sum_i(s_i-1)+O_{C_1}\left(\sum_i(s_i-1)^2\right).
\]
The complementary probability is \(O_{C_1}(1/\sqrt D)\) by the squared errors above. Since \(s_i\le4\) and \(k\) is bounded, the raw powers and their linear corrections have bounded norms on the entire sign support. Thus we may average the constant and linear terms over all labels at this same cost. The normalized powers have trace norm one, choosing any fixed unit direction at a zero vector. Their average consequently has the required order of error.

\paragraph{Preserving the one-particle states.}

At each posterior node the uniform sign average satisfies \(\mathbb E_g s_i=1\) by degree-two matching. Tilting each species separately by \(s_i\) therefore gives exactly the desired conditional second moment \(\mathbb E_g w_iw_i^*\). Zero vectors carry no tilted mass. The tower identity recovers both true one-particle states on averaging.

We verify that the tilt is inexpensive even though \(w_i\) can vanish. Use the eigenbasis of the posterior covariance \(S\), write \(Z=\mu+S^{1/2}g\), and let \(B\) be the real Gram matrix of \(w_i\) in this basis. Then \(\|B\|_{\rm op}\le2\) and
\[
 s_i=1+\ell^\top g+g^\top Qg-\operatorname{tr}Q,\qquad
 \ell=2S^{1/2}B\mu,\qquad Q=S^{1/2}BS^{1/2}.
\]
As in Section~\ref{up:coupling}, \(\|\ell\|^2+\|Q\|_{\rm F}\le C\|S\|_{\rm F}\). If \(\|S\|_{\rm F}\) exceeds a small fixed threshold, an arbitrary coupling costs at most \(2\le C\|S\|_{\rm F}\). Otherwise \(\|\ell\|\le1/2\). The independent changes of sign bias to means \(\ell_j\) give mean displacement of \(Z\) at most
\[
 \sum_j\sqrt{\lambda_j(S)}|\ell_j|
 \le2\|S\|_{\rm F}\|B\mu\|,
\]
where \(\lambda_j(S)\) are the covariance eigenvalues. The product density differs from \(s_i\) in \(L^2\) by \(O(\|\ell\|^2+\|Q\|_{\rm F})\) by sign orthogonality. Thus the remaining change by maximal coupling has probability \(O(\|S\|_{\rm F})\).

The original probability of \(s_i<1/2\) is at most \(4\operatorname{Var}_g s_i\le C\|S\|_{\rm F}\) by the same sign expansion. On this event use the diameter. Else the power cost of the first change from \(w_i\) to \(w_i'\) is at most \(2\sqrt k\,\|w_i-w_i'\|/\|w_i\|\), valid also at \(w_i'=0\) by the diameter bound. This gives a total conditional cost \(O_{C_1}(\|S\|_{\rm F})\). Couple both tilts to the same initial draw and average using \(E_{\rm node}\|S\|_{\rm F}^2\le C/(2D)\). We obtain \(O_{C_1}(1/\sqrt D)\) simultaneously for all eligible \(k\), completing \eqref{up:cal-1}.

\subsection{An improved upper bound for a single two-mode gas}\label{app:twoupper}

We prove \cref{prop:twoupper}. For a two-mode gas with balanced PPT the required uniform estimate is
\begin{equation}\label{two:estimate}
 \inf_{\mu}\left\|X_k-\int P_u^{\otimes k}\,\dif\mu(u)\right\|_1
 \le C\left(\frac{\sqrt k}{n}\right)^{5+\varepsilon}
 \qquad (1\le k\le n).
\end{equation}
The infimum is attained since the pure powers have compact convex hull in finite dimension. This gives \(O(n^{-5/2-\varepsilon/2})\) at full retention and \(O_k(n^{-5-\varepsilon})\) at fixed order. The law may depend on \(k\), and we impose no separate marginal constraints. We give one proof at the scale \(\sqrt k/n\). The extra power comes from a two-variable estimate for positive polynomials.

\subsubsection{Perturbations of bivariate quartics}
Write $z=(x,y)$, $r^2=x^2+y^2$ and $W=(1+r^2)^4$. All polynomials are real unless otherwise stated. The coefficient norm is the sum of absolute coefficients. The degree of a polynomial in a sum of squares refers to the degree before squaring.

\begin{lemma}[Uniform perturbation bound]\label{two:uniform}
For each $M\ge1$ there are $C<\infty$ and $0<\eta\le1$ with the following property. Let $0<\alpha\le1$, let $q$ have degree at most four, and let $h$ be homogeneous of degree five. Suppose both coefficient norms are at most $M$ and
\begin{equation}\label{two:qpositive}
             p=q+\alpha h+\alpha^2 r^6\ge0\qquad\text{on }\R^2.
\end{equation}
Then $p+C\alpha^{1+\eta}W$ is a sum of squares of polynomials of degree at most four. The exponent need not be explicit.
\end{lemma}
\begin{proof}

The key step is to show that the coefficient of $W$ needed to enter the cone of sums of squares is uniformly $o(\alpha)$. A semialgebraic argument then supplies the power gain. We give the degree bounds explicitly because increasing the degree along a sequence would invalidate this last step.

\paragraph{Preliminary quartic estimate.}
There is a constant $B$ depending only on $M$ such that
\begin{equation}\label{two:qrepair}
                   Q=q+B\alpha r^4\ge0\qquad\text{on }\R^2.
\end{equation}
Indeed, fix a unit direction $v$, write $q(tv)=\sum_{j=0}^4 a_jt^j$, $h(tv)=bt^5$ and consider $t\ge0$. For $t\le4$ the assertion follows directly from \eqref{two:qpositive}. For $R\ge2$ apply \eqref{two:qpositive} divided by $t^4$ at $t=R/2,-R$ with weights $2/3,1/3$, then reverse both signs. The quintic term cancels, giving
\[
 a_4\pm a_3/R\ \ge -C_M(R^{-2}+\alpha^2R^2).
\]
For $\alpha\le1/4$ take $R=\alpha^{-1/2}$. For $t\ge R$ the number $a_4+a_3/t$ lies between $a_4\pm a_3/R$ and the remaining terms of $q(tv)/t^4$ have magnitude $O_M(t^{-2})=O_M(\alpha)$. For $\alpha>1/4$ bounded coefficients suffice for $t\ge4$.

Suppose $4<t<\alpha^{-1/2}$ and $q(tv)<0$. Then $a_4+a_3/t\le C_M/t^2$ and $a_4\pm2a_3/t\ge-C_M/t^2$ by taking $R=t/2$. The first expression is a convex combination of the latter two with weights $3/4,1/4$. Hence $|a_4|+|a_3|/t\le C_M/t^2$. Applying \eqref{two:qpositive} divided by the fourth power of the argument at $\pm1/(\alpha t)$ gives $|b|/t\le C_M/t^2$, since $1/(\alpha t)\ge t$. Now $q(tv)/t^4\ge-\alpha |b|t-\alpha^2t^2\ge-C_M\alpha$, proving \eqref{two:qrepair}.

We use Hilbert's theorem on ternary quartics~\cite{HilbertQuartic} in its affine form. Every nonnegative polynomial in two variables of degree at most four is a sum of squares of polynomials of degree at most two. Homogenization preserves nonnegativity by continuity at infinity.

\paragraph{The limiting functional.}
Let $\Sigma_4$ be the cone of sums of squares of polynomials of degree at most four. This cone is closed. Indeed a positive semidefinite Gram matrix for such a sum has bounded trace whenever the polynomial has bounded coefficients. Integrate against a fixed nondegenerate Gaussian and use positive definiteness of the Gram matrix of the monomials in Gaussian $L^2$. The same observation applies at degree two.

Consider the compact set of real linear functionals $\Lambda$ on polynomials of degree at most eight satisfying
\[
           \Lambda(W)=1,\qquad \Lambda(a^2)\ge0\quad(\deg a\le4).
\]
The expansion of $W$ contains every squared monomial of degree at most four before squaring, with positive coefficients. Thus Cauchy--Schwarz bounds all moments, and every nonzero positive functional of this kind can be normalized by $W$. By separation the least nonnegative correction in Lemma~\ref{two:uniform}, maximized over admissible $q,h$ at fixed $\alpha$, is
\[
     D(\alpha)=\max_{q,h,\Lambda}\max\{0,-\Lambda(p)\}.
\]
The maximum exists because the coefficient constraints and \eqref{two:qpositive} give a closed bounded set.

Assume $D(\alpha)$ fails to be $o(\alpha)$. Choose a sequence $\alpha\downarrow0$, admissible $q_\alpha,h_\alpha,\Lambda_\alpha$ and $c_*>0$ with
\begin{equation}\label{two:qbad}
 \Lambda_\alpha(p_\alpha)\le-c_*\alpha .
\end{equation}
Pass to limits $q_0,h_0,\Lambda_0$ along a subsequence. By \eqref{two:qrepair}, Hilbert's theorem and boundedness of the moments, $0\le\Lambda_\alpha(Q_\alpha)=O(\alpha)$. Diagonalize a positive semidefinite Gram matrix of $Q_\alpha$ in the six monomials of degree at most two. Thus
\[
 Q_\alpha=q_\alpha+B\alpha r^4=\sum_{i=1}^{6}\lambda_{i,\alpha}g_{i,\alpha}^2
\]
with $\lambda_{i,\alpha}\ge0$ bounded and coefficient vectors of $g_{i,\alpha}$ orthonormal in the Euclidean inner product. Pass to further subsequences so the vectors converge to $g_i$ and each $\lambda_{i,\alpha}/\alpha$ has a limit in $[0,\infty]$. Let $I$ index the infinite limits and put
\[
 U=\operatorname{span}\{g_i:i\in I\},\quad
 R_\alpha=\sum_{i\notin I}(\lambda_{i,\alpha}/\alpha)g_{i,\alpha}^2,\quad
 R=\lim R_\alpha .
\]
Then $\Lambda_0(g_i^2)=0$ for $i\in I$. By Cauchy--Schwarz,
\begin{equation}\label{two:qkill}
         \Lambda_0(g a)=0\qquad(g\in U,\ \deg a\le4).
\end{equation}
Moreover $q_0$ is a sum of nonnegative multiples of $g_i^2$ with $i\in I$.

Let $G(x,y,t)=t^2g(x/t,y/t)$ denote the quadratic homogenization of $g\in U$, and let $Z$ be their common real projective zero set. We also use $Z_{\rm aff}$ for its part in $t=1$. Superscript $\mathrm h$ denotes homogenization to degree four for polynomials of degree at most four. At every direction $v\in\R^2$ with $[v:0]\in Z$ we have
\begin{equation}\label{two:qdir}
                           h_0(v)=0.
\end{equation}
In fact $q_0^{\rm h}(v,0)=0$. Evaluate \eqref{two:qpositive} at $uv/\alpha$ and multiply by $\alpha^4/u^4$ for each fixed $u\ne0$. Taking the limit gives $u h_0(v)+u^2\norm v^6\ge0$, proving the claim by both signs of $u$.

\paragraph{Two ways to contradict the negative limit.}
The first way is to prove
\begin{equation}\label{two:qonconic}
                 \Lambda_0(R-Br^4+h_0)\ge0 .
\end{equation}
Indeed the terms indexed by $I$ have nonnegative $\Lambda_\alpha$-values. Discarding them gives $\liminf\Lambda_\alpha(p_\alpha)/\alpha\ge\Lambda_0(R-Br^4+h_0)$. When $U=0$, \eqref{two:qdir} gives $h_0=0$ and $p_\alpha/\alpha$ tends to the nonnegative quartic $R-Br^4$. Thus Hilbert's theorem proves \eqref{two:qonconic} in this case.

The second way is to find $H$ of degree at most four such that
\begin{align}
 H=h_0\ \text{on }Z_{\rm aff},\qquad &\Lambda_0(H-h_0)=0, \label{two:qH1}\\
 \liminf_{\alpha\to0}\left(q_\alpha^{\rm h}(v_\alpha,t_\alpha)/\alpha
                 +H^{\rm h}(v_\alpha,t_\alpha)\right)&\ge0
       \quad \text{if }(v_\alpha,t_\alpha)\to(v,0),\ [v:0]\in Z .
 \label{two:qH2}
\end{align}
For \eqref{two:qH2} it suffices to have $H^{\rm h}(v,0)=B\norm v^4$ by \eqref{two:qrepair}. To see why these conditions work, minimize $q_\alpha^{\rm h}/\alpha+H^{\rm h}$ on the unit sphere in $\R^3$ and pass to a limiting point. Off $Z$, one term from $I$ tends to positive infinity in $Q_\alpha^{\rm h}/\alpha$. At a finite point of $Z$ use $q_\alpha/\alpha\ge-h_\alpha-\alpha r^6$ in the affine chart and \eqref{two:qH1}. At infinity use \eqref{two:qH2}. The minimum is therefore bounded below by $-o(1)$. Dehomogenizing, we get
\[
              q_\alpha/\alpha+H+o(1)(1+r^2)^2\ge0
\]
with a nonnegative correction tending to zero. Apply Hilbert's theorem and $\Lambda_\alpha$. Using \eqref{two:qH1} now contradicts \eqref{two:qbad}.

\paragraph{One reduced real conic.}
Suppose $\dim U=1$ and the single nonzero generator $g$ has infinitely many real affine zeros and no repeated factor. This includes a single affine line. Put $T=R-Br^4+h_0$. Every smooth real zero $z$ of $g$ is a limit of real zeros $z_\alpha$ of the corresponding $g_{i,\alpha}$, by a sign change along a transverse segment. At those zeros the only term indexed by $I$ vanishes. Hence $p_\alpha(z_\alpha)/\alpha\ge0$ gives $T(z)\ge0$. The smooth points are dense in the real affine zero set, including for two distinct lines, so $T\ge0$ there.

We show that $T$ agrees on this zero set with a sum of squares of polynomials of degree at most three. Invertible real affine coordinate changes preserve these degree bounds. Completing squares and diagonalizing the quadratic part reduces to the following list.
\begin{itemize}[leftmargin=1.5em,itemsep=2pt,topsep=2pt]
\item On a line the restriction is nonnegative of degree at most five, hence has degree at most four. By pairing conjugate roots and halving even multiplicities at real roots it is a sum of squares of polynomials of degree at most two. For two intersecting lines use the coordinate axes. Pad the two vectors of polynomials with zero entries and rotate one vector so that both values at the origin agree, which is possible because their squared lengths agree there. If the two vectors are $a(x),b(y)$ then $a(x)+b(y)-a(0)$ restricts to both. For parallel lines $x=0,1$ use $(1-x)a(y)+xb(y)$.
\item On $y=x^2$ the restriction has degree at most ten in $x$. Its squared terms have roots of degree at most five. Replace each $x^{2j+e}$ in a root by $y^jx^e$ for $e=0,1$. This gives degree at most three.
\item On $xy=1$ the polynomial $u^6T(u,u^{-1})$ has degree at most eleven and is nonnegative on the whole real line by continuity. It has degree at most ten. Divide its polynomial square roots in a sum of squares by $u^3$. Their exponents lie in $[-3,2]$, so they lift to polynomials of degree at most three using $x=u$, $y=u^{-1}$.
\item On $x^2+y^2=1$ the restriction is a nonnegative trigonometric polynomial of order $m\le5$. It equals $|A(\zeta)|^2$ on $|\zeta|=1$ for a complex polynomial $A$ of degree at most $m$. Indeed for a nonconstant restriction multiply its Laurent polynomial by $\zeta^m$. Zeros off the unit circle occur in reciprocal conjugate pairs and those on the circle have even multiplicity by nonnegativity. Taking one root from each pair and half of each circle multiplicity gives the claimed factor up to a positive constant, fixed by evaluation at a nonzero value. Now multiply $A$ by $\zeta^{-2}$ without changing the modulus. The exponents lie in $[-2,3]$. Use $\zeta=x+iy$, $\zeta^{-1}=x-iy$ and take real and imaginary parts.
\end{itemize}
For a genuine quadratic $g$, the difference of $T$ and that sum of squares is divisible by $g$ and has degree at most six. For two lines this follows by divisibility by each factor. For a parabola or hyperbola it follows from the indicated substitutions, whose kernels are $(y-x^2)$ and $(xy-1)$. For the circle divide by $y^2+x^2-1$ in $y$ and test both signs of $y$ for $|x|<1$. Thus the quotient has degree at most four. For a single line the difference has degree at most five, again giving quotient degree at most four. Equation~\eqref{two:qkill} now proves \eqref{two:qonconic}.

\paragraph{Finitely many affine zeros.}
Suppose $U\ne0$ and $Z_{\rm aff}$ is finite, possibly empty. We show that it has at most four points and that the restriction of $\Lambda_0$ to degrees at most five is a nonnegative combination of point evaluations there. This suffices for \eqref{two:qH1}--\eqref{two:qH2}. Indeed take $H=Br^4+H_3$, where $H_3$ of degree at most three interpolates $h_0-Br^4$ on these points. One can interpolate in any linear coordinate separating the points.

First suppose $\dim U=1$. The generator has constant sign, since the complement of a finite subset of the plane is connected. Up to sign it is a sum of affine linear squares by completing the square. By \eqref{two:qkill} its value under $\Lambda_0$ is zero, so each affine linear factor $l$ satisfies $\Lambda_0(l^2)=0$, hence $\Lambda_0(la)=0$ for $\deg a\le4$. The common zero set of these affine forms is empty or a single point. If it is a point, the forms span the two translated coordinates and the assertion follows by subtracting the value at that point. If it is empty, the forms span the constant one, so $\Lambda_0(1)=0$. Cauchy--Schwarz then kills all moments through degree four and hence also degree five, using $\Lambda_0(x^2)=\Lambda_0(y^2)=0$.

For $\dim U\ge2$, if the homogenized forms have a common complex factor, it must be a real linear factor up to scaling. A common quadratic factor, or a nonreal linear factor together with its conjugate, would force dimension one. In the finite affine case the common factor must be $t$. Then $U$ consists of affine linear forms, already covered by the linear argument above.

It remains to consider the case without a common factor. Choose two coprime real quadratic forms $G_1,G_2$ from the homogenized space. To do so, fix any nonzero member and choose a second outside the finitely many proper linear subspaces of members divisible by one of its complex irreducible factors. Let
\[
           A=\R[x,y,t]/(G_1,G_2),\qquad A_j=\text{its degree $j$ part}.
\]
We have $\dim A_j=4$ for $j\ge2$. Indeed, if $S_j$ is the space of degree $j$ forms, zero in negative degrees, then the dimension is $\dim S_j-2\dim S_{j-2}+\dim S_{j-4}$ since every relation between the two coprime forms is a multiple of $(G_2,-G_1)$. This also holds over $\C$. Thus there are at most four distinct common complex projective zeros. Otherwise evaluation on five distinct representatives would have rank five already in degree four by products of separating linear forms.

Choose a real linear form $l$ avoiding those projective zeros. Multiplication by $l$ maps $A_j$ isomorphically to $A_{j+1}$ for $j\ge2$. Indeed on the line $l=0$ the two binary quadratic forms have no common complex zero and are coprime. Their linear multiples span all binary cubics by dimension and the absence of a degree-one relation, hence their ideal contains every binary form of degree at least three. This proves surjectivity, and the dimensions agree.

By \eqref{two:qkill}, the map $\Phi(F)=\Lambda_0(F(x,y,1))$ on forms of degree six descends to $A_6$. Define on $A_2$ the positive semidefinite bilinear form
\[
                         \langle a,b\rangle=\Phi(l^2ab).
\]
For $v=x,y,t$ let $M_v$ on $A_2$ be defined by $lM_v a=va$ in $A_3$. The operators commute since $l^2 M_v M_w a=vw a=l^2 M_w M_v a$ in $A_4$ and multiplication by $l^2$ is injective on $A_2$. They are self-adjoint since $\Phi(l^2(M_va)b)=\Phi(lvab)$. They therefore preserve the null space of the form. On the quotient by that null space they have a joint orthonormal eigenbasis (the zero quotient gives the empty sum). The joint eigenvalues $\xi\in\R^3$ satisfy $G_1(\xi)=G_2(\xi)=0$ and $l(\xi)=1$, by the defining multiplication identities.

For any form $F$ of degree six,
\[
               \Phi(F)=\langle l^2,F(M_x,M_y,M_t)l^2\rangle
                      =\sum_\xi w_\xi F(\xi),\qquad w_\xi\ge0.
\]
For the first equality multiply $F(M)l^2$ by $l^6$ to obtain $Fl^2$ in $A_8$, then cancel $l^2$ by injectivity to get $l^4F(M)l^2=F$ in $A_6$. The second equality follows by diagonalization. Homogenizing any polynomial of degree at most five to degree six kills all terms with $\xi_t=0$. Each remaining term is evaluation at $(\xi_x,\xi_y)/\xi_t$ with weight $w_\xi\xi_t^6$. Finally \eqref{two:qkill} applied to $g^2$ for a basis of $U$ ensures that all positive weights lie on $Z_{\rm aff}$. This proves the assertion, including when there are no affine real zeros.

\paragraph{A double line or a common line.}
The remaining cases are a single doubled affine line, or $\dim U\ge2$ with infinitely many real affine zeros. In the latter case the preceding coprime argument shows that all the forms have a common real linear factor cutting out an affine line. After an orthogonal change of $x,y$ write this factor as $x-ct$. Then the homogenized space equals $(x-ct)V$, where $V$ consists of linear forms. For the double line $V$ is the span of $x-ct$. In all other cases $\dim V\ge2$, so the common projective zero set of $V$ is empty or a single point $P$.

Let $I_\infty=[0:1:0]$. By \eqref{two:qdir}, $h_0(0,1)=0$, so $H_*(x,y)=h_0(c,y)$ has degree at most four. Its value after homogenization at $(0,1,0)$ is $c\partial_xh_0(0,1)$. Choose
\[
                    H=H_*+(x-c)J,\qquad \deg J\le3.
\]
We arrange \eqref{two:qH1} and \eqref{two:qH2} away from $I_\infty$ as follows.
\begin{itemize}[leftmargin=1.5em,itemsep=2pt,topsep=2pt]
\item For the double line, $\Lambda_0((x-c)^2)=0$ by \eqref{two:qkill}. Thus $\Lambda_0$ kills $(x-c)$ times any polynomial of degree at most four, including $H-h_0$. Take $J=0$.
\item If $P$ is finite, choose $J$ constant so $(H-h_0)/(x-c)$ vanishes at $P$, using the polynomial quotient even if $P$ lies on the line. This quotient has degree at most four and is a sum of the two translated coordinates at $P$ times polynomials of degree at most three. Those coordinates span the dehomogenized $V$. Thus \eqref{two:qkill} gives $\Lambda_0(H-h_0)=0$ and $H=h_0$ on $Z_{\rm aff}$.
\item If $P$ is absent or at infinity, $t\in V$. Thus $x-c\in U$ and \eqref{two:qkill} applies to $H-h_0$. If $P=[v:0]\ne I_\infty$, choose a homogeneous cubic $J$ giving $H^{\rm h}(v,0)=B\norm v^4$, possible because $v_x\ne0$. Otherwise take $J=0$.
\end{itemize}

It remains to prove \eqref{two:qH2} at $I_\infty$. By homogeneity work in the chart $y=1$. Write $t=t_\alpha\to0$, $x=w+ct$ with $w=w_\alpha\to0$, and put
\[
        F(s)=q_\alpha^{\rm h}(w+cs,1,s),\quad
        b_\alpha=h_\alpha(w,1),\quad L=c\partial_x h_0(0,1).
\]
Here $F$ depends on $\alpha$. We need $\liminf F(t)/\alpha\ge-L$ because $H^{\rm h}(w+ct,1,t)\to L$. By \eqref{two:qrepair}, $F(s)\ge-C\alpha$ for $|s|\le1$. It suffices to study a subsequence with $F(t)=O(\alpha)$. The limiting polynomial $q_0^{\rm h}(cs,1,s)$ vanishes identically since all its squared terms vanish on the line. Consequently $\sup_{|s|\le1}|F''(s)|=o(1)$. We claim that $F'(t)=o(\sqrt{\alpha})$. Indeed, for any fixed $A>0$ the lower bounds at $t\pm A\sqrt{\alpha}$ and Taylor's formula give
\[
          |F'(t)|/\sqrt{\alpha}\ \le\ C'/A+(A/2)\sup_{|s|\le1}|F''(s)|.
\]
First take a limit superior, then let $A$ tend to infinity.

For every sequence $s\to0$, $s\ne0$, apply \eqref{two:qpositive} at $((w+cs)/s,1/s)$ and multiply by $s^4/\alpha$. Expand $h_\alpha(w+cs,1)$ at $w$. We obtain
\begin{equation}\label{two:qvalley}
              F(s)/\alpha+b_\alpha/s+L+o(1)\ \ge\ -C\alpha/s^2 .
\end{equation}
Pass to a further subsequence so that $|t|/\sqrt{\alpha}$ is bounded or tends to infinity.
\begin{itemize}[leftmargin=1.5em,itemsep=2pt,topsep=2pt]
\item In the bounded case take $s=\pm A\sqrt{\alpha}$ with $b_\alpha/s\le0$. For fixed $A$, $F(s)=F(t)+o(\alpha)$ by the derivative bounds. Hence $\liminf F(t)/\alpha\ge-L-C/A^2$. Let $A$ tend to infinity.
\item In the unbounded case take $s=\pm A\alpha/|t|$ with $b_\alpha/s\le0$. Now $s=o(|t|)$ and $F(s)=o(t^2)$ by the same derivative bounds. Multiply \eqref{two:qvalley} by $|s|$ to get $|b_\alpha|\le o(|t|)+C|t|/A$ for each fixed $A$. Thus $b_\alpha=o(|t|)$. Taking $s=t$ in \eqref{two:qvalley} yields $\liminf F(t)/\alpha\ge-L$.
\end{itemize}
This proves \eqref{two:qH2}. The alternatives are exhaustive, so \eqref{two:qbad} is impossible and $D(\alpha)=o(\alpha)$.

\paragraph{From the limit to a power.}
The graph of $d(\alpha)=D(\alpha)/\alpha$ on $0<\alpha\le1$ is semialgebraic by the Tarski--Seidenberg theorem~\cite{TarskiSeidenberg}. All coefficient constraints, positivity for all real $x,y$, the moment matrix inequalities, and attainment and optimality of the maximum have finite descriptions with real polynomial equalities, inequalities and quantifiers.

For completeness, write the resulting description of the graph as a Boolean combination of sign conditions on finitely many nonzero polynomials. Some polynomial vanishes at each graph point, since otherwise the graph would contain a neighborhood of that point. Their product thus gives a nonzero polynomial $P(a,b)$ vanishing at $(\alpha,d(\alpha))$. Remove its maximal power of $a$ so that $P(0,b)$ is a nonzero polynomial. Since $d(\alpha)\to0$, this polynomial has a zero of finite order $m\ge1$ at $b=0$. Consequently for small $\alpha$,
\[
   c\,d(\alpha)^m\le |P(0,d(\alpha))|
          =|P(0,d(\alpha))-P(\alpha,d(\alpha))|\le C\alpha .
\]
This gives Lemma~\ref{two:uniform} with $\eta=1/m$ after enlargement of the constant on the remaining compact interval. 
\end{proof}
\subsubsection{A uniform Taylor estimate}
Let $f$ be nonnegative with a bounded $C^6$ norm on a fixed ball around zero in $\R^2$. Write $[f]_j$ for its homogeneous Taylor term of order $j$ and $T_jf$ for the Taylor polynomial of degree $j$. Suppose that
\[
      \max_{0\le j\le3}\norm{[f]_j}_{\rm coeff}^{1/(4-j)}
           \le\alpha\le1,\qquad \alpha>0 .
\]
There is a fixed $A\ge1$ such that $T_5f(z)+A\norm z^6\ge0$ on the whole plane. Use Taylor's theorem inside the ball and the coefficient bounds outside. Apply Lemma~\ref{two:uniform} to
\[
       p(z)=\frac{T_5 f(\alpha z)}{A\alpha^4}+\alpha^2r^6 .
\]
The assumed inequalities bound the rescaled coefficients through order three, the $C^6$ bound controls order four, and the degree-five part is $\alpha[f]_5(z)/A$. Substituting $sz/\alpha$ and multiplying by $A\alpha^4$ gives, for $0<s\le\alpha$,
\begin{equation}\label{two:qtaylor}
       T_5f(sz)+A s^6r^6+C\alpha^{5+\eta}
              \big(1+(s/\alpha)^2r^2\big)^4 \in \Sigma_4 .
\end{equation}

To handle arbitrary lower coefficients suppose that \(f\) has a uniformly bounded holomorphic extension to a fixed complex ball in the complexified real coordinates, and that \(f\ge0\) on the real ball. For some fixed integer \(J\ge8\), a constant \(C\) and \(\varepsilon>0\) depending only on these bounds, we claim that for \(0<s\le1\) there is a sum of squares \(S\) of real polynomials of degree at most \(J\) satisfying
\begin{equation}\label{two:tay}
              \|T_5 f(s\,\cdot)-S\|_{\rm coeff}\le C s^{5+\varepsilon}.
\end{equation}
Here the norm is again the sum of absolute coefficients. Put
\[
  \rho=\max_{0\le j\le3}\|[f]_j\|_{\rm coeff}^{1/(4-j)},\qquad
  \theta=\frac{\eta}{2(5+\eta)},\qquad
  \alpha=s^{1-\theta},\qquad \varepsilon=\eta/2,
\]
where \(\eta\) is the uniform exponent from \eqref{two:qtaylor}. If \(\rho\le\alpha\), the correction in \eqref{two:qtaylor} has norm \(O(s^6+\alpha^{5+\eta})=O(s^{5+\varepsilon})\).

For \(\rho>\alpha\), set $g(z)=\rho^{-4}f(\rho z)$. These functions are uniformly bounded on a smaller fixed complex ball. Indeed $\rho$ is bounded above, the first four terms are controlled by definition, and the remaining coefficients are bounded by a geometric sequence by Cauchy's estimate.

There is a uniform $\eta_0>0$ such that either $g(0)\ge\eta_0$ or some second directional derivative at zero is at least $\eta_0$. Otherwise a convergent subsequence on a smaller ball would have a nonnegative limit with value zero and Hessian negative semidefinite at zero. At a minimum its gradient vanishes and its Hessian is positive semidefinite, so the Hessian is zero. Its cubic term must vanish by testing both signs. This contradicts the fact that at least one of the first four coefficient norms of $g$ equals one.

After an orthogonal change of variables, on a uniform neighborhood we can therefore write
\[
             g(x,y)=B(x,y)^2+h(y),\qquad h(y)\ge0
\]
with uniformly bounded holomorphic extensions of both functions on a smaller fixed ball. If $g(0)$ is bounded below, take its local square root and $h=0$. Otherwise reduce the value threshold further while keeping the second derivative threshold. The gradient at zero is $O(\sqrt{g(0)})$ by nonnegativity and the second derivative bound. Choose the $x$ direction with $g_{xx}(0)\ge\eta_0$. The equation $g_x(\xi(y),y)=0$ has a uniform analytic solution near zero. Indeed $x\mapsto x-g_x(x,y)/g_{xx}(0)$ is a contraction on a small complex disc by the uniform third derivative bound. It maps the disc into itself by smallness of $g_x(0,0)$ and of $y$. Set $h(y)=g(\xi(y),y)$ and
\[
 B(x,y)=(x-\xi(y))\sqrt{\int_0^1(1-t)g_{xx}(\xi(y)+t(x-\xi(y)),y)\,\dif t}.
\]
The integral stays uniformly close to $g_{xx}(0)/2$ on the smaller ball. All functions are real on real inputs.

For every even $J\ge8$, the univariate polynomial $T_{J-1} h(y)+C^J y^J$ is nonnegative everywhere for a uniform $C$. Use the analytic Taylor remainder inside half the fixed radius and bound the lower coefficients geometrically outside. A nonnegative univariate polynomial is a sum of squares by factorization. Hence
\[
 S_J=(T_{J-1}B)^2+T_{J-1}h+C^J y^J
\]
is a sum of squares, agrees with $g$ through order $J-1$, and has coefficient norm at most $C_1^J$. Returning to the original real coordinates costs at most another exponential in $J$.

Choose \(J\) even with \(J\ge8\) and \(4+\theta(J-4)\ge5+\varepsilon\), and set \(S(z)=\rho^4 S_J(sz/\rho)\). Through degree five its coefficients are exact. At degrees \(6\le j<J\) the coefficients cost \(O_J(s^j)\) by the Taylor bounds on \(f\). Since \(s/\rho\le1\), the remaining cost is \(O_J(s^J\rho^{4-J})=O_J(s^{4+\theta(J-4)})\). This proves \eqref{two:tay}.

\subsubsection{From the local polynomial to the particle marginal}

Let \(H\) be any Hermitian contraction on \(\operatorname{Sym}^k\C^2\), let
\(c_H=\min_{\|u\|=1}\Tr(HP_u^{\otimes k})\), and set \(s=\sqrt k/n\).
We prove
\begin{equation}\label{two:dual}
                 \Tr(HX_k)-c_H\ge-C s^{5+\varepsilon}.
\end{equation}
This suffices by separation of \(X_k\) from the sum of the compact convex hull of powers and the closed trace ball of radius \(Cs^{5+\varepsilon}\).

At a unit center $x=(x_1,x_2)$ use the basis $x,x_\perp$ with $x_\perp=(-\bar x_2,\bar x_1)$. Express $H$ in the corresponding tensor basis. Define
\[
 b=x_\perp^*P_u x,\qquad t=x_\perp^*P_u x_\perp,\qquad
 P_u=\begin{pmatrix}1-t&\bar b\\ b&t\end{pmatrix},\qquad t=t^2+|b|^2.
\]
Write \(\boldsymbol b=(\Re b,\Im b)\). For \(z=(z_1,z_2)\) put
\[
 b^\pm=(z_1\pm \mathrm i z_2)/\sqrt k,\quad
 a=\tfrac12(1-\sqrt{1-4 b^+b^-}),\qquad
 P(z)=\begin{pmatrix}1-a& b^-\\ b^+&a\end{pmatrix},\qquad
 f_x(z)=\Tr(H P(z)^{\otimes k})-c_H.
\]
Extend \(H\) by zero on the orthogonal complement. For real \(z\) in a fixed small ball, \(P(z)\) is a rank-one orthogonal projector, so \(f_x\ge0\). In the complexified variables on a fixed smaller ball, take the branch with \(a(0)=0\). The matrix still has rank one, with \(|a|\le C\|z\|^2/k\), hence
\(\|P(z)\|_1=\|P(z)\|_{\rm F}\le1+C\|z\|^2/k\). This gives a uniform holomorphic bound for \(f_x\) independently of \(n,k,x,H\). In particular the constants and \(J\) in \eqref{two:tay} can be fixed once for the whole family.

Apply the localization and reconstruction of Section~\ref{up:reconstruction} with a trivial second block. In choosing the kernel and truncation one may use any fixed integer \(D_0\ge\max(3,J)\) in place of \(D\). Indeed the degree budget and angle estimates used only an upper bound on the mode count, and the factor \(4^D\) in compression is bounded by \(4^{D_0}\). Put \(R=10D_0\). It suffices to take \(n\ge C_1D_0\), as a larger absolute constant in \eqref{two:dual} covers the finitely many remaining pairs. Denote the one-gas localized functional by \(L_x\) and its uniform center measure by \(\dif x\).

For every monomial \(m=b^i\bar b^j t^\ell\) of weight \(w=i+j+2\ell\le 4R\),
\begin{equation}\label{two:mom}
      \int |L_x(m)|\,\dif x
      \le \left(\int L_x(|m|^2)\,\dif x\right)^{1/2}
      \le C_R n^{-w}.
\end{equation}
Indeed \(m\) has real degree at most \(2w\), so the first inequality follows from \eqref{up:re-G} with the other factor equal to one. In the invariant integrand \(|b|^2=t(1-t)\), and for ordinary rotations \(t\le\|U-I\|^2\). More precisely, $|m|^2=t^{i+j+2\ell}(1-t)^{i+j}$, so the center integral is an ordinary rotation average bounded by $\E\|U-I\|_\infty^{2w}$. This uses angle moments through $2w\le8R$ and root degree at most $8R$, both within the $50R$ budget. The integral of $L_x(1)$ is one. The same estimate applies to monomials in the two real components of \(\boldsymbol b\) by expansion.

We claim that
\begin{equation}\label{two:comparison}
 \left|\Tr(HX_k)-c_H-
       \int L_x\big[(T_5 f_x)(s n\boldsymbol b)\big]\,\dif x\right|
       \le C s^6 .
\end{equation}
We justify the replacement algebraically because \(L_x\) is only positive on the specified squares. Put \(C_x=P_x\). By \eqref{up:re-R}, it suffices to start with the polynomial
\[
 \sum_{j=0}^R [v^j]\Tr\!\left(H(C_x+v(P_u-C_x))^{\otimes k}\right)-c_H .
\]
The reconstruction error is \(O_R(s^{R+1})\) since the parameter in \eqref{up:re-R} is \(k(D_0/n)^2=D_0^2s^2\) and \(D_0\) is fixed. The dummy factor is identically one and its kernel integrates to one. Every monomial of weight \(w\) in the displayed polynomial has coefficient at most \(C_R k^{w/2}\). In fact each active slot contributes \(b,\bar b,t\) or \(-t\). If their counts are \(p,q,l,d\), respectively, there are \(p+l\) transverse slots on the ket and \(q+l\) on the bra. Compression onto the symmetric subspace costs the inverse square roots of the binomial coefficients for these two counts. Thus the absolute contribution is at most
\[
 \frac{\binom{k}{p,q,l,d,k-p-q-l-d}}
      {\sqrt{\binom{k}{p+l}\binom{k}{q+l}}}
 \le C_R k^{(p+q)/2+l+d}.
\]
Here the multinomial counts disjoint placements and \(\binom{k}{j}\ge(k/j)^j\) for \(1\le j\le k\). There are boundedly many count choices. The estimate \eqref{two:mom} therefore bounds the integrated cost of every term of weight at least six by \(C_Rs^6\).

For the remaining terms replace one occurrence of \(t\) at a time by \(|b|^2+t^2\), setting aside every term of weight at least six as soon as it occurs. Each replacement either increases weight by two or reduces the exponent of \(t\) at unchanged weight. It terminates in boundedly many steps, keeps the coefficient bound up to constants, and gives a polynomial in \(b,\bar b\) of degree at most five at integrated cost \(O_R(s^6)\). This polynomial is exactly \((T_5 f_x)(\sqrt k\,\boldsymbol b)\). Indeed the analytic solution of \(t=|b|^2+t^2\) at the origin has vanishing order two, so each discarded term vanishes through degree five after that substitution. Each omitted insertion of order \(>R\) has the same property. Evaluating the full product at \(v=1\) on this branch gives \(f_x(\sqrt k\,\boldsymbol b)\). This proves \eqref{two:comparison} without restricting the functional to a coordinate neighborhood.

Finally apply \eqref{two:tay} with \(z=n\boldsymbol b\), so \(sz=\sqrt{k}\,\boldsymbol b\). Each root after substitution has real degree at most \(2J\) in \(u\). Its square has nonnegative \(L_x\)-value. The error polynomial has degree at most \(2J\) in \(z\), with coefficient norm \(O(s^{5+\varepsilon})\). Pointwise in \(x\), bound its \(L_x\)-value in absolute value by this coefficient bound times the sum of absolute \(L_x\)-moments of all monomials through degree \(2J\) in \(n\boldsymbol b\). This sum has bounded integral by \eqref{two:mom}, so no measurable selection of the sums of squares is needed. Together with \eqref{two:comparison} this proves \eqref{two:dual}, hence \eqref{two:estimate}.

\Needspace{.33\textheight}
\section{A single lower-bound state for all retained sizes}\label{low:rates}

We prove the lower bounds in Theorems~\ref{main:full} and~\ref{main:retained}
in two stages. Here we determine the powers of the parameters by testing coherences between neighboring occupation sectors. Appendix~\ref{low:threshold} uses a different family to identify when the error tends to two.

\begin{proposition}\label{low:oneparent}
Let \(m\) be sufficiently large and \(n\ge m\). There is a real state \(X\) supported on
\(\operatorname{Sym}^n(\mathbb C^{m+1})\), fixed by every particle partial transpose, such that for each \(2\le k\le n\), with \(y=km^2/n^2\),
\[
 \inf_{\mu}\left\|X_k-\int P_u^{\otimes k}\,d\mu(u)\right\|_1
 \ \ge\ c\min\left\{1,\frac{y}{\sqrt m},\frac{y^{3/2}}{\sqrt m},y^2\right\}.
\]
The infimum is over probability laws on complex unit vectors. The law and the test may depend on \(k\). The state \(X\) is fixed once \(m,n\) are specified.
\end{proposition}

The idea is to find a cubic observable with a large value on a functional that is positive on squares up to a specified degree. The value exceeds its maximum on real unit vectors. Embedding the arguments of the cubic into a small neighborhood of one orbital gives a signed mixture of powers. We first prove the required positivity, then correct the mixture and exhibit a test valid even against complex powers.

\subsection{A cubic on the sign cube}

\begin{lemma}\label{low:cubic}
For an absolute \(\kappa>0\) and every sufficiently large \(m\), there exist
a real symmetric trilinear form \(T\) on \(\mathbb R^m\) and a real linear functional \(\mathcal L\) on functions of \(s\in\{-1,1\}^m\) with the following properties. Put \(v=s/\sqrt m\), \(B(x)=T(x,x,x)\) and \(r=\lfloor\kappa m\rfloor\). Then
\begin{equation}\label{low:signgap}
 \sup_{\substack{\|x\|=\|y\|=\|z\|=1\\x,y,z\ \mathrm{real}}}|T(x,y,z)|\le 1,
 \qquad \mathcal L B(v)\ge2,\qquad
 \mathcal L1=1,\qquad \mathcal L|p|^2\ge0\quad(\deg p\le r).
\end{equation}
\end{lemma}

We call \(r\) the root degree, since the square may have degree \(2r\). Positivity for complex coefficients follows from positivity for real ones by separating the real and imaginary parts.

The truncated expansion below is related to the pseudocalibration method of Barak et al.~\cite[Eq.~(2.2)]{BHKKMP}. For related tensor lower bounds see the statement and Boolean-to-Gaussian comparison in \cite[Theorem~1.4 and Appendix~C]{HKPRSS} and the Gaussian result in \cite[Corollary~1.4]{PRtensor}. Here we need a constant gap at root degree proportional to \(m\). We prove positivity at that degree directly by tracking the negative part of a weighted matrix as the signs are revealed.

\paragraph{The random tensor.}

Choose independent uniform signs \(\varepsilon_e\) on the unordered triples \(e\) of distinct elements of \([m]=\{1,\ldots,m\}\). Define a real symmetric trilinear form \(T\) and its cubic \(B\) by
\[
 T_{ijk}=\begin{cases}
  \varepsilon_{\{i,j,k\}}/(K_0\sqrt m),& i,j,k\text{ distinct},\\
  0,&\text{otherwise},
 \end{cases}
 \qquad K_0=32,\qquad B(x)=T(x,x,x).
\]

For fixed real unit arguments the sum of squared sign coefficients of \(K_0T(x,y,z)\) is at most \(6/m\). Apply Cauchy--Schwarz to the six permutations and sum the ordered squared products, whose unrestricted sum is one. For \(Z=K_0T(x,y,z)\), independence and \(\cosh t\le e^{t^2/2}\) give \(\mathbb E e^{\lambda Z}\le e^{3\lambda^2/m}\). Applying Markov's inequality at \(\lambda=16m/6\) to \(Z\) and \(-Z\) yields \(\mathbb P(|Z|>16)\le 2e^{-16^2m/12}\). A maximal \(1/6\)-separated set on the sphere is a net of size at most \(13^m\) by packing balls of radius \(1/12\). The union bound on three nets costs \(13^{3m}\), leaving failure probability \(o(1)\). Changing the three arguments successively costs at most \(3(1/6)\) times the full norm. Thus \(K_0T\) has norm at most 32.

\subsubsection*{Revealing half the signs}

We use a signed weight and bound the negative part of its moment matrix. A small amount of uniform mass then restores positivity up to the required degree.

Write \(\mathbb E_s\) for uniform cube averaging. The characters \(\chi_A(s)=\prod_{i\in A}s_i\) satisfy
\[
 \chi_A\chi_B=\chi_{A\triangle B},\qquad
 \mathbb E_s\chi_A\chi_B=\mathbf1_{A=B},\qquad
 \widehat W(A)=\mathbb E_s W(s)\chi_A(s),
\]
where \(\triangle\) denotes symmetric difference. On the cube \(s_i^2=1\), so any polynomial of degree at most \(j\) is a linear combination of characters with \(|A|\le j\).

Call each triple an edge. Order the \(M=\binom m3\) edges uniformly at random, independently of the signs. Reveal the edges and their signs one at a time up to \(J=\lfloor M/2\rfloor\). Write \(\mathcal E_t\) for the first \(t\) edges. Stopping halfway will keep the average over the remaining edges under control.

Choose \(b,\delta,\kappa\) once, independently of \(m\), and set the step size \(h\) and cutoffs \(L,r\) as follows.
\[
 b=256,\qquad h=b/m,\qquad \delta=10^{-48},\qquad
 L=\lfloor\delta m\rfloor,\qquad \kappa=\delta/512,\qquad r=\lfloor\kappa m\rfloor .
\]
For \(U\subseteq\mathcal E_t\) put \(\varepsilon_U=\prod_{e\in U}\varepsilon_e\) and let \(\partial U\) be the set of vertices occurring an odd number of times in \(U\). Define, for every \(\ell\ge0\),
\[
 W_{t,\ell}=h^\ell\!\!\sum_{\substack{U\subseteq\mathcal E_t\\ |U|=\ell}}
         \varepsilon_U\chi_{\partial U},\qquad
 W_t=\sum_{\ell=0}^L W_{t,\ell}.
\]
Thus \(W_{t,0}=1\). These are the terms through order \(L\) in the expansion of \(\prod_{e\in\mathcal E_t}(1+h\varepsilon_e\chi_e)\). The order \(\ell\) counts edges. The character degree \(|\partial U|\) counts vertices left after cancellations. For example, two edges sharing two vertices give order two and character degree two, while two disjoint edges give order two and degree six.

The first order \(W_{J,1}=h\sum_{e\in\mathcal E_J}\varepsilon_e\chi_e\) is aligned with the cubic. Its inner product with the full signed sum of triples is \(hJ\), of order \(m^2\). This is exactly the scale we need, since
\[
 B(s/\sqrt m)=\frac{6}{K_0m^2}\sum_e\varepsilon_e\chi_e(s).
\]
Keeping the entire product would give a positive weight for \(h<1\), hence a probability law after normalization. Truncation permits the gap in~\eqref{low:signgap}, but forces us to prove positivity on squares separately.

\paragraph{Weighting the moment matrix.}

For a real weight \(W\) form \(\mathsf M(W)_{AB}=\widehat W(A\triangle B)\) on \(|A|,|B|\le L\). If \(p=\sum_{|A|\le L}c_A\chi_A\), then
\[
 c^*\mathsf M(W)c=\mathbb E_s W|p|^2 .
\]
We seek positivity only on indices through degree \(r<L\). Work first with the larger matrix
\[
 u=10^{-3},\qquad q^2=u\sqrt\delta=10^{-27},\qquad
 D_{AA}=q^{|A|},\qquad S_t=D\mathsf M(W_t)D ,
\]
where \(D\) is diagonal and \(q>0\). The weights suppress rows and columns near degree \(L\). We will undo them only through degree \(r\), where the cost is small enough to preserve exponential decay.

\subsubsection*{How one new sign affects positivity}

For real symmetric \(S\) let \(S_-\) replace each eigenvalue \(\lambda\) by \(\max(0,-\lambda)\). Write \(F(S)=\|S_-\|_{\mathrm F}^2\), the squared Frobenius distance to the positive semidefinite cone. Indeed, in an eigenbasis of \(S\) a positive semidefinite approximant has nonnegative diagonal and its off-diagonal entries only increase the cost.

\paragraph{A matrix estimate without a spectral gap.}

Let \(Y=SX+E\) be symmetric, with \(X,E\) arbitrary real matrices. Let \(P\) project onto the negative eigenspace of \(S\) and \(Q=I-P\). For \(h\ge0\), \(h\|X\|_{\mathrm{op}}\le1/2\) and a fresh fair sign \(\epsilon\),
\begin{equation}\label{low:b3}
 \mathbb E_\epsilon F(S+h\epsilon Y)
 \le F(S)+4h^2\|PSX\|_{\mathrm F}^2+4h^2\|E\|_{\mathrm F}^2 .
\end{equation}
The term involving \(PSX\) vanishes if \(S\succeq0\). Thus the additive error \(E\) alone can start a loss of positivity. To prove~\eqref{low:b3}, put \(H=S+h\epsilon Y\). Approximate \(H\) by the positive part of its \(Q\) block, extended by zero. The squared error is
\[
 \|PHP\|_{\mathrm F}^2+2\|PHQ\|_{\mathrm F}^2+F(QHQ).
\]
Since \(PSQ=0\) and \(\mathbb E_\epsilon\epsilon=0\), the first two terms have expectation
\[
 \begin{aligned}
 F(S)+h^2\big(\|PYP\|_{\mathrm F}^2+2\|PYQ\|_{\mathrm F}^2\big)
 &\le F(S)+2h^2\|PY\|_{\mathrm F}^2\\
 &\le F(S)+4h^2\big(\|PSX\|_{\mathrm F}^2+\|PE\|_{\mathrm F}^2\big).
 \end{aligned}
\]
On the range of \(Q\) write \(A=QSQ\succeq0,\ X_0=QXQ,\ E_0=QEQ\). Because \(QSP=0\), the last block is \(A+h\epsilon(AX_0+E_0)\). For a unit eigenvector \(v\) at \(\lambda<0\), use the transpose of this symmetric block to put \(A\) next to \(v\). This gives
\[
 (A-\lambda I)v=-h\epsilon(X_0^\top Av+E_0^\top v),\qquad
 \|(A-\lambda I)v\|\le\tfrac12\|Av\|+h\|E_0^\top v\|.
\]
The squared norm on the left is \(\|Av\|^2-2\lambda\langle v,Av\rangle+\lambda^2\ge\|Av\|^2+\lambda^2\). Absorbing the term \(\tfrac12\|Av\|\) gives \(\|(A-\lambda I)v\|\le2h\|E_0^\top v\|\), so \(|\lambda|\le2h\|E_0^\top v\|\). Summing squares over an orthonormal negative eigenbasis yields \(F(QHQ)\le4h^2\|QEQ\|_{\mathrm F}^2\). Now \(\|PE\|_{\mathrm F}^2+\|QEQ\|_{\mathrm F}^2\le\|E\|_{\mathrm F}^2\), proving~\eqref{low:b3}.

\paragraph{The exact update and its two errors.}

Fix the past and the next edge \(e\), before revealing its sign. A new subset containing \(e\) can use at most \(L-1\) old edges. Thus
\[
 W_{t+1}=W_t+h\varepsilon_e\chi_e(W_t-W_{t,L}).
\]
By linearity,
\[
 S_{t+1}=S_t+h\varepsilon_eY_e,\qquad
 Y_e=D\mathsf M\big(\chi_e(W_t-W_{t,L})\big)D .
\]
For each column \(B\) write \(B'=B\triangle e\). Send its basis vector by \(X_e\) to \(q^{|B|-|B'|}\) times the vector at \(B'\) if \(|B'|\le L\), and to zero otherwise. The factor converts the column weight \(q^{|B'|}\) to \(q^{|B|}\). In fact,
\[
 (S_t X_e)_{AB}=\mathbf1_{|B'|\le L}\,q^{|A|+|B|}\widehat W_t(A\triangle B'),
 \qquad
 \widehat{\chi_e W_t}(A\triangle B)=\widehat W_t(A\triangle B').
\]
Subtracting the shifted column from \(Y_e\) gives \(Y_e=S_tX_e+E_e\), where
\begin{equation}\label{low:b4}
 \frac{(E_e)_{AB}}{q^{|A|+|B|}}=
 \begin{cases}
 -\widehat W_{t,L}(A\triangle B'), & |B'|\le L,\\[2pt]
 \displaystyle\sum_{\ell<L}\widehat W_{t,\ell}(A\triangle B'), & |B'|>L .
 \end{cases}
\end{equation}

\paragraph{Why the row average is small.}

On all subsets, \(B\mapsto B\triangle e\) is an involution that changes size by at most three. Hence \(\|X_e\|_{\mathrm{op}}\le q^{-3}\) and \(h\|X_e\|_{\mathrm{op}}\le1/2\) for large \(m\). Distinct rows have disjoint support, so \(X_eX_e^\top\) is diagonal with nonnegative entries. Row \(A\) can receive only column \(A\triangle e\). Its squared norm is zero if that column is missing, and otherwise equals
\[
 q^{2(|A\triangle e|-|A|)}=q^{6-4|A\cap e|}.
\]
In particular the empty row has squared norm \(q^6\) for \(L\ge3\), whereas the empty column has squared norm \(q^{-6}\). This distinction matters because the empty column alone prevents a small estimate for \(X_e^\top X_e\).

For a uniform triple among all \(M\), the probability of exactly \(j\) hits in \(A\) is at most \(\binom3j\delta^j\). Indeed, there are \(\binom3j\) choices of positions, and the chance that prescribed positions hit \(A\) is at most \((|A|/m)^j\) by sampling without replacement. Conditional on the past \(\mathcal F_t\) of revealed edges and signs, the next edge is uniform on the remaining set. At least half the edges remain, so the average of a nonnegative quantity increases by at most a factor two. Thus
\begin{equation}\label{low:b5}
 \mathbb E[X_eX_e^\top\mid\mathcal F_t]
 \preceq 2(q^2+\delta/q^2)^3 I=C_u\delta^{3/2}I,\qquad C_u=2(u+1/u)^3.
\end{equation}
With \(P\) the negative spectral projection of \(S_t\), both \(S_t\) and \(P\) are fixed given \(\mathcal F_t\). The identities
\[
 \|PS_tX_e\|_{\mathrm F}^2=\operatorname{tr}(S_tPS_t X_eX_e^\top),
 \qquad S_tPS_t\succeq0,\qquad \operatorname{tr}(S_tPS_t)=F(S_t)
\]
and~\eqref{low:b5} therefore give
\[
 \mathbb E[\|PS_tX_e\|_{\mathrm F}^2\mid\mathcal F_t]\le C_u\delta^{3/2}F(S_t).
\]

\subsubsection*{Both errors are small in mean square}

For \(0\le t\le J\), fix the exposed edge set \(U=\mathcal E_t\) and average over its signs \(\sigma=(\varepsilon_f)_{f\in U}\). For the update at \(t<J\) we also fix the next edge \(e\notin U\). In~\eqref{low:b5} the signs were fixed and the edge was random. We combine the two averages below.

\paragraph{Count edge sets with a prescribed boundary.}

Two distinct subsets of \(U\) give orthogonal sign products, since some edge occurs in exactly one of them. This holds even when their vertex boundaries coincide. In particular different orders are orthogonal, and for every \(C\subseteq[m]\),
\begin{equation}\label{low:b6}
 \mathbb E_\sigma|\widehat W_{t,\ell}(C)|^2
  =h^{2\ell}\#\{V\subseteq U: |V|=\ell,\ \partial V=C\}.
\end{equation}
To sum the squared entries over all character degrees, put
\[
 G_\ell(x,y)=\sum_{A,B\subseteq[m]}x^{|A|}y^{|B|}
     \mathbb E_\sigma|\widehat W_{t,\ell}(A\triangle B)|^2,
 \qquad x,y\ge0.
\]
At a vertex outside \(C=A\triangle B\), membership in \(A,B\) agrees, giving weight \(1+xy\). At a vertex in \(C\), exactly one set contains it, giving weight \(x+y\). Thus with \(\alpha=1+xy\) and \(\omega=x+y\),
\[
 \sum_{A\triangle B=C}x^{|A|}y^{|B|}=\alpha^{m-|C|}\omega^{|C|},
 \qquad
 G_\ell=h^{2\ell}\!\!\sum_{\substack{V\subseteq U\\ |V|=\ell}}
          \alpha^{m-|\partial V|}\omega^{|\partial V|}.
\]
Each such \(V\) gives exactly \(6^\ell\ell!\) words of length \(3\ell\) by ordering its edges and the three vertices of each edge. The vertices of odd multiplicity form \(\partial V\). Since all weights are nonnegative, we may enlarge the count to all words on \([m]\), allowing repetitions, then divide by \(6^\ell\ell!\).

For example, the edges \(\{1,2,3\},\{1,2,4\}\) give \(2!\,6^2\) words with odd multiplicities on \(\{3,4\}\). The enlarged count includes \((1,1,3,2,2,4)\), with the same parity but invalid triples.

A vertex appearing \(j\) times contributes \(\alpha z^j/j!\) for even \(j\) and \(\omega z^j/j!\) for odd \(j\). Summing over \(j\) gives \(\alpha\cosh z+\omega\sinh z\). Multiply over the \(m\) vertices and take the coefficient of \(z^{3\ell}\). For multiplicities \(j_1+\cdots+j_m=3\ell\), multiplying by \((3\ell)!\) gives the word count \((3\ell)!/(j_1!\cdots j_m!)\). Hence
\[
 G_\ell(x,y)\le
 \frac{h^{2\ell}(3\ell)!}{6^\ell\ell!}
 [z^{3\ell}]\big(\alpha\cosh z+\omega\sinh z\big)^m .
\]
For a single prescribed boundary \(C\), force each letter in \(C\) to have odd multiplicity and every other letter to have even multiplicity. The same count gives
\[
 \mathbb E_\sigma|\widehat W_{t,\ell}(C)|^2
 \le\frac{h^{2\ell}(3\ell)!}{6^\ell\ell!}
 [z^{3\ell}]\Big((\cosh z)^{m-|C|}(\sinh z)^{|C|}\Big).
\]

Both series have nonnegative coefficients, so \([z^{3\ell}]f(z)\le f(w)/w^{3\ell}\) for either series at any \(w>0\). For the first one, Cauchy--Schwarz gives
\[
 (\alpha\cosh w+\omega\sinh w)^2
 \le(\alpha^2+\omega^2)\cosh(2w)
 \le(\alpha^2+\omega^2)e^{2w^2}.
\]
Here \(\cosh^2w+\sinh^2w=\cosh(2w)\). In the second series each factor is at most \(\cosh w\le e^{w^2/2}\), so \(e^{mw^2}\) bounds the product. For \(\ell\ge1\) choose \(w^2=3\ell/(2m)\) to minimize \(e^{mw^2}/w^{3\ell}\). Since \((3\ell)!/\ell!\le(3\ell)^{2\ell}\) and \(h=b/m\), the common factor is bounded by
\[
 \frac{h^{2\ell}(3\ell)!}{6^\ell\ell!}\frac{e^{mw^2}}{w^{3\ell}}
 \le\left(\sqrt{2/3}\,e^{3/2}b^2\sqrt{\ell/m}\right)^\ell=:p_\ell .
\]
Set \(p_0=1\). Using \(\alpha^2+\omega^2=(1+xy)^2+(x+y)^2\) and \(G_0=(1+xy)^m\), we obtain for all \(\ell\ge0\)
\begin{equation}\label{low:b7}
 \begin{aligned}
 G_\ell(x,y)&\le p_\ell(1+x^2+y^2+4xy+x^2y^2)^{m/2},\\
 \mathbb E_\sigma|\widehat W_{t,\ell}(C)|^2&\le p_\ell .
 \end{aligned}
\end{equation}

\paragraph{Bounding both sources of error.}

For \(1\le\ell\le L+1\) and large \(m\), we have \(\ell/m\le2\delta\). Thus \(p_\ell\le(10^{-18})^\ell\) since \(\sqrt{2/3}\,e^{3/2}<4\) and \(4b^2\sqrt{2\delta}<10^{-18}\). Hence \(\sum_{\ell=0}^{L+1}p_\ell\le2\). Put \(x=q^2\). For \(y=x\) or \(256x\), the logarithm of the factor multiplying \(p_\ell\) in~\eqref{low:b7} is at most
\[
 \tfrac12(1+256^2+4\cdot256+1)u^2\delta m<L/20
\]
for large \(m\), since \(x^2=u^2\delta\), \(256^2x^2<1\), and \(\log(1+t)\le t\).

Now sum~\eqref{low:b4} in squared Frobenius norm. Reindexing \(B\) by \(B'=B\triangle e\) is injective and \(q^{2|B|}\le q^{-6}x^{|B'|}\). The two cases have disjoint columns.

For \(|B'|>L\), orthogonality removes all cross terms between orders \(\ell<L\) after averaging over \(\sigma\). Use \(x^{|B'|}\le256^{-L}(256x)^{|B'|}\) to bound the sum over these columns. For \(|B'|\le L\), only order \(L\) occurs. Enlarging both sums to all pairs of character indices gives
\begin{equation}\label{low:b8}
 \begin{aligned}
 \mathbb E_\sigma\|E_e\|_{\mathrm F}^2
 &\le q^{-6}\left(256^{-L}\sum_{\ell<L}G_\ell(x,256x)+G_L(x,x)\right)\\
 &\le q^{-6}e^{L/20}\left(2\cdot256^{-L}+p_L\right)\le e^{-4L}.
 \end{aligned}
\end{equation}
Here \(q^{-6}=10^{81}\) is fixed and \(\log256>5\). The sum already includes all rows and columns.

\subsubsection*{Averaging and removal of the weights}

The matrix \(S_t\) depends only on the signed set \((U,\sigma)\) of exposed edges. Thus \(R_t=\mathbb E F(S_t)\) is a uniform average over \(\binom Mt 2^t\) signed sets. Given \(U\) with \(t<J\), draw \(\sigma\) uniformly from the \(2^t\) sign assignments and \(e\) independently and uniformly from the \(M-t\) unused edges.

Adjoining \(e\) with its sign produces a uniform signed set of size \(t+1\). Indeed, each resulting set has exactly \(t+1\) predecessors, one for each choice of the edge to delete, and
\[
 \binom Mt 2^t(M-t)\,2=(t+1)\binom M{t+1}2^{t+1}.
\]
Apply~\eqref{low:b3} to the fresh fair sign \(\varepsilon_e\) with \(U,\sigma,e\) fixed. By the count above, averaging over \(U,\sigma,e\) gives \(R_{t+1}\) on the left. Summing the two terms on the right in different orders gives
\[
 \begin{aligned}
 R_{t+1}\le R_t
 &+4h^2\mathbb E_U\!\left[\frac1{2^t}\sum_\sigma
       \frac1{M-t}\sum_{e\notin U}\|PS_t X_e\|_{\mathrm F}^2\right]\\
 &+4h^2\mathbb E_U\!\left[\frac1{M-t}\sum_{e\notin U}
       \frac1{2^t}\sum_\sigma\|E_e\|_{\mathrm F}^2\right].
 \end{aligned}
\]
In the first line, \(S_t,P\) are fixed in the inner sum over \(e\), so~\eqref{low:b5} applies. In the second, \(U,e\) are fixed in the inner sum over all old signs \(\sigma\), as required by~\eqref{low:b8}. The two error terms need not be independent.

Put \(\gamma=4C_u h^2\delta^{3/2}\). We have \(R_{t+1}\le(1+\gamma)R_t+4h^2e^{-4L}\) and \(R_0=0\) since \(S_0=D^2\). Iterating and using \(Jh^2\le b^2m\) gives
\begin{equation}\label{low:b9}
 R_J\le 4h^2e^{-4L}\sum_{i=0}^{J-1}(1+\gamma)^i
 \le 4b^2m\exp\!\left(-4L+4C_u b^2m\delta^{3/2}\right)
 \le e^{-3L}.
\end{equation}
The last inequality follows from \(4C_ub^2\sqrt\delta<10^{-8}\), \(\delta m<L+1\), and \(\log(4b^2m)=o(L)\).

\paragraph{Removing the weights and normalizing.}

Define \(\mathcal G=\{S_J\succeq-e^{-L}I\}\). A failure would give \(F(S_J)>e^{-2L}\). Markov's inequality and~\eqref{low:b9} imply \(\mathbb P(\mathcal G^c)\le e^{-L}\). On \(\mathcal G\), restrict to \(|A|\le r\) and multiply on both sides by the inverse of the restricted diagonal matrix \(D_r\). This gives
\[
 \mathsf M(W_J)_{\le r,\le r}\succeq-e^{-L}D_r^{-2}
 \succeq-e^{-L}q^{-2r}I\succeq-e^{-3L/4}I,
\]
since \(\log(q^{-2r})=27r\log 10\le (27\log 10)(L+1)/512<L/4\).
Take \(\eta=e^{-L/2}\). The uniform cube weight 1 has identity moment matrix, so adding \(\eta\) makes this restriction positive semidefinite. Moreover, the empty character gives
\[
 \mathbb E_s W_J+\eta=(S_J)_{\varnothing,\varnothing}+\eta\ge\eta-e^{-L}>0
 \qquad\text{on }\mathcal G.
\]
Define the functional on every outcome by
\begin{equation}\label{low:b10}
 \mathcal L f=
 \begin{cases}
 \displaystyle\frac{\mathbb E_s[(W_J+\eta)f]}{\mathbb E_s W_J+\eta}, &\text{on }\mathcal G,\\[6pt]
 \mathbb E_s f, &\text{on }\mathcal G^c .
 \end{cases}
\end{equation}
Both branches are normalized and positive on \(|p|^2\) for \(\deg p\le r\) by the character expansion of the moment matrix.

\subsubsection*{The cubic score}

We now show that the same functional has cubic value tending to four in probability. We estimate the unnormalized mass and numerator before restricting to any event.

Write \(Z_\ell=\mathbb E_s W_{J,\ell}=\widehat W_{J,\ell}(\varnothing)\), including order \(L+1\) for the calculation below. We have \(Z_0=1\). Given the ordering, the positive orders have mean zero, are pairwise orthogonal and satisfy \(\mathbb E_\varepsilon Z_\ell^2\le p_\ell\) by~\eqref{low:b7}. Moreover,
\[
 \rho_m:=\sum_{\ell=1}^{L+1}p_\ell\longrightarrow0,\qquad
 \mathbb E\big|\mathbb E_s W_J-1\big|^2\le\rho_m.
\]
Indeed each fixed positive order tends to zero, and the geometric majorant for \(p_\ell\) controls the tail uniformly.

\paragraph{The revealed edges supply the signal.}

Split the full sum \(\sum_e\varepsilon_e\widehat W_J(e)=V_{\rm in}+V_{\rm out}\) into the edges in \(\mathcal E_J\) and its complement. For the revealed edges,
\begin{equation}\label{low:b11}
 V_{\rm in}=\mathbb E_s\!\left[W_J\sum_{e\in\mathcal E_J}\varepsilon_e\chi_e\right]
 =\sum_{\ell=1}^{L+1}\frac{\ell}{h}Z_\ell
   +h\sum_{\ell=0}^{L-1}(J-\ell)Z_\ell .
\end{equation}
To see this, multiply the term indexed by \(U\) in \(W_J\) by \(\varepsilon_e\chi_e\). If \(e\notin U\), the new set \(U\cup\{e\}\) of size \(\ell\) has \(\ell\) choices for the distinguished edge and the old coefficient is \(h^{\ell-1}\). If \(e\in U\), the edge cancels. The new set \(U\setminus\{e\}\) has \(J-\ell\) possible removed edges and the old coefficient is \(h^{\ell+1}\). These two cases explain both endpoints in~\eqref{low:b11}.

After division by \(m^2\), the constant term is \(hJ/m^2=bJ/m^3\to b/12\). The combined coefficient of any \(Z_\ell\) of positive order is at most \(1/b+b/12<22\), since \(L+1\le m\). Thus
\[
 \mathbb E\left|\frac{V_{\rm in}-hJ}{m^2}\right|^2\le 22^2\rho_m .
\]

\paragraph{The remaining edges have negligible variance.}

The separate sum \(V_{\rm out}=\sum_{e\notin\mathcal E_J}\varepsilon_e\widehat W_J(e)\) is centered given the ordering and exposed signs. Those coefficients are fixed and the remaining signs are independent. Using~\eqref{low:b7} for \(C=e\) and orthogonality across orders gives
\[
 \mathbb E\left|\frac{V_{\rm out}}{m^2}\right|^2
 =m^{-4}\mathbb E\sum_{e\notin\mathcal E_J}|\widehat W_J(e)|^2
 \le 2M/m^4\longrightarrow0 .
\]
Each triple occurs six times in the cubic. The added constant has zero cubic score. On \(\mathcal G\),
\[
 \mathcal L B(s/\sqrt m)=\frac{6}{K_0}\,
 \frac{(V_{\rm in}+V_{\rm out})/m^2}{\mathbb E_s W_J+\eta}.
\]
Since \(\mathbb P(\mathcal G^c)\to0\), the cubic score converges in probability to \(b/(2K_0)=4\). The score therefore exceeds two with probability tending to one. Intersecting with the event \(\mathcal G\) and the trilinear norm bound proves~\eqref{low:signgap} jointly over signs and ordering. If a sign vector admits no successful ordering, every order fails. Hence with probability tending to one over the signs a suitable order exists. This proves Lemma~\ref{low:cubic}.\hfill\(\square\)

\subsection{From positive squares to normalized powers}

The following construction will also apply to the counting example. Its use of normalized orbitals ensures exact consistency under partial trace before the positivity correction.

\begin{lemma}\label{low:embedding}
Fix \(\gamma>0\) and an integer \(R\ge\gamma m\). Let \(\mathcal L\) be a normalized real linear functional on the \(m\)-dimensional sign cube, positive on squares of root degree at most \(R\). Let \(v(s)\) be a real unit vector whose coordinates are polynomials of degree at most \(b_0\), for fixed \(b_0\ge1\). Adjoin one orthogonal real unit vector \(e_0\). For all sufficiently large \(m\), all \(n\ge m\) and \(0\le t\le\beta_0m/n\), with \(\beta_0>0\) depending only on \(\gamma,b_0\), there is a real state \(X\) on the symmetric subspace, fixed by all particle partial transposes, with
\begin{equation}\label{low:normalized}
 u_s=\frac{e_0+t v(s)}{\sqrt{1+t^2}},\qquad
 A_k=L_* P_{u_s}^{\otimes k},\qquad
 X_k=\frac{A_k+2^{-m}H_k}{1+2^{-m}},\qquad
 \|X_k-A_k\|_1\le 2^{1-m}.
\end{equation}
Here \(L_*\) agrees with \(\mathcal L\) through degree \(2R\), and \(|L_* f|\le 2^m\mathbb E_s|f|\) for arbitrary functions. The state \(H_k\) is the marginal of a true mixture of real powers with orbitals \(e_0\cos u+v(s)\sin u\), with \(s\) uniform and independent of \(u\). Its angle law satisfies \(\mathbb E|\sin u|^j\le C_j n^{-j}\) for \(0\le j\le4\).
\end{lemma}

\begin{proof}
For \(|C|\le 2R\), split \(C\) into two disjoint sets of size at most \(R\). Their characters have squared norm one for the form \(\mathcal L(p\bar q)\). Hence \(|\mathcal L\chi_C|\le1\) by Cauchy--Schwarz. Set
\[
 W_*(s)=\sum_{|C|\le2R}(\mathcal L\chi_C)\chi_C(s),\qquad
 L_* f=\mathbb E_s[W_*(s)f(s)].
\]
Orthogonality and the number of characters give both claimed properties. Applying \(L_*\) entrywise to \(P_{u_s}^{\otimes n}\) gives a signed mixture \(A_n\) of trace one. Pointwise normalization makes \(A_k\) its \(k\)-site marginal. All these operators have symmetric support and are invariant under every partial transpose.

Use the angular measure \(d\nu(u)=n(1+n^2\sin^2u)^{-4}\,du\) on \([0,2\pi]\), and use \(d\nu/\nu([0,2\pi])\) as the probability law for \(H_n\). Its mass is bounded above and below by absolute positive constants. Comparison of \(|\sin u|\) with the distance to \(\pi\mathbb Z\), followed by rescaling that distance by \(n\), gives this assertion and the moment bounds.

For a complex test vector \(g\) and fixed \(s\), abbreviate
\[
 f(u)=\left\langle g,(e_0\cos u+v(s)\sin u)^{\otimes n}\right\rangle
     =\sum_{j=0}^n c_j(s)\cos^{n-j}u\,\sin^ju .
\]
We need a coefficient estimate uniform even when \(n\) grows arbitrarily fast compared with \(m\). Dropping \(s\) from the notation, we claim
\[
 |c_j|\le100^{j+1}\binom nj\sqrt I,\qquad
 I=\int_0^{2\pi}|f(u)|^2\,d\nu(u),\qquad
 d\nu(u)=\frac{n\,du}{(1+n^2\sin^2 u)^4}.
\]

Write \(f(u)=e^{-inu}P(e^{2iu})\), with \(P\) of degree at most \(n\). Then
\[
 Q(z)=\sum_j c_jz^j=(1-iz)^nP\left(\frac{1+iz}{1-iz}\right).
\]
This follows by taking \(z=\tan u\) for real \(u\) near zero and using the polynomial identity. Put \(\rho=e^{-1/n}\) and write \(P(w)/(1-\rho w)^4=\sum_{l\ge0}b_l w^l\). Since \(|1-\rho e^{2iu}|^2=(1-\rho)^2+4\rho\sin^2u\ge(1+n^2\sin^2u)/(4n^2)\), Parseval gives
\[
 \sum_l |b_l|^2=\frac1{2\pi}\int_0^{2\pi}
 \frac{|f(u)|^2}{|1-\rho e^{2iu}|^8}\,du\le\frac{256n^7}{2\pi}\,I .
\]

Take \(J'=\max(j,1)\) and \(z=J'e^{i\theta}/(4n)\). In the upper half-plane \(w=(1+iz)/(1-iz)\) satisfies
\[
 1-|w|^2=\frac{4\operatorname{Im}z}{|1-iz|^2},\qquad
 |1-\rho w|\le\frac{1+J'/2}{n|1-iz|}.
\]
Thus \(|w|<1\) and Cauchy--Schwarz gives
\[
 |Q(z)|\le |1-iz|^n|1-\rho w|^4\left(\sum_l|b_l|^2\right)^{1/2}(1-|w|^2)^{-1/2}.
\]
As \(1\le|1-iz|\le e^{J'/(4n)}\), we get
\[
 |Q(z)|\le \frac{16}{\sqrt{2\pi}}\,
 \frac{e^{J'/4}(1+J'/2)^4\sqrt I}{\sqrt{J'|\sin\theta|}} .
\]
Apply the same argument to \(f(-u)\) for the lower half-plane. The circle mean of \(|\sin\theta|^{-1/2}\) is at most two by the chord bound on \([0,\pi/2]\). Cauchy's coefficient formula gives
\[
 |c_j|\le13e^{J'/4}(1+J'/2)^4(4n/J')^j\sqrt I
 \le100^{j+1}\binom nj\sqrt I .
\]
For \(j=0\) this is direct. For \(j\ge1\) use \(1+j/2\le(3/2)^j\) and \(\binom nj\ge(n/j)^j\).

In \((1+t^2)^n\langle g,A_n g\rangle=L_*|\sum_j c_j(s)t^j|^2\), the square of the sum through \(r'=\lfloor R/b_0\rfloor\) is nonnegative under \(L_*\), since \(\deg c_j\le b_0 j\). Every other pair \(i,j\) has \(\ell=i+j>r'\). Use the absolute bound for \(L_*\), the coefficient estimate and \(\sum_{i+j=\ell}\binom ni\binom nj=\binom{2n}\ell\). Since \(\mathbb E_s I=\nu([0,2\pi])\langle g,H_ng\rangle\), we obtain
\[
 \langle g,A_ng\rangle\ge
 -C2^m\sum_{\ell>r'}\binom{2n}\ell(100t)^\ell\langle g,H_ng\rangle
 \ge -2^{-m}\langle g,H_ng\rangle.
\]
Indeed \(\ell>R/b_0\ge\gamma m/b_0\), so \(\binom{2n}\ell(100t)^\ell\le \theta^\ell\) with \(\theta=200e\beta_0 b_0/\gamma\). Choose \(\beta_0\) so that \(\theta<1\) and \(\theta^{\gamma/b_0}<1/4\). Then \(C2^m\theta^{\gamma m/b_0}/(1-\theta)\le2^{-m}\) for all sufficiently large \(m\), uniformly in \(n\). This proves positivity of \(X=X_n\) in~\eqref{low:normalized}. Finally \(A_k-X_k=2^{-m}(X_k-H_k)\), proving the trace estimate.
\end{proof}

\subsection{The test for small transverse counts}\label{low:state}

Use Lemma~\ref{low:embedding} with \(v=s/\sqrt m\) and the functional of Lemma~\ref{low:cubic}, taking \(R=r\) and \(\gamma=\kappa/2\). Fix \(\beta>0\) sufficiently small, in particular \(\beta^2\le1/20\). Choose \(t=\beta m/n\) once for all \(k\). Write
\[
 p=\frac{t^2}{1+t^2},\qquad a=\sqrt k\,t,\qquad
 P_j=\binom kj p^j(1-p)^{k-j}.
\]
In this appendix \(P_j\) with an integer subscript denotes a binomial weight. The sector with \(j\) excitations orthogonal to \(e_0\) is a copy of \(\operatorname{Sym}^j\mathbb C^m\). Its isometry adds the \(\binom kj\) mutually orthogonal placements and divides by their square root. In these coordinates the \(j\)th component of \(u_s^{\otimes k}\) is \(\sqrt{P_j}\,v^{\otimes j}\). Hence the \(i,j\) block of \(A_k\) equals
\[
 \sqrt{P_iP_j}\ L_*\!\left[\,|v^{\otimes i}\rangle\langle v^{\otimes j}|\,\right].
\]
In particular, for \(i+j\le2r\) we may replace \(L_*\) by \(\mathcal L\).

Extend \(T\) complex multilinearly and let \(U:\operatorname{Sym}^2\mathbb C^m\to\mathbb C^m\) satisfy \((Uz^{\otimes2})_i=T(e_i,z,z)\). The real unit slices of \(T\) have operator norm at most one by~\eqref{low:signgap}, so their Frobenius norms are at most \(\sqrt m\). These slices represent \(U^*x\) on real unit inputs. Complexification preserves the real operator norm. Writing \(z=x+\mathrm i w\) with real \(x,w\), symmetry also gives
\begin{equation}\label{low:flat}
 \|U\|_{\rm op}\le\sqrt m,\qquad
 \operatorname{Re}T(\bar z,z,z)=B(x)+T(x,w,w)
 \le\|x\|\|z\|^2\le\|z\|^3 .
\end{equation}
Assume \(a^2\le8\). On sectors one and two take the Hermitian matrix
\[
 W_k=\begin{pmatrix}
 -a^2 I & aU/b_2\\ aU^*/b_2 & -I/b_2^2
 \end{pmatrix},\qquad b_2=\sqrt{\binom k2}/k\ge\tfrac12 ,
\]
extended by zero elsewhere. Its operator norm is at most \(8+2a\sqrt m\).
Those sectors of \((e_0+z/\sqrt k)^{\otimes k}\) are \(z,b_2 z^{\otimes 2}\). Thus the score on this unnormalized power is
\[
 2a\operatorname{Re}T(\bar z,z,z)-a^2\|z\|^2-\|z\|^4
 \le-\|z\|^2(\|z\|-a)^2\le0 .
\]
Scaling covers every complex vector with nonzero \(e_0\) coordinate, and continuity covers the others. In \(A_k\) substitute \(z=av\). By~\eqref{low:signgap},
\[
 \operatorname{tr}(W_k A_k)
 =2(1+t^2)^{-k}a^4\big(\mathcal L B(v)-1\big)\ge2e^{-8}a^4 .
\]

An additive trace bound on the correction would be insufficient when \(n\) is extremely large. Instead apply the homogeneous score formula to the real orbital in \(H_k\). The three terms contain respectively three, two and four powers of \(\sin u\), and nonnegative powers of \(\cos u\) even at \(k=2\). Since \(|B(v)|\le1\) pointwise, Lemma~\ref{low:embedding} gives
\[
 |\operatorname{tr}(W_k H_k)|\le
 C\left(a k^{3/2}n^{-3}+a^2 k n^{-2}+k^2 n^{-4}\right)
 \le C_\beta a^4 .
\]
Indeed the three terms divided by \(a^4\) are \((\beta m)^{-3},(\beta m)^{-2},(\beta m)^{-4}\), respectively. After the factor \(2^{-m}\) this is negligible. Trace duality and the norm of the test yield a lower bound \(c\min(a^4,a^3/\sqrt m)\) against every mixture of complex powers.

\subsection{Neighboring sectors at larger counts}

Now assume \(8<a^2\le\sqrt m\). We will use adjacent sectors with indices of order \(a^2\). The cubic transition between these sectors can have a large operator norm. We cut off its largest singular values and bound the loss in expectation.

\paragraph{Moments on real vectors.}
Let \(q(z)=T(z,z,\cdot)\), \(F_z=T(z,\cdot,\cdot)\) in coordinates and \(f(v)=\|q(v)\|^2\). Pointwise \(0\le f(v)\le1\) on the real normalized sign cube. For a power of two \(h\) in \([r/8,r/4]\), repeated Cauchy--Schwarz for the positive form on polynomials gives
\[
 0\le(\mathcal L f)^h\le\mathcal L f^h=L_* f^h\le2^m .
\]
Indeed the largest polynomial being squared has degree at most \(2h\), and \(\mathcal L f\ge0\) since \(f\) is a sum of squares. Hence \(\mathcal L f\le C_\kappa\). Also
\[
 \mathcal L[B(v)^2]\le \mathcal L f(v),\qquad
 \mathcal L\|F_v\|_{\rm F}^2\le m .
\]
For the first inequality \(f(v)-B(v)^2\) equals \(\sum_{i<j}(v_i q_j(v)-v_j q_i(v))^2\) on the cube. For the second, \(m\|x\|^2-\|F_x\|_{\rm F}^2\) is a positive semidefinite quadratic form on real vectors by the slice estimate.

\paragraph{Truncated singular values.}
Write \(z^j=z^{\otimes j}\) locally. On transverse symmetric tensors use the annihilation operators \(a_i z^j=\sqrt j\,z_i z^{j-1}\), with adjoints \(a_i^\dagger\). For \(1\le j\le 2\sqrt m\) put
\[
 D_j=\sum_{i,\ell,b}T_{i\ell b}a_i^\dagger a_\ell^\dagger a_b:
 \operatorname{Sym}^j\mathbb C^m\longrightarrow\operatorname{Sym}^{j+1}\mathbb C^m,
 \qquad h_j=j\sqrt{j+1}.
\]
For unit complex \(z\), the creation and annihilation identities give
\[
 \begin{aligned}
 \langle z^{j+1},D_j z^j\rangle&=h_j T(\bar z,\bar z,z),\\
 \|D_j^*z^{j+1}\|^2&=j(j+1)\big(\|q(z)\|^2+(j-1)|z^*q(z)|^2\big),\\
 \|D_j z^j\|^2&=j\big(2\|F_z\|_{\rm F}^2+4(j-1)\|F_z\bar z\|^2
       +(j-1)(j-2)|T(\bar z,\bar z,z)|^2\big).
 \end{aligned}
\]
Indeed two annihilations in \(D_j^*\) leave \(\sqrt{j(j+1)}\,q(z)\) as coefficients of the single creation operator. Commuting its adjoint past it gives the two terms in the second identity. In \(D_j\), annihilation leaves \(\sqrt j\,F_z\) as coefficients of the two creators. In the squared norm, commuting the two annihilators past these creators via \([a_i,a_\ell^\dagger]=\delta_{i\ell}I\) gives two double contractions, four single contractions and one normally ordered term. The identities also hold at \(j=1\), where the terms with \(j-1\) vanish.

On real cube vectors the right sides reduce to the moments just bounded. Since \(j^2\le4m\), this gives
\[
 \mathcal L\|D_j^* v^{j+1}\|^2\le C_\kappa h_j^2,\qquad
 \mathcal L\|D_j v^j\|^2\le C_\kappa jm .
\]
These estimates use \(j+1\le r\), which holds for all sufficiently large \(m\). Replace each singular value of \(D_j\) larger than \(R_0\sqrt{jm}\) by this threshold to obtain \(C_j\), taking \(R_0\) a large constant. Then \(D_j-C_j=D_j E_j\), where \(E_j\) acts on each right singular vector of value \(\sigma>0\) by \((1-R_0\sqrt{jm}/\sigma)_+\) and vanishes on the kernel. Thus \(0\le E_j^2\le D_j^*D_j/(R_0^2jm)\). The difference on the right is a positive matrix, so evaluating its quadratic form on \(v^j\) gives a sum of squares with root degree at most \(j\). Cauchy--Schwarz for the positive form on vector polynomials now gives
\[
 \big|\mathcal L\langle v^{j+1},(D_j-C_j)v^j\rangle\big|
 \le\big(\mathcal L\|D_j^* v^{j+1}\|^2\big)^{1/2}
 \left(\frac{\mathcal L\|D_j v^j\|^2}{R_0^2jm}\right)^{1/2}
 \le C_\kappa h_j/R_0 .
\]
Choose \(R_0\) so large that \(\mathcal L\langle v^{j+1},C_j v^j\rangle\ge7h_j/4\), using real singular vectors and~\eqref{low:signgap}. On the other hand, for a complex unit vector \(z=x+\mathrm i w\),
\[
 \|q(z)\|^2\le(\|x\|^2+\|w\|^2)^2+4\|x\|^2\|w\|^2\le2
\]
by the real trilinear bound. The adjoint estimate above yields
\(\|C_j^* z^{j+1}\|\le\|D_j^*z^{j+1}\|\le\sqrt2\,h_j\).

\paragraph{Summing the scores.}
For each integer \(j\in[a^2/3,2a^2]\), we have \(1\le j<k\), and
\[
 \rho_j^2=P_{j+1}/P_j=\frac{a^2-jt^2}{j+1}
\]
is bounded above and below by positive constants since \(t^2\le1/20\). Regard \(C_j\) as the corresponding block from sector \(j\) to \(j+1\) and denote sector projections by \(\Pi_j\). With the positive square root \(\rho_j\), use the test
\[
 W_j=\frac{C_j+C_j^*-\sqrt2\,h_j(\rho_j\Pi_j+\rho_j^{-1}\Pi_{j+1})}{\sqrt{jm}} .
\]
A complex power has adjacent sectors of the form \(\alpha z^j,\alpha' z^{j+1}\) for the same unit vector \(z\). The adjoint estimate and \(2|\alpha\alpha'|\le\rho_j|\alpha|^2+\rho_j^{-1}|\alpha'|^2\) make its score nonpositive. On \(A_k\), the sector formula gives
\[
 \operatorname{tr}(W_j A_k)\ge
 2(7/4-\sqrt2)\,h_j\sqrt{P_jP_{j+1}}/\sqrt{jm}
 \ge c\,j P_j/\sqrt m .
\]
The sum of the forward blocks \(C_j/\sqrt{jm}\) has norm at most \(R_0\) by orthogonality of their domains and ranges. Each diagonal appears at most twice, with coefficients \(O(j/\sqrt m)=O(1)\). Hence \(\|\sum_j W_j\|_{\rm op}\le C\).

The binomial mean \(kp=a^2/(1+t^2)\) belongs to \([20a^2/21,a^2]\). An interval of radius \(a^2/2\) about that mean lies inside the chosen band. Its mass is at least \(1-4/a^2\ge1/2\) by the variance bound \(kp(1-p)\le a^2\). The total score on \(A_k\) is therefore at least \(c a^2/\sqrt m\). The correction in~\eqref{low:normalized} costs \(O(2^{-m})\) and preserves this order.

Finally, if \(a^2>\sqrt m\), use \(k'=\lfloor\sqrt m/t^2\rfloor\) sites. Then \(k'<k\) and \(k't^2\in[\sqrt m-t^2,\sqrt m]\), giving a positive constant lower bound for large \(m\). A \(k\)-site power mixture reduces to a \(k'\)-site one. Trace contraction gives the same bound at \(k\). Since \(a^2=\beta^2 y\) with \(\beta\) fixed, these cases prove Proposition~\ref{low:oneparent}.\hfill\(\square\)

\Needspace{.62\textheight}
\section{Counting obstructions and the dimension threshold}\label{low:threshold}

We now construct a second family. The statistic that certifies the threshold is a function of occupation counts in a single basis. In particular we can prove convergence of the worst error to the trace-norm diameter, beyond the constant lower bound of Proposition~\ref{low:oneparent}.

\subsection{Consistent local assignments of signs}

The parity construction uses the linear-degree phenomenon for random XOR constraints studied by Schoenebeck~\cite{Schoenebeck}. For the model with unordered triples of distinct variables see O'Donnell et al.~\cite[Theorem~2.1]{OWWZ}. For an explicit family of 3-XOR gaps at linearly many levels see Hopkins and Lin~\cite[Theorem~1.1]{HDX}. Here a random construction gives the specified counts and consistent local distributions for every sufficiently large \(m\).

\begin{lemma}\label{low:parity}
For all sufficiently large \(m\) there is a system of \(M=10m\) equations
\[
  \prod_{i\in e}x_i=\beta_e,\qquad x_i,\beta_e\in\{-1,1\},
\]
on triples \(e\) of distinct vertices of \([m]\), with the following properties. Every assignment satisfies at most \(q=9m\) equations. There is a normalized functional \(L\) on the sign cube, positive on squares up to root degree \(R\ge\gamma m\) for an absolute \(\gamma>0\). On each set of at most \(R\) variables, \(L\) defines a probability law satisfying every equation contained in that set, and these laws are consistent under marginals.
\end{lemma}

\begin{proof}
Choose triples independently and uniformly and their signs independently and fairly. For any assignment the number of equations satisfied has law \(\operatorname{Bin}(10m,1/2)\). The chance of exceeding \(9m\) for any assignment is at most \(2^m e^{-3.2m}\) by the exponential bound for sums of fair signs.

For a set \(F\) of equation indices, write \(\partial F\) for its vertices of odd incidence. For \(j\le a m\) and \(u=\lfloor 1.6j\rfloor\), the probability that any \(j\) triples cover at most \(u\) vertices is bounded by
\[
 \binom{10m}j\binom m u(u/m)^{3j}
 \le [C(j/m)^{0.4}]^j .
\]
Indeed sampling without replacement inside each triple can only decrease this probability, and \(j\le u\le1.6j\). Choose \(a>0\) small enough that \(Ca^{0.4}<1/2\). The sum up to \(\sqrt m\) is bounded by a geometric series with ratio \(Cm^{-0.2}\), and the rest by the tail with ratio \(1/2\). Thus with probability tending to one every such family covers more than \(1.6j\) vertices. The \(3j\) incidences then include more than \(j/5\) vertices occurring exactly once. Fix an instance with both desired properties, so
\(\lvert\partial F\rvert\ge |F|/5\) for \(|F|\le am\).

Set \(H_0=\lfloor am/2\rfloor\), \(R=\lfloor H_0/10\rfloor\). For each \(S\) of size at most \(2R\), assign the character \(x_S=\prod_{i\in S}x_i\) the value
\[
 L x_S=\begin{cases}
 \prod_{e\in F}\beta_e,&\partial F=S,\quad |F|\le H_0\text{ for some }F,\\
 0,&\text{otherwise}.
 \end{cases}
\]
Assign zero to higher characters and extend linearly. The witness \(F\) is unique, since any two witnesses have symmetric difference of size at most \(2H_0\) with empty boundary. In particular \(L1=1\).

For \(|S|,|T|\le R\) write \(S\sim T\) when the boundary \(S\triangle T\) has such a witness. This is an equivalence relation. For transitivity, the symmetric difference of two witnesses has size at most \(2H_0\), hence at most \(5(2R)\le H_0\) by the bound on its boundary. Along this composition the signs multiply. Thus the matrix \((Lx_{S\triangle T})_{S,T}\) is block diagonal, with a rank-one sign Gram matrix in each class. This proves positivity on squares through root degree \(R\).

On any set of at most \(R\) variables, the point indicators \(\prod_i\frac{1+z_ix_i}{2}\), for prescribed signs \(z_i\), square to themselves. Their values under \(L\) are nonnegative and sum to one. Summing indicators also proves consistency. Each contained equation holds surely because the expectation of \(x_e\) is \(\beta_e\).
\end{proof}

\subsection{Encoding the equations in occupation counts}

Let \(m=\min(\lfloor(d-1)/80\rfloor,n)\) be sufficiently large. Use one distinguished mode \(e_0\) and \(8M\) further modes labelled \((e,z)\) for a triple \(e\) and a sign assignment \(z\) on it. Put
\[
 v(x)=M^{-1/2}\sum_e |e,x{\restriction_e}\rangle ,
 \qquad t=\tan(bm/n),\qquad p=\frac{t^2}{1+t^2}=\sin^2(bm/n),
\]
where the ket denotes the mode with assignment \(x\) restricted to \(e\), and \(b>0\) is a sufficiently small absolute constant. The coordinates of \(v\) are scaled degree-three indicators. It has unit norm for every assignment. Lemma~\ref{low:embedding} with \(b_0=3\) applies since \(t\le2bm/n\). Call its state \(X\).

Measure \(k\) sites in this basis. A permutation-invariant test that uses a random ordering of the measured labels requires only the occupation counts. Conversely the ordered diagonal probabilities of a symmetric state are unchanged by this random ordering. A site is active if its label differs from \(0\). In the signed operator \(A_k\) of~\eqref{low:normalized}, the probabilities of the locations alone are independent Bernoulli probabilities with parameter \(p\). This follows by summing the labels pointwise before applying \(L_*\). For at most \(r_0=\lfloor R/3\rfloor\) active sites the joint diagonal has the following positive representation conditional on the locations.
\begin{enumerate}
\item Choose an independent uniform equation index at each active site.
\item Draw signs on the union of their vertices according to the corresponding law of Lemma~\ref{low:parity}. Report the resulting assignment on each chosen triple.
\end{enumerate}
Indeed squared indicators equal indicators and the union uses at most \(R\) variables. For more than \(r_0\) active sites, summing absolute values of diagonal entries for those locations costs at most \(2^m\) times their Bernoulli probability by the bound on \(L_*\). Write \(K_j\) for the number of active sites in a sample of size \(j\). Under the independent locations, \(np\le b^2m\), and
\[
 2^m\Pr(K_n>r_0)\le e^{-c m}.
\]
This follows by the binomial upper bound \((enp/r_0)^{r_0}\) on the unscaled probability, taking \(b\) sufficiently small. The same estimate holds conditional on two specified active sites, using \(r_0-2\) in place of \(r_0\). Thus for bounded tests we may use the two-step description, choosing arbitrary outcomes on the exceptional event, with an exponentially small additive error even after passing to \(X_k\). We keep the conditional estimate when the test concerns a rarer event.

\paragraph{The compatibility test.}
A valid label satisfies its equation. Connect two valid labels when their equation indices are distinct and their assignments agree on shared vertices. A clique is a set of pairwise connected labels. It determines a consistent partial assignment that can be completed arbitrarily and hence has size at most \(q=9m\). Unused labels count as invalid.

For \(j\) active samples require a clique of \(j\) distinct valid labels. With \(D_u(j)=(u)_j/u^j\), where \((u)_j=u(u-1)\cdots(u-j+1)\) is zero for integers \(j>u\), the success probability in the two-step description is \(D_M(j)\) for \(j\le r_0\). Only a repeated index causes failure.

Conditional on active locations, a fixed complex power gives independent identically distributed active labels. Its probability of success is at most \(D_q(j)\). This is a case of the weighted clique inequality of Khadzhiivanov, proved in \cite[Eq.~(1)]{Nikiforov}. We give the argument since we will also allow repetitions.

Moving invalid mass to a valid label cannot decrease success. The success probability is \(j!\) times the sum over unordered \(j\)-cliques of the products of their masses. At fixed total mass on two nonadjacent labels it is affine in the first mass. Thus an endpoint is as good, and iteration leaves a clique. On that support the probability of distinct draws is maximized at uniform weights. Indeed averaging a pair cannot decrease the elementary symmetric polynomial, and strictly reduces the sum of squared weights if the two differed. Apply this to a maximizer of least sum of squared weights. If the support size is \(u\le q\), then \(D_u(j)\le D_q(j)\). This argument bounds the success of each competing power uniformly, so it survives arbitrary mixing.

\paragraph{A finite bound from one basis.}
With \(d_*=\min(d,n)\), the same state satisfies
\begin{equation}\label{low:countfinite}
 \inf_{\mu}\left\|X_k-\int P_u^{\otimes k}\,d\mu(u)\right\|_1
 \ \ge\ c\min(1,k(k-1)d_*^3/n^4)\qquad(2\le k\le n).
\end{equation}
Use only \(\ell=\min(k,\lfloor n^2/m^{3/2}\rfloor)\) of the sites. For \(j=K_\ell\ge2\) use the signed score given by the clique indicator minus \(D_q(j)\), and score zero otherwise. It is bounded by one in absolute value and has nonpositive expectation on any power mixture. For \(j\le r_0\) the two-step description gives a nonnegative conditional mean, and for \(2\le j\le\sqrt M\) this mean is at least \(c j(j-1)/M\). Indeed \(D_M(j)\ge c>0\) by \(\log(1-z)\ge-2z\) for \(0\le z\le1/2\), and
\[
 \frac{D_q(j)}{D_M(j)}
 \le\exp\left[-(1/q-1/M)j(j-1)/2\right].
\]
The ratio bound follows term by term from the derivative of \(\log(1-z)\).

Under the Bernoulli law, condition on two specified sites among \(\ell\) being active. The conditional expectation of \(K_\ell\) is at most \(2+b^2\sqrt m\), so \(K_\ell\le\sqrt M\) with probability at least \(1/2\) by Markov's inequality. Summing over ordered pairs gives a score at least \(c\ell(\ell-1)p^2/M\) from \(2\le K_\ell\le\sqrt M\), since \(\sqrt M<r_0\) for large \(m\). On \(K_\ell>r_0\) use the conditional tail estimate and a union bound over active pairs. This costs at most \(\ell(\ell-1)p^2 e^{-cm}\). The correction \(2^{-m}H_\ell\) costs at most \(C2^{-m}\ell(\ell-1)n^{-4}\), using the fourth angular moment since the score vanishes on fewer than two active sites. The two costs are negligible even for arbitrarily large \(n/m\). The result follows from \(p\asymp b^2m^2/n^2\), \(m\asymp d_*\) and \(n^2/m^{3/2}\ge\sqrt m\).

\subsection{Separation up to the diameter}\label{low:diameter}

The number of active sites under the independent locations satisfies
\[
 \frac{\mathbb E K_k}{\sqrt M}=\frac{kp}{\sqrt M}\asymp k m^{3/2}/n^2.
\]
If this ratio is bounded below by a positive constant, choose \(s=\lfloor a\sqrt M\rfloor\) with \(a>0\) smaller than its lower limit. Test the first \(s\) active samples and reject shortages. The variance bound \(\operatorname{Var}K_k\le\mathbb E K_k\) makes a shortage negligible. The test succeeds with probability tending to \(e^{-a^2/2}\) on \(X_k\), compared with at most \(e^{-a^2/1.8}+o(1)\) on powers, by
\(\log D_u(s)=-s(s-1)/(2u)+O(s^3/u^2)\) for \(u=M,q\).
This gives a positive gap along every such subsequence.

If the ratio tends to infinity, fix \(a>0\) and take \(J=\lfloor kp/(2s)\rfloor\) disjoint groups of \(s\) active samples each. Then \(J\to\infty\), and shortages again have probability tending to zero. Conditional on sufficient locations with \(K_k\le r_0\), success in each group depends only on distinctness within that group's independent uniform equation indices. The signs in the groups may be correlated. Under any fixed power, conditional on sufficient locations, the tests are independent, with success probability at most \(D_q(s)\). A threshold for the success fraction halfway between the two distinct limiting probabilities has both error probabilities tending uniformly to zero by the variance bound for an average. The exponentially small tail and correction for \(X_k\) have no effect on these limits. Mixing powers cannot increase the uniform upper bound on acceptance. A binary event with probability gap \(g\) implies full trace norm at least \(2g\). Consequently the worst error tends to two.

For \(k=n\), the criterion for this last conclusion is met whenever \(d/n^{2/3}\to\infty\), including arbitrary growth above \(n\), since \(m\asymp\min(d,n)\). For \(d=O(n)\) and \(k\ge2\), the same reasoning applies to \(kd^{3/2}/n^2\to\infty\). If either parameter fails to tend to zero in its respective range, there is a subsequence giving the positive gap above. In two gases use the larger one for the construction and append a real power in the other gas. Ignoring the latter maps every joint competing mixture to a one-gas mixture.

\subsection{A lower envelope at the critical dimension}\label{low:critical}

\begin{proof}[Proof of \cref{prop:poisson}]
Suppose \(d_i/n^{2/3}\to c_i<\infty\) for \(i=A,B\), allowing one trivial species. Take \(a=b^4/(20\cdot80^3)\) with the fixed small \(b\) of the count construction, and put
\[
 \Lambda=\frac{b^4(c_A^3+c_B^3)}{20\cdot80^3}.
\]
We prove the bound
\begin{equation}\label{low:poisson}
 \liminf_{n\to\infty}\Delta_n
 \ge 2\,\operatorname{TV}\big(\operatorname{Pois}(\Lambda),\operatorname{Pois}(\Lambda/0.9)\big),
\end{equation}
where total variation is half the \(\ell^1\) distance.

Allow repeated labels in the compatibility test and require that all distinct labels form a valid clique, with at most \(l\) repetitions among \(s\) draws. Repetitions mean \(s\) minus the number of distinct labels. Let \(R_M(s)\) be the number of repetitions in \(s\) independent uniform draws from \(M\) boxes. In the two-step description repeated indices give the same label, so the repetition count has law \(R_M(s)\). For arbitrary independent identically distributed labels the probability of acceptance is at most \(\Pr(R_q(s)\le l)\). To see this, reduce the support to a clique as before. With two nonadjacent masses of fixed sum \(t\), the acceptance polynomial consists of a constant and terms \(cx^j\) or \(c(t-x)^j\), \(c\ge0\), since an accepted word never uses both labels. Thus it is convex in \(x\) on \([0,t]\), so one endpoint is as good. On a clique, pad the probabilities to \(q\) abstract boxes with zero weights. For a pair of boxes condition on the positions falling in that pair and on the outcomes elsewhere. With \(j\ge1\) positions in the pair, a nonconstant success event must require both boxes occupied. Its probability is \(1-u^j-(1-u)^j\) for normalized first mass \(u\). This is maximized at \(1/2\), so pair averaging and the same minimization of squared weights prove the claim.

Use independent count states for the species with \(c_i>0\) and real powers otherwise. For each tested species write \(m_i=\lfloor(d_i-1)/80\rfloor,\ M_i=10m_i,\ q_i=9m_i,\ p_i=\sin^2(bm_i/n)\). Take \(s_i=\lfloor(1-\zeta)np_i\rfloor\) for fixed \(0<\zeta<1\). Shortages vanish and \(s_i\asymp\sqrt{M_i}\). Require validity and consistency within each gas, with at most \(l\) repetitions in total. The target gives the lower tail of the sum of independent \(R_{M_i}(s_i)\), up to a vanishing error. For any fixed pair of powers, conditional on sufficient locations, the active labels of the gases are independent. Bound the acceptance probability first for one gas with the remaining threshold fixed by the other. Integrate and then reverse the roles with the independent uniform-box comparison. This bounds acceptance by the lower tail of the sum of independent \(R_{q_i}(s_i)\), uniformly even after correlated mixing of the orbitals.

If \(s^2/(2M)\to\mu<\infty\) and \(M\to\infty\), the probability of a triple hit is at most \(\binom{s}{3}/M^2=o(1)\). Apart from this event, repetitions equal the number of matching unordered pairs. Its factorial moment of order \(j\) has disjoint contribution \((s)_{2j}/(2^j M^j)\to\mu^j\). Any remaining pattern of distinct pairs has \(v\) vertices and \(a'\) connected components with \(v>2a'\), hence contributes \(O_j(s^v/M^{v-a'})=o(1)\). These are the factorial moments of a Poisson variable, whose law is moment determinate. Thus the two sums converge to Poisson laws of means \((1-\zeta)^2\Lambda\) and \((1-\zeta)^2\Lambda/0.9\), since \(np_i\sim b^2m_i^2/n\). Integer lower tails may be evaluated at half-integer continuity points. The likelihood ratio is monotone, so one lower tail attains total variation. Optimize the integer threshold at each fixed \(\zeta\), take \(n\to\infty\) first, then let \(\zeta\downarrow0\) by continuity. The case \(\Lambda=0\) is immediate. This proves~\eqref{low:poisson}.
\end{proof}

\subsection{Retention with more modes than particles}\label{low:grouped}

We prove \cref{prop:grouped}. The upper bound follows from \cref{prop:linear} since \(D=d_A+d_B\le2d\). Write \(C\) for the base constant \(C_0\) in the lower bound. For sufficiently large \(n\), \(d\ge Cn\) and \(2\le k\le n\) we will show
\begin{equation}\label{low:groupineq}
 \Delta_k\ge c\min(1,k^2 S/n),\qquad S=\left\lfloor\frac{\log d}{\log(Cn)}\right\rfloor .
\end{equation}
Moreover \(\Delta_k\to2\) if \(k^2S/n\to\infty\). One state at each \(d,n\) suffices for all of these lower bounds. Construct it in the larger gas, append a real power in the other gas and ignore that gas in the test. This construction allows a coherent measurement, whereas~\eqref{low:countfinite} uses only counts.

\paragraph{Grouping slots.}
Harrow, Natarajan and Wu~\cite[Corollary~4.8 and \S4.3]{HNW} already use local constraint assignments, permutation symmetry of tensor indices and grouped registers to obtain gaps for separability relaxations. Their Corollary~4.8 gives effects of separable value at most any fixed $\varepsilon>0$ with relaxation value one at levels $o(\log d/\operatorname{polylog}\log d)$, using extensions invariant under partial transposes. Here we track the cost of each group in modes and the probability of a collision as the retained size varies.

For a positive integer \(s\le S\), take \(m=Bns\) with \(B\) a fixed positive integer large enough for \(R\ge 3ns\) in Lemma~\ref{low:parity}. Use \(M=10m\), \(b_0=8M\), and the associated vector \(v(x)\) of assignment indicators, now without a distinguished mode. Set
\[
 Y=L\big[P_{v(x)}^{\otimes ns}\big]\quad\text{on }(\mathbb C^{b_0})^{\otimes ns}.
\]
An amplitude has degree at most \(3ns\), giving positivity. Pointwise normalization gives trace one and the exact smaller moments by contraction. Permutations on either side leave \(Y\) unchanged, as do all particle partial transposes. Group \(s\) slots as one boson on \(\mathcal K=\operatorname{Sym}^s\mathbb C^{b_0}\). This requires
\[
 \dim\mathcal K=\binom{b_0+s-1}{s}\le[e(80B+1)n]^s\le(Cn)^s
\]
for a sufficiently large absolute \(C\). In the real occupation basis of \(\mathcal K\) a group transpose corresponds to transposing all its slots and compressing by the same real isometry. Thus we obtain an \(n\)-particle state with symmetric support, fixed by every physical partial transpose.

Take an even number \(h\) of retained groups with \(h^2s\le n\), and split the \(hs\) internal slots into halves of \(r'=hs/2\) slots, keeping whole groups on each side. Project locally on each half to its internal symmetric subspace, rejecting failure. The target passes surely. A grouped power can have entanglement within its own internal slots, so we allow arbitrary product vectors across the two halves after this projection.

\paragraph{A separable effect on two halves.}
We use the product test analyzed by Harrow and Montanaro~\cite[Protocol~1]{HMproduct}. The elementary bound below adapts the Schmidt decomposition argument of Soleimanifar and Wright~\cite[\S2.1]{SWproduct}. For the exact acceptance curve see Beckey, Jeronimo and Wu~\cite[Theorem~1.1]{BJWproduct}.

Let \(T\) now denote the product of \((I+\mathrm{SWAP})/2\) on the \(r'\) disjoint corresponding pairs between halves. Let \(F\) be the diagonal effect accepting a clique of \(hs\) valid labels with distinct equation indices. Both yes effects are separable across the halves. Indeed the pair symmetric projection equals
\(\binom{b_0+1}{2}\int P_u\otimes P_u\,du\) for uniform complex unit \(u\). To see this, independent standard complex Gaussian coordinates have fourth moments
\(\mathbb E[g_i g_j\bar g_k\bar g_l]=\delta_{ik}\delta_{jl}+\delta_{il}\delta_{jk}\) by independence and phase symmetry, and \(\mathbb E\|g\|^4=b_0(b_0+1)\). Separate the radius from the uniform direction. Products and local compressions preserve separability. This argument concerns the yes effect only.

The target passes \(T\) surely and fails \(F\) with probability \(f_M=1-D_M(hs)\), by the same diagonal law as before, now with no discarded mass. An identical power on all internal slots fails \(F\) with probability at least \(f_q=1-D_q(hs)\). To relate these statements for arbitrary products \(\psi\otimes\phi\) of normalized half vectors, write
\[
 P(\psi,\phi)=\langle \psi\otimes\phi,T(\psi\otimes\phi)\rangle,\qquad
 O(\psi)=\max_{\|u_i\|=1}|\langle\psi,u_1\otimes\cdots\otimes u_{r'}\rangle|^2 .
\]
First \(P(\psi,\psi)\le(1+O(\psi))/2\) for arbitrary \(\psi\). Induct on the slot count, starting with one. Schmidt-expand \(\psi=\sum_i\sqrt{\lambda_i}|i\rangle u_i\) at the first slot. For \(i<j\), projecting the first pair onto the normalized symmetrized \(i,j\) basis vector leaves a residual vector of squared norm \(\lambda_i\lambda_j\), since \(u_i\otimes u_j\) and \(u_j\otimes u_i\) are orthogonal. Remaining projections are contractions. Diagonal terms contribute \(\lambda_i^2P(u_i,u_i)\). The different first-pair labels are orthogonal. By induction the result is bounded by
\[
 \sum_{i<j}\lambda_i\lambda_j+\tfrac12\sum_i\lambda_i^2(1+O(u_i))
 =\tfrac12(1+\sum_i\lambda_i^2 O(u_i))\le\tfrac12(1+O(\psi)),
\]
using \(\lambda_i O(u_i)\le O(\psi)\).

For symmetric \(\psi\), an identical product attains \(O(\psi)\) by Banach's theorem on symmetric multilinear forms, as discussed in \cite[\S II]{Hubener}. Here is a direct proof. Choose among maximizing tuples one maximizing the sum of squared pair overlaps. If two factors \(u,w\) are nonparallel, fixing the others gives a symmetric complex bilinear form \(B_0\) with
\[
 4B_0(u,w)=B_0(u+w,u+w)-B_0(u-w,u-w).
\]
Both normalized equal-vector choices must maximize, by the triangle inequality and \(\|u+w\|^2+\|u-w\|^2=4\). Weighting these choices by \(\|u\pm w\|^2/4\) preserves the sum of squared overlaps with each other factor on average by the parallelogram identity. The mutual squared overlap strictly increases, a contradiction.

Finally let \(P(\psi,\phi)=1-\eta\). Expanding the pair symmetrizers gives the average of
\(\operatorname{tr}(\rho_\psi^U\rho_\phi^U)\) over subsets \(U\) of internal slots, where \(\rho^U\) denotes the corresponding reduction. This follows by contracting the two copies against the swap on \(U\). Hilbert--Schmidt Cauchy--Schwarz gives \(P(\psi,\psi)\ge(1-\eta)^2\) since \(P(\phi,\phi)\le1\). Also \(T\le(I+\mathrm{SWAP}_{\rm halves})/2\), so \(|\langle\psi,\phi\rangle|^2\ge1-2\eta\). Thus \(O(\psi)\ge1-4\eta\). For symmetric half vectors, adjust phases to obtain \(\|\psi-u^{\otimes r'}\|\le\sqrt{8\eta}\) and \(\|\phi-\psi\|\le2\sqrt\eta\). Their tensor product is within \(8\sqrt\eta\) of an identical internal power.

If \(f\) is the failure probability of the product on \(F\), apply \((I-F)^{1/2}\) before using the triangle inequality. This gives
\[
 \sqrt{f_q}\le\sqrt f+8\sqrt\eta,\qquad
 f\ge(1-\epsilon)f_q-64\eta/\epsilon\qquad (0<\epsilon<1)
\]
by weighted Cauchy--Schwarz. With \(x=\binom{hs}2/M\le1/(20B)\), the union bound and the product formula give
\[
 f_M\le x,\qquad f_q\ge1-e^{-x/0.9},\qquad
 (1-1/40)f_q-f_M\ge x/25 ,
\]
using \(1-e^{-t}\ge t-t^2/2\). Choose \(\epsilon=1/40\) and \(0<\alpha\le\epsilon/(64+\epsilon)\). With the specified local projections, the separable yes effect \(E=(1-\alpha)T+\alpha F\) accepts the target with probability \(p_*=1-\alpha f_M\). Product failure is at least \(\alpha(1-\epsilon)f_q\) because \(1-\alpha-64\alpha/\epsilon\ge0\). Local projection before the test can only lower this upper bound on acceptance for products. Thus for every separable alternative acceptance is at most \(q_*=p_*-\alpha x/25\).

\paragraph{Repetition.}
We use the separable acceptance argument of Harrow and Montanaro~\cite[Lemmas~7 and~10]{HMproduct}. For a positive operator \(G\) write \(h_{\rm sep}(G)\) for its largest expectation on products across the halves. If \(A=\sum_i A_i\otimes B_i\) with positive factors, then under local regrouping
\[
 h_{\rm sep}(A\otimes G)=h_{\rm sep}(A)\,h_{\rm sep}(G).
\]
Indeed, starting from a product across the halves, apply the local square roots of \(A_i,B_i\) and trace away the first pair of registers. This gives an unnormalized positive product on the remaining registers, even for inputs entangled within each half. Its expectation on \(G\) is at most its trace times \(h_{\rm sep}(G)\). Summing those traces gives the expectation of \(A\) on a product of reduced density operators, at most \(h_{\rm sep}(A)\) by convexity. The reverse bound uses maximizing products. This applies also to a positive integral by continuity. Since \(I+(e^\lambda-1)E\) is positive separable for \(\lambda>0\), the exponential moment of the number of successes on \(J\) disjoint tests for such an alternative is at most
\((1-q_*+q_*e^\lambda)^J\).

Fix
\[
 s=\min(S,\lfloor n/4\rfloor),\qquad t=\lfloor S/s\rfloor .
\]
Take \(t\) independent copies of the grouped state and combine corresponding particles. The mode count is at most \((Cn)^{st}\le d\). Symmetric support and transpose invariance persist by simultaneous permutations and transposes in each copy. For a test on \(k\) retained particles put
\[
 h=2\left\lfloor\min(k,\sqrt{n/s})/2\right\rfloor,\qquad
 g=\lfloor k/h\rfloor .
\]
Then \(h\ge2,\ h^2s\le n\) and \(x\asymp_B h^2s/n\asymp_B\min(1,k^2S/n)\). The last comparison follows because taking the even floor loses at most a factor two, and if \(s=\lfloor n/4\rfloor\) then \(h^2s/n\) is bounded below for all \(k\ge2\). Testing just \(h\) particles of one copy proves~\eqref{low:groupineq}, since discarding other copies preserves separability across the two halves. If unused modes have been added, first project the tested particles onto the encoded tensor-product spaces, rejecting failure, then unpack the copies. Conditioned on success, a power remains a product across the chosen halves. The target succeeds surely.

When \(k^2S/n\to\infty\), \(x\) is bounded below and \(J=tg\to\infty\). For \(s=S\) this follows from \(k\sqrt{s/n}\to\infty\). For \(s=\lfloor n/4\rfloor\) we have \(h=2\) for large \(n\), and \(tg\ge c kS/n\ge c' k\sqrt{S/n}\). Split the \(k\) particles into \(g\) disjoint sets of \(h\), dropping leftovers. Divide each set into two halves once, using the same division in every copy. In each copy apply \(E\) to each set. This choice keeps every tested physical particle entirely on one side of the partition, even if its orbital is entangled among the copies.

The target gives independent Bernoulli successes of parameter \(p_*\). Indeed compute each joint yes moment on any subset of the tests by expanding the convex combinations. All local symmetry compressions on these disjoint sets can be removed at the two ends of the expectation by symmetry of the original state. Each \(T\) acts as the identity on the original state and commutes with the \(F\)'s on the other sets. The remaining diagonal \(F\) tests depend almost surely only on distinctness within their own sets, hence are independent under the independent uniform equation indices. All joint yes moments factor, determining the binary joint law. Distinct copies are independent by construction.

Conditional on a competing power, after the initial projections the alternative is separable across the union of first halves versus second halves. Its exponential moment is bounded as above. A threshold at \((p_*+q_*)/2\) gives both errors at most \(\exp[-J(p_*-q_*)^2/2]\) by the Bernoulli exponential bound. Indeed for any Bernoulli variable the second derivative of its log moment generating function is at most \(1/4\), giving the centered bound \(\exp(\lambda^2/8)\) by integration. This proves convergence of the norm to two. Since \(S\asymp\log d/\log n\) for \(d\ge Cn\), the divergent parameter is equivalently \(k^2\log d/(n\log n)\).

\subsection{Dimensions, bounded lengths and a retained pair}\label{low:pair}

For the finite-order bounds use Proposition~\ref{low:oneparent} in the larger gas with \(m=\min(d-1,n)\) and append a fixed real power in the other gas. A separating score nonpositive on all powers extends by zero to unused modes. Indeed compressing a power to the active modes gives a nonnegative multiple of a normalized power or zero. This also applies to the scores lifted from smaller sizes by tracing down, after restricting them to symmetric support. For \(d\le n\) large this is precisely the desired lower order up to absolute factors. At full size and \(d>n\), \(m=n\) suffices for a constant bound when \(n\) is large. For the finitely many smaller \(n\ge2\), fix a sufficiently large integer \(m_0\) exceeding them all and take the parent of Proposition~\ref{low:oneparent} at \(n=m=m_0\). Its two-particle gap is positive. Its \(n\)-site reduction retains this gap by contraction and is still fixed by every particle partial transpose. Embed in \(d\ge m_0+1\) dimensions as above. This supplies absolute constants for all \(n\ge2\) and sufficiently large \(d\).

\begin{proof}[Proof of \cref{prop:pair}]
At \(k=1\) the comparison set is exactly the separable states, by spectral decomposition of each product factor. An exact representation automatically matches both means. This covers a pair with a one-mode species. For \(n\ge2\), retain one transposed site of \(A\) and one untransposed site of \(B\) in the joint balanced transpose. Tracing out the other sites gives \(X_{1,1}^{\Gamma_A}\ge0\) by symmetry. Thus the \(2\times2\) and \(2\times3\) cases, in either order, are also exact by~\cite{HHH}.

Without any PPT assumption, \(X\) is a two-sided Bose-symmetric extension of \(X_{1,1}\) at levels \((n,n)\). By \cite[Theorem~1.4 and Eq.~(2.1)]{JWXarg} the distance of this marginal to the separable states in half trace norm is at most \(\sqrt{\min(d_A,d_B)-1}/(2n)\). Doubling and taking the supremum gives \(\Delta_1\le\sqrt{\min(d_A,d_B)-1}/n\). This estimate concerns unrestricted laws. A nearby separable state need not have the prescribed means.

For the lower bound let \(r=\min(d_A-1,d_B-1,n)\) be sufficiently large. Use the parent of Proposition~\ref{low:oneparent} in \(r+1\) modes at length \(2n\), then split its slots into two gases of length \(n\). Its two-site witness \(W\) may be taken to have norm at most one, supported on the symmetric square and nonpositive on identical powers. For unit \(u,v\) in the common space choose a phase so that \(s=\langle u,v\rangle\ge0\). The symmetric part of \(u\otimes v\) is
\[
 \frac{1+s}{2}\,x^{\otimes2}-\frac{1-s}{2}\,z^{\otimes2},
 \qquad x=\frac{u+v}{\|u+v\|},\quad z=\frac{u-v}{\|u-v\|},
\]
omitting the last term if \(s=1\). The diagonal terms in the score are nonpositive and the cross term is at most \((1-s^2)/2\). Thus \(W-(I-\mathrm{SWAP})/2\) is nonpositive on all product states and still has norm at most one by orthogonality of the two supports. The target score is unchanged. Extending by zero as above gives the pair lower bound
\[
 \Delta_1\ge c\,R_r(r^2/n^2).
\]
Here \(R_r\) denotes the four-term minimum in~\eqref{eq:profile}. Its argument differs by a factor two from that in the witness with length \(2n\) and retention two, which only changes the absolute constant. On the upper side when \(d\le n\), trace one site from each gas in the calibrated \(k=2\) approximation of Theorem~\ref{main:retained}. Both one-site equalities persist and \(R_d(2y)\le4R_d(y)\). This matches the pair lower order for comparable large dimensions up to \(n\).
\end{proof}

For much larger mode counts, the grouped construction above also gives~\eqref{low:groupineq} at \(k=1\) with \(d\) replaced by \(\min(d_A,d_B)\) and \(C\) enlarged. Use length \(2n\) and two retained groups, splitting the full set of groups into two gases of length \(n\). The two retained groups are the two halves of the test. Its soundness estimate and amplification hold for arbitrary products across the two halves, including distinct orbitals.

\subsection{Assembly of the two sharp profiles}\label{app:assembly}

\begin{proof}[Proof of \cref{main:retained}]
Let $d\le n$ be sufficiently large. As $d\le D=d_A+d_B\le2d$, the law of \eqref{up:lin-L} gives $C\min(1,y/\sqrt d)$ at $y=kd^2/n^2$. The law of \eqref{up:quartic-law} gives $Cy^2$. For $1/d\le y\le1$ we have $kD^2/n^2\le4$, so \eqref{up:cal-1} gives $Cy^{3/2}/\sqrt d$ with a single law throughout this interval. Each law preserves the individual first moments. In order of increasing $y$, successive terms $y^2,y^{3/2}/\sqrt d,y/\sqrt d,1$ have ratios $\sqrt{dy},\sqrt y,y/\sqrt d$. Their crossings give the four ranges in the table after \cref{main:retained}. Choosing the law at the specified size proves the upper inequality.

For the lower inequality use \cref{low:oneparent} with $m=d-1$ in the larger gas and append a fixed real power in the other gas. Tracing out the latter maps every competing law to a one-gas law. Replacing $d$ by $m$ in the four terms multiplies them by $(m/d)^4,(m/d)^{5/2},(m/d)^{3/2},1$, respectively. Each factor is at least $1/16$, so the bound holds across the transitions without changing the parent state.

For the convergence criterion, \eqref{up:lin-L} gives sufficiency even without $d\le n$. For $d=O(n)$ the converse and the diameter limit follow from \cref{low:diameter}. More explicitly, on any subsequence with $kd^{3/2}/n^2$ bounded away from zero, $d$ must diverge since $k\le n$. The active dimension in the count argument is then comparable to $d$, with constants allowed to depend on the bound for $d/n$. Thus the obstruction applies along that subsequence. This argument also covers sequences on which the parameter has no limit. Calibration can only increase the best error and leaves two as an upper bound.
\end{proof}

\begin{proof}[Proof of \cref{main:full} and the prefactor assertion]
Set $k=n$ and $D=d_A+d_B\le 2d$. The calibrated laws in \eqref{up:lin-L} and \eqref{up:quartic-law} give errors at most $C\min\{1,d^{3/2}/n\}$ and $Cd^4/n^2$, respectively. For $n\ge d^2$ we have $D^2/n\le4$, so \eqref{up:cal-1} gives $CD^{5/2}/n^{3/2}$. For $n<d^2$ the intermediate term in \eqref{eq:fulld} exceeds $d^{3/2}/n$. Choosing the best applicable law proves \eqref{eq:fulld} for every $d$. For sufficiently large $d\le n$, sharpness follows from \eqref{eq:prescribed} with $y=d^2/n$. If $d>n$ and $d$ is sufficiently large, the minimum is one and \cref{low:pair} gives the lower bound even for bounded $n\ge2$. The real lower-bound states are invariant under every particle partial transpose.

Sufficiency of $d=o(n^{2/3})$ follows from \eqref{up:lin-L}. If $d/n^{2/3}$ stays above a positive constant on a subsequence, the active count parameter of \cref{low:diameter} is bounded away from zero there, since $\min(d,n)^{3/2}/n$ is. If the ratio diverges, this last parameter diverges as well, so the distance tends to two. The two conclusions hold for both errors. Finally $n^2\Delta_n\le C d^4$ by \eqref{eq:fulld}, and the lower bound at $n=d^3$ gives $n^2\Delta_n\ge c d^4$. The same bounds hold for the calibrated prefactor.
\end{proof}

For the event bound, any traceless Hermitian difference $Z$ satisfies $\sup_{0\le M\le I}|\Tr(MZ)|=\norm{Z}_1/2$ by its positive and negative parts. The equal-prior decision problem adds a factor $1/2$. For the fixed-dimensional lower bound at full size in one gas use \cref{th:lower}\ref{it:single}. The rates for pairs in \cref{sec:discussion} use the two-site witness and antisymmetric penalty in \cref{low:pair}. The sufficient and necessary conditions there for $d/n\to\infty$ use \eqref{up:lin-L} and \eqref{low:groupineq}, respectively. Indeed $\lfloor\log d/\log(Cn)\rfloor$ is comparable to $\log d/\log n$ once $d\ge Cn$ and $n$ is large.

\Needspace{.33\textheight}
\section{The cost of one law}\label{app:common}
We prove \cref{main:common}. This appendix uses $D=d_A+d_B$ and $y=kD^2/n^2$. Replacing $d$ by $D$ throughout the minimum or the comparison factor changes either by at most an absolute factor.

Put \(\delta=D/n\) and define
\[
R_D(y)=\min\{1,y/\sqrt D,y^{3/2}/\sqrt D,y^2\}.
\]
Consider a density operator on the tensor product of two length-\(n\) symmetric powers, positive under the joint transpose on \(\lfloor n/2\rfloor\) slots of each gas. A trivial second factor covers one gas. Write \(\epsilon_k\) for the full trace norm between the \((k,k)\) marginal and the joint mixture of orbital powers at size \(k\). The individual orbitals are arbitrary complex unit vectors.

\panel{Obstruction} For \(n=m^2\) and \(m+1\) modes in one gas there is a real state fixed by every particle partial transpose such that every single law satisfies
\begin{equation}\label{cm:1}
\max_{2\le k\le n}\frac{\epsilon_k}{R_D(kD^2/n^2)}
        \ \ge\ c\frac{\sqrt D}{\log(2D)} .
\end{equation}
  Here \(D=m+2\) with the dummy. Even just \(\epsilon_2=O(m^{-4})\) forces \(\liminf_m\epsilon_n>0\). Appending a fixed power in a second gas of dimension \(O(m)\) preserves PPT and the error lower bounds by partial trace, with constants allowed to depend on this dimension ratio. Take a real basis vector to retain reality and invariance under every particle transpose.
\panel{Upper bound} For every length and every admissible state there is one law, exactly matching both individual one-site matrices, with
\begin{equation}\label{cm:2}
\epsilon_k\le C\min\left\{1,\frac{\sqrt D}{\log(2D)} R_D(y)\right\}
                     \qquad(1\le k\le n).
\end{equation}
  For unequal retained sizes use their maximum and contract by partial trace. A one-gas one-site marginal has zero error under this law.

Thus a uniform constant times the pointwise minimum is impossible. The worst multiplicative loss as a function of dimension alone has matching orders in \eqref{cm:1} and \eqref{cm:2}, even allowing uncalibrated approximations in \eqref{cm:1}. This does not identify a best simultaneous error vector for each fixed pair \((D,n)\). 

\subsection{Two sites force an excess third moment}

Use \cref{low:cubic,low:embedding} and the sector coordinates of \cref{low:state} with \(n=m^2,\ t=\beta/m,\ p=t^2/(1+t^2)\), where \(\beta>0\) is fixed sufficiently small after the Boolean root-degree constant. The state uses a center \(e_0\) and \(m\) transverse modes. The real symmetric trilinear form \(T\) has real trilinear norm at most one and \(\mathcal L T(v,v,v)\ge2\) on the normalized sign vector \(v\). In addition to the symmetric support and transpose invariance, the following facts follow from the exact signed marginals and the trace norm bound on the positive correction.

The vacuum probability in \(k\) sites equals \((1-p)^k+O(e^{-cm})\) uniformly in \(k\). The two-site probability that both sites are transverse equals \(p^2+O(e^{-cm})\).

Write \(U:\operatorname{Sym}^2\mathbb C^m\to\mathbb C^m\) for the flattening of \(T\), and use the normalized insertion coordinates for one and two transverse excitations in two sites. Take the Hermitian test with off-diagonal blocks \(U/2,U^*/2\) and zeros elsewhere. Its norm is at most \(\sqrt m/2\) by the real slice bound and complexification. Its score is at least
\[
(2-o(1))\sqrt{2}\,p^{3/2}\sqrt{1-p}.
\]
  Indeed in the signed mixture the sector weights are \(2p(1-p)\) and \(p^2\). The cross term is their geometric mean times the Boolean cubic value. By \eqref{low:normalized}, the positive correction changes the score by at most \(2^{-m}\sqrt m\).

For an orbital drawn from the common law let \(Q\) be its transverse probability, and put \(V=Q/p\). Choose its center amplitude real nonnegative by phase. On a transverse component \(z\) the real part \(\Re T(\bar z,z,z)\) is at most \(\|z\|^3\) by the real and imaginary decomposition in \eqref{low:flat}. Hence the score on this orbital is at most \(\sqrt{2}\sqrt{1-Q}\,Q^{3/2}\). From the test, the count probabilities and contraction to one site,
\begin{equation}\label{cm:3}
\begin{split}
 \mathbb E V^{3/2}&\ge 2-o(1)-C\sqrt m\,\epsilon_2/p^{3/2},\\
 |\mathbb E V-1|&\le (\epsilon_2+Ce^{-cm})/p,\qquad
 \mathbb E V^2\le 1+(\epsilon_2+Ce^{-cm})/p^2 .
 \end{split}
\end{equation}
All constants hereafter may depend on the fixed \(\beta\).

\subsection{Vacuum probabilities on different scales}

For \(2\le k\le n\), subtract the tangent at one from \(\phi_k(v)=(1-pv)^k\) on \(0\le v\le1/p\), obtaining the nonnegative function \(D_k(v)\). The vacuum comparison yields
\begin{equation}\label{cm:4}
\mathbb E D_k(V)\le\epsilon_k+Ce^{-cm}
             +kp\,|\mathbb E V-1| .
\end{equation}
In particular \(D_n(v)\) is bounded away from zero outside every fixed neighborhood of one. On \([0,2]\) this follows from a uniform positive lower bound on \(\phi_n''\), and for \(v\ge2\) from monotonicity. If \(\epsilon_2=O(m^{-4})\) and \(\epsilon_n\to0\) on any subsequence then \(V\to1\) in probability there. The second-moment bound gives uniform integrability of \(V^{3/2}\), contradicting \eqref{cm:3}. This proves the two-size assertion.

For the quantitative assertion set \(H\) equal to the maximum on the left of \eqref{cm:1}. We have
\[
\epsilon_2\le C H m^{-4},\qquad
 \epsilon_{\lfloor n/u\rfloor}\le C H/(\sqrt m\,u^{3/2})
                  \quad(1\le u\le m).
\]
For \(2\le u\le m,\ k=\lfloor n/u\rfloor\), the second derivative on \(1\le v\le u\) is at least \(c/u^2\), since \(k\asymp n/u,\ p\asymp n^{-1}\) and \((1-pu)^{k-2}\ge c\). Therefore \(D_k(u)\ge c\) uniformly. Equations \eqref{cm:3} and \eqref{cm:4} and monotonicity give
\[
\Pr(V\ge u)\le C(1+H)/(\sqrt m\,u^{3/2}),\qquad 2\le u\le m .
\]
The contribution from the mean error in \eqref{cm:4} is at most \(C(1+H)/(m^2u)\) and fits this bound. At \(u=5/4\) use \(k=n\) for the analogous \(C(1+H)/\sqrt m\) estimate. Bound \(V^{3/2}\) below the latter threshold by \((5/4)^{3/2}\). The interval \([5/4,2)\) and each dyadic interval \([2^j,2^{j+1})\) starting at \(2^j\le m\) contribute at most \(C(1+H)/\sqrt m\) each. Above \(m\) use \(\mathbb E V^2/\sqrt m\). In particular the dyadic contribution of a single interval starting at $u$ is bounded by $(2u)^{3/2}\Pr(V\ge u)$, and the term above $m$ is $O((1+H)/\sqrt m)$ by \eqref{cm:3}. This gives
\[
2-o(1)-CH/\sqrt m\ \le\ \mathbb E V^{3/2}\
 \le (5/4)^{3/2}+C(1+H)\log(2m)/\sqrt m .
\]
The constant gap proves \eqref{cm:1}. Only two sites, the full size and a logarithmic list of other retained sizes were needed. The rest of the proof concerns the upper bound.

\subsection{Local comparison over a longer interval}

Take \(D\) sufficiently large and write \(L=\log(2D)\). We aim for
\begin{equation}\label{cm:5}
C\min\{1,\ y/L,\ y^{3/2}/L,\ \sqrt D\,y^2/L\}.
\end{equation}
This implies \eqref{cm:2}. If \(\delta\ge L/\sqrt D\), then \(y\ge L^2/D\) at every size and the linear estimate in \cref{up:linear} gives \eqref{cm:5} immediately. If \(n\ge D^3\), then \(y\le 1/D\) at every size and the quartic estimate in \cref{up:quartic} suffices. Bounded dimensions use the quartic estimate and a larger absolute constant. In the remaining range \(\delta<L/\sqrt D,\ n<D^3\), any error \(Ce^{-cD}\) is harmless at all sizes.

Use the notation and construction of \cref{up:calibrated}, changing \(m\) from its meaning in the lower proof. In particular
\[
m=2D+1,\quad R=10D,\quad M=4R,\quad h=K\delta,\quad b=\sqrt k\,h,
\]
and \(K\) is a sufficiently large fixed constant. The repaired real functional \(F_x=F_x^0+\alpha_x\omega\) of mass \(p_x\) is positive through root degree \(M\) on the unit sphere in \(\mathbb R^m\). The repair has total mass \(A\le e^{-cD}\). Use \(F=F_x/p_x\) at positive mass, and centers weighted by \(p_x/(1+A)\). Let
\[
G(v)=\bigotimes_i\left(\frac{w_i(v)w_i(v)^*}{s_i(v)}\right)^{\otimes k},
 \qquad
 w_i(v)=(1+h^2 r_i+\mathrm i hq_i)x_i+h z_i,\quad s_i=\|w_i\|^2
\]
with the center direction at a zero vector. These maps disregard the slack coordinate. Let \(J_k\) be the degree-\(\le6R\) polynomial of \eqref{up:cal-4}. On the original variables \(w_i=u_i,\ s_i=1\). Write \(Z\) for the conditional sign construction of \cref{up:interpolation}, averaged over its posterior nodes at fixed \(F\).

We need the approximation by \(Z\) through \(b^2\le c_1 L\) for a sufficiently small fixed \(c_1>0\). The signed estimate in \eqref{up:cal-5} continues to hold since \(y/R=O(L/D)\). For the polynomial comparison, let \(a_j\) be the sum of costs at degree \(j\) in the sense of \cref{up:calibrated}, using the complete series without either cutoff. We claim that for any fixed \(B\ge1\) and sufficiently large \(D\),
\begin{equation}\label{cm:6}
\sum_{j\ge0}a_j B^j\le C\exp(C b^2 B^2).
\end{equation}
The weighted coefficient estimate of \cref{up:calibrated} applies directly with weight \(B\). Indeed \(h\le KL/\sqrt D\), so \(hB\) is sufficiently small for every fixed \(B\) at large \(D\). The estimate allows \(b^2\) to grow, which is essential in this step.

Take \(B\) larger than twice both the exponential constant in \eqref{up:interp-1} and \(\sqrt2\). On the real ball \(\|v\|\le\sqrt2\), dropping the two cutoffs costs at most \(2^{-R}C e^{C b^2 B^2}\), since every omitted term has degree \(>R\). This also bounds the effect of replacing \(J_k\) by \(G\) on the sign law. In particular \(J_k\) is bounded by two there. The comparison before calibration satisfies
\begin{equation}\label{cm:7}
\|F J_k-\mathbb E G(Z)\|_1
 \le
 \begin{cases}
 C b^3/\sqrt m+Ce^{-cD}, & b\le b_0,\\
 C m^{-1/4}, & b_0<b,\ b^2\le c_1 L ,
 \end{cases}
\end{equation}
using the small absolute constant \(b_0<1\) of \eqref{up:cal-8} on the first line. On the second line use \eqref{cm:6} and \eqref{up:interp-1}, then take \(c_1\) small after \(B\). The integrated target is the center average of \(FJ_k\) up to \(Ce^{-cD}\) by signed reconstruction and the small repair. When \(b^2>c_1L\) the diameter suffices for \eqref{cm:5}.

\subsection{A distribution of scales to restore the third moment}

Let \(F_\theta\) be the posterior at a node \(\theta\) of \cref{up:interpolation}, with mean \(\mu\), covariance \(S\), and centered sign perturbation \(g\) from the eigenbasis of \(S\). Thus \(Z=\mu+g\), \(\|g\|\le1\) and \(\mathbb E g^{\otimes3}=0\) at each node. Here \(2(M-m/8)\ge6R\).

At this node there exists a genuine centered random vector \(W\) with
\begin{equation}\label{cm:8}
\mathbb E WW^\top=S,\qquad
 \mathbb E W^{\otimes3}=F_\theta[(v-\mu)^{\otimes3}],\qquad
 \mathbb E\|W\|^4\le C .
\end{equation}
Apply \eqref{up:q-match} on the full sphere including the slack coordinate, with $N=s=m$, $\Psi=F_\theta$, $t=v$ and $z=v-\mu$. Apply \cref{th:gaussian} with degree parameter $M$ and ratio parameter $1$. Thus every posterior retains root degree $M-\lfloor m/8\rfloor\ge m+4$ and their average agrees with $F$ through degree $6R$. The weight $\|v\|^{2m}$ and the sixth radial moment both equal one by the sphere relation. The fourth-moment cost in \eqref{cm:8} is therefore bounded by an absolute constant.

Choose \(\Lambda\) to be the largest power of two at most \(\sqrt D/(K L)\). For large \(D\), \(\Lambda h\le1\) and the number \(N\) of dyadic scales \(2,4,\ldots,\Lambda\) is comparable to \(L\). Choose \(\lambda\) uniformly from this list, independently of the node. The factor \(\lambda^{-3}\) compensates exactly for the amplification of the third moment. Given \(\lambda,\theta\), use the label
\begin{equation}\label{cm:9}
V_\lambda=
 \begin{cases}
 \mu+\lambda W,&\text{with probability }\lambda^{-3},\\
 \mu+c_\lambda g,&\text{with probability }1-\lambda^{-3},
 \end{cases}
 \qquad
 c_\lambda^2=\frac{1-\lambda^{-1}}{1-\lambda^{-3}},\quad c_\lambda>0 .
\end{equation}
The covariance weights are $\lambda^{-1}$ and $1-\lambda^{-1}$. The first branch supplies the entire centered third moment. Here we use the conditional signs from \cref{up:interpolation}, whose centered third moment is zero.  Thus each scale agrees with \(F_\theta\) through degree three, and \(\mathbb E\|V_\lambda\|^4\le C\lambda\). Write \(V_*\) for the final mixture at fixed center, averaging also over nodes. It matches \(F\) through degree three with \(\mathbb E\|V_*\|^4\le C\Lambda/L\).

No measurability of the selection in \eqref{cm:8} is needed. Before choosing these laws take finite positive quadrature over the centers preserving the masses \(p_x,\alpha_x\), all the \(F_x J_k\) used here and the matrices \(F_x^0(w_i w_i^*)\). These functions are continuous in ambient coordinates since the physical expressions and uniform repair are independent of transverse bases. Alternatively, compact center frames can be included as coordinates. At each center preserve the posterior moments through \(6R\) and sign-law power matrices for the finitely many eligible \(k\) by a second finite quadrature. The posterior data and ordered orthonormal eigenbases lie in a compact set after taking their closure. Every limit retains sphere positivity, the eigenbasis identities and the bounds on the sign law. The powers on that support are continuous because their center coordinates stay bounded away from zero. The compact convex hull therefore contains the required barycenter, and \eqref{cm:8} applies at every selected node including limit points.

\subsection{Error before calibration}

For \(\lambda\le1/b\), use the Taylor polynomial of \(G\) through degree three. Its terms agree with those of \(J_k\), and the rest of \(FJ_k\) costs \(Cb^4\) for \(b\le b_0\) by the geometric estimate of \cref{up:calibrated}. Here the required shapes of the raw moment tensors up to \(6R\) can be bounded by \(C^j\) at degree \(j\) using \eqref{up:interp-1} and the bounded sign labels. The global trace norm remainder on a genuine \(v\) is at most \(Cb^4\|v\|^4\) by \cref{up:quartic}, applied to the affine displacement \(w_i(v)-x_i\) of norm at most \(Ch\|v\|\). Thus for \(b\le b_0\), after averaging nodes, this scale costs at most \(Cb^4\lambda\).

At any scale one also has
\begin{equation}\label{cm:10}
\|\mathbb E G(V_\lambda)-\mathbb E G(Z)\|_1\le C b^2/\lambda .
\end{equation}
To see this conditionally at \(\theta\), expand at \(\mu\). The pre-normalization vectors there have lengths bounded below by \(1/2\), so the global first-order Taylor remainder is at most \(C b^2\|v-\mu\|^2\) by the same argument as \cref{up:quartic}, rescaling the base orbitals to unit length. The centered rare branch after weighting therefore differs from its weight times \(G(\mu)\) by at most \(C b^2/\lambda\). For the sign branch let \(f(c)=\mathbb E G(\mu+c g)\). Then \(f'(0)=0\), and \(\|f''(c)\|_1\le C b^2\) on \([0,1]\) by the normalized projector derivative bound at each point, since \(\|g\|\le1\) and the base vector lengths stay above \(1/2\). Thus \(\|f(c_\lambda)-f(1)\|_1\le C b^2/\lambda\) and \(\|f(1)-G(\mu)\|_1\le Cb^2\). These prove \eqref{cm:10}.

For \(b\le b_0\), sum \(Cb^4\lambda\) over scales \(\lambda\le1/b\) and use \eqref{cm:10} with \eqref{cm:7} on the larger scales. If all scales are in the first range the cost after division by \(N\) is at most \(Cb^4\Lambda/L\), bounded both by \(C\sqrt D\,b^4/L\) and by \(Cb^3/L\) since \(b\Lambda\le1\). Otherwise it is at most \(C b^3/L+C e^{-cD}\). In this latter case \(b>1/\Lambda\ge1/\sqrt D\), so the estimate fits both small-\(b\) terms in \eqref{cm:5}. For \(b_0<b,\ b^2\le c_1 L\), use \eqref{cm:10} at all scales and \eqref{cm:7}, giving \(Cb^2/L+C m^{-1/4}\). This fits \eqref{cm:5} since \(b\ge b_0\) and \(b=K\sqrt y\). All size comparisons have used the same law.

\subsection{Exact individual one-site constraints}

For the mixed law \eqref{cm:9} the tilt is done \emph{after} mixing scales and posterior nodes at each center. This is different from the sign-only coupling. Use the coupling from \cref{up:quartic}. At fixed \(x\), write \(v=V_*\), \(\rho_x=\alpha_x/p_x\), and \(\tau_i=s_i/\mathbb E s_i\), with the expectations conditional on the center. The true variables satisfy \(s_i=1\) and \(s_i-1=2h^2r_i+h^4r_i^2+h^2q_i^2+h^2\|z_i\|^2\). Cubic matching gives, for any affine matrix function \(A(v)\),
\[
\mathbb E[(s_i-1)A(v)]=\rho_x\,\omega[(s_i-1)A(v)] .
\]
In particular \(|\mathbb E s_i-1|\le C\rho_x h^2\), so the denominator is bounded below. For \(A\) equal to the first-order Taylor polynomial of the joint powers or of a single species' powers, \(\|A(v)\|_1\le C(1+b\|v\|)\). It follows that \(\|\mathbb E[(\tau_i-1)A]\|_1\le C\rho_x h^2(1+b)\). Also
\begin{equation}\label{cm:11}
\mathbb E(\tau_i-1)^2\le C h^4\,\Lambda/L,\qquad
 \mathbb E[|\tau_i-1|\|v\|^2]\le C h^2\,\Lambda/L .
\end{equation}
These follow from \eqref{cm:9}, the explicit expansion of \(s_i-1\), and Cauchy--Schwarz. Here \(\Lambda/L\ge1\) for sufficiently large \(D\).

At each center maximally couple two draws \(v_A,v_B\) from the respective tilted laws, using their common density \(\min(\tau_A,\tau_B)\) on equal draws. Output species \(i\) of draw \(v_i\). Denote the two powers from a single draw by \(A(v),B(v)\) and the center powers by \(A_0,B_0\). The change to weighting the full product by \(\tau_A\) costs at most
\[
C\rho_x h^2(1+b)+C b^2h^2\Lambda/L
\]
by the affine estimate, \eqref{cm:11} and the global first-order Taylor remainder. In the subsequent change \(\mathbb E[A(v_A)\otimes(B(v_B)-B(v_A))]\), the term with \(A_0\) obeys the same bound by the difference of the two weights. The rest vanishes on matched draws. Insert \(B_0\) between the two powers. On unmatched draws the expected squares of \(\|A(v_A)-A_0\|_1\) and each \(\|B(v_i)-B_0\|_1\) are at most \(C b^2 h^2\Lambda/L\) with the event indicator included, by the bound \(C b\|v_i\|\) on each distance and the residual densities dominated by \(|\tau_A-\tau_B|\). Cauchy--Schwarz gives the same order for the product.

The center average of \(\rho_x\) is exponentially small. Since \(\Lambda\le\sqrt D,\ h\le b,\ h\Lambda\le1\), the remaining cost \(Cb^2 h^2\Lambda/L\) is bounded by each of \(C\sqrt D\,b^4/L,\ C b^3/L,\ C b^2/L\). When $b^2\le c_1 L$ these estimates, together with the diameter bound, give \eqref{cm:5}. For larger sizes the same calibrated law works by the diameter alone. Each tilted singleton equals \(\mathbb E[w_iw_i^*]/\mathbb E s_i\) even if some original labels vanish. The numerator is \(F(w_iw_i^*)\) by quadratic matching. Removing the denominator costs \(|\mathbb E s_i-1|\). Averaging therefore gives the required physical singleton up to \(Ce^{-cD}\) by \eqref{up:cal-3} and the original kernel identity. The final finite quadrature and purification coupling in \cref{up:calibrated} restore both exactly at exponentially small cost for \(k\le n<D^3\). This proves \eqref{cm:2}.

\Needspace{.33\textheight}
\section{Preserving both one-particle states}\label{app:means}
We prove \cref{main:means}. Here $m,n$ are the parent lengths. Write $l=\ell$ in this appendix. Let $R=R((m,n),(k,l))$, $S=\sqrt l/(m^3n)$ and $P_j(u)=P_u^{\otimes j}$ for unit vectors. Constants in the upper bound may depend on $d_A,d_B$.

\subsection{Coupling the two sets of weights}
Use \cref{sec:ensemble,sec:reconstruct,sec:short}. Suppose $m$ is above the fixed cutoff in \cref{sec:localize}. Use a single quadrature that includes the two unnormalized one-particle projectors and the moment identities in \eqref{eq:weighted}. There are finitely many centers $(x,y)$ with probability weights. At each center there is a joint random displacement $(z,w)$ matching a localized sphere functional through degree three in real coordinates. Set

\[
 s=\norm{x+z}^2,\quad t=\norm{y+w}^2,\quad
 A=P_k((x+z)/\sqrt s),\quad B=P_l((y+w)/\sqrt t).
\]
Use the center at zero denominator. Write $\E$ for the average over centers and samples, $\E_c$ for the conditional average at a center. With the convention that $A_1,B_1$ are the respective one-site projectors, the needed facts are
\begin{align}
  &\norm{X_{k,l}-\E[sA\otimes B]}_1\le C R,\qquad
       \E[sA_1]=X_{1,0},\quad \E[tB_1]=X_{0,1}, \label{j:input}\\
  &\E_c s=\E_c t=1,\qquad
       \E_c[(s-t)f(z,w)]=0\quad(\deg f\le1),\label{j:lin}\\
  &\E[(m^2\norm z^2+n^2\norm w^2)^2]\le C,\qquad
       \E|s-t|^2\le C/m^4.\label{j:mom}
\end{align}
The first approximation is the common ensemble in \eqref{eq:G}, weighted on the shorter block. Both separate marginal identities follow from the unnormalized quadratic projectors and moment matching. Equation~\eqref{j:lin} follows because the formal displacements $u-x,v-y$ satisfy $s=t=1$ on the spheres and the displayed products are cubic. For the last estimate, $s-1=2\operatorname{Re}(x^*z)+\norm z^2$. The quadratic moment of the first term matches the localized moment of $\norm{u-x}^4$ by the sphere identity. Its integral is $O(m^{-4})$ by the kernel estimate in \cref{lem:kernel}. The actual fourth moment of $z$ is bounded separately by the first part of \eqref{j:mom}. Use the same argument for $t$. No agreement of fourth moments is required.

\panel{The coupling}
Retain the same centers. At each center, couple the two probability measures with densities $s$ and $t$ relative to the joint sample law. Match their common part with density $\min(s,t)$ identically and couple the remaining equal masses by their normalized product, omitting a zero residual. From the first sample take $A$, from the second take $B$. This is an ensemble of powers, independent of $k,l$, and both one-site marginals are exact. Denote the two coupled samples by $i,j$, so the old model uses $(A_i,B_i)$ and the new one $(A_i,B_j)$.

\panel{Estimating the change}
Write $A_0=P_k(x), B_0=P_l(y)$. The following uniform bounds are immediate from the pure-power overlap formula and the second derivative estimate in \cref{lem:taylor}.
\[
 \norm{A-A_0}_1\le C\sqrt k\norm z,\quad
 \norm{B-B_0}_1\le C\sqrt l\norm w,\quad
 \norm{B-B_0-D_y(w)}_1\le C l\norm w^2.
\]
Here $D_y$ is the real differential of the normalized power at $w=0$. Indeed on the ball $\norm w\le1/2$ the second derivative along $w$ has rank at most three and Hilbert--Schmidt norm $O(l\norm w^2)$ by twice differentiating the overlap in both variables. Outside the ball use the bounded projectors and the first derivative bound.

Expand $A_i=A_0+(A_i-A_0)$. The term with $A_0$ in the change is controlled at each center by $\norm{\E_c[(t-s) B]}_1$. Equation~\eqref{j:lin} removes the constant and linear terms. By \eqref{j:mom} the averaged cost is at most
\[
                        Cl\,\E |s-t|\norm w^2\le C l/(m^2 n^2).
\]
The remaining term vanishes on the common part. On the unmatched part the marginal densities are $(s-t)_+$ and $(t-s)_+$. The squared distance of $A_i$ from $A_0$ integrated there is at most $Ck\E|s-t|\norm z^2\le Ck/m^4$. The integral of the squared norm of $B_i-B_j$ is at most $Cl\E|s-t|\norm w^2\le Cl/(m^2 n^2)$ by using $B_0$ in between. Cauchy--Schwarz gives a joint cost $C\sqrt{kl}/(m^3n)$. This equals $CS$ if $k=1$ and is absorbed by $R$ otherwise. Indeed for $k\ge2$,
\[
       \frac{\sqrt{kl}}{m^3n}
            =\sqrt{\frac{1}{m^4}\frac{kl}{m^2n^2}}
            \le \frac12\left(\frac{k(k-1)}{m^4}+\frac{kl}{m^2n^2}\right).
\]
This proves the upper estimate for long blocks.

\panel{A short first block}
If $m$ is bounded, use \cref{sec:short}. Retain one untransposed site of the first block and trace out its others. For $k=1$ the result has a common model $\sum p_i A_i\otimes P_l(v_i)$ with $A_i$ pure, the correct first marginal and error $Cl/n^2$. For $k\ge2$ the requested estimate is automatic for any extension of this model by powers of the $A_i$, since $R\ge2/m^4$.

For the remaining adjustment put $T^2=\sum_i p_i P_{v_i}$ and $D^2=X_{0,1}$, using positive square roots. Then $\norm{T^2-D^2}_1\le C/n^2$. The matrix of columns $\sqrt{p_i}v_i$ is $TU$ for a coisometry $U$ by polar decomposition, with zero columns appended if necessary. In fact the partial isometry in the polar decomposition can be completed by mapping unused orthogonal directions in the column index space onto $\ker T$. Write the columns of $DU$ as $\sqrt{q_i}y_i$. This realizes the desired second mean. For $K=T-D$,
\[
 \Tr K^2\le\Tr |K|(T+D)
 =\Tr\big(\operatorname{sgn}(K)(T^2-D^2)\big)\le\norm{T^2-D^2}_1 .
\]
The first inequality holds on diagonal entries in an eigenbasis of $K$, and the equality follows by expanding $KT+DK$ and using cyclicity. Since $UU^*=I$, the squared Hilbert--Schmidt distance of the two column matrices is $\Tr K^2$. Thus $\sum_i|p_i-q_i|\le C/n$ by Cauchy--Schwarz and

\[
  \sum_i\min(p_i,q_i)\norm{v_i-y_i}^2\le
  \sum_i\norm{\sqrt{p_i}v_i-\sqrt{q_i}y_i}^2\le C/n^2 .
\]
Couple indices of laws $p,q$ by matching their common masses, and output $A_i$ with $P_l(y_j)$. The unmatched cost is $O(1/n)$ and the matched cost is $O(\sqrt l/n)$ by Cauchy--Schwarz. This gives the asserted rate for every $l$ with both marginals exact.

\subsection{A witness whose expensive term disappears}
The bounds of \cref{cor:unequal} give $\Omega(R)$ in the dimensions here. It remains to treat $k=1$ and $n/m\ge\sqrt l$, since otherwise $S\le R$ by the arithmetic--geometric mean inequality or the mixed term in $R$.

Start on the real unit sphere with $u=(u_0,x)\in\R^5$, $x=(x_1,x_2,x_3,t)$. Use the Choi--Lam quartic~\cite{CL}
\[
 p(x)=x_1^2x_2^2+x_2^2x_3^2+x_3^2x_1^2+t^4-4x_1x_2x_3t.
\]
It is nonnegative by the arithmetic--geometric mean inequality. In any representation as a sum of squares of quadratics, the roots must be homogeneous by the vanishing constant and quadratic terms. There can be no $x_i^2$ in a root, since the coefficient of $x_i^4$ is zero for $i\le3$. The missing $x_i^2t^2$ then excludes $x_it$. This leaves no way to form $x_1x_2x_3t$.

Let $A(u)=\norm x^2$. For cyclic permutations $(i,j,h)$ of $(1,2,3)$, the four groups of coordinates of $b(u)\in\R^{13}$ are
\[
         u_0x\,,\qquad x_i^2,\qquad
         x_ix_j+\tfrac23 x_h t,\qquad
         \tfrac{\sqrt{14}}3 x_i t .
\]
Expansion gives $\norm b^2=u_0^2\norm x^2+\norm x^4-p(x)=A-p$. Extend all forms by their real symmetric matrices to Hermitian forms, and by zeros outside the first five coordinates. Then $A\ge\norm b^2$ on the entire complex unit sphere. Indeed the vector of form values is a convex combination of those on the normalized real and imaginary parts, with unused weight at zero.

For $v\in\C^{d_B}$ unit, let $v'$ contain all coordinates except $v_0$. Write $g_i(v)=\operatorname{Re}(\bar v_0 v_i)|v_0|^{2l-2}$ for $1\le i\le13$. With $L=B n/m$ and $B\ge1$ constant, define
\[
        F(u,v)= A(u)-2L\, b(u)\cdot g(v)+L^2\norm{v'}^2 .
\]
Since $\norm g\le\norm{v'}$, this is nonnegative. It is the product-state symbol of an observable on one and $l$ particles. The observable for $g_i$ is
\[
        \frac{\ket{0^l}\bra{i;1}+\ket{i;1}\bra{0^l}}{2\sqrt l},
\]
where $\ket{i;1}$ is the normalized symmetric one-excitation vector. Indeed $\langle i;1\mid v^{\otimes l}\rangle=\sqrt l\,v_i v_0^{l-1}$. The last term of $F$ uses the mean transverse one-site projector times $L^2$. Upon comparing states with the same mean one-site marginal on the longer block it cancels \emph{exactly}. Since $l\le(n/m)^2$ in this part of the proof, the remaining observable has norm $\le C(1+L/\sqrt l)\le C'L/\sqrt l$. Our aim is thus a negative expectation of order $m^{-4}$ uniform in the aspect ratio.

\subsection{An anisotropic sum-of-squares obstruction}
\begin{lemma}\label{j:obstruct}
Write $F_l$ for $F$ at retained size $l$, with $L=Bn/m$. There are absolute constants $B\ge1,\eta>0$ such that for every $1\le m\le n$ no convex combination of the family
\[
       \big\{F_l+\eta/m^4:1\le l\le\min(n,(n/m)^2)\big\}
\]
on $S^4\times S^{13}$ is a sum of squares of real polynomials of separate degrees at most $m,n$.
\end{lemma}
\begin{proof}
Suppose otherwise. Take $B\to\infty$ and $\eta=1/B$. For each $B$ take offending lengths and stack the square roots as the components of a vector polynomial $G(u,v)$, so $\norm G^2=\sum_l\theta_l F_l+\eta/m^4$ on the real spheres for probability weights on the allowed indices. Constants below are independent of all lengths, the number of roots and $B$ sufficiently large.

Restrict to the real graph
\[
  v(u)=(1,b(u)/L)(1+\norm{b(u)}^2/L^2)^{-1/2}.
\]
Putting $q=\norm b^2/L^2$, direct substitution gives
\[
 F(u,v(u))=p(x)+\norm b^2\big[1+(1+q)^{-1}-2(1+q)^{-l}\big].
\]

The bracket lies between zero and $2lq$. Since $l\le(n/m)^2$ and $\|b\|^2\le\|x\|^2$, the correction is at most $2\|x\|^4/B^2$. For a real unit $z\in\R^4$ let $u(r)=(\cos r,z\sin r)$ and $H_z(r)=G(u(r),v(u(r)))$. In particular $\|H_z(r)\|\le C(\sqrt\eta/m^2+r^2)$ for real $r$.

\panel{A bound at scale $1/m$}

Extend $r$ to the strip $|\Im r|\le1$, using the real polynomials $b$ and the bilinear square $\sum b_i^2$ in $q$. The denominator has an analytic square root near 1. Uniformly $v\cdot v=1$ and $\norm{v-e_0}\le C/L$. Each such complex value can be written
\[
 v=v_*\cosh t+\mathrm i\,w\sinh t,\quad 0\le t\le C/L,
 \quad\norm{v_*-e_0}\le C/L,
\]
for real orthonormal $v_*,w$, by splitting real and imaginary parts. For any fixed \emph{real} unit $u$, the vector trigonometric polynomial
$h(\theta)=G(u,v_*\cos\theta+w\sin\theta)$
has degree $\le n$. On the real line the sum-of-squares identity implies $\norm{h(\theta)}\le C(1+L|\sin\theta|)$ from the transverse norm of this circle.

With $\zeta=e^{\mathrm i\theta}$, the function
\[
             \frac{\zeta^n h(\theta)}{1-(1-1/L)\zeta}
\]
is analytic on the closed disk and has boundary norm at most $CL$, since the modulus of the denominator dominates $c(L^{-1}+|\sin\theta|)$. Apply the scalar maximum principle against each unit vector. At $\zeta=e^{-t}$ the denominator is at most $1/L+t=O(1/L)$, so $\norm{h(\mathrm i t)}\le C e^{nt}\le C e^{Cm}$. This estimate is uniform over all real $u$. Holding this complex $v$ fixed, continue the first argument along its circle. The same disk argument with no denominator and degree $m$, in either half-plane, costs at most $e^m$. Thus
\[
             \sup_{|\Im r|\le1}\norm{H_z(r)}\le C e^{C_1m}.
\]
In particular no prefactor depending on $n/m$ remains.

On $0\le\Im r\le1$ consider $e^{\mathrm i C_1mr}H_z(r)/(r+\mathrm i/m)^2$. Its norm is uniformly bounded on the lower edge by the real estimate and on the upper edge by the strip estimate. On the vertical sides of expanding rectangles it tends to zero for fixed $m$. Applying the maximum principle to scalar projections and using reflection gives
\[
             \sup_{|r|\le1/m}\norm{H_z(r)}\le C/m^2 .
\]
For $\norm z\le1$ use $u_z(r)=(\cos(r\norm z),z\sin(r\norm z)/\norm z)$ with the continuous interpretation at zero. This just rescales the argument for the unit direction. The same disk estimate holds. Cauchy's formula now bounds the Taylor remainder after degree two at $\delta/m$ by $C\delta^3/(m^2(1-\delta))$ for $0<\delta<1$.

\panel{Extracting the forbidden quartic}
Set $\delta=\eta^{1/8}$. Taylor expand $H_z$ through order two at zero and evaluate at $\delta/m$. After multiplication by $m^2/\delta^2$ this gives a vector polynomial $Q(z)$ of degree at most two with uniform remainder $O(\delta)$ on the unit ball by the disk estimate. Polynomial dependence holds because the curve is the exponential chart evaluated at $rz$. The squared norm of the rescaled unexpanded vector converges uniformly to $p(z)$. Indeed the shift contributes $\eta/\delta^4$, the graph error is $O(B^{-2})$ and the sine factor divided by its argument tends uniformly to one.

Consequently $\norm{Q(z)}^2\to p(z)$ uniformly. The coefficient vectors of $Q$ have bounded norms by interpolation at fixed unisolvent points in the ball. Their Gram matrices have bounded size and entries independently of the number of roots. A converging subsequence gives a positive semidefinite Gram representation of $p$ by quadratics, a contradiction.
\end{proof}

\subsection{Producing the PPT state}
Work in the finite-dimensional space of polynomials restricted to these spheres, of separate degrees at most $2m,2n$. The cone of sums of squares in Lemma~\ref{j:obstruct} is closed. Indeed use an orthonormal basis for the root space with respect to uniform probability on the product of spheres. The integral of a represented polynomial equals the trace of its positive Gram matrix, so a convergent sequence has a subsequence of bounded, convergent Gram matrices.

Separate the compact convex hull of all $F_l+\eta/m^4$ strictly from the cone. The resulting functional $\Lambda$ is nonnegative on squares and can be normalized by $\Lambda(1)=1$. To check this, the sum of squares of the orthonormal basis is constant by orthogonal invariance. If $\Lambda(1)=0$, positivity and Cauchy--Schwarz give zero on all products of basis elements. Those products span the test space. Hence
\[
 X=\Lambda(P_m(u)\otimes P_n(v)),\qquad \Lambda(F_l)<-\eta/m^4\quad\text{for all allowed }l
\]
defines a trace-one Bose state. Positivity follows by testing any vector and separating the real and imaginary parts of the resulting squared amplitude. Every partial transpose fixes $X$ since each real projector is transpose invariant. Embed isometrically by real coordinate inclusion for larger dimensions.

Let $Y$ be any power mixture on $1,l$ sites and $\alpha=\norm{Y_{0,1}-X_{0,1}}_1$. The witness is nonnegative on $Y$. By its operator bounds,
\[
   \eta/m^4 \le (C L/\sqrt l)\norm{Y-X_{1,l}}_1 + L^2\alpha .
\]
Thus for $\alpha\le c_0/(m^2 n^2)$ with a sufficiently small absolute $c_0$ the lower bound is $c\sqrt l/(m^3 n)$. For long $m$ the upper construction before coupling allows $\alpha\le C_{d_A,d_B}/(m^2 n^2)$ by taking $k=l=1$. For bounded $m$ use the original reference construction instead. Consequently the tolerance that allows the original order $R$ is determined up to constants whenever $S/R$ diverges. If $S=O(R)$ the two bounds already have the same order at zero tolerance. The same lower-bound state works for all $l\le\min(n,(n/m)^2)$ at fixed $m,n$.

\panel{Extension to arbitrary products}
On $v_1\otimes\cdots\otimes v_l$ the same off-diagonal observables have joint expectation vector
\[
  \frac1l\sum_{j=1}^l \Re(\bar v_{j0}v'_j)\prod_{h\ne j}|v_{h0}|^2
\]
restricted to the first thirteen transverse coordinates. Its squared norm is at most $l^{-1}\sum_j\norm{v'_j}^2$ by convexity. Thus the witness is nonnegative on every fully separable state with the last observable taken to be the mean transverse projector. The previous argument requires only the prescribed mean long-block marginal.

\subsection{Local detection with bounded scores}
Let $\norm{\cdot}_{\rm LO}$ be the supremum of the classical $\ell^1$ norm of the outcome difference over separate local measurements of the individual particles. Shared randomness and a final bounded score are allowed. The lower bound for $R$ already uses this norm. For the new term $S$ it suffices to realize each off-diagonal observable for $g_i$ by local measurements with score bounded by $C/\sqrt l$.

For $\zeta$ uniform over the $(l+1)$-st roots of unity set
\[
     C_\zeta=\ket0\bra0+\frac{\zeta}{\sqrt l}\ket0\bra i,\qquad
     \E_\zeta\,\bar\zeta\, C_\zeta^{\otimes l}=\ket{0^l}\bra{i;1}.
\]
Indeed the phase average extracts the term with exactly one transverse index. At each site the contraction $D=C_\zeta/\sqrt{1+1/l}$ is the first moment of a POVM with unit-modulus complex outcomes. For example, embed the system by the isometry $v\mapsto(Dv,\sqrt{I-D^*D}\,v)$, extend its columns to a unitary on the doubled space and compress that unitary's spectral measure to the first summand. Its first moment is $D$.

Multiply all local outcomes, multiply by $\bar\zeta(1+1/l)^{l/2}$ and take the real part. The score is bounded by $\sqrt e$. Dividing by $\sqrt l$ realizes $g_i$. Multiply this score by the local measurement of the corresponding Hermitian form in $b$ on the first site. Their norms are bounded absolutely. The term $A$ is a one-site test, and the large last term has expectation difference bounded directly by the calibration error. Thus
\[
   \frac{\eta}{m^4}
      \le \frac{CL}{\sqrt l}\norm{Y-X_{1,l}}_{\rm LO}+L^2\alpha
\]
for every fully separable $Y$, now with $\alpha=\|l^{-1}\sum_{j=1}^l Y_{B_j}-X_{0,1}\|_1$. Here $Y_{B_j}$ denotes the marginal on the $j$th site of the longer block. Combining this estimate with \cref{cor:unequal} for $R$ proves \cref{main:means}.

\panel{Operational qualification}
This test distinguishes the constructed PPT state from all fully separable competitors obeying the calibration constraint, using measurements on individually accessible sites. The attainable scores shrink with $m,n$ after normalization. In a gas without separate particle addressability this local protocol need not be the simplest implementation. The underlying witness uses a mean population and coherence between the all-zero and symmetric one-excitation sectors.

\panel{Full retention}
When $k=m\ge2$ the arithmetic--geometric mean estimate above absorbs $S$. At $m=k=1$ and $l=n$ we have $S=n^{-1/2}$ and $R=n^{-1}+(n-1)/n^3$. For the stated sharpness dimensions the change in order persists even when every particle is kept.

\Needspace{.33\textheight}
\section{Channels, optimization and relative entropy}\label{app:applications}

\subsection{Broadcast channels with PPT Choi states}\label{sec:channel}
Can receivers who pool all their outputs tell whether the sender used a quantum channel or measured the input once and prepared the same pure state for everyone? We allow the receivers to hold a reference initially entangled with the input.

Let $\Phi$ be a quantum channel from a $D$-dimensional input to $n$ copies of $\C^d$, with output supported on $\Sym^n\C^d$. Write $\Phi_k$ for its marginal on $k$ outputs. We use the diamond norm without a factor of $1/2$. For a difference of channels it is the supremum of the trace norm of the output difference over all joint input states with a reference. A channel is entanglement breaking if it always produces a state separable between the reference and the full output.

Chiribella \cite[Theorem~4]{Chiribella} constructed a single measure-and-prepare channel with identical pure outputs whose $k$-output marginals approximate $\Phi_k$ with diamond-norm error at most $2dk/n$ for all $k$. We ask how the error changes if the Choi state is PPT on $\lfloor n/2\rfloor$ outputs, with the input reference on the untransposed side.

For one receiver an $O_d(n^{-2})$ bound already follows from Navascu\'es, Owari and Plenio \cite[Theorem~3, Eqs.~(8)--(11)]{NOP}. For $d\ge2$ their cut places the reference with $\lceil n/2\rceil$ outputs. For either parity of $n$, their result applied to the Choi state of $\Phi_1$ gives a separable state by mixing it with $(I_D/D)\otimes(I_d/d)$ at noise weight $\varepsilon=O_d(n^{-2})$. The resulting channel $(1-\varepsilon)\Phi_1+\varepsilon\Tr(\cdot)I_d/d$ is entanglement breaking \cite[Theorem~4]{HSR} and has diamond distance at most $2\varepsilon$ from $\Phi_1$.

Under the PPT assumption we obtain error $O_d(k/n^2)$ for every $k$ with a common simulation. The extra factor of $1/n$ at fixed $d$ makes the error vanish even when $k=n$. Broadcast channels have a single input. The permutation-covariant setting of \cite{BBFS,YBD} concerns several input and output systems and approximation by tensor powers of channels.

\begin{proof}[Proof of \cref{th:channel}]
For $d=1$ the unique output is a fixed pure power and the error is zero. Assume $d\ge2$. The Choi state determines a single input measurement. To obtain an error bound independent of the input dimension $D$, we estimate the error directly on each joint input and reference state.

Let $\mathcal S_{n,k}$ denote average conjugation by $U^{\otimes k}$ for the law of \cref{lem:kernel} at length $n$. These maps commute with taking marginals in the sense that tracing out $n-k$ outputs after $\mathcal S_{n,n}$ amounts to applying $\mathcal S_{n,k}$ to the marginal.

\panel{A single input measurement}
Set $\ket{\Omega_D}=D^{-1/2}\sum_{a=1}^D\ket{a}\otimes\ket{a}$ and $C_\Phi=(\id\otimes\Phi)(P_{\Omega_D})$. Apply \cref{sec:short} to $C_\Phi$ with its input reference. Only the output block is rotated. The smoothed Choi state for $n$ outputs is a finite sum $\sum_j W_j\otimes P_{v_j}^{\otimes n}$ with $W_j\ge0$. Since $\sum_j W_j=I_D/D$, the operators $M_j=D W_j^{\mathsf T}$ in the defining Choi basis form a POVM. By the Choi formula $\Psi_k=\mathcal S_{n,k}\circ\Phi_k$ for every $k$, as in \eqref{eq:diamond}.

\panel{Uniformity over the reference}
The unnormalized Choi matrix of $\Gamma_{\rm out}\circ\Phi$ is $D C_\Phi^{\Gamma_{\rm out}}\ge0$. Hence this composition is completely positive. Thus for any input with any reference the joint output $Z$ is PPT on the same cut. Its output block has Bose support, since its output marginal has that support and the joint state is positive. Write $Z_k$ for the marginal including the reference and $Y_k=(\id\otimes\mathcal S_{n,k})Z_k$. The same averaging map works for every input. By \cref{sec:short},
\[
                    \|Z_k-Y_k\|_1\le C_d\, k/n^2 .
\]
The constant depends only on the output dimension because \cref{lem:inverse,lem:signed} apply to the output block with the reference left untouched. Taking the supremum over input states proves the upper bound.

\panel{Matching channels}
Apply part \ref{it:pair} of \cref{th:lower} to a reference $R$ of length one and an output block of length $n$. It gives a single state $X$ for which $X_{R B^k}$ is at trace-norm distance at least $c_{D,d} k/n^2$ from all states separable across $R:B^k$. Use an eigenbasis of $\rho=X_R$, let $P$ denote its support projector, and let the inverse below be taken on the support. Define the unnormalized Choi matrix
\[
 J=(\rho^{-1/2}\otimes I)X(\rho^{-1/2}\otimes I)
                  +(I_D-P)\otimes P_v^{\otimes n}
\]
for any fixed unit $v$. It is positive with input marginal $I_D$ and is PPT across every cut, since a local filter preserves these properties of positivity under partial transposition. It defines a channel $\Phi$. Positivity of $X$ and $\Tr[(I-P)X_R]=0$ imply $(P\otimes I)X(P\otimes I)=X$. Consequently $(\sqrt\rho\otimes I)J(\sqrt\rho\otimes I)=X$. On the normalized input vector
$\sum_a\sqrt{\rho_{aa}}\,\ket{a}_R\ket{a}_{\rm in}$
the joint output is $X$. Every entanglement-breaking competitor gives a separable output on the same input. This proves the claimed diamond-norm lower bounds for the whole family.
\end{proof}

\panel{Event error with a reference}
For any reference and input state, the difference on the reference and the $k$ retained outputs has trace zero and trace norm at most the diamond error in \eqref{eq:diamond}. Its positive part therefore has trace at most $C_dk/(2n^2)$. This bounds the change in probability of any event on these systems, including at $k=n$.

\subsection{Energy bounds for growing observables}\label{sec:energy}
Let $H_t$ be a Hermitian observable on $t$ particles from each of two blocks of length $n$, with $1\le t\le n$. We want to minimize its expectation when all particles in each block are prepared in the same pure state. The level-$n$ semidefinite relaxation allows the marginal of any separately Bose-symmetric state $X$ that is PPT across the balanced cut, as in \cref{th:global}. Write
\[
 E_{\rm prod}=\min_{\|u\|=\|v\|=1}
 \Tr\!\left[H_t\big(P_u^{\otimes t}\otimes P_v^{\otimes t}\big)\right],
 \qquad
 E_{\rm PPT}=\min_X\Tr(H_t X_{t,t}).
\]
Every product candidate extends to a feasible state, so $E_{\rm PPT}\le E_{\rm prod}$. Conversely, \eqref{eq:growing} approximates the marginal of an optimizer by a mixture of product candidates. The mixture has energy at least $E_{\rm prod}$. Trace-norm duality therefore gives
\[
  0\le E_{\rm prod}-E_{\rm PPT}
       \le C_{d_A,d_B}\,\frac{t^2}{n^4}\,\|H_t\|_\infty .
\]
For $2\le t\le n$ the worst-case gap over $\|H_t\|_\infty\le1$ has this order, even with PPT imposed across every cut. Indeed, the normalized local score constructed in \cref{sec:lower} lies in $[-1,1]$, so the corresponding observable has norm at most one. Its product minimum is nonnegative, yet a feasible state gives expectation at most $-c\,t^2/n^4$.

At $t=n$ with $\|H_n\|_\infty=O(n)$, the error in the \emph{total} energy is $O(1/n)$. This estimate concerns the minimum over pure tensor powers in each block. The unrestricted ground energy may be lower.

\subsection{Certificates for observables of different orders}\label{sec:sos}
The feasible set remains compact when positivity of the original operator is dropped. Indeed its partial transpose is still a density operator, and partial transpose is a continuous involution. The same energy bound holds if we drop $X\ge0$ while retaining Hermiticity, unit trace, Bose support and $X^\Gamma\ge0$ for the balanced cut. As we show below, this enlarged relaxation is dual to the balanced sum-of-squares certificate. Allowing a sum of observables at different retained sizes captures the requirement that one measure approximate all marginals.

For one-sided extensions, see Fang and Fawzi \cite{FF} for the duality with sum-of-squares certificates and Gribling, Laurent and Steenkamp \cite[Proposition 29]{GLS} for the moment formulation. For two retained sites of a single Bose-symmetric block, see Britz and Laurent \cite[Theorem~4.1]{Britz} for duality. In local dimension at least five, for every finite block length $n\ge2$, Gulati, Nechita and Park \cite[Theorem~8.16 and Corollary~8.18 of arXiv v4]{GNPark} give a Bose-symmetric state that is PPT across all cuts and has an entangled two-particle marginal. The marginal can depend on $n$. Zeiss and Berta \cite[full manuscript, Corollary~4.3]{ZB} treat the two-sided biquadratic problem with one retained site per block and PPT across every cut.

\panel{Dependence on the degree}
Related results include estimates for real maximally symmetric matrices \cite{BL} and for polynomial optimization on products of spheres \cite{Magron}. Taveira Blomenhofer et al.\ \cite[Theorem 2.19]{BSS} give a fourth-order convergence rate under a constraint qualification, with constants depending on the polynomial. See also \cite[full manuscript, Appendix C]{ZB} for the application of their hypercube bound to fixed marginals. In the Lean formalization accompanying \cite{BSS}, a separate bound for a homogeneous polynomial of even degree $D\ge4$ on a single real sphere in $m\ge3$ variables has error $O_m(D^4/r^4)$ times the oscillation of the polynomial for orders $r\ge8mD$ \cite[\S11]{Lean}. Here we control the operator norm of the observable defining the polynomial. For example, $W=\ket{0^t}\bra{1^t}+\ket{1^t}\bra{0^t}$ has norm one, whereas $\max_{\|u\|=1}|\Tr(WP_u^{\otimes t})|=2^{1-t}$. The normalizations differ. The following estimate has quadratic dependence on the number of retained sites and remains effective at full degree.

\begin{proof}[Proof of \cref{cor:sos}]
First, \cref{th:main} also holds for Hermitian $X$ of trace one supported on $\mathcal H_{\nn}$ with $X^\Gamma\ge0$, where $\Gamma$ denotes the balanced partial transpose. Indeed \cref{lem:positive} uses precisely this condition. The marginal transposes are positive by tracing out excess sites on each side of the cut. Thus \cref{lem:signed,lem:direct} and the reference argument in \cref{sec:short} apply as stated. For the trivial short-block bounds use $\|X_{\kk}\|_1\le\prod_i4^{d_i-1}$ by \cref{lem:inverse}. The one-site marginal of a single block is positive since the retained site may be chosen untransposed.

The real linear space of symbols $\Tr(W\Pi_{\nn})$ is isomorphic to the space of Hermitian operators on $\mathcal H_{\nn}$ by the monomial argument of \cref{sec:localize}. It contains the lower-degree terms by padding with unit norms. The cone of balanced squares on the right of \eqref{eq:sos} is closed by the Gram matrix argument of \cref{lem:minimax}, using a complex orthonormal basis for the specified factors. Any nonzero separating functional nonnegative on this cone corresponds by trace duality to a Hermitian $X$ for which $X^\Gamma\ge0$. Indeed, let $p_i=\lceil n_i/2\rceil$, $q_i=\lfloor n_i/2\rfloor$. For arbitrary $z$ on the full tensor product, set
\[
 f_z(u)=\left\langle z,\ \bigotimes_i
       (u_i^{\otimes p_i}\otimes \bar u_i^{\otimes q_i})\right\rangle .
\]
Then $L_X(|f_z|^2)=\bra z X^\Gamma\ket z$, since the square is the symbol of a partially transposed rank-one test compressed to $\mathcal H_{\nn}$. Conversely these forms exhaust the specified bidegrees. Thus $X^\Gamma\ge0$, and $\Tr X=\Tr X^\Gamma>0$ because partial transpose is invertible and the functional is nonzero. Normalize to trace one.

For the common ensemble of the extended upper bound we have
\[
 \sum_{\kk}\Tr(W_{\kk}X_{\kk})
 \ge \int p(u)\,\dif\mu(u)-C_{\dd}\sum_{\kk}R(\nn,\kk)\|W_{\kk}\|_\infty
 \ge p_{\min}-C_{\dd}\sum_{\kk}R(\nn,\kk)\|W_{\kk}\|_\infty .
\]
Thus every such functional is nonnegative on the left side of \eqref{eq:sos}, which proves the identity by separation. If $p\ge0$, add back $p_{\min}$ by expanding $p_{\min}\prod_i\big(\|u_i\|^{2p_i}\|\bar u_i\|^{2q_i}\big)$ into squared moduli of monomials.

Conversely, evaluate \eqref{eq:sos} by the functional of an admissible $X$. Set $\mathcal C=\conv\{(\Pi_{\kk}(u))_{\kk}:u\}$ and let $\mathcal D_{\kk}$ be the ball of Hermitian matrices of trace norm at most $C_{\dd}R(\nn,\kk)$. The minimum of the tuple objective on $\mathcal C$ is $p_{\min}$ because the same $u$ enters every coordinate. On $\prod_{\kk}\mathcal D_{\kk}$ the minimum is $-C_{\dd}\sum_{\kk}R(\nn,\kk)\|W_{\kk}\|_\infty$ by trace-norm duality. Hence every objective at $(X_{\kk})_{\kk}$ is at least its minimum on $\mathcal C+\prod_{\kk}\mathcal D_{\kk}$. Separation places the tuple in this compact convex set, recovering \eqref{eq:main} with the same constant. The exact shortest-block marginal uses the separate construction in \cref{sec:match}.

For sharpness take the local score operator for $p_{21}$ at size $(t,t)$, restrict it to $\mathcal H_{(t,t)}$ and divide by its score bound. The resulting operator is a contraction with nonnegative symbol vanishing at the poles. Its expectation under the state of \cref{lem:minimax} is at most $-c\,t^2/n^4$ by \cref{sec:lower}. Balanced squares have nonnegative expectation under this state, which forces the claimed shift.
\end{proof}

\panel{Singleton symbols}
For a contraction on one retained site in each of two equal blocks the shift in \eqref{eq:sos} is at most $C_{d_A,d_B}/n^4$, since only the pair term survives. For one block and one site $R=0$, so no shift is needed. The flip observable in the comparison above acts as a swap on the two orthogonal strings and vanishes on their complement. Its norm is one and its symbol has modulus bounded by $2|u_0u_1|^t\le 2^{1-t}$, attained at $u_0=u_1=1/\sqrt2$.

\panel{Relative entropy of entanglement}
For two fixed local dimensions under the assumptions of \cref{th:global}, a single ensemble also gives a relative entropy bound for every $t$. Mix the measure in that corollary with weight $n^{-4}$ of independent Haar draws, and write $Z_t$ for its state on $t$ particles per block. On the product of the two symmetric subspaces, of dimension $r_t$, the Haar component is $I/r_t$. Hence $\beta=\lambda_{\min}(Z_t)\ge n^{-4}/r_t$ there, while $T=\tfrac12\|X_{t,t}-Z_t\|_1=O(t^2/n^4)$. For quantum relative entropy with natural logarithms, Audenaert and Eisert \cite[Theorem~1]{AE} give
\[
 D(X_{t,t}\|Z_t)\le(\beta+T)\log(1+T/\beta)
 \le T[1+\log(1+T/\beta)]=O\!\left(\frac{t^2\log(1+t)}{n^4}\right),
\]
since $T/\beta\le C_{d_A,d_B}t^2 r_t$ and $r_t$ grows polynomially in $t$ at fixed local dimensions. Taking $t=n$, full separability of $Z_n$ bounds the relative entropy of entanglement of the entire state by $O(\log n/n^2)$ for $n\ge2$.

\clearpage

\phantomsection
\pdfbookmark[1]{References}{References}

\begingroup\small
\begin{thebibliography}{99}
\interlinepenalty=10000\setlength{\itemsep}{2.2pt}\setlength{\parskip}{0pt}\setlength{\parsep}{0pt}
\bibitem{deFinetti}
B.~de Finetti.
\href{https://www.numdam.org/item/AIHP_1937__7_1_1_0/}{La pr\'evision : ses lois logiques, ses sources subjectives}.
\emph{Annales de l'Institut Henri Poincar\'e} \textbf{7}, 1--68 (1937).

\bibitem{Stormer}
E.~St{\o}rmer.
Symmetric states of infinite tensor products of $C^*$-algebras.
\emph{Journal of Functional Analysis} \textbf{3}, 48--68 (1969).

\bibitem{HM}
R.~L.~Hudson and G.~R.~Moody.
\href{https://doi.org/10.1007/BF00534784}{Locally normal symmetric states and an analogue of de Finetti's theorem}.
\emph{Zeitschrift f\"ur Wahrscheinlichkeitstheorie und Verwandte Gebiete} \textbf{33}, 343--351 (1976).

\bibitem{CFS}
C.~M.~Caves, C.~A.~Fuchs and R.~Schack.
Unknown quantum states: the quantum de Finetti representation.
\emph{Journal of Mathematical Physics} \textbf{43}, 4537--4559 (2002). \arx{quant-ph/0104088}.

\bibitem{LNR}
M.~Lewin, P.~T.~Nam and N.~Rougerie.
Remarks on the quantum de Finetti theorem for bosonic systems.
\emph{Applied Mathematics Research eXpress} \textbf{2015}, 48--63 (2015). \arx{1310.2200}.

\bibitem{CKMR}
M.~Christandl, R.~K\"onig, G.~Mitchison and R.~Renner.
One-and-a-half quantum de Finetti theorems.
\emph{Communications in Mathematical Physics} \textbf{273}, 473--498 (2007).
\arx{quant-ph/0602130}.

\bibitem{Chiribella}
G.~Chiribella.
On quantum estimation, quantum cloning and finite quantum de Finetti theorems.
\emph{Lecture Notes in Computer Science} \textbf{6519}, 9--25 (2011).
\arx{1010.1875}.

\bibitem{Peres}
A.~Peres. Separability criterion for density matrices.
\emph{Physical Review Letters} \textbf{77}, 1413--1415 (1996). \arx{quant-ph/9604005}.

\bibitem{HHH}
M.~Horodecki, P.~Horodecki and R.~Horodecki.
Separability of mixed states: necessary and sufficient conditions.
\emph{Physics Letters A} \textbf{223}, 1--8 (1996).
\arx{quant-ph/9605038}.

\bibitem{Yu}
N.~Yu.
Separability of a mixture of Dicke states.
\emph{Physical Review A} \textbf{94}, 060101(R) (2016). \arx{1501.02957}.

\bibitem{QRS}
R.~Quesada, S.~Rana and A.~Sanpera.
Entanglement and nonlocality in diagonal symmetric states of $N$ qubits.
\emph{Physical Review A} \textbf{95}, 042128 (2017). \arx{1701.03399}.

\bibitem{TG}
G.~T\'oth and O.~G\"uhne.
Entanglement and permutational symmetry.
\emph{Physical Review Letters} \textbf{102}, 170503 (2009). \arx{0812.4453}.

\bibitem{Tura}
J.~Tura, R.~Augusiak, P.~Hyllus, M.~Ku\'s, J.~Samsonowicz and M.~Lewenstein.
Four-qubit entangled symmetric states with positive partial transpositions.
\emph{Physical Review A} \textbf{85}, 060302(R) (2012). \arx{1203.3711}.

\bibitem{Louvet}
J.~Louvet, E.~Serrano-Ens\'astiga, T.~Bastin and J.~Martin.
Nonequivalence between absolute separability and positive partial transposition in the symmetric subspace.
\emph{Physical Review A} \textbf{111}, 042418 (2025). \arx{2411.16461}.

\bibitem{LouvetRandom}
J.~Louvet, F.~Damanet and T.~Bastin.
Bound entanglement in symmetric random induced states.
\emph{Physical Review A} \textbf{113}, 042440 (2026). \arx{2510.23480}.

\bibitem{GNP}
A.~Gulati, I.~Nechita and C.~Pellegrini.
Entanglement in the Dicke subspace.
\href{https://doi.org/10.22331/q-2026-07-01-2150}{\emph{Quantum} \textbf{10}, 2150 (2026)}. \arx{2602.15800}.

\bibitem{BS}
S.~Beigi and P.~W.~Shor.
Approximating the set of separable states using the positive partial transpose test.
\emph{Journal of Mathematical Physics} \textbf{51}, 042202 (2010). \arx{0902.1806}.

\bibitem{DF}
P.~Diaconis and D.~Freedman.
Finite exchangeable sequences.
\emph{Annals of Probability} \textbf{8}, 745--764 (1980).

\bibitem{ZB}
J.~A.~Zeiss and M.~Berta.
The power of PPT in quantum de Finetti theorems.
\arx{2612.25029} (overview, 2026).
\href{https://hexagonmath.org/pdf/2612.00375v3}{Hexagon 2612.00375v3} includes the overview, the full manuscript beginning on p.~20, and the supplement.

\bibitem{MWW}
W.~Matthews, S.~Wehner and A.~Winter.
Distinguishability of quantum states under restricted families of measurements with an application to quantum data hiding.
\emph{Communications in Mathematical Physics} \textbf{291}, 813--843 (2009). \arx{0810.2327}.

\bibitem{JWXarg}
F.~G.~Jeronimo, P.~Wu and H.~Xu.
Optimal quantum de Finetti theorems via argmax rounding.
\arx{2608.02590} (2026).

\bibitem{JWXsphere}
F.~G.~Jeronimo, P.~Wu and H.~Xu.
An argmax principle for sum-of-squares relaxations on the sphere.
\arx{2608.02594} (2026).

\bibitem{BH}
F.~G.~S.~L.~Brand\~ao and A.~W.~Harrow.
Quantum de Finetti theorems under local measurements with applications.
\emph{Communications in Mathematical Physics} \textbf{353}, 469--506 (2017). \arx{1210.6367}.

\bibitem{LS}
K.~Li and G.~Smith.
Quantum de Finetti theorem under fully-one-way adaptive measurements.
\emph{Physical Review Letters} \textbf{114}, 160503 (2015). \arx{1408.6829}.

\bibitem{JWX}
F.~G.~Jeronimo, P.~Wu and H.~Xu.
A quantum de Finetti theorem for full LOCC.
\arx{2612.22902} (2026).

\bibitem{DPS}
A.~C.~Doherty, P.~A.~Parrilo and F.~M.~Spedalieri.
Complete family of separability criteria.
\emph{Physical Review A} \textbf{69}, 022308 (2004).
\arx{quant-ph/0308032}.

\bibitem{DPSm}
A.~C.~Doherty, P.~A.~Parrilo and F.~M.~Spedalieri.
Detecting multipartite entanglement.
\emph{Physical Review A} \textbf{71}, 032333 (2005). \arx{quant-ph/0407143}.

\bibitem{NOP}
M.~Navascu\'es, M.~Owari and M.~B.~Plenio.
Power of symmetric extensions for entanglement detection.
\emph{Physical Review A} \textbf{80}, 052306 (2009).
\arx{0906.2731}.

\bibitem{BC}
F.~G.~S.~L.~Brand\~ao and M.~Christandl.
Detection of multiparticle entanglement: quantifying the search for symmetric extensions.
\emph{Physical Review Letters} \textbf{109}, 160502 (2012). \arx{1105.5720}.

\bibitem{BBFS}
M.~Berta, F.~Borderi, O.~Fawzi and V.~B.~Scholz.
Semidefinite programming hierarchies for constrained bilinear optimization.
\emph{Mathematical Programming} \textbf{194}, 781--829 (2022). \arx{1810.12197}.

\bibitem{KZ}
G.~Ko\ss mann and J.~A.~Zeiss.
Fixed points in de Finetti hierarchies.
\arx{2607.23689} (2026).

\bibitem{BBG}
F.~Bohnet-Waldraff, D.~Braun and O.~Giraud.
\href{https://doi.org/10.1103/PhysRevA.96.032312}{Entanglement and the truncated moment problem}.
\emph{Physical Review A} \textbf{96}, 032312 (2017). \arx{1704.02277}.

\bibitem{ZG}
Y.~Zhao and T.~Gan.
Sharp degree bounds for Putinar certificates in terms of the positivity margin via analytic sums of squares.
\arx{2610.26976v2} (2026).

\bibitem{CL}
M.-D.~Choi and T.-Y.~Lam.
\href{https://doi.org/10.1007/BF01360024}{Extremal positive semidefinite forms}.
\emph{Mathematische Annalen} \textbf{231}, 1--18 (1977).

\bibitem{BHHA}
P.~Badzi\k{a}g, P.~Horodecki, R.~Horodecki and R.~Augusiak.
Separability in terms of a single entanglement witness.
\emph{Physical Review A} \textbf{88}, 010301(R) (2013). \arx{quant-ph/0703097}.

\bibitem{Fawzi}
H.~Fawzi.
The set of separable states has no finite semidefinite representation except in dimension $3\times2$.
\emph{Communications in Mathematical Physics} \textbf{386}, 1319--1335 (2021).
\arx{1905.02575}.

\bibitem{Choi}
M.-D.~Choi.
\href{https://doi.org/10.1016/0024-3795(75)90058-0}{Positive semidefinite biquadratic forms}.
\emph{Linear Algebra and its Applications} \textbf{12}, 95--100 (1975).

\bibitem{HK}
K.-C.~Ha and S.-H.~Kye.
Construction of exposed indecomposable positive linear maps between matrix algebras.
\emph{Linear and Multilinear Algebra} \textbf{64}, 2188--2198 (2016). \arx{1410.5545}.

\bibitem{Reznick}
B.~Reznick.
On the absence of uniform denominators in Hilbert's 17th problem.
\emph{Proceedings of the American Mathematical Society} \textbf{133}, 2829--2834 (2005). \arx{math/0306163}.

\bibitem{HSR}
M.~Horodecki, P.~W.~Shor and M.~B.~Ruskai.
Entanglement breaking channels.
\emph{Reviews in Mathematical Physics} \textbf{15}, 629--641 (2003). \arx{quant-ph/0302031}.

\bibitem{YBD}
L.~Ye, B.~Bergh and N.~Datta.
Quantum de Finetti theorems for states and channels in any distance measure.
\arx{2609.40343} (2026).

\bibitem{DW}
A.~C.~Doherty and S.~Wehner.
Convergence of SDP hierarchies for polynomial optimization on the hypersphere.
\arx{1210.5048} (2012).

\bibitem{FF}
K.~Fang and H.~Fawzi.
The sum-of-squares hierarchy on the sphere and applications in quantum information theory.
\emph{Mathematical Programming} \textbf{190}, 331--360 (2021). \arx{1908.05155}.

\bibitem{GLS}
S.~Gribling, M.~Laurent and A.~Steenkamp.
Bounding the separable rank via polynomial optimization.
\emph{Linear Algebra and its Applications} \textbf{648}, 1--55 (2022). \arx{2109.14494}.

\bibitem{Britz}
J.~Britz and M.~Laurent.
Semidefinite hierarchies for diagonal unitary invariant bipartite quantum states.
\arx{2512.06551v2} (2026).

\bibitem{GNPark}
A.~Gulati, I.~Nechita and S.-J.~Park.
Positive maps and extendibility hierarchies from copositive matrices.
\href{https://doi.org/10.1007/s00023-026-01763-3}{\emph{Annales Henri Poincar\'e} (2026)}. \arx{2509.15201v4}.

\bibitem{BL}
A.~Taveira Blomenhofer and M.~Laurent.
Moment-SOS and spectral hierarchies for polynomial optimization on the sphere and quantum de Finetti theorems.
\emph{SIAM Journal on Optimization} \textbf{36}, 204--232 (2026). \arx{2412.13191}.

\bibitem{Magron}
V.~Magron.
Convergence rates for polynomial optimization on set products.
\emph{SIAM Journal on Optimization} \textbf{36}, 1867--1886 (2026). \arx{2505.18580}.

\bibitem{BSS}
A.~Taveira Blomenhofer, S.~Gribling, D.~Henrion, M.~Korda, P.~Kumar, V.~Magron, L.~Slot, L.~F.~Vargas and J.~Vera.
Optimal degree bounds for sum-of-squares representations. \arx{2610.24638} (2026).

\bibitem{Lean}
OptimalConvergenceRates contributors.
\href{https://github.com/Lucas-Slot/OptimalConvergenceRates}{OptimalConvergenceRates}, Sec.~11, homogeneous sphere upper bound, Lean formalization, \texttt{sphereDimensionUpperRate\_membership} (accessed 20 December 2026).

\bibitem{AE}
K.~M.~R.~Audenaert and J.~Eisert.
Continuity bounds on the quantum relative entropy -- II.
\emph{Journal of Mathematical Physics} \textbf{52}, 112201 (2011). \arx{1105.2656}.

\bibitem{ESBL}
K.~Eckert, J.~Schliemann, D.~Bru\ss{} and M.~Lewenstein.
Quantum correlations in systems of indistinguishable particles.
\emph{Annals of Physics} \textbf{299}, 88--127 (2002). \arx{quant-ph/0203060}.

\bibitem{Aug}
R.~Augusiak, J.~Tura, J.~Samsonowicz and M.~Lewenstein.
Entangled symmetric states of $N$ qubits with all positive partial transpositions.
\emph{Physical Review A} \textbf{86}, 042316 (2012). \arx{1206.3088}.

\bibitem{TuraDS}
J.~Tura, A.~Aloy, R.~Quesada, M.~Lewenstein and A.~Sanpera.
Separability of diagonal symmetric states: a quadratic conic optimization problem.
\emph{Quantum} \textbf{2}, 45 (2018). \arx{1706.09423}.

\bibitem{Meckes}
E.~S.~Meckes.
\emph{The Random Matrix Theory of the Classical Compact Groups}.
Cambridge University Press (2019).

\bibitem{Eldan}
R.~Eldan.
Taming correlations through entropy-efficient measure decompositions with applications to mean-field approximation.
\arx{1811.11530} (2018).

\bibitem{EM}
A.~El Alaoui and A.~Montanari.
An information-theoretic view of stochastic localization.
\arx{2109.00709} (2021).

\bibitem{BKS}
B.~Barak, P.~Kothari and D.~Steurer.
Quantum entanglement, sum of squares, and the log rank conjecture.
\arx{1701.06321} (2017).

\bibitem{HNW}
A.~W.~Harrow, A.~Natarajan and X.~Wu.
Limitations of semidefinite programs for separable states and entangled games.
\emph{Communications in Mathematical Physics} \textbf{366}, 423--468 (2019). \arx{1612.09306}.

\bibitem{BHKKMP}
B.~Barak, S.~B.~Hopkins, J.~Kelner, P.~K.~Kothari, A.~Moitra and A.~Potechin.
A nearly tight sum-of-squares lower bound for the planted clique problem.
\arx{1604.03084} (2016).

\bibitem{HKPRSS}
S.~B.~Hopkins, P.~K.~Kothari, A.~Potechin, P.~Raghavendra, T.~Schramm and D.~Steurer.
The power of sum-of-squares for detecting hidden structures.
\arx{1710.05017} (2017).

\bibitem{PRtensor}
A.~Potechin and G.~Rajendran.
Machinery for proving sum-of-squares lower bounds on certification problems.
\arx{2011.04253} (2020). See also their
\href{https://www.proceedings.com/content/068/068431-2589open.pdf}{Sub-exponential time sum-of-squares lower bounds for principal components analysis},
\emph{Advances in Neural Information Processing Systems} \textbf{35} (2022), Theorem~3.2.

\bibitem{Schoenebeck}
G.~Schoenebeck.
\href{https://schoeneb.people.si.umich.edu/papers/Lasserre.html}{Linear level Lasserre lower bounds for certain $k$-CSPs}.
\emph{49th Annual IEEE Symposium on Foundations of Computer Science} (2008).

\bibitem{OWWZ}
R.~O'Donnell, J.~Wright, C.~Wu and Y.~Zhou.
\href{https://people.eecs.berkeley.edu/~jswright/papers/robust-giso.pdf}{Hardness of robust graph isomorphism, Lasserre gaps, and asymmetry of random graphs} (2013).

\bibitem{HDX}
M.~Hopkins and T.-C.~Lin.
Explicit lower bounds against $\Omega(n)$-rounds of sum-of-squares.
\arx{2204.11469} (2022).

\bibitem{Nikiforov}
V.~Nikiforov.
An extension of Maclaurin's inequalities.
\arx{math/0608199} (2006).

\bibitem{Hubener}
R.~H\"ubener, M.~Kleinmann, T.-C.~Wei, C.~Gonz\'alez-Guill\'en and O.~G\"uhne.
The geometric measure of entanglement for symmetric states.
\emph{Physical Review A} \textbf{80}, 032324 (2009). \arx{0905.4822}.

\bibitem{HMproduct}
A.~W.~Harrow and A.~Montanaro.
Testing product states, quantum Merlin--Arthur games and tensor optimisation.
\arx{1001.0017} (2010).

\bibitem{SWproduct}
M.~Soleimanifar and J.~Wright.
Testing matrix product states.
\arx{2201.01824} (2022).

\bibitem{BJWproduct}
J.~Beckey, F.~G.~Jeronimo and P.~Wu.
An optimal analysis of the product test.
\arx{2607.21477} (2026).

\bibitem{HilbertQuartic}
A.~Pfister and C.~Scheiderer.
An elementary proof of Hilbert's theorem on ternary quartics.
\arx{1009.3144} (2010).

\bibitem{TarskiSeidenberg}
J.~Bochnak, M.~Coste and M.-F.~Roy.
\emph{Real Algebraic Geometry}. Springer, Berlin (1998).

\bibitem{VOne}
J.~A.~Zeiss.
No Particle Left Behind: A Quantum de Finetti Theorem Without a Partial Trace.
\href{https://hexagonmath.org/2612.03079v1}{Hexagon 2612.03079v1} (2026). Lean~4 for v1 at
\url{https://github.com/JuliusAZeiss/no-particle-left-behind-lean}.

\end{thebibliography}

\endgroup
\end{document}